\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{microtype}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{booktabs,array,tabularx}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\DeclareMathOperator{\Vol}{Vol}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\rank}{rank}

\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\Ent}{H}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\var}{var}
\DeclareMathOperator{\ad}{ad}

\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\HH}{\mathcal H}
\newcommand{\M}{\mathcal M}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\B}{\mathscr B}
\newcommand{\Tt}{\mathsf T}
\newcommand{\V}{\mathbf V}
\newcommand{\dd}{\,d}
\newcommand{\cA}{\mathcal A}
\newcommand{\fall}[2]{(#1)^{\underline{#2}}}
\newcommand{\cG}{\mathscr G}
\newcommand{\cU}{\mathscr U}
\newcommand{\cZ}{\mathfrak Z}
\newcommand{\DD}{\mathscr D}
\newcommand{\KK}{\mathcal K}
\newcommand{\bk}{\boldsymbol\kappa}
\newcommand{\bh}{\boldsymbol h}
\newcommand{\bq}{\boldsymbol q}
\newcommand{\bz}{\boldsymbol z}
\newcommand{\one}{\mathbf1}
\newcommand{\len}{\ell}
\newcommand{\lab}{\mathrm{lab}}
\newcommand{\un}{\mathrm{un}}

\newcommand{\eff}{\mathrm{eff}}
\newcommand{\Ccal}{\mathcal C}
\newcommand{\Lcal}{\mathcal L}

\newcommand{\onorm}[1]{\lVert#1\rVert_T}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\allowdisplaybreaks[2]
\title[Odd quadratic strata in large genus]{Large-genus asymptotics for odd strata
of quadratic differentials}
\author{Helen W.\ J. Zhang}
\address{School of Mathematics, Hunan University}
\email{helenzhang@hnu.edu.cn}
\author{Chengdong Zhao}
\address{School of Mathematics and Statistics, Central South University}
\email{cdzhao@csu.edu.cn}
\date{December 16, 2026}
\hypersetup{pdftitle={Large-genus asymptotics for odd strata of quadratic differentials},
pdfauthor={Helen W. J. Zhang and Chengdong Zhao}}
\begin{document}
\begin{abstract}
Consider a stratum of quadratic differentials of complex dimension $D$
with labelled singularities of odd orders $d_i\ge-1$, including $p$
simple poles and $q$ simple zeros. We divide its Masur--Veech volume by
the product $\frac4\pi\prod_i\frac{2^{d_i+2}}{d_i+2}$ conjectured by
Aggarwal et al.\ and compute the first two large-genus corrections
uniformly for $p=O(\log D)$. The first is $-\pi^2/(24D)$. The coefficient
of $D^{-2}$ depends only on $p$ and $q/D$, with leading term
$-\pi^2p^3/96$ as $p$ grows. For bounded $p$ we obtain the mod-Poisson
law predicted by Duryev, Goujard and Yakovlev for cylinder counts on
non-hyperelliptic components. In the principal stratum with $n$ poles,
the error after the first correction is $o(D^{-1})$ precisely for
$n=o(g^{1/3})$, whereas the volume ratio tends to one precisely for
$n=o(g^{2/3})$. The area Siegel--Veech constant tends to $1/4$ if and
only if $n=o(\sqrt g)$. We compute the three transition profiles and,
at every positive pole density, the exponential decay rate of the volume
ratio and the linear growth rate of the area constant. A uniform expansion
of the linear Hodge polynomial on a fixed complex disc yields the full
volume expansion conjectured by Yang, Zagier and Zhang for fixed $n$.
We derive the area expansion from it, answering their question.
A coefficient estimate for the Hodge series also proves the
Bernoulli--Catalan sign conjecture.
\end{abstract}

\maketitle
\enlargethispage{10pt}
{\linespread{0.90}\selectfont\tableofcontents\par}
\clearpage

\section{Introduction}\label{sec:introduction}

How much information about the singularities of a quadratic
differential survives in its Masur--Veech volume at large genus?
The conjecture of Aggarwal, Delecroix, Goujard, Zograf and Zorich
\cite[Conjecture~1]{ADGZZ} assigns a local factor to each singularity.
We prove the product formula for odd orders with at most logarithmically
many poles. After division by the conjectured product, the entire
first correction depends only on the dimension of the stratum.
The number of zeros and their orders may vary simultaneously, from two
zeros of large order to a number of simple zeros linear in the genus.
At the next order it suffices to know the number of poles and
the ratio of the number of simple zeros to the dimension. We find
the full coefficient, including a term cubic in the number of poles.
An independent calculation in the principal family recovers this
coefficient and shows how the cubic term determines two critical scales.

How far does this universality persist? Consider the principal
family, with only simple zeros and $n$ simple poles. For
$n=\lfloor g^{3/5}\rfloor$ the product still predicts the volume
up to a relative error tending to zero, yet the area Siegel--Veech
constant grows like $g^{1/5}/192$. Even before this separation occurs,
the correction $-\pi^2/(24D)$ has ceased to be accurate to $o(D^{-1})$,
where $D$ is the complex dimension.
We determine the three thresholds, including what happens at each
of them.

\subsection{Volumes of odd strata}

Let $\cQ^{\lab}(\mu)$ be the stratum of pairs $(X,q)$, where $X$ is
a compact Riemann surface of genus $g$ and $q$ is a nonzero
meromorphic quadratic differential with labelled singularities
of orders $\mu=(d_1,\ldots,d_\ell)$. We assume throughout that
poles are simple. An \emph{odd signature} is a nonempty list of
odd integers $d_i\ge-1$ with $\sum_i d_i=4g-4$. Let $p(\mu)$ count the poles, and write
\begin{equation}\label{eq:intro-data}
 D=2g-2+\ell,\qquad
 \M(\mu)=\frac4\pi\prod_{i=1}^{\ell}\frac{2^{d_i+2}}{d_i+2}.
\end{equation}
When the stratum is nonempty, $D$ is its complex dimension.
The Masur--Veech volume
$\Vol\cQ^{\lab}(\mu)$ is the total volume of all labelled
components. We use the square-tiled counting convention of
\cite[(4.6)]{DGZZmeanders} and \cite[Section~4.1]{DGY}.
Section~\ref{sec:odd-count} compares this convention with the
period coordinates in the Hodge integral formula.
In particular a simple pole contributes a factor of two to $\M(\mu)$.
On each component the measure of a fixed positive area slice is
finite, so we can normalize it to a probability measure. For the
Masur--Veech theorem \cite{Masur,Veech} in the generality of quadratic
strata with simple poles, see \cite{Veech86,Veech90} and
\cite[Remark~1.3]{Lanneau08}. Finiteness passes to the finite
labelling cover. We treat ergodicity on each connected lift in
Lemma~\ref{o:lem:labelled-slice}.

Delecroix, Goujard, Zograf and Zorich conjectured the leading
term $(4/\pi)(8/3)^{4g-4}$ with relative error $O(g^{-1})$ in
the holomorphic principal stratum \cite[Conjecture~1.9]{DGZZ21}.
Aggarwal proved the leading equivalence in the principal
family with $20p(\mu)\le\log g$ \cite[Theorem~1.7]{AggQ}.
For general signatures, Aggarwal, Delecroix, Goujard, Zograf and
Zorich conjectured that the ratio to $\M(\mu)$ tends uniformly
to one for $p(\mu)\le\log g$ \cite[Conjecture~1]{ADGZZ}.

\begin{theorem}\label{thm:odd-volume-main}
Let $p=p(\mu)$, let $q$ count the simple zeros and put $X=q/D$.
For every fixed $B>0$, uniformly over odd signatures with
$p\le B\log(D+1)$, as $g\to\infty$,
\begin{equation}\label{r5:eq:intro-log-volume}
 \frac{\Vol\cQ^{\lab}(\mu)}{\M(\mu)}
 =1-\frac{\pi^2}{24D}+\frac{F(p,X)}{D^2}
       +O_B\!\left(\frac{(1+p)^6}{D^3}\right),
\end{equation}
where
\begin{equation}\label{r17:eq:F}
 F(p,X)=\frac{\pi^2}{96}(-p^3+9p^2-24p+12)
     +\pi^4\left(\frac1{1152}-\frac{9(p-2)X^2}{512}\right).
\end{equation}
\end{theorem}

The formula uses the actual value of $X$ for each signature.
Since $3q\le2D-p$, it gives, for each fixed $P$ and $p\le P$,
\begin{equation}\label{eq:odd-volume-main}
 \frac{\Vol\cQ^{\lab}(\mu)}{\M(\mu)}
 =1-\frac{\pi^2}{24D}+O_P(D^{-2}).
\end{equation}
For $p\to\infty$ in the logarithmic range, the difference between
the volume ratio and $1-\pi^2/(24D)$ is asymptotic to
$-\pi^2p^3/(96D^2)$. At $p=2$ the dependence on $X$ disappears.

This proves the odd-signature case of \cite[Conjecture~1]{ADGZZ}
and the volume prediction of Duryev, Goujard and Yakovlev
\cite[Conjecture~8.2 and Remark~8.1]{DGY}, with the product over
all singularities. Yang, Zagier and Zhang predicted the correction
$-\pi^2/(144g)$ for fixed $n$ in the principal family
\cite[Conjecture~1]{YZZ}. There $D=6g+O_n(1)$. With two singularities
$D=2g$, so the coefficient of $1/g$ is three times as large in
absolute value. Expressing the correction in terms of $D$ accounts
for the difference.

To see where dependence on the zero orders first appears, take $g=3k+1$ with $k\ge1$
and compare the two holomorphic signatures
\[
 \mu_k=(3^{4k}),\qquad \nu_k=(8k+1,1^{4k-1}).
\]
Both have $4k$ zeros and dimension $D=10k$. All zeros of $\mu_k$
have order three, whereas all but one of the zeros of $\nu_k$ are
simple. After division by their respective products, both volumes are
$1-\pi^2/(240k)+O(k^{-2})$. Yet $X$ tends to $0$ and $2/5$,
respectively, so
\[
 \lim_{k\to\infty}D^2\left(
 \frac{\Vol\cQ^{\lab}(\nu_k)}{\M(\nu_k)}
 -\frac{\Vol\cQ^{\lab}(\mu_k)}{\M(\mu_k)}\right)
 =\frac{9\pi^4}{1600}.
\]
The two examples give the same first correction for different reasons.
In the first, the correction comes entirely from a degeneration.
In the second, both the completed count and the subtraction of
degenerations contribute. Section~\ref{sec:odd-spectrum} explains why
their sum is independent of the number of simple zeros at first order.

\subsection{Three thresholds in the principal family}

Write
\begin{equation*}
 \cQ_{g,n}=\cQ^{\lab}(1^{4g-4+n},-1^n),\qquad
 M_{g,n}=\frac{2^{12g+4n-10}}{3^{4g+n-4}\pi}.
\end{equation*}
Here $n$ is the number of poles and $D=6g-6+2n$.
The product in \eqref{eq:intro-data} specializes to $M_{g,n}$.
Set $V_{g,n}=\Vol\cQ_{g,n}/M_{g,n}$ and
$c_{g,n}=c_{\mathrm{area}}(\cQ_{g,n})$.
The area Siegel--Veech constant records the quadratic growth of
area-weighted cylinder counts on a typical flat surface.
For the mean value formula and the almost-sure counting theorem
see Veech \cite{Veech98} and Eskin and Masur \cite{EM01}.
We use the area normalization of \cite[(1.4)]{EKZ}.

The question of how many poles the large-genus predictions tolerate
was raised in \cite[Remark~2]{ADGZZ}. The following theorem allows
arbitrary sequences of pole numbers.

\begin{theorem}\label{thm:growing-poles}
Let $n=n(g)$ be nonnegative integers and let $g\to\infty$.
For $t\in[0,\infty]$ the following implications hold, with the
right sides interpreted by continuity in the extended real line:
\begin{align*}
 n/g^{1/3}\to t &\quad\Longrightarrow\quad
 D(V_{g,n}-1)\longrightarrow -\frac{\pi^2}{24}
                      \left(1+\frac{t^3}{24}\right),\\
 n/\sqrt g\to t &\quad\Longrightarrow\quad
 c_{g,n}\longrightarrow\frac14+\frac{t^2}{192},\\
 n/g^{2/3}\to t &\quad\Longrightarrow\quad
 V_{g,n}\longrightarrow\exp\!\left(-\frac{\pi^2t^3}{3456}\right).
\end{align*}
Moreover, if $n\to\infty$ and $n=o(g)$, then
$c_{g,n}-1/4\sim n^2/(192g)$.
\end{theorem}

Each of the three conclusions at $t=0$ is an equivalence
(Corollary~\ref{g:cor:thresholds}). The first threshold concerns
the precision of the volume approximation. The last two concern
the limiting values of two distinct observables.
The origin of the exponents can be seen in the two estimates
\[
 \log V_{g,n}=-\frac{\pi^2}{144g}
 -\frac{\pi^2 n^3}{3456g^2}+o(g^{-1}+n^3/g^2),\qquad
 c_{g,n}-\frac14\sim\frac{n^2}{192g}
\]
for $n\to\infty$, $n=o(g)$. The cubic term first changes the
coefficient of $1/g$ and later changes the limiting volume ratio.
The area constant changes between these two events.
The estimates require uniform remainders, since a fixed-$n$
expansion alone says nothing about these limits.

\begin{figure}[htbp]
\centering
\renewcommand{\arraystretch}{1.32}
\begin{tabular}{@{}lcccc@{}}
\toprule
Quantity & $\alpha_*$ & $\alpha<\alpha_*$ &
 $\alpha=\alpha_*$ & $\alpha>\alpha_*$\\
\midrule
$D(V_{g,n}-1)$ & $1/3$ & $-\pi^2/24$ & $-25\pi^2/576$ & $-\infty$\\
$c_{g,n}$ & $1/2$ & $1/4$ & $49/192$ & $+\infty$\\
$V_{g,n}$ & $2/3$ & $1$ & $\exp(-\pi^2/3456)$ & $0$\\
\bottomrule
\end{tabular}
\caption{Limits for $n=\lfloor g^\alpha\rfloor$, $\alpha>0$.
Each row uses its own critical exponent $\alpha_*$.}
\label{fig:pole-scales}
\end{figure}

We also determine the behavior at positive pole density. For every
$u>0$ there are real analytic rates $I(u)<0$ and $J(u)>0$ such that
\[
 n/g\longrightarrow u \quad\Longrightarrow\quad
 \frac{\log V_{g,n}}g\longrightarrow I(u),\qquad
 \frac{c_{g,n}}g\longrightarrow J(u).
\]
The volume rate is strictly concave, with
$u\log(3\pi^2/32)<I(u)<0$. Propositions~\ref{g:prop:global}
and~\ref{g:prop:area-density} extend the formulas obtained near zero
by the saddle-point method. For $n/g\to\infty$ we obtain
$\log V_{g,n}/n\to\log(3\pi^2/32)$ and $c_{g,n}/n\to1/(6\pi^2)$.

The volume and area limits establish the principal cases of
\cite[Conjectures~1 and~2]{ADGZZ} throughout the stated logarithmic
range. In Remark~2 of the published version of \cite{ADGZZ}, the authors
suggested that both asymptotics might hold for $n\le g^\alpha$ for
each fixed $\alpha<1$. The unlabelled principal stratum is connected
and non-hyperelliptic in large genus \cite{Lanneau08}. Labelling the
singularities leaves the area constant unchanged. Taking
$n=\lfloor\sqrt g\rfloor$ for the area constant and
$n=\lfloor g^{2/3}\rfloor$ for the volume gives counterexamples to
the two proposed extensions.

The two-parameter problem also differs from taking the limits successively.
For fixed genus $g\ge1$ and $n\to\infty$, Chen, M\"oller and
Sauvaget obtained the volume asymptotic
$\Vol\cQ_{g,n}\sim\kappa_g n^{g/2}(\pi^2/2)^n$ \cite[Theorem~1.4]{CMS}.
Yang, Zagier and Zhang gave a recursion for the constant $\kappa_g$
\cite[Corollary~4]{YZZ}. Rafi and Zorich studied another fixed-genus
regime in which one zero order grows with the number of simple poles
\cite[Theorem~1.3]{RZmany}.

The two parts can be read independently. For the geometry of
general odd strata, the next result gives the cylinder law.
For the analytic input behind the thresholds, one can pass directly
to Theorem~\ref{p:thm:Hodge-polynomial}.

\subsection{Cylinders on square-tiled surfaces}

Counting square-tiled surfaces gives a discrete description of
the volume. For the covering construction in the quadratic case
see Eskin and Okounkov \cite[Section~1.2.4]{EO06}.
Fix a connected component $\Ccal$. Count isomorphism classes of
surfaces of area at most $A$ with weight $1/|\Aut|$, as in
\cite[Convention~3.3]{DGZZmeanders}. Let $K$ denote the number of maximal horizontal cylinders.
We write $\PP_{\Ccal}$ and $\EE_{\Ccal}$ for probability and expectation
in the limiting distribution as $A\to\infty$. On a fixed component, ordinary counting gives
the same limit (Lemma~\ref{o:lem:weights}). Only then do we let the
genus grow.

Put
\begin{equation*}
 \Phi_m(t)=[z^m]\exp\left(\frac t2
                  \sum_{j\ge1}\frac{\zeta(2j)}jz^j\right),\qquad
 Q_D^{\rm ref}(t)=\frac{\Phi_{D/2}(t)}{\Phi_{D/2}(1)}.
\end{equation*}
The polynomial $Q_D^{\rm ref}$ is the probability generating function for the
number of cycles in the weighted permutation model of
Delecroix, Goujard, Zograf and Zorich. They related this model to
cylinder counts in the holomorphic principal stratum
\cite[Sections~1 and~3]{DGZZ22}. For $F(t)=\sum_k f_kt^k$, write
$\|F\|_T=\sum_k|f_k|T^k$.

A horizontal singular leaf is a connected component of the graph of
horizontal saddle connections. The vertical definition is the same
with the direction rotated by $\pi/2$. The independence of the two
directions in the fixed-component counting limit follows the method
of \cite[Theorems~4.8 and~4.16, Corollary~4.24]{DGZZmeanders}.
Here we estimate the probability of having more than one singular
leaf as the component and the genus vary.

\begin{theorem}\label{thm:cylinder-main}
Fix $P\ge0$. Let $\Ccal$ be a non-hyperelliptic connected component of
an unlabelled odd stratum with $p(\mu)\le P$. For each fixed $1\le T<3$,
uniformly over these components as $g\to\infty$,
\begin{equation}\label{eq:cylinder-main}
 \left\|\EE_{\Ccal}t^K-Q_D^{\rm ref}(t)\right\|_T
 =O_{P,T}\!\left(D^{(T-3)/2}\right).
\end{equation}
For each compact $E\subset\{|t|<2\}$, uniformly for $t\in E$,
\[
 \EE_{\Ccal}t^K =
 D^{(t-1)/2}\frac{\sqrt\pi}{\Gamma(t/2)}
             \bigl(1+O_{P,E}(D^{-1})\bigr).
\]
The relative estimate at $t=0$ is understood after removing the
common factor $t$. With probability $1-O_P(D^{-1})$, all
singularities lie on a single horizontal singular leaf and on a single
vertical singular leaf. These assertions also hold on each connected
fully labelled lift of $\Ccal$. The singular-leaf estimate holds on
the full stratum as well.
\end{theorem}

For the holomorphic principal stratum, Delecroix, Goujard, Zograf and
Zorich proved concentration on one singular leaf in each direction
and mod-Poisson convergence on $|t|<8/7$
\cite[Theorems~1.4(a) and~1.12]{DGZZ22}. In
\cite[Section~6.2, Conjecture~2]{DGZZ22} they proposed a uniform
mod-Poisson estimate on non-hyperelliptic components of holomorphic
quadratic strata. Taking $p=0$ in Theorem~\ref{thm:cylinder-main}
proves this prediction for every signature of odd orders. Allowing
boundedly many poles gives both assertions of
\cite[Conjecture~8.1]{DGY} for the odd signatures specified in their
Remark~8.1, with the relative estimate
on compact subsets of $|t|<2$. At $T=1$, \eqref{eq:cylinder-main}
also bounds the $\ell^1$ error of the cylinder probabilities by
$O_P(D^{-1})$. Section~\ref{sec:cylinders} gives the fixed-count
probabilities, the mean and variance, and a central limit theorem.

\subsection{The principal family and its Hodge polynomial}

For the principal strata we have a second method of computing
volumes, which also gives all higher corrections. It uses
Aggarwal's leading asymptotic \cite[Theorem~1.7]{AggQ}, so
Part~\ref{part:principal} can be read independently of Part~\ref{part:odd}.

Yang, Zagier and Zhang already proposed studying the genus series
at fixed pole number and the associated shifted difference
\cite[Remark~1, (20)--(21)]{YZZ}. For growing pole numbers it is
useful to keep the marking variable complex throughout the
large-genus analysis.

The Hodge formula of Chen, M\"oller and Sauvaget
\cite[Theorem~1.3]{CMS} expresses these volumes through linear Hodge
integrals. We retain the degree of the Hodge class by defining,
for $g\ge2$,
\begin{equation}\label{p:eq:Hodge-polynomial}
 b_{g,j}=\frac{\langle\lambda_j\tau_2^{3g-3-j}\rangle_g}
 {(3g-3-j)!},\qquad
 P_g(s)=\sum_{j=0}^g b_{g,j}s^j.
\end{equation}
The brackets denote intersections of Hodge and cotangent-line
classes. The conventions are recalled in
Section~\ref{sec:hodge-borel}. Set
\begin{equation}\label{p:eq:Hodge-scale}
 K_g=\frac{2^{10g-11}}{3^{4g-4}\pi^{6g-5}}
       \frac{\Gamma(6g-6)}{\Gamma(4g-3)}.
\end{equation}
The same volume formula gives
$P_g(1)/K_g=\Vol\cQ_{g,0}/M_{g,0}$.

For one pole we already need the derivative of $P_g$. Write $H_{g,n}$
for the Hodge factor in the volume formula \eqref{p:eq:volume}.
The string and dilaton relations \eqref{p:eq:string-product} give
\[
 H_{g,0}=P_g(1),\qquad
 H_{g,1}=\sum_{j=0}^g(5g-5-j)b_{g,j}
        =(5g-5)P_g(1)-P'_g(1).
\]
More generally, if $s=\sqrt{1-2x}$ with $s(0)=1$, then
$H_{g,n}=n![x^n]s^{-(5g-5)}P_g(s)$.
Thus $s$ records Hodge degree and extraction in $x$ selects the number
of poles. A fixed complex neighbourhood of $s=1$ will allow the
extraction order $n$ to grow with $g$ in Section~\ref{sec:growing-poles}.

\begin{theorem}\label{p:thm:Hodge-polynomial}
There exist a complex disc $U$ centred at $1$ and functions $\chi$ and
$\mathcal D_k$, $k\ge0$, holomorphic on a neighbourhood of $\overline U$,
with $\chi(1)=0$ and $\mathcal D_0(1)=1$, such that for every integer
$R\ge0$ and all sufficiently large integer $g$,
\begin{equation}\label{p:eq:uniform-Hodge-polynomial}
 \frac{P_g(s)}{K_g}
 =e^{g\chi(s)}\left(
   \sum_{k=0}^R\frac{\mathcal D_k(s)}{g^k}+\mathcal R_{g,R}(s)
   \right),
 \qquad
 \sup_{s\in U}|\mathcal R_{g,R}(s)|\le C_Rg^{-R-1}.
\end{equation}
The disc $U$ is independent of $R$, and $\mathcal R_{g,R}$ is holomorphic
on $U$.
\end{theorem}

In terms of the action $\cA(x)$ constructed in
Section~\ref{sec:singularities}, the phase is
\[
 \chi(s)=5\log s+\phi\bigl((1-s^2)/2\bigr),\qquad
 \phi(x)=-2\log\frac{\cA(x)}{\cA(0)},\qquad
 \phi'(0)=\frac{48}{\pi^2}.
\]
Here $\log s$ vanishes at $s=1$ and $\phi(0)=0$. The function $\phi$
is the exponential rate of the Hodge potential in the pole variable $x$.
It will also determine the saddle point when the pole number grows.

For fixed $n$, Cauchy's formula extracts the $n$th derivative
of the Hodge potential at zero. The recurrence for adding a marking
gives polynomial dependence on $n$. Two transport equations
identify the coefficients of the normalized expansion over
$\Q[\pi^2]$ for $n\ge2$. Polynomial identity then gives the
same conclusion for $n=0,1$.

\begin{theorem}\label{thm:principal-main}
There is a unique sequence $m_j(N)\in\Q[\pi^2,N]$, $j\ge0$, such that
for every fixed integer $n\ge0$ and every
integer $R\ge0$,
\begin{equation}\label{eq:principal-main}
 \frac{\Vol\cQ_{g,n}}{M_{g,n}}
 =\sum_{j=0}^{R}\frac{m_j(n)}{g^j}+O_{R,n}(g^{-R-1})
 \qquad(g\longrightarrow\infty).
\end{equation}
The initial coefficients are $m_0=1$ and $m_1=-\pi^2/144$.
For every $j\ge2$, $\deg_N m_j=\lfloor3j/2\rfloor$.
\end{theorem}

This proves \cite[Conjecture~1]{YZZ}, including the formulas for
$m_0,\ldots,m_3$ in the revised text. Section~\ref{sec:principal-expansions}
gives a finite procedure for computing the polynomials and identifies
their highest-degree coefficients.

At $s=1$, uniqueness of the expansion gives $\mathcal D_k(1)=m_k(0)$.
The two volume formulas agree through the second correction
(Section~\ref{sec:principal-expansions}). At first order, for fixed $n$, the
dimension of the principal stratum is $6g-6+2n$, so
\begin{equation*}
 -\frac{\pi^2}{24D}
 =-\frac{\pi^2}{144g}+O_n(g^{-2})
 \qquad\text{on }\cQ_{g,n}.
\end{equation*}

\subsection{Area Siegel--Veech constants}

Goujard's formulas express the contributions of cylinder configurations
through ratios of boundary and ambient volumes
\cite[Section~1.3 and Theorem~1]{GoujardSV}. For principal strata,
Goujard gives the resulting identity in terms of volumes
\cite[Section~4.2, Corollary~1]{GoujardSV}. Yang, Zagier and Zhang write
it in terms of Hodge integrals \cite[(90)]{YZZ}.
Aggarwal used this relation to obtain the limit $1/4$ for each fixed
number of poles \cite[Theorem~1.8 and Section~11]{AggQ}.

Theorem~\ref{a:transfer} proves that a complete polynomial volume
expansion for the principal family gives a complete polynomial area
expansion and preserves the degree bound $2j$ at order $g^{-j}$.
Although the separating sum grows with the genus, only finitely many
low-genus endpoints contribute to any prescribed order.

Applying this transfer to the principal-volume expansion gives the
following asymptotics for the area constant.

\begin{theorem}\label{thm:area-main}
There is a unique sequence $c_j(N)\in\Q[\pi^2,N]$, $j\ge0$, such that
for every fixed integer $n\ge0$ and every
integer $R\ge0$,
\begin{equation*}
 c_{\mathrm{area}}(\cQ_{g,n})
 =\sum_{j=0}^{R}\frac{c_j(n)}{g^j}+O_{R,n}(g^{-R-1}).
\end{equation*}
For every $j\ge1$, $\deg_N c_j=j+1$. The first two coefficients are
\begin{equation*}
 c_0(N)=\frac14,\qquad
 c_1(N)=\frac{N^2-9N+12}{192}+\frac{\pi^2}{1152}.
\end{equation*}
\end{theorem}

Theorem~\ref{a:transfer} answers the question at the end of
\cite[Section~4]{YZZ} about the implication from the volume expansion
to the area expansion. Theorem~\ref{thm:area-main} proves the expansion
and polynomiality in \cite[Conjecture~2]{YZZ}. In the additive
normalization of their (91) the constant term is $1/4$, and the three
positive-order coefficients printed in the revised text must each be
divided by four. We give the comparison in
Section~\ref{a:sec:initial}.

\subsection{What the two proofs have in common}

In both proofs a term that could dominate the first observable
correction disappears. In Part~\ref{part:odd} this happens when we
pass from a completed graph count to connected surfaces with positive
edge lengths. In Part~\ref{part:principal} it happens when we divide
the Hodge integral by the volume scale. The estimates needed to
exhibit these cancellations are different.

\subsubsection{Summing the graphs before estimating them}
Chen, M\"oller and Sauvaget expressed volumes of odd strata as
intersection numbers on compactified projectivized strata
\cite[Theorem~1.2]{CMS}. In the principal case the graph formula
of \cite{DGZZ21} involves ordinary $\psi$-class intersections.
Andersen et al.\ recover these volumes as constant terms of
polynomials governed by topological recursion \cite{ABCDGLW}.

For odd strata, Duryev, Goujard and Yakovlev express completed
volumes through Witten--Kontsevich combinatorial classes and recover
the actual volumes by wall corrections when there are at least three
singularities \cite[Definition~2.5 and Theorem~2.6]{DGY}.
They discuss estimating the individual intersection numbers and
explain the difficulty of uniform estimates when the valencies vary
\cite[Sections~8.1--8.2]{DGY}. We sum over cylinder pairings first.
This replaces the need for separate asymptotics of the individual
intersection numbers by bounds for one sum over strict partitions.
The distinction between the two volumes appears already in a
one-loop ribbon graph. Two perimeters may vary freely when computing
a local polynomial. Gluing the ends of a cylinder forces them to agree.
This can put the entire integral on a wall where the polynomial
counts a graph with a zero length.

The first contraction uses the odd trace averages of Di Francesco,
Itzykson and Zuber \cite[Proposition~(K$'$)]{DFIZ} and Schur
$Q$-identities \cite{Macdonald,Okada}. Spin-character coefficients
already occur in \cite[Appendix~B]{DGY}. In
Sections~\ref{sec:odd-count} and~\ref{sec:two-contractions} we combine
this calculation with a second contraction pairing the cylinder ends,
retain the cylinder variable, and extract the connected part by a
cumulant. The single row gives precisely the weighted permutations of
\cite{DGZZ22}. We estimate the other rows uniformly in the valencies.
For a relative estimate at complex $t$ the coefficient norm alone
does not suffice. At $t=-1$ its error bound is as large as the single
row. Propositions~\ref{o:prop:complex-source} and~\ref{o:prop:complex-actual}
retain the dependence on $\operatorname{Re}t$ through the geometric
subtractions.

M\"oller and Prado identify the completed volume with an intersection
on the double ramification cycle \cite[Theorem~1.1]{MP}.
Their two-singularity wall formula \cite[Theorem~6.2]{MP}
complements the range of \cite{DGY}.
For orders at least three their joining coefficient uses the
genus-zero isoresidual count of Chen, Gendron, Prado and Tahar
\cite{CGPT}. Appendix~\ref{app:small-corners} gives a direct proof
by Lagrange inversion, including the cases of a simple pole and
a simple zero. The estimate used in Part~I needs only an upper bound
for these joinings. In the Abelian setting, uniform leading asymptotics
and a uniform first correction were obtained in \cite{AggAb,CMSZ},
and higher expansions in several families in \cite{CMZ,Sauvaget18,Sau}.

To see what the estimates must resolve, let $p$ count simple poles
and $q$ simple zeros. At $t=1$ the first terms of the unrestricted
sum, the disconnected subtraction and the wall subtraction have
signed numerators
\[
 \underbrace{3q(p-2)}_{\text{partition }(D-2,2)}
 \;-\underbrace{3pq}_{\text{disconnected}}
 \;-\underbrace{2(2D-p-3q)}_{\text{wall}}
 =-4D+2p
\]
with common factor $\pi^2/(96D^2)$. The first subtraction cancels
the mixed term. The second removes the remaining dependence on $q$.
To see the cubic term, retain also the choices involving only poles
in the row $(D-2,2)$ and the dimension-two subtraction. In the same
units these contribute
$3\binom{p-1}{4}-3\binom{p-1}{3}-3\binom p4=-6\binom{p-1}{3}$. This accounts for the term
$-\pi^2p^3/(96D^2)$ in \eqref{r5:eq:intro-log-volume}
(Section~\ref{r5:sec:log-volumes}).
The complete second correction also involves defects up to six,
pairs of marked components and two genus-one satellites.
The unrestricted count contains terms in $X^4$ and in $X$ times
the number of order-three zeros divided by $D$. Both cancel against
disconnected components. The remaining dependence on zero orders
is the quadratic term of \eqref{r17:eq:F}.
Section~\ref{sec:cylinders} treats the passage to components and
the joint horizontal and vertical laws.

\subsubsection{Keeping the pole variable through the genus limit}
The two Hodge equations of Yang, Zagier and Zhang
come from Buryak's Hodge--ILW correspondence \cite{Buryak15,Buryak16,YZZ}.
Kazarian obtained a quadratic recursion for the linear Hodge
integrals from the KP hierarchy \cite{Kazarian}. Borot, Eynard and
Giacchetto proved factorial bounds for topological recursion
amplitudes and discussed their application to principal-stratum
volumes \cite[Sections~5--6]{BEG}. Related large-genus results for
$\psi$-class intersections include the Borel analysis of \cite{EGGGL}
and the uniform estimates of \cite{GYZ}.
There is a useful comparison with the $j=0$ summand of $H_{g,n}$.
For the underlying pure $\psi$ integral, Guo, Yang and Zagier
\cite[Corollary~1]{GYZ} already obtain a transition at $\sqrt g$
in their normalization. Here the object is the full Hodge sum
divided by the principal volume scale.

In Sections~\ref{sec:hodge-borel} and~\ref{sec:singularities} we
locate the two dominant Borel singularities $\pm\cA(x)$,
$\cA(0)=\pi^3/24$. We continue the Borel transform near both of
them on a common disc in the marking variable $x$. A local Volterra
equation determines the singular exponent. The common disc is what
allows coefficient extraction of growing order. For the arithmetic
of the expansion we use the two equations of \cite{YZZ} on the
same local variation. Subtracting their transport equations
eliminates a derivative, yielding the recursion of
Section~\ref{sec:principal-expansions}. The passage from fixed $n$
to the first threshold uses an additional uniform estimate on
successive markings (Proposition~\ref{p:prop:uniform-log}).

At small pole density $u=n/g$, the Hodge and Gamma factors
each contribute $5u^2/24$ to their respective exponential rates.
The difference starts at cubic order in the limiting rate, giving
$-\pi^2 n^3/(3456g^2)$. In the common range $n=O(\log g)$ the same
coefficient follows from \eqref{r5:eq:intro-log-volume} on setting
$D=6g-6+2n$. The Hodge calculation tracks this term further, first
when it competes with $1/g$ and then when it is of order one. In Goujard's area formula the pole pair survives
at order $n^2/g$. This explains all three powers in
Figure~\ref{fig:pole-scales}. To go beyond the common complex disc,
we return to Kazarian's recursion. An upper bound for the whole
polynomial and a lower bound from a single Hodge degree give the
same exponential rate. Log-convexity then converts this rate into
a limit for adjacent coefficients, which is the input required for
the area constant (Section~\ref{g:sec:global}).

The Hodge expansion also gives a central limit theorem for Hodge
degree (Corollary~\ref{p:cor:Hodge-CLT}). Appendix~\ref{app:bernoulli-catalan}
proves the sign conjecture of Gibbons, Stokes and Veselov
\cite{GSV} at every positive even index by coefficient inequalities,
and uses the singular expansion separately to determine the size of
the numbers.

\clearpage
\part{Volumes and cylinders in odd strata}\label{part:odd}

The first correction to the volume comes from three terms.
Two of them already appear in dimension four, where a diagram
count can be carried out by hand. We use these examples to
distinguish the corrections for disconnected surfaces and for
vanishing edge lengths.

\section{Cylinder diagrams and perimeter polynomials}\label{sec:odd-count}

The two boundary circles of a cylinder have the same perimeter.
This elementary constraint has a consequence for volume computations.
A polynomial giving the volume of a ribbon graph sum at generic
perimeters need not give its value when two perimeters coincide. We
first count metrics with all lengths positive. We then construct the
polynomial and compare the two counts on the locus where we glue.

Two graphs will be useful. The horizontal saddle connections form a
ribbon graph, possibly disconnected. Its components are the vertices
of the \emph{cylinder graph}, with one edge for each cylinder.
For the use of singular layers in genus zero see \cite{AEZcount},
and for cylinder decompositions of pillowcase covers see
\cite[Section~2.3]{GMpil}. We use maximal cylinders and keep track of
their number throughout.

For an odd signature $\mu=(d_1,\ldots,d_\ell)$, put
$\kappa_i=d_i+2$ and $\bk=(\kappa_1,\ldots,\kappa_\ell)$.
Then $\sum_i\kappa_i=2D$, and both $\ell$ and $D$ are even.
For $g\ge0$ and $D>0$ we write
\begin{equation}\label{o:eq:Z-actual}
 Z_\mu(t)=\sum_{k\ge1}V_\mu^{(k)}t^k,
 \qquad Z_\mu(1)=\Vol\cQ^{\lab}(\mu),
 \qquad x_\mu(t)=\frac{Z_\mu(t)}{\M(\mu)}.
\end{equation}
Here $V_\mu^{(k)}$ is the contribution of surfaces with $k$
maximal horizontal cylinders. Empty strata contribute zero.
For $F(t)=\sum_k f_kt^k$ recall that
$\|F\|_T=\sum_k|f_k|T^k$. Write $F\preceq G$ if the coefficients
of $G-F$ are nonnegative.

\subsection{Periods and the counting measure}
Let $\widehat S$ be the orientation double cover of a surface $S$ in
our stratum. Write $\tau$ for its involution and $\widehat\Sigma$
for the preimage of the singularities. The square root $\omega$ of the
pulled-back differential defines an anti-invariant relative cohomology
class. Our integral lattice consists of the anti-invariant classes
taking values in $\ZZ+i\ZZ$ on the
anti-invariant subgroup of $H=H_1(\widehat S,\widehat\Sigma;\ZZ)$.

\begin{lemma}\label{o:lem:half-periods}
For an odd signature, $H^-=(1-\tau_*)H$. Thus the integral lattice
consists precisely of the anti-invariant classes taking values in
$\frac12(\ZZ+i\ZZ)$ on all of $H$.
\end{lemma}
\begin{proof}
Take a triangular decomposition of $S$ with vertex set the
singularities, allowing identified sides and vertices. Every vertex
is a branch point, including each simple pole. In the lifted
decomposition all open edges and faces occur in pairs. Orient
corresponding cells compatibly with $\tau$ and suppress the subscript
on the chain action.

If a relative $1$-chain $c$ represents an anti-invariant class, write
$(1+\tau)c=\partial F$ for an integral $2$-chain $F$.
Then $(1-\tau)F$ is an anti-invariant $2$-cycle. The group of
$2$-cycles is generated by the invariant fundamental cycle of the
connected cover, so $(1-\tau)F=0$. Pairing faces gives
$F=(1+\tau)F'$ over $\ZZ$. Now $c-\partial F'$ is an anti-invariant
chain, hence of the form $(1-\tau)c'$ by pairing edges. Every edge
is a relative cycle. This proves the inclusion $H^-\subseteq
(1-\tau_*)H$, and the reverse inclusion is immediate. The period
criterion follows from $\omega((1-\tau_*)c')=2\omega(c')$.
\end{proof}

We compare our measure with the explicit volume form in
\cite[(20)]{CMS}. Equation numbers in this comparison refer to the
published version of \cite{CMS}.
The boundary of an anti-invariant relative
cycle vanishes, since $\tau$ fixes $\widehat\Sigma$ pointwise and
$H_0(\widehat\Sigma;\ZZ)$ has no torsion. Thus $H^-$ is the
anti-invariant subgroup of absolute integral homology. Periods on
its basis in \cite[(17)]{CMS} are coordinates for our lattice.
The intersection in \cite[(15)]{CMS} imposes integrality on all of
$H$. By Lemma~\ref{o:lem:half-periods} this gives twice our lattice,
of index $4^D$ in it. The same factor occurs in
\cite[Proposition~4.3(3)]{DGZZmeanders}. Assigning covolume one to
this smaller lattice would divide our density by $4^D$.

We verify directly which density occurs in \cite[(20)]{CMS}. Write the
$D$ period coordinates in pairs $(u_j,v_j)$ and set
$z_j=(u_j-iv_j)/2$, $w_j=(u_j+iv_j)/2$. Each pair contributes
a real Jacobian of $1/4$. Thus our measure is $2^D$ times Lebesgue
measure in $(z,w)$. On a uniformizing chart of the projectivized
locus of covers, take $z_1\ne0$ and write
$(z,w)=r e^{i\theta}\sigma$ with $z_1(\sigma)=1$.
Let $h(\sigma)$ be the area of the cover at $\sigma$.
The local cone measure is
\[
 2^D\int_0^{2\pi}\!\int_0^{h(\sigma)^{-1/2}}
       r^{2D-1}\,dr\,d\theta\,d\mathrm{Leb}(\sigma)
 =\frac{2^D\pi}{D\,h(\sigma)^D}\,d\mathrm{Leb}(\sigma).
\]
This is \cite[(20)]{CMS} in real coordinates. The full phase interval
counts both $\omega$ and $-\omega$ over $q$. Integration on the
projectivized locus divides by the order-two deck group, as in
\cite[proof of Theorem~1.2]{CMS}. Thus the volume formulas in
\cite[Theorems~1.2 and~1.3]{CMS} have our normalization.

For a point of our lattice, integration from a point of
$\widehat\Sigma$ gives a map to
$\CC/(\frac12(\ZZ+i\ZZ))$ taking every marked point to zero and
intertwining $\tau$ with negation. Pull back the square of this torus.
The map ramifies only at zeros of $\omega$, all lying above zero. Thus
each open tile and each open edge has a distinct mate under $\tau$,
since a preserved one would have a fixed centre or midpoint off
$\widehat\Sigma$. This gives a tiling of $S$ by squares of side $1/2$.
Conversely, paths along lifted tile edges give half-integral relative
periods. The grid obtained by integration is independent of the marked
base point, so no choice of tiling is counted separately.

Let $\mathcal{ST}_\mu(2n)$ consist of the isomorphism classes of
such surfaces tiled by at most $2n$ squares. We impose all
singularity labels and count each class with weight $1/|\Aut(S)|$,
where automorphisms preserve the quadratic differential and the
labels. With the area slice $1/2$ we have
\begin{equation}\label{o:eq:count-volume}
 \Vol\cQ^{\lab}(\mu)
 =2D\lim_{n\to\infty}n^{-D}
   \sum_{S\in\mathcal{ST}_\mu(2n)}\frac1{|\Aut(S)|}.
\end{equation}
We use the reciprocal weight of \cite[Convention~3.3]{DGZZmeanders}
with label-preserving automorphisms, and the area cutoff of
\cite[Section~4.3, (4.6)]{DGZZmeanders}. See also
\cite{DGZZ21,GoujardVol} for the labelled normalization.
Restricting the sum to $k$ horizontal cylinders defines
$V_\mu^{(k)}$ in \eqref{o:eq:Z-actual}. We prove
\eqref{o:eq:count-volume} from the finite diagram counts in
Section~\ref{o:sec:tightness}. Lemma~\ref{o:lem:weights} compares
the resulting frequencies with those for unweighted counts.

Cyclic reparametrizations at fixed labelled vertices and the
permutations of equal-order singularity labels are different groups.
We use, respectively,
\begin{equation*}
 G_{\mathrm{rot}}(\bk)=\prod_{i=1}^{\ell} C_{\kappa_i},
 \qquad
 G_{\mathrm{lab}}(\mu)=\prod_d S_{m_d},
 \qquad m_d=\#\{i:d_i=d\}.
\end{equation*}
The first group occurs in the pairing formula. The second occurs only
when labels are forgotten in Section~\ref{sec:cylinders}.

\subsection{Diagrams and their lattices}
Fix a permutation $\sigma$ of $\{1,\ldots,2D\}$ whose cycles have
lengths $\kappa_i$, each assigned the label $i$. Let $\alpha$ be a
fixed-point-free involution. The $D$ transpositions of $\alpha$ are
the saddle connections, and the cycles of
\begin{equation*}
 \beta=\sigma\alpha,\qquad \beta(h)=\sigma(\alpha(h)),
\end{equation*}
are the boundary words of the ribbon graph. Every cycle of $\sigma$
is odd and $D$ is even, so $\beta$ is even. Its number of cycles is
therefore even, say $2K$.

Let $\varpi$ be an unordered pairing of these boundary cycles. The
cylinder graph $\Gamma_{\DD}$, for
$\DD=(\sigma,\alpha,\varpi)$, has one vertex for each orbit of
$\langle\sigma,\alpha\rangle$ and one edge for each pair in
$\varpi$. Multiple edges and loops are allowed. We sum over pairings for which $\Gamma_{\DD}$ is connected,
allowing several orbits of $\langle\sigma,\alpha\rangle$.

Temporarily order the boundary pairs as $(f_j^+,f_j^-)$, $1\le j\le K$,
and enumerate the saddle connections by $e$. Put
\begin{equation*}
 M_{fe}=\#\{\text{darts of edge }e\text{ in boundary }f\},\qquad
 A_{je}=M_{f_j^+,e}-M_{f_j^-,e},\qquad B_{je}=M_{f_j^+,e}.
\end{equation*}
Thus $M_{fe}\in\{0,1,2\}$. Define
\begin{equation*}
 E_{\DD}=\ker A,\qquad
 \Lambda_{\DD}=E_{\DD}\cap\ZZ^D,\qquad
 \KK_{\DD}=E_{\DD}\cap\RR_{>0}^D,\qquad b(x)=Bx.
\end{equation*}
The coordinate $x_e$ is twice the physical edge length. The equations
$Ax=0$ impose equality of the two boundary perimeters of every cylinder.
A diagram with empty $\KK_{\DD}$ contributes zero.

On the square pillowcase in Figure~\ref{o:fig:pillowcase}, take the
bottom boundary as $f^+$, the top as $f^-$, and order the saddle
connections as $AB,CD$. Each boundary traverses its saddle connection twice, so
\[
 M=\begin{pmatrix}2&0\\0&2\end{pmatrix},\qquad
 A=\begin{pmatrix}2&-2\end{pmatrix},\qquad
 B=\begin{pmatrix}2&0\end{pmatrix}.
\]
The perimeter equation gives $x_{AB}=x_{CD}$, and the common perimeter
in these coordinates is $2x_{AB}$. Thus $A\ZZ^2=B\Lambda_{\DD}=2\ZZ$,
and the positive integer widths realised by this diagram are precisely
the positive even integers.

\begin{figure}[tbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(342,90)
\small
\thinlines
\put(10,22){\framebox(100,50){}}
\multiput(60,24)(0,5){10}{\line(0,1){2}}
\put(10,41){\vector(0,1){12}}
\put(110,41){\vector(0,1){12}}
\put(24,22){\vector(1,0){16}}
\put(96,22){\vector(-1,0){16}}
\put(24,72){\vector(1,0){16}}
\put(96,72){\vector(-1,0){16}}
\multiput(10,22)(50,0){3}{\circle*{3}}
\multiput(10,72)(50,0){3}{\circle*{3}}
\put(10,14){\makebox(0,0){$A$}}
\put(60,14){\makebox(0,0){$B$}}
\put(110,14){\makebox(0,0){$A$}}
\put(10,81){\makebox(0,0){$C$}}
\put(60,81){\makebox(0,0){$D$}}
\put(110,81){\makebox(0,0){$C$}}
\put(60,0){\makebox(0,0){\footnotesize Cylinder cut open}}
\put(159,64){\line(1,0){43}}
\multiput(159,64)(43,0){2}{\circle*{3}}
\put(159,73){\makebox(0,0){$C$}}
\put(202,73){\makebox(0,0){$D$}}
\put(159,30){\line(1,0){43}}
\multiput(159,30)(43,0){2}{\circle*{3}}
\put(159,21){\makebox(0,0){$A$}}
\put(202,21){\makebox(0,0){$B$}}
\put(180,0){\makebox(0,0){\footnotesize Horizontal ribbon graph}}
\put(265,47){\line(1,0){58}}
\multiput(265,47)(58,0){2}{\circle*{5}}
\put(265,35){\makebox(0,0){$AB$}}
\put(323,35){\makebox(0,0){$CD$}}
\put(294,0){\makebox(0,0){\footnotesize Cylinder graph}}
\end{picture}
\caption{The square pillowcase in $\cQ(-1^4)$. Identify the vertical sides
by translation. On each horizontal boundary circle identify $x$ with
$2-x$, measuring $x$ in tile sides from the left edge. With twist origins at $A$ and $C$,
the integer coordinates are $b=2$, $h=1$, $r=0$, giving area $1/2$.
The four labelled points have cone angle $\pi$. The two horizontal saddle connections $AB$
and $CD$ are the two singular leaves. Each is traversed twice by a
boundary circle of the unique horizontal cylinder.}
\label{o:fig:pillowcase}
\end{figure}

Counting integer metrics requires both the real ranks of these maps
and the indices of their integral images.

\begin{lemma}\label{o:lem:metric-lattice}
For a diagram with connected cylinder graph,
\begin{equation*}
 \rank M=2K,\qquad \rank A=K,\qquad
 A\ZZ^D=\{z\in\ZZ^K:\textstyle\sum_jz_j\equiv0\pmod2\}.
\end{equation*}
In particular $K\le D/2$. The lattice-normalized measure on $E_{\DD}$ is
\begin{equation}\label{o:eq:kernel-measure}
 d\lambda_{\DD}
 =\frac{2}{\sqrt{\det(AA^{\mathsf T})}}\,
   d\mathcal H^{D-K}.
\end{equation}
If $c$ is the number of ribbon components and $C_\Gamma$ is the
unsigned incidence matrix of $\Gamma_{\DD}$, with loops counted twice,
then
\begin{equation}\label{o:eq:projected-lattice}
 B\Lambda_{\DD}
 =\{b\in\ZZ^K:C_\Gamma b\equiv0\pmod2\},
 \qquad [\ZZ^K:B\Lambda_{\DD}]=2^{c-1}.
\end{equation}
\end{lemma}
\begin{proof}
For each ribbon component, the corresponding block of $M$ is the
unsigned vertex--edge incidence matrix of its dual graph. That dual
graph is connected and non-bipartite since the dual walk around any original
vertex has odd length $\kappa_i$. Loops are allowed.
For a connected non-bipartite graph, the unsigned incidence matrix has
full row rank and its integer image is the even-sum sublattice. To see
this, take an alternating sum of the edge columns along a walk of
length $m$ from $v$ to $w$. This gives $e_v-(-1)^m e_w$.
An odd closed walk gives $2e_v$, and walks from $v$ to each vertex
then give all differences $e_w-e_v$. These vectors generate the
even-sum sublattice. This is also
the lattice fact in \cite[Lemma~3.4]{DGY}. Consequently
\begin{equation}\label{o:eq:M-image}
 M\ZZ^D
 =\left\{y\in\ZZ^{2K}:
     \sum_{f\text{ in component }v}y_f\equiv0\pmod2
     \text{ for each }v\right\}.
\end{equation}
This proves $\rank M=2K$. Since the map taking paired differences
has rank $K$, $A$ has rank $K$ as well.

Every column of $A$ has even coordinate sum. Conversely, let
$z\in\ZZ^K$ have even sum, and seek perimeter values
$y_{f_j^-}=u_j$, $y_{f_j^+}=u_j+z_j$. Condition \eqref{o:eq:M-image}
is a linear system for $u$ modulo two. Its matrix is the incidence
matrix of the connected cylinder graph, whose image over
$\mathbb F_2$ consists of the vectors of coordinate sum zero. The
compatibility condition is precisely $\sum_jz_j\equiv0$. Thus such
$y$ is in $M\ZZ^D$, and $z$ is in $A\ZZ^D$.
Extend a basis of $\Lambda_{\DD}$ by lifts of an integral basis of
$A\ZZ^D$ to obtain a basis of $\ZZ^D$. On $E_{\DD}^{\perp}$ the
Jacobian of $A$ is $\sqrt{\det(AA^{\mathsf T})}$. Thus the
projections of the lifts to $E_{\DD}^{\perp}$ have covolume
$2/\sqrt{\det(AA^{\mathsf T})}$. Multiplying by the covolume of
$\Lambda_{\DD}$ gives one, proving \eqref{o:eq:kernel-measure}.

Finally, a paired perimeter vector belongs to \eqref{o:eq:M-image}
exactly when $C_\Gamma b$ is even at every vertex. The connected
incidence matrix has rank $c-1$ over $\mathbb F_2$, proving
\eqref{o:eq:projected-lattice}.
\end{proof}

Equation \eqref{o:eq:kernel-measure} uses the saturated kernel lattice.
When the integral is disintegrated over the perimeters, the projected
lattice in \eqref{o:eq:projected-lattice} gives the density $2^{1-c}\,db$
in the perimeter variables. This is the factor used in the completed
graph formula \eqref{o:eq:completed-graph}.

The cone is nonempty exactly when the rational system $Ax=0$,
$x_e\ge1$ is feasible. Clearing denominators then gives a positive
integer metric. A perimeter equality can force an edge length to vanish,
in which case the diagram contributes zero. A cone of strictly positive
metrics on a perimeter wall carries its full relative measure.

The positive lengths determine the cylinder perimeters. Heights and
twists then recover the flat surface and its counting weight.
Given $x\in\KK_{\DD}$, attach to the $j$th boundary pair the annulus
$(\RR/(b_j/2)\ZZ)\times[0,h_j/2]$ with differential $dz^2$.
Choose a corner on each boundary word as origin and a relative shift
$r_j/2$.
Read the bottom boundary in one direction and the top in the opposite
direction, and glue the two occurrences of each saddle edge by the
orientation-reversing boundary isometry. In flat coordinates this is
a translation when the occurrences are on opposite sides and a
half-turn followed by a translation when they are on the same side.
The positions of the two occurrences determine the sign of each gluing.
The vertex permutation is $\beta\alpha=\sigma$, so the $i$th vertex
receives $\kappa_i$ sectors of angle $\pi$ and has order $d_i$.
The two side orders describe the same gluing after a half-turn of
the cylinder and the corresponding change of twist coordinate.

The oriented ribbon thickening has Euler characteristic $\ell-D$,
even when disconnected. Attaching annuli preserves it. Connectedness of
$\Gamma_{\DD}$ therefore gives a closed surface of genus $g$.
Every boundary word contains a singularity, so the resulting cylinders
are maximal. Conversely, cutting a square-tiled surface into its maximal
horizontal cylinders recovers these data. This is the actual-count
construction in \cite[Section~4.2 and Proposition~4.1]{DGY}.

For the period lattice of Lemma~\ref{o:lem:half-periods}, the metric parameters are
exactly
\begin{equation}\label{o:eq:integer-metrics}
 x\in\Lambda_{\DD}\cap\KK_{\DD},\qquad
 h_j\in\ZZ_{>0},\qquad
 r_j\in\ZZ/b_j(x)\ZZ.
\end{equation}
Indeed each saddle connection and each arc across a cylinder between
the two chosen corners lifts to a relative cycle. Up to sign its
period is $x_e/2$ or $(r_j+ih_j)/2$ respectively, with real part
taken modulo $b_j/2$ for the crossing arc. Apply
Lemma~\ref{o:lem:half-periods}. Conversely, under
\eqref{o:eq:integer-metrics} each cylinder carries the half-unit grid
with all corners at vertices. The boundary gluings identify grid edges
and give a square tiling of the surface. Changing origins or exchanging
ends induces $r_j\mapsto\pm r_j+c_j\bmod b_j$ for an integer $c_j$
given by signed boundary distances.

The heights vary independently. The number of twists is
$\prod_jb_j(x)$. The area and tile count are
\begin{equation*}
 \operatorname{Area}=\frac14\sum_jb_j(x)h_j,
 \qquad\#\{\text{squares of side }1/2\}=\sum_jb_j(x)h_j.
\end{equation*}
The projected congruences are already imposed by
$x\in\Lambda_{\DD}$.

The group $G_{\mathrm{rot}}(\bk)$ acts on $(\alpha,\varpi)$ by
cyclic reparametrization at each fixed labelled vertex. Its stabilizer
is $\Aut_\mu(\DD)$. This stabilizer also acts on the integer metric
parameters. For any finite invariant set of such parameters, orbit--
stabilizer gives
\begin{equation}\label{o:eq:diagram-mass}
 \sum_{\text{parameter orbits}}\frac1{|\mathrm{Stab}|}
 =\frac{\#\{\text{parameters}\}}{|\Aut_\mu(\DD)|}.
\end{equation}
Indeed a relabelling of the darts preserving the diagram and its
metric extends uniquely over the cylinders, because the relative
shifts match. Conversely an automorphism of the surface induces
such a relabelling. Fixing an outgoing horizontal germ forces it to
be the identity in an open flat chart and hence everywhere.

Table~\ref{o:tab:counting-conventions} records the two volume conventions
used below. For the Abelian column we use the unit-square count of
\cite[\S1.2 and Proposition~2.1]{Yak}. Both columns use reciprocal
automorphism weights in the counting limits.

\begin{table}[tbp]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\textwidth}{@{}p{.31\textwidth}
    >{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
 & Labelled odd quadratic stratum & Minimal Abelian stratum $\HH(2h-2)$ \\
\midrule
Complex dimension & $D$ & $2h$ \\
Area slice and tile side & $1/2$ and $1/2$ & $1$ and $1$ \\
Length coordinates & Twice the physical length, width, height and twist
                    & Physical length, width, height and twist \\
Tile cutoff in the volume limit & $2n$ tiles & $n$ tiles \\
Count multiplier
 & $2D$ & $4h$ \\
Singularities and cylinder ends &
Every singularity is labelled. Cylinder ends are unordered. &
The unique zero is marked for $h>1$. For $h=1$ a regular point is
marked. Upper and lower cylinder ends are distinguished. \\
Laplace multiplier &
$2^{D+1}/\Gamma(D)$ in \eqref{o:eq:pairing-orbits} &
$2/\Gamma(2h)$ in \eqref{o:eq:Abelian-Laplace-conversion} \\
\bottomrule
\end{tabularx}
\caption{Counting and volume conventions for the quadratic and Abelian
factors. Divide the counts by $n^D$ and $n^{2h}$, respectively,
before taking limits. In integer coordinates a cylinder of width $b$ and
height $u$ has $b$ twist values and contributes $bu$ tiles.}
\label{o:tab:counting-conventions}
\end{table}

\subsubsection{Short saddle connections and tightness}\label{o:sec:tightness}
Fix a nonempty odd stratum. Count surfaces with at most $2N$ tiles,
then scale flat lengths by $N^{-1/2}$. The scaled points lie in
$\Omega=\{0<\operatorname{Area}\le1/2\}$. Write $U_N$ for their
counting measure and $W_N$ for the measure with weights $1/|\Aut|$.
We may work on the whole stratum or on a single component, with
or without labels. Let $\operatorname{sys}$ denote the length of a
shortest saddle connection, allowing simple poles as endpoints.
We claim that, for $N\ge1$, $\epsilon>0$ and $0<\delta\le1/2$,
\[
 N^{-D}U_N\{\operatorname{sys}<\epsilon\}\ll_\mu\epsilon^2,
 \qquad
 N^{-D}U_N\{\operatorname{Area}\le\delta\}\ll_\mu\delta^D.
\]
Both bounds hold for $W_N$ by domination. The signature is fixed
throughout these estimates.

\smallskip
\noindent\emph{One horizontal length.}
Work before scaling, with a cutoff of $L\ge1$ tiles. In a diagram
with $K$ cylinders and nonempty positive cone, each edge occurs
twice among all boundary words. Equality of the two perimeters of
each cylinder and positivity of the integer heights give
\[
 \sum_e x_e=\sum_{j=1}^K b_j(x)
 \le\sum_{j=1}^K b_j(x)h_j\le L .
\]
By Lemma~\ref{o:lem:metric-lattice}, $\dim E_{\DD}=D-K$.
Prescribing $x_e=m$ for a specified edge and a positive integer
$m$ lowers the dimension by one, since $x_e$ is positive somewhere
on $E_{\DD}$. There are at most $L^{D-K-1}$ integral length vectors
in this slice. Indeed, choose $D-K-1$ coordinate functions whose
restrictions form a basis of the dual of the direction space
$E_{\DD}\cap\{x_e=0\}$. They separate points of every translate,
and each takes at most $\lfloor L\rfloor$ positive integer values.
For each length vector, \eqref{o:eq:integer-metrics} gives at most
\[
 \prod_{j=1}^K b_j(x)\left\lfloor L/b_j(x)\right\rfloor\le L^K
\]
choices of heights and twists. Summing over the finitely many
diagrams and choices of edge bounds the number of surfaces with
a horizontal saddle connection of length $m/2$ by
$O_\mu(L^{D-1})$, uniformly in $m$. Counting all labelled
parameters gives an upper bound also when labels are forgotten.
Without prescribing an edge length the same projection argument
uses $D-K$ coordinates and gives $O_\mu(L^D)$ surfaces in total.
Taking $L=4\delta N$ proves the area estimate, with no surfaces
when $L<1$.

\smallskip
\noindent\emph{All directions.}
By Lemma~\ref{o:lem:half-periods}, each saddle connection before
scaling has holonomy $\pm v/2$ for some nonzero $v\in\ZZ^2$.
For each such $v$, choose a matrix in $\mathrm{SL}_2(\ZZ)$ sending
$v$ to $(m,0)$, where $m=\gcd(|v_1|,|v_2|)$. This change of flat
coordinates preserves the period lattice, area and labels, and
carries saddle connections to saddle connections. It preserves
each component since $\mathrm{SL}_2(\RR)$ is connected.
Thus the bound for one horizontal length applies to each $v$,
including nonprimitive vectors. After scaling, only vectors with
$0<|v|<2\epsilon\sqrt N$ can contribute. There are
$O(\epsilon^2 N)$ such vectors, with none when the radius is at
most one. Summing the bound with $L=2N$ proves the first estimate.

\smallskip
\noindent\emph{Passage to the volume.}
The unit-area surfaces with $\operatorname{sys}\ge\sqrt2\,\epsilon$
form a compact set by the compactness criterion for strata
\cite[Section~1.1, item~6]{EMRcompact}. This also holds on a finite
cover obtained by labelling the singularities. Let $K_{\delta,\epsilon}$
be the image of this set times $[\sqrt\delta,1/\sqrt2]$ under flat
scaling. It is compact in $\Omega$ and contains every surface there
with area at least $\delta$ and shortest length at least $\epsilon$.
Indeed, rescaling such a surface to unit area multiplies lengths by
at least $\sqrt2$. We have proved the uniform tail bound
\[
 N^{-D}W_N(\Omega\setminus K_{\delta,\epsilon})
 \le N^{-D}U_N(\Omega\setminus K_{\delta,\epsilon})
 \ll_\mu\delta^D+\epsilon^2 .
\]

For a compactly supported continuous test function on $\Omega$,
period-chart Riemann sums give convergence of $N^{-D}W_N$ to the
lattice-normalized Masur--Veech measure $d\nu$. The mesh is
$N^{-1/2}$ in $2D$ real dimensions and the area boundary is null.
In a quotient chart, dividing the lifted sum by the full chart
group order gives exactly the reciprocal stabilizer weights.
A partition of unity gives the claim on the support. The compact
sets above exhaust $\Omega$ as $\delta,\epsilon\downarrow0$.
For a bounded continuous function, insert a continuous cutoff
between zero and one, equal to one on $K_{\delta,\epsilon}$ and
compactly supported in $\Omega$. The error for both measures tends
to zero uniformly in $N$ by the tail bound and finiteness of $\nu$.
This proves weak convergence. Taking the constant function one on
the labelled stratum and integrating the radial density $r^{2D-1}$
over $0<r\le1$ relative to the area-$1/2$ slice proves
\eqref{o:eq:count-volume}.

\subsection{The positive integral formula}
Define
\begin{equation}\label{o:eq:metric-integral}
 I(\DD)=\int_{\KK_{\DD}}
       \prod_{j=1}^K\frac{b_j(x)}{e^{b_j(x)}-1}\,d\lambda_{\DD}(x).
\end{equation}
This is an explicit integral of the incidence data, including those on
perimeter walls.

Summing these integrals with the diagram automorphism weights recovers
the actual cylinder polynomial.

\begin{proposition}\label{o:prop:metric-formula}
The integral \eqref{o:eq:metric-integral} is finite and is positive exactly
when $\KK_{\DD}$ is nonempty. The actual cylinder polynomial is
\begin{equation}\label{o:eq:pairing-orbits}
 Z_\mu(t)=\frac{2^{D+1}}{\Gamma(D)}
    \sum_{[\DD]}\frac{t^{K(\DD)}I(\DD)}{|\Aut_\mu(\DD)|}.
\end{equation}
Equivalently, with $\sigma$ fixed,
\begin{equation}\label{o:eq:pairing-labelled}
 x_\mu(t)=\frac{\pi}{2^{D+1}\Gamma(D)}
 \sum_{\alpha}
 \sum_{\substack{\varpi\text{ pairs the cycles of }\sigma\alpha\\
                  \Gamma_{\DD}\text{ connected}}}
 t^K I(\sigma,\alpha,\varpi).
\end{equation}
These formulas include two-singularity strata, poles and self-loops.
\end{proposition}
\begin{proof}
On the cone, every saddle edge occurs twice among all boundary words,
so
\begin{equation*}
 \sum_jb_j(x)=\sum_ex_e.
\end{equation*}
Let $C_{\DD}(L)$ count the integer metrics in
\eqref{o:eq:integer-metrics} with $\sum b_jh_j\le L$, including the
$\prod b_j$ twists but before division by $|\Aut_\mu(\DD)|$.
For $a_n=C_{\DD}(n)-C_{\DD}(n-1)\ge0$, summing heights gives
\begin{equation}\label{o:eq:laplace-count}
 \sum_{n\ge1}a_ne^{-sn}
 =s^{-K}\sum_{x\in\Lambda_{\DD}\cap\KK_{\DD}}F(sx),
 \qquad F(y)=\prod_j\frac{b_j(y)}{e^{b_j(y)}-1}.
\end{equation}
On the closed cone the factors extend continuously at zero, and
\[
 0\le F(y)\le
 (1+\textstyle\sum_ey_e)^K e^{-\sum_ey_e}.
\]
This majorant is integrable on $\ker A\cap\RR_{\ge0}^D$.
A nonempty positive cone is relatively open of dimension $D-K$;
its boundary lies in finitely many proper coordinate hyperplanes.
Lattice Riemann sums on compact sets and the displayed exponential bound
therefore give
\[
 s^{D-K}\sum_{x\in\Lambda_{\DD}\cap\KK_{\DD}}F(sx)
 \longrightarrow I(\DD).
\]
For completeness, the uniform tail of this fixed-diagram Riemann sum
follows by bounding lattice points in a ball of radius $R$ by
$O_{\DD}((1+R)^{D-K})$ and summing radial annuli. No large-$D$
uniformity is needed at this step.

The finite measures $\nu_s=s^D\sum_{n\ge1}a_ne^{-sn}\delta_{sn}$
have Laplace transforms converging for $u\ge0$ to
$I(\DD)(1+u)^{-D}$, by \eqref{o:eq:laplace-count} with
$s$ replaced by $(1+u)s$. This includes convergence of total mass.
The continuity theorem for Laplace transforms gives weak convergence
to $I(\DD)e^{-x}x^{D-1}dx/\Gamma(D)$ on $[0,\infty)$.
The limit has no atom at $1$. Integrating $e^x\mathbf1_{[0,1]}(x)$
and taking $s=1/L$ gives
$L^{-D}C_{\DD}(L)\to I(\DD)/\Gamma(D+1)$.
For an empty cone both sides vanish identically.

Using \eqref{o:eq:count-volume} and \eqref{o:eq:diagram-mass}, the contribution
of one diagram is
\[
 \frac{2D\,2^D}{\Gamma(D+1)|\Aut_\mu(\DD)|}I(\DD)
 =\frac{2^{D+1}}{\Gamma(D)|\Aut_\mu(\DD)|}I(\DD).
\]
There are finitely many diagrams for a fixed signature. Their unique
maximal-cylinder decomposition proves \eqref{o:eq:pairing-orbits}.
Orbit--stabilizer for $G_{\mathrm{rot}}$, followed by division by
$\M(\mu)=4\cdot2^{2D}/(\pi\prod_i\kappa_i)$, proves
\eqref{o:eq:pairing-labelled}.
\end{proof}

As a normalization check, a one-cylinder diagram in $\cQ(3,-1^3)$ has
$b=2x_1+2x_2+x_3=2x_4+x_3$, so $A=(2,2,0,-2)$.
Its lattice measure is $dx_1dx_2dx_3$ after $x_4=x_1+x_2$, and
\[
 I(\DD)=\frac18\int_0^\infty\frac{b^3}{e^b-1}\,db
 =\frac34\zeta(4).
\]
Each labelled diagram contributes $4\zeta(4)$. The six pole labellings
of this shape give $24\zeta(4)$, the first contribution in
\cite[Table~1]{DGY}. The full count in that table is
\begin{equation}\label{o:eq:small-actual}
 Z_{(3,-1^3)}(t)=30\zeta(4)t+8\zeta(2)^2t^2.
\end{equation}
We will return to this example after performing the two contractions
in Section~\ref{sec:two-contractions}.

\subsection{Perimeters of a single ribbon component}

Fix a nonempty set $B$ of singularity labels. Let
$d_B=\frac12\sum_{i\in B}\kappa_i$ and take integers $n\ge1$, $h\ge0$ with
\[
 |B|-d_B+n=2-2h .
\]
Let $R$ range over the isomorphism classes of connected ribbon
graphs with vertices $i\in B$ of valencies $\kappa_i$ and $n$
labelled boundary circles. Capping these circles gives genus $h$.
The perimeter matrix $M_R$ has full row rank by the odd-walk
argument of Lemma~\ref{o:lem:metric-lattice}. For $\boldsymbol b>0$
define
\[
 V_R(\boldsymbol b)
 =\frac1{\sqrt{\det(M_RM_R^{\mathsf T})}}
   \int_{\substack{x>0\\M_Rx=\boldsymbol b}}d\mathcal H^{d_B-n}(x),
 \qquad
 F^B_{h,n}(\boldsymbol b)
 =2\sum_R\frac{V_R(\boldsymbol b)}{|\Aut R|}.
\]
The automorphisms fix the vertex and boundary labels. An empty
graph sum is zero. In particular this is our convention for $n>d_B$. The factor two converts the quotient measure
in the integral to the measure normalized by the kernel lattice,
since the image lattice has index two by \eqref{o:eq:M-image}.

Call an edge \emph{static} if its length coordinate vanishes on
$\ker M_R$. Its length on the affine fiber is a fixed linear form
in $\boldsymbol b$. We call the zero loci of these forms
\emph{walls}. They lie in a finite union of proper hyperplanes.
Throughout the paper, evaluation of $F^B_{h,n}$ uses strictly
positive lengths even at points on a wall.

\begin{lemma}\label{o:lem:vertex-polynomial}
There is a unique symmetric polynomial $N^B_{h,n}$ in the
$b_j^2$, homogeneous of degree $d_B-n$ in the $b_j$, that agrees
with $F^B_{h,n}$ off the walls. An empty graph sum gives the zero
polynomial. For all positive perimeters,
\[
 0\le F^B_{h,n}(\boldsymbol b)\le N^B_{h,n}(\boldsymbol b).
\]
\end{lemma}

In the range of \cite[Definition~2.3]{DGY}, $N^B_{h,n}$ is the
labelled Kontsevich polynomial. Indeed the generic values agree
by \cite[Section~3.3]{Kontsevich} and
\cite[Lemma~3.7 and Proposition~3.9]{DGY}, after labelling the
vertices. Every positive rational perimeter vector can be scaled to an
integral vector with even sum, without changing chambers. Homogeneity
and density thus give the identity at all generic perimeters. We also need $(h,n)=(0,1),(0,2)$, as occurs with
simple poles. Here $n$ counts only cylinder ends. If $p_B$ counts
the poles in $B$, then
\[
 2(2h-2+n+p_B)=\sum_{i\in B}(\kappa_i-2)+2p_B\ge |B|.
\]
We therefore use $2h-2+n+p_B>0$ as in the calculation of
\cite[Remark~2.1]{DGY}. The inequality $2h-2+n>0$ printed in
\cite[Definition~2.4]{DGY} would exclude the two cases above,
which occur in the computations of \cite[Tables~1--2 and Appendix~D]{DGY}.
The following Gaussian proof covers them as well.

\begin{proof}
For a positive diagonal matrix $\Lambda$ take a Hermitian Gaussian
matrix $X$ with density proportional to
$\exp(-\operatorname{Tr}(\Lambda X^2)/2)$. Write $\Lambda_i$ for the diagonal entries
of $\Lambda$. We have
\begin{equation}\label{o:eq:gaussian-covariance}
 \EE(X_{ij}X_{kl})=\frac{2\delta_{il}\delta_{jk}}{\Lambda_i+\Lambda_j}.
\end{equation}
Let $W_B$ be the joint cumulant of the $\operatorname{Tr}X^{\kappa_i}$,
$i\in B$. Equivalently, it is the coefficient of $\prod_{i\in B}u_i$
in $\log\EE\prod_{i\in B}(1+u_i\operatorname{Tr}X^{\kappa_i})$.
The theorem of Di Francesco, Itzykson and Zuber
\cite[Propositions~(K) and (K$'$)]{DFIZ}, applied to each moment,
expresses $W_B$ as a polynomial in the $p_a=\operatorname{Tr}\Lambda^{-a}$
for positive odd $a$, independent of the matrix size once it is
large enough. It has weight $d_B$ for $\wt(p_a)=a$, by scaling
$\Lambda$ in \eqref{o:eq:gaussian-covariance}.

Give distinct positive eigenvalues $\lambda_1,\ldots,\lambda_n$
multiplicities $r_1,\ldots,r_n$. The Gaussian identities extend
to repeated eigenvalues by continuity. Substitution of
$p_a=\sum_j r_j\lambda_j^{-a}$ gives
\begin{equation}\label{o:eq:face-choices}
 [r_1\cdots r_n]W_B
 =2^{d_B-1}\Bigl(\prod_{i\in B}\kappa_i\Bigr)
   \int_{\RR_{>0}^n}e^{-\boldsymbol\lambda\cdot\boldsymbol b}
                 F^B_{h,n}(\boldsymbol b)\,d\boldsymbol b .
\end{equation}
To see this, pair the entries in the cyclically ordered traces by
Wick's formula. Each pairing factors over its connected components
on the set of traces, so taking the cumulant retains precisely
the connected pairings. The two Kronecker deltas in
\eqref{o:eq:gaussian-covariance} leave one free index per boundary
cycle. These choices are independent, even when several cycles
use the same index. A color $j$ on $k$ cycles thus contributes
$r_j^k$, so the square-free coefficient labels exactly $n$ cycles,
each with a different color. This extraction is a polynomial
identity since it holds for all sufficiently large integral
multiplicities.

For a fixed labelled ribbon graph the number of choices of
cyclic origins in the traces is
$\prod_{i\in B}\kappa_i/|\Aut R|$, by orbit--stabilizer. Write
each covariance factor for an edge between colors $j,k$ as
$2\int_0^\infty e^{-(\lambda_j+\lambda_k)x}\,dx$, including
$j=k$. Taking the product and disintegrating by $M_R x$ gives
\eqref{o:eq:face-choices}. The factor $2^{d_B}$ from the edges is
divided by two because of the definition of $F^B_{h,n}$.

The left side of \eqref{o:eq:face-choices} is a linear combination
of $\prod_j\lambda_j^{-a_j}$ with $a_j$ positive odd and
$\sum_j a_j=d_B$. Their inverse Laplace transforms are
$\prod_j b_j^{a_j-1}/\Gamma(a_j)$. Uniqueness gives the stated
symmetric polynomial almost everywhere after division by the
constant in front of the integral. Indeed the transforms
are finite for every positive parameter by the edge integrals,
so one can apply uniqueness to finite measures after exponential
weighting.

Choose a right inverse $U$ of $M_R$ and write
$x=U\boldsymbol b+y$ with $y\in\ker M_R$. The positive fibers
are locally uniformly bounded, since $2\sum_e x_e=\sum_j b_j$.
Each nonstatic coordinate vanishes only on a null hyperplane in
$y$. Off the walls, every static coordinate has locally constant
sign. Dominated convergence gives continuity there, hence
pointwise equality with the polynomial. At every $\boldsymbol b$,
the indicator of strict positivity is lower semicontinuous. Fatou's
lemma along a sequence avoiding the walls gives the asserted
inequality, also for zero-dimensional fibers.
\end{proof}

Three small graphs illustrate both the normalization and the
role of strict positivity. In the superscripts below we list
valencies. For $[1,1]$ the unique edge has $2x=b$, giving
$N^{[1,1]}_{0,1}=1$. For $[3,1^3]$ there are two cyclic orders
of the labelled leaves. In each case $2(x_1+x_2+x_3)=b$ gives
quotient volume $b^2/16$, so $N^{[3,1^3]}_{0,1}=b^2/4$.

For $[3,1]$ there is one loop and one tail. The loop has length
$b_{\rm in}$, and the tail has length $(b_{\rm out}-b_{\rm in})/2$.
For distinct perimeters the larger one determines the outer
boundary and $|\det M_R|=2$. Equal perimeters force the tail
to disappear. Thus
\[
 F^{[3,1]}_{0,2}(b_1,b_2)=\mathbf1_{b_1\ne b_2},
 \qquad N^{[3,1]}_{0,2}(b_1,b_2)=1,
\]
in agreement for the polynomial with \cite[Appendix~D]{DGY}.
The diagonal has measure zero in the Laplace integral. Gluing
the two boundaries into a cylinder restricts the entire integral
to that diagonal, as in Figure~\ref{o:fig:tail-wall}.

\begin{figure}[tbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(353,89)
\small
\multiput(16,17)(182,0){2}{\vector(1,0){143}}
\multiput(16,17)(182,0){2}{\vector(0,1){55}}
\multiput(13,17)(182,0){2}{\makebox(0,0)[r]{$0$}}
\multiput(13,53)(182,0){2}{\makebox(0,0)[r]{$1$}}
\multiput(86,6)(182,0){2}{\makebox(0,0){$1$}}
\multiput(166,17)(182,0){2}{\makebox(0,0){$r$}}
\put(86,78){\makebox(0,0){Positive metrics $F^{[3,1]}_{0,2}$}}
\put(268,78){\makebox(0,0){Polynomial $N^{[3,1]}_{0,2}$}}
\multiput(86,23)(0,4){7}{\line(0,1){1.8}}
\multiput(268,18)(0,4){8}{\line(0,1){1.8}}
{\linethickness{1.15pt}
\put(16,53){\line(1,0){66.5}}\put(89.5,53){\line(1,0){66.5}}
\put(198,53){\line(1,0){140}}}
\put(86,53){\circle{7}}\put(86,17){\circle*{6}}
\put(268,53){\circle*{6}}
\end{picture}
\caption{The wall for $[3,1]$, in the coordinate $r=b_1/b_2$.
The tail has positive length on either side of $r=1$. Only the
polynomial contributes on the wall itself.}
\label{o:fig:tail-wall}
\end{figure}

\subsection{Pairing boundary circles}
The cylinder-graph sum runs over finite connected multigraphs
$\Gamma$ with $K\ge1$ edges, allowing loops and multiple edges. Their
vertices carry a partition $\bigsqcup_v B_v=[\ell]$ into nonempty
source-label sets and genera $h_v\ge0$. The incident edge ends at $v$
form its temporary boundary labels, of number $n_v=\deg(v)\ge1$, and must satisfy
$|B_v|-d_{B_v}+n_v=2-2h_v$. Equivalently, these data are obtained by
pairing all the boundary labels of the vertex graphs just defined and
requiring the resulting cylinder graph to be connected. Their total
genus is $\sum_vh_v+K-|V(\Gamma)|+1=g$. Empty vertex-graph sets
contribute zero, and the same small-boundary conventions remain in force.
Put $c=|V(\Gamma)|$ and
$N_v=N^{B_v}_{h_v,n_v}$. Each $N_v$ is evaluated at its incident cylinder
circumferences, a loop using the same circumference twice. The \emph{completed} contribution is
\begin{equation}\label{o:eq:completed-graph}
 \bar Z_{\mu,\Gamma}(t)
 =\frac{2^{D+1}}{\Gamma(D)}
   \frac{2^{1-c}t^K}{|\Aut_{\rm lab}(\Gamma)|}
 \int_{b_e>0}\prod_{e\in E(\Gamma)}
    \frac{b_e}{e^{b_e}-1}\prod_{v\in V(\Gamma)}N_v(b_v)\,db.
\end{equation}
Here $\Aut_{\rm lab}(\Gamma)$ fixes every source label, and can
permute edges and flip loops. Let $\bar Z_\mu=\sum_\Gamma\bar Z_{\mu,\Gamma}$.
The integrals converge, since the factors $b_e/(e^{b_e}-1)$ are
bounded at zero and decrease exponentially up to a polynomial at
infinity. Each term is nonnegative for $t\ge0$ by
Lemma~\ref{o:lem:vertex-polynomial}.

At $t=1$ this gives the completed graph prescription of
\cite[Definition~2.5]{DGY} with the pole legs included in the
stability condition as above.
In their notation the pole labels are the leg labels. For an
unallocated set of zero labels the number of allocations to the
vertices with given valencies is $c_{\bk}/\prod_v c_{\bk_v}$,
where $c_\rho$ is the product of the multiplicity factorials of
parts greater than one in $\rho$, and $\bk_v=\bk_{B_v}$.
Passing to orbits of allocations divides the mass by the original
graph automorphism order and leaves precisely the stabilizer
denominator in \eqref{o:eq:completed-graph}. The polynomial
$\prod_e b_e\prod_vN_v$ is homogeneous of degree $D-K$, so
integrating with the exponential height weights in place of a
unit simplex multiplies each term by $\Gamma(D+1)$. This accounts
for the denominator $\Gamma(D)$ together with the counting
factor $2D\,2^D$.

\begin{lemma}\label{r5:lem:graph-domination}
The contribution $Z_{\mu,\Gamma}(t)$ of surfaces with cylinder
graph $\Gamma$ is given by \eqref{o:eq:completed-graph} with
$F_v=F^{B_v}_{h_v,n_v}$ in place of $N_v$ at every vertex.
In particular,
$0\preceq Z_{\mu,\Gamma}\preceq\bar Z_{\mu,\Gamma}$.
\end{lemma}
\begin{proof}
Disintegrate \eqref{o:eq:metric-integral} over the paired widths.
By \eqref{o:eq:projected-lattice} the projected lattice gives
$2^{1-c}\,db$. The kernel lattice is the product of the separate
vertex kernel lattices, giving twice the quotient density at each
vertex. These measures multiply to the measure on the full metric
lattice since one can extend a kernel basis by lifts of an image
basis.

With all flags of $\Gamma$ fixed, choose the ribbon graphs at its
vertices independently. This gives $\prod_v F_v$ including the
local automorphism weights. On forgetting the flag names,
$\Aut_{\rm lab}(\Gamma)$ acts on the tuples of local isomorphism
classes. The automorphism group of an assembled diagram maps onto
the stabilizer of the tuple with kernel the product of the local
automorphism groups. Thus orbit--stabilizer gives the denominator
in \eqref{o:eq:completed-graph} even for isomorphic decorations.
The height and twist factors and the power $t^K$ are unchanged.
Lemma~\ref{o:lem:vertex-polynomial} now gives the inequality
pointwise under the integral, including on the paired walls.
\end{proof}

\section{Two Gaussian contractions}\label{sec:two-contractions}

The first Gaussian average forms horizontal ribbon graphs. Its
connected pieces are the vertices of the cylinder graph. A second
average joins their boundary circles in pairs. Only after this
second operation do we impose connectedness of the surface.

\subsection{The first contraction}
Let $\QQ[p_1,p_3,\ldots]$ be the algebra of odd power sums,
with $\wt(p_a)=a$. Denote by $\cG$ the map of
\cite[Propositions~(K) and (K$'$)]{DFIZ} used in
Lemma~\ref{o:lem:vertex-polynomial}. It sends a polynomial in the
odd traces $\operatorname{Tr}X^a$ to its expectation, written as a
polynomial in the $\operatorname{Tr}\Lambda^{-a}$. We write $p_a$
for both the input and output variables. The map halves even
weights and kills odd weights. Equal parts in
$p_{\bk}=\prod_i p_{\kappa_i}$ give distinct labelled factors.

For the local cumulant $W_B$ in Lemma~\ref{o:lem:vertex-polynomial},
\begin{equation}\label{o:eq:vertex-transform}
 W_B=2^{d_B-1}\Bigl(\prod_{i\in B}\kappa_i\Bigr)
 \sum_{h,n}\frac1{n!}\mathcal L\bigl(N^{B}_{h,n}\bigr),
\end{equation}
where $h,n$ satisfy the vertex Euler relation and
\begin{equation}\label{o:eq:laplace-basis}
 \mathcal L\left(\prod_{j=1}^n
        \frac{b_j^{a_j-1}}{\Gamma(a_j)}\right)
 =p_{a_1}\cdots p_{a_n},\qquad a_j>0\text{ odd}.
\end{equation}
Indeed, extracting $[r_1\cdots r_n]$ after the substitution
$p_a=\sum_jr_j\lambda_j^{-a}$ sums the $n!$ permutations of the
exponents of any product of $n$ power sums. The factor $1/n!$
therefore recovers \eqref{o:eq:face-choices} by symmetry of
$N^B_{h,n}$. If $n$ gives no admissible $h$, the same coefficient is zero by
the face count in Wick's formula. These extractions determine every homogeneous part
in ordinary degree, since distinct exponent multisets give linearly
independent symmetrized monomials. Thus \eqref{o:eq:vertex-transform}
holds in the power-sum algebra. For a nonintegral $d_B$ set $W_B=0$.
The cumulant identity reads
\[
 \cG p_{\bk}=\sum_{\mathcal P\vdash[\ell]}
                         \prod_{B\in\mathcal P}W_B,
\]
where $\mathcal P$ is a set partition. In particular a ribbon
component of odd integral weight $d_B$ is allowed at this stage.

\subsection{The second contraction}
For positive odd $a,b$, put
\begin{equation}\label{o:eq:W}
 W_{ab}=\frac{\Gamma(a+b)\zeta(a+b)}
                 {2^{a+b-1}\Gamma(a)\Gamma(b)},\qquad
 \cU_t(F)=\left.
 \exp\left(\frac t4\sum_{a,b>0\text{ odd}}
 W_{ab}\partial_{p_a}\partial_{p_b}\right)F\right|_{p=0}.
\end{equation}
The sum is over ordered pairs. On a monomial of ordinary power-sum degree
$2k$, this gives
\begin{equation}\label{o:eq:U-pairing}
 \cU_t(p_{a_1}\cdots p_{a_{2k}})
 =\frac{t^k}{2^k}
 \sum_{\varpi}\prod_{\{i,j\}\in\varpi}W_{a_i a_j},
\end{equation}
where $\varpi$ pairs the $2k$ labelled positions.
The ordinary degree counts boundaries. The weight records the
number of saddle connections. The operator is finite
on every polynomial and vanishes on monomials of odd ordinary degree.

Set
\begin{equation*}
 b_D=\frac{\sqrt\pi}{2}\frac{\Gamma(D+1/2)}{\Gamma(D)}.
\end{equation*}
For a source of total weight $2D$, define
\begin{equation}\label{o:eq:algebraic-model}
 M_D=(2D-1)!!,\qquad
 \cZ_{\bk,D}(t)
 =\frac{2b_D}{M_D}\cU_t(\cG p_{\bk})
 =\frac{\pi}{2^D\Gamma(D)}\cU_t(\cG p_{\bk}).
\end{equation}
The second equality follows from
$M_D=2^D\Gamma(D+1/2)/\sqrt\pi$.
We will use the algebraic model for every partition of $2D$ into positive
odd parts, even if it does not define a connected geometric stratum.
For a nonempty source, a nonzero result after both contractions
requires $D$ to be a positive even integer, because a sum of an
even number of odd indices is even.

\subsection{Connected cylinder graphs}
For a subset $B\subseteq[\ell]$ set
\[
 R_B(t)=\cU_t\left(\cG\prod_{i\in B}p_{\kappa_i}\right),
 \qquad R_\varnothing=1.
\]
For independent commuting square-zero variables $u_i$ put
$u_B=\prod_{i\in B}u_i$ and define
\begin{equation}\label{o:eq:cumulant}
 \begin{aligned}
 C_{\bk}(t)
 &=[u_1\cdots u_\ell]
    \log\left(\sum_{B\subseteq[\ell]}R_B(t)u_B\right)\\
 &=\sum_{\mathcal P\vdash[\ell]}(-1)^{s-1}(s-1)!
       \prod_{B\in\mathcal P}R_B(t),\qquad s=|\mathcal P|.
 \end{aligned}
\end{equation}
Set $\cZ^\circ_{\bk,D}=\pi C_{\bk}/(2^D\Gamma(D))$.
For each nonempty block $B$ write $D_B=d_B$. Only positive even
$D_B$ survive both contractions. Consequently
\begin{equation*}
 \begin{aligned}
 \cZ^\circ_{\bk,D}
 ={}&\cZ_{\bk,D}\\
 &+\sum_{\substack{\mathcal P\vdash[\ell]\\s=|\mathcal P|\ge2\\
                    D_B\in 2\ZZ_{>0}\ (\forall B\in\mathcal P)}}
 (-1)^{s-1}(s-1)!\pi^{1-s}
 \frac{\prod_{B\in\mathcal P}\Gamma(D_B)}{\Gamma(D)}
 \prod_{B\in\mathcal P}\cZ_{\bk_B,D_B}.
 \end{aligned}
\end{equation*}
We discard vanishing blocks before introducing the Gamma factors.

\begin{proposition}\label{o:prop:identification}
For the completed graph sum in \eqref{o:eq:completed-graph},
\begin{equation}\label{o:eq:identify}
 \cZ^\circ_{\bk,D}(t)=\frac{\bar Z_\mu(t)}{\M(\mu)},\qquad
 0\preceq x_\mu\preceq \cZ^\circ_{\bk,D}\preceq\cZ_{\bk,D}.
\end{equation}
\end{proposition}
\begin{proof}
Substitute \eqref{o:eq:vertex-transform} into the first
contraction and apply \eqref{o:eq:U-pairing}. The set partition
chooses the ribbon components and the pairing joins all their
boundary positions. For fixed source sets and genera the product
of symmetric groups on the $n_v$ positions acts on the pairings.
Its stabilizer is precisely $\Aut_{\rm lab}(\Gamma)$, including
flips of loops. The $1/n_v!$ factors therefore give the correct
automorphism weight. Every term before the overall normalization
factors over its connected cylinder graphs. The logarithm in
\eqref{o:eq:cumulant} selects exactly the connected ones.

For the numerical weight, a pair of factors in
\eqref{o:eq:laplace-basis} gives the geometric moment
\[
 \int_0^\infty
 \frac{u^{a+b-1}}{e^u-1}\frac{du}{\Gamma(a)\Gamma(b)}
 =\frac{\Gamma(a+b)\zeta(a+b)}{\Gamma(a)\Gamma(b)}
 =2^{a+b-1}W_{ab}.
\]
The algebraic moment is $W_{ab}/2$ after removing the common cylinder
mark $t$. The ratio over all pairs is $2^{-D}$ since the boundary
exponents sum to $D$. The vertex factors in
\eqref{o:eq:vertex-transform} give $2^{D-c}\prod_i\kappa_i$.
Multiplying also by $\pi/(2^D\Gamma(D))$ yields
\begin{equation*}
 \frac{\pi\prod_i\kappa_i}{2^{D+c}\Gamma(D)}
 =\frac1{\M(\mu)}\frac{2^{D+1}}{\Gamma(D)}2^{1-c}.
\end{equation*}
This proves the equality in \eqref{o:eq:identify}.
The first two inequalities follow from
Lemma~\ref{r5:lem:graph-domination}. Every connected contribution
is nonnegative, so summing also over disconnected graphs gives the
last inequality. This argument for the two algebraic counts works
on every formal source of positive even half-weight. When the
genus computed by Euler's formula is negative, no connected graph
can occur. A source representing an empty stratum in nonnegative
genus can still have a nonzero completed count.
\end{proof}

\subsection{Expansion in Schur \texorpdfstring{$Q$}{Q}-functions}
The first contraction acts particularly simply on the Schur
$Q$-basis. In the volume calculation of \cite[Appendix~B]{DGY}
the coefficients of this basis occur as spin characters.
For related results on averages of Schur $Q$-functions and the BKP
hierarchy see \cite{BW}.

Define the Schur $Q$-functions by
\begin{equation}\label{o:eq:q}
 q(z)=\sum_{n\ge0}q_nz^n
 =\exp\left(2\sum_{a>0\text{ odd}}\frac{p_az^a}{a}\right),
 \qquad q_0=1,
\end{equation}
\begin{equation}\label{o:eq:Qpair}
 Q_{a,b}=q_aq_b+2\sum_{j=1}^{b}(-1)^jq_{a+j}q_{b-j}
 \quad(a>b>0),\qquad Q_{a,0}=q_a.
\end{equation}
For a strict partition $\lambda$, $Q_\lambda$ is the Pfaffian of these
entries, appending a zero when its length is odd. We use the standard
normalization $Q_\lambda=2^{\ell(\lambda)}P_\lambda$.
Writing $l=\ell(\lambda)$, the equivalent coefficient formula is
\begin{equation}\label{o:eq:Qcoeff}
 Q_\lambda=[z_1^{\lambda_1}\cdots z_l^{\lambda_l}]
 \prod_{i<j}\frac{z_i-z_j}{z_i+z_j}\prod_{i=1}^lq(z_i),
 \qquad |z_1|>\cdots>|z_l|.
\end{equation}
The Pfaffian and Cauchy identities in this normalization are recorded in
\cite[Chapter~III, Section~8]{Macdonald} and
\cite[Theorems~4.1 and~5.1]{Okada}.

In these conventions, the strict Gaussian formula is
\begin{equation}\label{o:eq:DFIZ}
 \cG Q_\nu=0\quad\text{if $\nu$ has an odd part},\qquad
 \cG Q_{2\lambda}
 =\left(\prod_i(2\lambda_i-1)!!\right)Q_\lambda.
\end{equation}
Specifically, this is \cite[Proposition~(K$'$), (2.14a)--(2.14b)]{DFIZ}.
To check the convention, in their (2.3) the variables are
$\theta_a=-2p_a/a$. The shifted determinant in their (2.6)
contributes $\prod_{i<j}(1-z_j/z_i)\prod_i q(-z_i)$ by coefficient
extraction. Inversion in (2.26)--(2.27) introduces
$\prod_{i<j}(1+z_j/z_i)^{-1}$ on the ordered contours. Thus
\eqref{o:eq:Qcoeff} gives $f_\nu=(-1)^{|\nu|}Q_\nu$. The sign in their even-index average cancels the sign of the
output $f_\lambda$, giving \eqref{o:eq:DFIZ}. See also
\cite[Section~3.3, (55)--(56)]{MMQ}, with Schur functions
$2^{-\ell(\lambda)/2}Q_\lambda$. This rescaling is the same for
$\lambda$ and $2\lambda$.

To use the Gaussian identity, we express the source in the Schur $Q$-basis.
On odd power sums use the scalar product
\[
 \langle p_\rho,p_\eta\rangle
 =\mathbf1_{\rho=\eta}\,2^{-\ell(\rho)}z_\rho,
 \qquad z_\rho=\prod_jj^{m_j(\rho)}m_j(\rho)!.
\]
The Schur $Q$ Cauchy identity implies
$\langle Q_\lambda,Q_\nu\rangle
=2^{\ell(\lambda)}\mathbf1_{\lambda=\nu}$.
Consequently, for a strict partition $\lambda\vdash D$ of length $l$,
the coefficient of $Q_{2\lambda}$ in $p_{\bk}$ is
\begin{equation}\label{o:eq:a}
 \begin{aligned}
 a_\lambda(\bk)
 ={}&2^{-l}[z_1^{2\lambda_1}\cdots z_l^{2\lambda_l}]
 \prod_{i<j}\frac{z_i-z_j}{z_i+z_j}\,
 \prod_s(z_1^{\kappa_s}+\cdots+z_l^{\kappa_s}).
 \end{aligned}
\end{equation}
The coefficient is interpreted on the same ordered Laurent contours as
\eqref{o:eq:Qcoeff}.

To check the normalization, the coefficient of $p_{\bk}$ in
$\prod_iq(z_i)$ is
\[
 \frac{2^{\ell(\bk)}}{z_{\bk}}
 \prod_s(z_1^{\kappa_s}+\cdots+z_l^{\kappa_s}).
\]
The factor $2^{-\ell(\bk)}z_{\bk}$ from the power-sum scalar product
cancels it. Dividing by the square norm $2^l$ gives
\eqref{o:eq:a}. This accounts for the source labels even when some parts
of $\bk$ coincide.

Combining \eqref{o:eq:DFIZ} and \eqref{o:eq:a}, put
\begin{equation}\label{o:eq:R}
 R_\lambda=\frac{\prod_i(2\lambda_i-1)!!}{(2D-1)!!}.
\end{equation}
We obtain the exact finite identity
\begin{equation}\label{o:eq:spectral-identity}
 \cZ_{\bk,D}
 =2b_D\sum_{\lambda\vdash D\text{ strict}}
     a_\lambda(\bk)R_\lambda\cU_t(Q_\lambda).
\end{equation}
The sum ranges over every strict partition of $D$. Section~\ref{sec:odd-spectrum} estimates the terms in coefficient
norm. The positivity in Proposition~\ref{o:prop:identification}
concerns their sum.

\subsection{The single row}
For even $D\ge2$ recall the reference polynomial
\begin{equation}\label{o:eq:H}
 \Phi_m(t)=[w^m]\exp\left(\frac t2
       \sum_{j\ge1}\frac{\zeta(2j)}j w^j\right),
 \qquad Q_D^{\rm ref}(t)=\frac{\Phi_{D/2}(t)}{\Phi_{D/2}(1)}.
\end{equation}

Let
\begin{equation*}
 S(z)=\frac{\pi z}{\sin(\pi z)}
     =\prod_{j\ge1}(1-z^2/j^2)^{-1}.
\end{equation*}
For $|x|,|y|<1$, the odd-binomial sum gives
\begin{equation}\label{o:eq:L}
 L(x,y):=\sum_{a,b>0\text{ odd}}\frac{W_{ab}}{ab}x^ay^b
 =\frac12\log\frac{S((x+y)/2)}{S((x-y)/2)}.
\end{equation}
Indeed, at $a+b=2j$ its homogeneous part is
$\zeta(2j)(2j)^{-1}
\{((x+y)/2)^{2j}-((x-y)/2)^{2j}\}$.
Applying \eqref{o:eq:W} to \eqref{o:eq:q}, for fixed $T>0$ we get
\begin{equation}\label{o:eq:multiG}
 \begin{aligned}
 G_l(\bz;T)
 &:=\cU_T\left(\prod_{i=1}^lq(z_i)\right)\\
 &=\prod_iS(z_i)^{T/2}
   \prod_{i<j}
   \left(\frac{S((z_i+z_j)/2)}{S((z_i-z_j)/2)}\right)^T.
 \end{aligned}
\end{equation}
This series has nonnegative Taylor coefficients since its logarithm is
$T\sum_{i,j}L(z_i,z_j)$ with nonnegative coefficients.
For $l=1$, \eqref{o:eq:multiG} gives
\begin{equation}\label{o:eq:onerow}
 \cU_t(q_D)=\Phi_{D/2}(t).
\end{equation}
Since $a_{(D)}=1/2$ and $R_{(D)}=1$, the single row of
\eqref{o:eq:spectral-identity} is exactly $b_D\Phi_{D/2}(t)$.

For later estimates, let $1>r_1>\cdots>r_l>0$ and put
$K_l^+(\boldsymbol r)=\prod_{i<j}(r_i+r_j)/(r_i-r_j)$.
The $q_n$ have nonnegative power-sum coefficients, and every contraction
in \eqref{o:eq:U-pairing} is positive. Taking absolute values only in the
Laurent kernel of \eqref{o:eq:Qcoeff} yields
\begin{equation}\label{o:eq:Umajor}
 \|\cU_t(Q_\lambda)\|_T
 \le\left(\prod_i r_i^{-\lambda_i}\right)
       K_l^+(\boldsymbol r)G_l(\boldsymbol r;T).
\end{equation}
Taking absolute values in the series of each pair factor gives
$\prod_{i<j}(1+z_j/z_i)/(1-z_j/z_i)$. This product converges on the
chosen radii and bounds the absolute coefficients of the full kernel.
For a fixed exponent tuple $\lambda$, only finitely many terms
contribute. Indeed, the powers of $z_j/z_i$ with $i<j$ transfer
exponents from earlier to later variables. The total transfer into
each suffix of the variables is bounded by the sum of the corresponding
parts of $\lambda$, since the powers supplied by the $q$-series are
nonnegative. Hence \eqref{o:eq:Umajor} bounds the whole coefficient
norm, without assuming that the coefficients of $Q_\lambda$ are positive.

\subsubsection{A Pfaffian for the scalar moments}
At $t=1$ all the moments needed for the volume can also be
computed from two-row moments. Append a zero to $\lambda$ if
necessary to make its length even. Then
\begin{equation}\label{r17:eq:moment-pf}
 \cU_1(Q_\lambda)=
 \operatorname{Pf}\bigl[\cU_1(Q_{\lambda_i,\lambda_j})\bigr]_{i<j},
\end{equation}
where the displayed entries specify the upper triangle. Indeed, put
$T_i=\tan(\pi z_i/2)$. In \eqref{o:eq:Qcoeff} and \eqref{o:eq:multiG}
each pair of variables contributes the product
\[
 \frac{z_i-z_j}{z_i+z_j}
 \frac{S((z_i+z_j)/2)}{S((z_i-z_j)/2)}
 =\frac{\sin(\pi(z_i-z_j)/2)}{\sin(\pi(z_i+z_j)/2)}
 =\frac{T_i-T_j}{T_i+T_j}.
\]
By Schur's Pfaffian identity the product of these last ratios is
the Pfaffian of the ratios. This follows also by clearing the
denominators. The numerator is alternating of Vandermonde degree,
and the constant is one by letting $T_{i+1}/T_i\to0$ successively.
In each matching, assign $S(z_i)^{1/2}$ to the pair containing $i$.
Coefficient extraction on the ordered contours now factors over
disjoint pairs. Each pair gives exactly the corresponding entry of
\eqref{r17:eq:moment-pf}, including $\cU_1(q_{\lambda_i})$ for a
pair ending in zero.

\subsection{What must be subtracted}
The unrestricted Gaussian sum $\cZ_{\bk,D}$ includes disconnected
cylinder graphs and uses polynomial values on the walls of perimeter
space. After taking
the connected part we separate the latter excess according to whether
a quadratic core remains. In the notation of
Section~\ref{sec:odd-volume}, the decomposition is
\begin{equation}\label{o:eq:positive-decomposition}
 \cZ_{\bk,D}-x_\mu
 =(\cZ_{\bk,D}-\cZ^\circ_{\bk,D})
   +\mathcal S_\mu+\one_{\ell=2}\mathcal E_\mu,
\end{equation}
where each summand has nonnegative coefficients. Here
$\mathcal S_\mu$ consists of corrections with a quadratic core and
Abelian satellites, while $\mathcal E_\mu$ consists of the terms with
only Abelian pieces that occur for two singularities. We give the precise definitions and prove the identity in
Section~\ref{sec:odd-volume}.

Consider two examples of dimension four. The entries in the first
two columns of polynomials have been put in the same volume units
as the third. We write $\bar Z_\mu$ for the connected completed count.

\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
$\mu$ & $\M(\mu)\cZ_{\bk,D}/\pi^4$ &
       $\bar Z_\mu/\pi^4$ & $Z_\mu/\pi^4$\\
\midrule
$(3,-1^3)$ & $(3t+3t^2)/9$ & $(3t+3t^2)/9$ & $(3t+2t^2)/9$\\
$(1^2,-1^2)$ & $(5t+5t^2)/27$ & $(5t+4t^2)/27$ & $(5t+4t^2)/27$\\
\bottomrule
\end{tabular}
\end{center}

For both rows the only strict partitions are $(4)$ and $(3,1)$.
Equation~\eqref{o:eq:a} gives $a_{(4)}=1/2$ and $a_{(3,1)}=-1/4$.
Thus \eqref{o:eq:DFIZ} and \eqref{o:eq:U-pairing} give
\[
 \cG p_{\bk}=30p_1^4+75p_1p_3,\qquad
 \cU_t(\cG p_{\bk})=\frac{5\pi^4}{32}(t+t^2).
\]
The first column follows by \eqref{o:eq:algebraic-model}.

In the first row every nonempty proper source block has zero complete
contraction. Grouping \cite[Tables~1--2]{DGY} by cylinder number
and comparing with \eqref{o:eq:small-actual} gives the excess
$\pi^4t^2/9$. It comes from a genus-one piece attached to the
pillowcase stratum $\cQ(-1^4)$ in Figure~\ref{o:fig:pillowcase}.
The limiting probability of two cylinders is therefore $2/5$.

In the second row the two splittings of the labelled valencies
into $(3,1)\sqcup(3,1)$ account for the excess. Each block gives
$\cU_t(\cG(p_3p_1))=\pi^2t/8$, although the stratum $\cQ(1,-1)$
is empty. The connected count therefore subtracts
$2(\pi^2t/8)^2$ before normalization. No wall term occurs here.
Indeed, the decomposition in Section~\ref{sec:odd-volume} would
require either a zero of order at least three or a signature
with only two singularities.

\section{From completed counts to actual counts}\label{sec:odd-volume}

A perimeter wall has measure zero before the cylinder ends are paired.
After pairing, the whole integral for a graph can lie on that wall.
We compute the excess of the completed integral over its positive-length
part. At $t=1$ this is the correction of Duryev, Goujard and Yakovlev
\cite[Theorem~2.6]{DGY} for $\ell\ge4$ and of M\"oller and Prado
\cite[Theorem~6.2]{MP} for two singularities. We keep the cylinder
variable throughout the deletion and reconstruction.

There are two possibilities, shown in Figure~\ref{o:fig:wall-graphs}.
In the first, deleting the vanishing edges leaves a quadratic diagram
and one or more minimal Abelian diagrams. In the second, only Abelian
diagrams remain. We compute the first contribution exactly and bound
the second without using its exact multiplicity.
Appendix~\ref{app:small-corners} gives a direct enumeration of the
joinings in the second case.

\begin{figure}[tbp]
\centering
\setlength{\unitlength}{0.9pt}%
\begin{picture}(162,64)
\put(81,3){\makebox(0,0){\footnotesize (a) Quadratic core and satellites}}
\put(21,40){\circle{22}}
\put(81,40){\circle{30}}
\put(141,40){\circle{22}}
\put(21,40){\makebox(0,0){$A_1$}}
\put(81,40){\makebox(0,0){$Q$}}
\put(141,40){\makebox(0,0){$A_2$}}
\linethickness{0.7pt}
\multiput(32,40)(6,0){6}{\line(1,0){3}}
\multiput(96,40)(6,0){6}{\line(1,0){3}}
\put(56,31){\makebox(0,0){\scriptsize $i$}}
\put(106,31){\makebox(0,0){\scriptsize $i$}}
\end{picture}
\hspace{13pt}%
\begin{picture}(173,64)
\put(87,3){\makebox(0,0){\footnotesize (b) One cycle}}
\put(24,49){\circle{20}}
\put(98,49){\circle{20}}
\put(61,20){\circle{20}}
\put(149,49){\circle{20}}
\put(24,49){\makebox(0,0){$A_1$}}
\put(98,49){\makebox(0,0){$A_2$}}
\put(61,20){\makebox(0,0){$A_3$}}
\put(149,49){\makebox(0,0){$A_4$}}
\linethickness{0.7pt}
\multiput(35,49)(8,0){7}{\line(1,0){4}}
\multiput(109,49)(8,0){4}{\line(1,0){4}}
\qbezier(32,43)(34,41.5)(36,40)
\qbezier(39,37.5)(41,36)(43,34.5)
\qbezier(46,32)(48,30.5)(50,29)
\qbezier(90,43)(88,41.5)(86,40)
\qbezier(83,37.5)(81,36)(79,34.5)
\qbezier(76,32)(74,30.5)(72,29)
\put(61,39){\makebox(0,0){\scriptsize $1$}}
\put(120,32){\makebox(0,0){\scriptsize $2$}}
\end{picture}
\caption{Dashed edges represent vanishing saddle connections.
In (a) two Abelian satellites meet the quadratic core at the
singularity labelled $i$. In (b) contracting each Abelian piece
gives the graph $H$, with four vertices, four edges and one cycle.
The labels $1,2$ belong to the two faces. In both panels each cylinder
is retained inside one piece, so the cylinder counts of the pieces add.}
\label{o:fig:wall-graphs}
\end{figure}

\subsection{The edges lost on the wall}
Fix a connected cylinder graph in \eqref{o:eq:completed-graph}.
Give its $K$ cylinders distinct labels and order their ends
$j^+,j^-$ for $1\le j\le K$. We work first with these labels fixed.
At a vertex let $G^*$ be the dual of one of the ribbon graphs in the
perimeter sum. Its vertices are cylinder ends, its edges are saddle
connections and its faces carry the source labels. Write $M$ for its
unsigned incidence matrix. It has full row rank by
Lemma~\ref{o:lem:metric-lattice}. An edge is static if its length is
determined by the perimeters, or equivalently if its column of $M$
is independent of the other columns.

Take generic positive cylinder widths $b_j$. In each local perimeter
vector keep $b'_{j^+}=b_j$ and put
\begin{equation}\label{o:eq:two-chamber}
 b'_{j^-}-b'_{j^+}=2^j\varepsilon,\qquad\varepsilon>0.
\end{equation}
The width kernel in the integral stays at $b_j$. Only the arguments
of the vertex functions are perturbed.
To see that this reaches an open chamber, delete a single static
edge. The incidence matrix loses one rank. The left kernel of any
unsigned incidence matrix has a basis of alternating signs on its
bipartite components, extended by zero elsewhere. Indeed its vectors
must change sign along each edge. Thus the length of the deleted
edge is a signed sum of perimeters divided by $\pm1$ or $\pm2$,
by pairing the original equations with the resulting kernel vector.
If this length vanishes at generic paired widths, the numerator must
be a nonempty signed sum of paired differences. Its sign under
\eqref{o:eq:two-chamber} is fixed by the largest label appearing.
All other static lengths retain their signs for small $\varepsilon$.
There are only finitely many graphs and forms to consider.

By Lemma~\ref{o:lem:vertex-polynomial}, $N_v$ at the paired vector
is the limit of $F_v$ at these perturbed vectors. To evaluate the limit
for one graph write the fiber as $x=Rb'+y$, where $R$ is a right inverse
of $M$ and $y\in\ker M$. Every nonstatic coordinate has a null zero set
in this fiber. The positive fibers stay in a fixed bounded region
of the $y$-space since each length is bounded by a perimeter. Dominated
convergence therefore leaves exactly the following rule. A negative
static length gives zero. If all static lengths are positive at the
paired vector we recover the actual contribution. Otherwise let $S$
be the set of static edges of length zero there. We get an extra term
only if every length in $S$ becomes positive under the perturbation and
the remaining edges admit a strictly positive metric at the limit.
In that case take the volume with the inequalities on $S$ omitted.
This argument includes a zero-dimensional fiber with its quotient
mass. It is a pointwise calculation of the polynomial on the paired
locus, so no interchange of a limit with the width integral is required.

\begin{lemma}\label{o:lem:delete-wall}
At a vertex contributing a positive extra term, contract the components
of $G^*\setminus S$ to vertices of a graph $H$ with edge set $S$.
One of the following holds.
\begin{enumerate}
\item $H$ is a tree with one nonbipartite component as its root.
Every other component is bipartite with one face.
\item $H$ has one cycle and every component of $G^*\setminus S$ is
bipartite with one face. The cylinder graph has just one vertex and
$\ell=2$.
\end{enumerate}
Each bipartite component contains both ends, of opposite colors, of
every cylinder it meets.
\end{lemma}
\begin{proof}
All columns in $S$ are independent modulo the remaining columns, so the
rank drops by $|S|$. If there are $s$ components after deletion, exactly
$|S|$ of them are bipartite. Connectedness gives $s-1\le |S|\le s$.
In a bipartite component the alternating sum of perimeters vanishes
at the limit. Since the widths are generic, the coefficient of each
width vanishes separately. This proves the assertion about cylinder
ends. Every component has edges, since all perimeters are positive.

For $|S|=s-1$, root the tree as in the statement. A bridge joins two
faces into one, adding two sides. The faces of a bipartite component
all have even degree. If one of its faces missed the bridge to its
parent, that face could only be merged with even faces from below.
The resulting even face is impossible. Hence each such component has
one face. The faces of the root correspond bijectively to the original
faces and are odd.

For $|S|=s$, first restore a spanning tree of $H$. The resulting
graph is bipartite, after reversing colors in some components if
necessary. Its faces are all even. The last edge must split a face,
since merging two even faces gives an even face. Only the two faces
created by splitting can be odd, so there was just one face before
the split. Restoring the tree merged $s-1$ pairs of faces, whence
each of the $s$ components had one face. All cylinders at this vertex
are loops by the assertion about ends. Connectedness now gives a
single vertex and two source labels.
\end{proof}

The second alternative is the configuration of
\cite[Proposition~6.5]{MP}. The argument above also allows faces of
degree one or three. A bipartite piece with $K_i$ pairs has $2K_i$
vertices and one face. If its genus before gluing is $p_i$, Euler's
formula gives $e_i=2q_i-1$ edges, where $q_i=p_i+K_i\ge1$.
Its face has $2e_i$ corners of alternating colors. In the primal
graph these colors orient the saddle connections coherently, with
each boundary monochromatic and opposite cylinder ends of opposite
colors. This is a diagram of $\HH(2q_i-2)$, including a marked
regular point for $q_i=1$.

\subsection{The quotient measure and the cylinder labels}
Choose a coloring $\chi_i=\pm1$ on each bipartite component $G_i^*$.
Index the rows of $L$ by these components and the columns by $e\in S$.
Set
\begin{equation}\label{o:eq:signed-static-matrix}
 L_{ie}=\sum_{v\in V(G_i^*)\cap\partial e}\chi_i(v),
\end{equation}
counting both ends of a loop. Write $z=(x_e)_{e\in S}$ and
$\delta_i=\sum_{v\in V(G_i^*)}\chi_i(v)b'_v$. Then
\begin{equation}\label{o:eq:static-balance-equations}
 Lz=\delta.
\end{equation}

\begin{lemma}\label{o:lem:signed-static}
The absolute determinant of $L$ is one in the tree case and two
in the one-cycle case. The limiting quotient fiber measure from
the positive side is $|\det L|^{-1}$ times the product of the
remaining quotient fiber measures, with primitive coordinates on
each bipartite balance hyperplane.
\end{lemma}
\begin{proof}
Deleting a leaf distinct from the root expands the determinant
along a row with one entry $\pm1$. This proves the tree assertion.
In the second case leaf deletion reduces $L$ to the cycle. A choice of
component color reversals making all inserted edges join opposite
colors would make $G^*$ bipartite, which is impossible. Thus a loop
has entry $\pm2$. For two parallel edges or a longer cycle, the
determinant consists of two terms of modulus one. Cancellation would
give a left null vector, whose entries around the cycle agree in
absolute value by the column equations. Their signs would give the
forbidden color reversals. This proves the second assertion.

In each bipartite component replace one perimeter by its signed sum
$\delta_i$. This integral change of coordinates is unimodular.
The remaining variables are the other perimeters and, in the tree
case, all root perimeters. In edge coordinates take $z$ first,
then the remaining lengths. The perimeter map has block triangular
form with diagonal blocks $L$ and the component maps to their
independent perimeters. Disintegrating Lebesgue measure in these
coordinates gives the factor $|\det L|^{-1}$. In a bipartite component
a spanning tree gives a minor of determinant $\pm1$ after removal of
one row, by leaf deletion. Thus these independent perimeter coordinates
give the whole integral image and require no further index.
At $z=0$ the residual fiber is the product of the component fibers.
The positive-side limit calculated above gives the asserted measure.
\end{proof}

The restriction $e\in S$ in \eqref{o:eq:signed-static-matrix}
is essential. A surviving edge can be static too.
Figure~\ref{fig:marked-two-piece} gives a marked example for
$\mu=(-1,9)$ with two Abelian pieces of genera $1,2$. Give the torus cylinder label $1$ and circumference $u$.
On the genus-two piece use the path
$B_2,W_3,B_3,W_2$ in that order, with $B,W$ denoting its two colors.
This plane tree has one face. Pair equal subscripts to give cylinder
circumferences $v,w$. Take generic $u,v,w$ with $u>0$ and $0<v<w$. The three path lengths
are $v,w-v,v$. Attach a bridge from $B_1$ to a corner at $W_3$ and
insert a loop with consecutive ends in a corner at $B_3$. The loop
bounds a monogon. The other face has eleven sides, giving the prescribed
orders.

\begin{figure}[htbp]
\centering
\begingroup
\setlength{\unitlength}{1mm}
\small
\begin{picture}(88,31)
  \linethickness{0.45pt}
  \put(5.85,24){\line(1,0){26.15}}
  \put(5,7){\line(1,0){26.15}}
  \put(32.85,7){\line(1,0){23.15}}
  \put(56,7){\line(1,0){25.15}}
  \linethickness{0.8pt}
  \multiput(32,8.15)(0,2.6){6}{\line(0,1){1.65}}
  \qbezier(55.741,7.140)(54.442,7.853)(53.474,8.598)
  \qbezier(52.739,9.212)(51.906,9.969)(51.404,10.758)
  \qbezier(51.049,11.408)(50.683,12.210)(50.647,13.043)
  \qbezier(50.673,13.729)(50.772,14.575)(51.202,15.453)
  \qbezier(51.640,16.172)(52.350,17.028)(53.060,17.570)
  \qbezier(53.640,17.959)(54.350,18.372)(55.060,18.470)
  \qbezier(55.640,18.497)(56.350,18.466)(57.060,18.120)
  \qbezier(57.640,17.784)(58.350,17.310)(59.060,16.520)
  \qbezier(59.619,15.843)(60.208,15.044)(60.466,14.245)
  \qbezier(60.621,13.592)(60.744,12.794)(60.536,11.995)
  \qbezier(60.311,11.343)(59.967,10.544)(59.293,9.745)
  \qbezier(58.687,9.093)(57.878,8.294)(56.738,7.495)
  \linethickness{0.55pt}
  \put(5,24){\circle{1.7}}
  \put(32,24){\circle*{1.7}}
  \put(5,7){\circle*{1.7}}
  \put(32,7){\circle{1.7}}
  \put(56,7){\circle*{1.7}}
  \put(82,7){\circle{1.7}}
  \put(5,27.4){\makebox(0,0){$W_1$}}
  \put(32,27.4){\makebox(0,0){$B_1$}}
  \put(5,3.5){\makebox(0,0){$B_2$}}
  \put(32,3.5){\makebox(0,0){$W_3$}}
  \put(56,3.5){\makebox(0,0){$B_3$}}
  \put(82,3.5){\makebox(0,0){$W_2$}}
  \put(18.5,26){\makebox(0,0)[b]{$u$}}
  \put(18.5,9){\makebox(0,0)[b]{$v$}}
  \put(44,9){\makebox(0,0)[b]{$w-v$}}
  \put(69,9){\makebox(0,0)[b]{$v$}}
  \put(34,15.5){\makebox(0,0)[l]{$z_1$}}
  \put(62,16){\makebox(0,0)[l]{$z_2$}}
\end{picture}
\endgroup
\caption{A marked joining for $\mu=(-1,9)$. The solid edges have the lengths
shown at $\varepsilon=0$. For $\varepsilon>0$ the dashed bridge and
loop have lengths $z_1,z_2$. Deleting them leaves the torus edge and
the three-edge path of the genus-two piece. The subscripts pair the two
ends of each cylinder. Filled vertices have sign $+1$ and open
vertices sign $-1$. Columns of the balance matrix are ordered as
bridge, loop.}
\label{fig:marked-two-piece}
\end{figure}

The six-vertex graph has six edges and full row rank, so all six
lengths are static. Only the bridge and loop vanish. Take $B_1$
to be $1^-$, $B_2$ to be $2^+$ and $B_3$ to be $3^-$. Then
\eqref{o:eq:static-balance-equations} reads
\[
 \begin{pmatrix}1&0\\-1&2\end{pmatrix}
 \binom{z_1}{z_2}=\varepsilon\binom{2}{8-4}.
\]
They give $(z_1,z_2)=(2,3)\varepsilon$. The torus edge retains length
$u$ and the three path lengths become $v,w-v-2\varepsilon,v+4\varepsilon$.
All edge lengths are positive for $0<2\varepsilon<w-v$.
Reversing the endpoint assignment at label $2$ gives $(z_1,z_2)=(2,7)\varepsilon$,
and the three path lengths become $v+4\varepsilon,w-v-6\varepsilon,v$.
Thus for $0<6\varepsilon<w-v$ both choices give positive ribbon metrics
at their perturbed perimeters. At $\varepsilon=0$ the paired perimeters
agree again. The torus piece carries cylinder $1$ and the genus-two
piece carries cylinders $2,3$, giving the mark $t^{1+2}=t^3$ in
the wall polynomial.

\subsubsection{Endpoint labels}
For each bipartite piece let $J_i$ be its cylinder labels and set
$j_i=\max J_i$. Color the end $j_i^-$ black, with sign $+1$.
The coloring is now unique. In the reverse construction, starting with
a colored Abelian diagram, the possible endpoint assignments are
\begin{equation}\label{o:eq:endpoint-lift-set}
 \mathscr E(J_i)=
 \{\epsilon\in\{+1,-1\}^{J_i}:\epsilon_{j_i}=+1\}.
\end{equation}
The black end of $j$ receives the label $j^-$ if $\epsilon_j=+1$
and $j^+$ otherwise. Hence
$\delta_i=\varepsilon\sum_{j\in J_i}\epsilon_j2^j$.
In order of increasing $j_i$ the balances satisfy
\begin{equation}\label{o:eq:superincreasing}
 \delta_i>\sum_{a<i}\delta_a\qquad(i\ge1).
\end{equation}
Indeed the cylinder-label sets are disjoint and
$2^{j_i}>\sum_{j<j_i}2^j$. This holds for every lift in
\eqref{o:eq:endpoint-lift-set}.

Insert new edges at corners, keeping a linear order on all insertions
in any one corner. These edges must produce either a tree of pieces
at a root face or a connected graph with one cycle and two labelled
faces, with the required degrees. Call such a joining admissible if
\eqref{o:eq:static-balance-equations} gives $z>0$. For these prescribed
graph types the matrix is invertible by the determinant argument,
so each inserted edge is static. At the paired widths all inserted
lengths vanish. Conversely every positive residual metric persists
under a small perturbation. Subtract the perimeter contributions of
the new edges and lift the remaining change by a right inverse on
each component image. The corrections are $O(\varepsilon)$ and all
old lengths remain positive. This proves that deletion recovers
exactly the inserted set $S$, together with the order of its ends
in the corners.

\begin{lemma}\label{o:lem:two-mass}
Suppose there are $m$ Abelian pieces with $K_i$ cylinders and, if
present, a quadratic core with $K_0$ cylinders. Put $K_0=0$ when there
is no core. For each fixed allocation of labels the number of
admissible joinings is independent of the endpoint lifts.
For an ordered list of pieces, the total weight of the cylinder
label allocations and endpoint lifts, before counting corner
decorations, is
\begin{equation}\label{o:eq:color-mass}
 \frac1{2^K K!}
 \frac{K!}{K_0!\prod_{i=1}^m K_i!}
 \prod_{i=1}^m2^{K_i-1}
 =\frac1{2^{K_0}K_0!}\prod_{i=1}^m\frac1{2K_i!}.
\end{equation}
The cylinder variable is preserved as $t^K=t^{K_0}\prod_i t^{K_i}$.
\end{lemma}
\begin{proof}
Eliminating leaves expresses a tree-edge length as a signed sum of
the balances in its detached subtree. In the one-cycle case elimination
leaves a signed sum at each cycle vertex, on disjoint sets of pieces.
The inverse of the remaining cycle matrix has entries $\pm1/2$,
since deleting one edge and one row gives a reduced tree minor of
determinant $\pm1$, including the empty minor for a loop.
Each length sign is therefore determined by the greatest index in
its sum, independently of the smaller bits of the lifts.

Work first with all cylinder labels and end orders specified.
The two constructions are inverse by the unique coloring and the
recovery of $S$ above. At the paired widths each cylinder belongs
to a unique piece or to the core. The widths, heights and number
of twists are unchanged. Changing a boundary origin or an end order
replaces an integral twist by $\pm r_j+c_j\bmod b_j$ with $c_j$
integral. The width integrals and the kernels in
\eqref{o:eq:completed-graph} thus factor by pieces, as does $t^K$.

A frame labels all cylinders and orders their ends. We average
over the $2^K K!$ frames before separating the wall terms. Indeed,
in each frame the sum of the graph limits evaluates the same
polynomials $N_v$, although individual limits can depend on the
perturbation. The action of $\Aut_{\rm lab}(\Gamma)$ on frames is
free, since a frame names every flag and every vertex has a flag.
Summing over isomorphism classes of framed cylinder graphs and
dividing by $2^K K!$ thus incorporates the graph denominator in
\eqref{o:eq:completed-graph}. We account below for automorphisms
of the decorations fixing all flags.

Fix an ordered tuple of pieces with local cylinder labels, ordered
ends on the core and colored ends on the Abelian pieces. Allocate
the global labels to these pieces in disjoint sets
$\mathcal J=(J_0,J_1,\ldots,J_m)$ of sizes $K_i$, using increasing
order to identify each set with the local labels. The multinomial
in \eqref{o:eq:color-mass} counts the allocations. For each allocation
there are $\prod_{i=1}^m2^{K_i-1}$ endpoint lifts on the Abelian
pieces. Dividing by the number of frames proves
\eqref{o:eq:color-mass}.

For fixed $\mathcal J$ and lift $\eta$, a decoration in
$\mathscr F_{\mathcal J,\eta}$ consists only of the ordered
insertions in corners, the pairing of the new ends and the required
face labels of an admissible joining. Let $A$ be the product of
the piece automorphism groups preserving all local labels, end
orders and colors. It acts on this set. A framed automorphism of
the assembled diagram preserves
the intrinsic set $S$. It fixes each piece setwise because every
piece contains a labelled cylinder.
Its restriction to the pieces determines it uniquely. Every old
vertex retains a dart, so the order in each gap forces the images
of the inserted darts. Conversely, every element of $A$ stabilizing
the decoration extends by these orders. Thus orbit--stabilizer gives
mass $|\mathscr F_{\mathcal J,\eta}|/|A|$ for these decorations.
\end{proof}

For clarity, group the Abelian pieces by the labelled core face to
which they attach, or take a single group if there is no core.
Write $m_f$ for the group sizes, with $\sum_f m_f=m$. In the sum
over ordered tuples we divide by $\prod_f m_f!$. Indeed, the
disjoint nonempty cylinder label sets distinguish all the pieces
in a frame, even when the underlying diagrams are isomorphic.

For a fixed ordered tuple, take the residual quotient integrals in
\eqref{o:eq:completed-graph} without automorphism, frame or vertex
density factors. Apart from the common $2^{D+1}t^K/\Gamma(D)$,
the coefficient of their product is
\[
 \frac{2^{1-c}\,2^c}{2^K K!\prod_f m_f!}
 \left(\prod_v|\det L_v|^{-1}\right)
 \sum_{\mathcal J}\ \sum_{\eta\in\prod_{i=1}^m\mathscr E(J_i)}
 \frac{|\mathscr F_{\mathcal J,\eta}|}{|A|}.
\]
Here $c$ counts the original cylinder-graph vertices, $2^{1-c}$
comes from the projected lattice, and $2^c$ from the vertex
densities. The matrix $L_v$ is \eqref{o:eq:signed-static-matrix}
at vertex $v$, with determinant one at unaffected vertices. The
residual integrals use the quotient measures of
Lemma~\ref{o:lem:signed-static} and include the height and twist
kernels. In the one-cycle case $c=1$ and the determinant cancels
the vertex factor two.

The inner sum uses the lift independence just proved. In the
outer sum we use \eqref{o:eq:color-mass} once the decoration count
is independent of the priority order, or with a common upper bound
for all allocations. This leaves a single core factor
$1/(2^{K_0}K_0!)$ and the usual factor $1/K_i!$ on each colored
Abelian piece \cite[Convention~4.4 and Proposition~4.5]{DGY},
with an extra $1/2$ per Abelian piece.

\subsubsection{The Abelian factors}
Let $A_h(t)$ denote the actual cylinder polynomial of
$\HH(2h-2)$ in the unit-square normalization of \cite[(2)]{Yak}.
It has
nonnegative coefficients, $A_1(t)=\pi^2t/3$, and degree at most $h$.
Indeed the critical horizontal graph of a minimal Abelian stratum has
one vertex. Cutting $K$ cylinder curves leaves genus $h-K\ge0$.
Consequently, for $T\ge1$,
\begin{equation}\label{o:eq:abelian-bound}
 A_h(T)\le T^hv_h,\qquad v_h=A_h(1),\qquad
 B_{\rm Ab}:=\sup_{h\ge1}(2h-1)v_h<\infty.
\end{equation}
The finiteness follows from \cite[Theorem~1.4]{AggAb}, together with
the genus-one value $v_1=\pi^2/3$.
Let $\mathcal B_h(t)$ be the quotient-metric Laplace sum of colored
minimal-Abelian diagrams, including the factor $1/K!$ for their
cylinder labels and the complete height--twist kernel. Use ordinary
unit-square integer lengths for this auxiliary Abelian sum.
Since its perimeter image is the whole integral balance lattice,
every integral choice of paired widths is in the lattice image.
The integer fiber measure is its primitive quotient measure by the
spanning-tree minor above. The diagram count therefore gives the
same integral as in Proposition~\ref{o:prop:metric-formula}, with
colored ends and unit squares as in
Table~\ref{o:tab:counting-conventions}.
The counting-to-volume normalization
\cite[Proposition~2.1 and the preceding volume definition]{Yak} gives
\begin{equation}\label{o:eq:Abelian-Laplace-conversion}
 A_h(t)=\frac2{\Gamma(2h)}\mathcal B_h(t).
\end{equation}
Indeed, coefficient by coefficient in $t$, the Laplace integral is
$\Gamma(2h+1)$ times the leading area-counting coefficient, whereas
the Abelian volume is $4h$ times that coefficient. Their ratio gives \eqref{o:eq:Abelian-Laplace-conversion}.

\subsection{Trees on a quadratic core}
Suppose first that all affected vertices give trees. Their nonbipartite
roots, together with the unaffected vertices and the remaining
cylinders, form a connected quadratic diagram. Indeed only loops in
the cylinder graph have been removed and each root still has at
least one end. Call the other pieces satellites. Each satellite
contributes its $2e_i$ sides and two bridge sides to one original
face, increasing its degree by $4q_i$.
Thus for a face of order $d$ with satellites of total genus $h$
the corresponding face of the core has
$b=d+2-4h$ corners. In particular $b>0$. Conversely the trees on
different core faces can be inserted independently.

For a tree rooted at a core face, call the first edge on the path
from a satellite towards the root its parent edge. A parent edge
must attach at a black corner of that satellite if the satellite has
the largest label in its own subtree. Otherwise it must attach at a
corner of the color opposite to the edge towards the largest descendant.
These conditions are necessary and sufficient. Indeed, after solving
for all child edges, the remaining balance is the balance of the
satellite minus the signed sum of the child lengths. By
\eqref{o:eq:superincreasing} its sign is positive in the first case
and opposite to the sign of the indicated child attachment in the
second. Induction from the leaves proves the assertion.

For $a\ge-1$ and integers $n\ge1$ put
\begin{equation}\label{o:eq:f2}
 f_2(a,1)=\frac1{a+2},\qquad
 f_2(a,n)=\prod_{j=0}^{n-3}(a-2j)\quad(n\ge2),
\end{equation}
with the empty product equal to one. We give a path decomposition of
the tree count in \cite[Proposition~5.7 and Section~6]{DGY}. We will
also need a version with a restriction on the first corner.

\begin{lemma}\label{o:lem:rooted-joining}
Attach $m\ge1$ indexed pieces with $u_i=2e_i$ alternating corners
to a boundary of $b$ corners. Suppose its final length is
$d+2=b+\sum_i(u_i+2)$. If the path from the boundary to the
greatest piece must begin at one of $v$ specified boundary corners,
the number of admissible joinings is
\begin{equation}\label{o:eq:restricted-tree-count}
 v f_2(d,m+1)\prod_{i=1}^m e_i .
\end{equation}
For the unrestricted count take $v=b$. This last formula includes
$m=0$, since $b f_2(d,1)=1$ in that case.
\end{lemma}
\begin{proof}
Let $T(b;J)$ count the unrestricted joinings on a set $J$ of
pieces, divided by $\prod_{i\in J} e_i$, with $T(b;\varnothing)=1$.
Renumber the pieces by priority so that $m$ is greatest. First
restore the path to $m$. For a chosen set $I\subseteq[m-1]$ of
$k$ internal pieces there are $k!$ orders. Each internal piece
has $2e_i^2$ ordered pairs of corners of opposite colors, and
piece $m$ has $e_m$ black corners. The initial corner has $b$ choices.

This path enlarges the boundary to length
$b_I=b+u_m+2+\sum_{i\in I}(u_i+2)$. Every remaining branch attaches
to one of the corners of that boundary, including the two corners
created at each inserted end. Deleting these branches recovers the
path and records the branch insertions in their original order.
Conversely, inserting them in the enlarged boundary imposes no
condition on the color at the root of a branch. All path signs
are determined by piece $m$, and all other signs are determined
within the branches. We obtain
\[
 \frac{T(b;[m])}{b}=\sum_{I\subseteq[m-1]} k!\prod_{i\in I}u_i\,
 T(b_I;[m-1]\setminus I),\qquad k=|I|.
\]
A restriction on the initial corner just replaces the outer factor
$b$ by $v$.

Set $Q=b+\sum_i u_i+2$ and let $E_k$ be the elementary symmetric
polynomial of degree $k$ in $u_1,\ldots,u_{m-1}$. For $k\le m-2$,
the induction hypothesis gives the sum of the terms with $|I|=k$
as
\[
 \bigl(k!E_k(Q+2k)-(k+1)!E_{k+1}\bigr)
        \prod_{j=k+1}^{m-2}(Q+2j).
\]
Indeed $b_I=Q+2k-\sum_{i\in[m-1]\setminus I}u_i$, and each
product of $k+1$ distinct variables occurs $k+1$ times in the
subtracted sum. Adding the last term $(m-1)!E_{m-1}$ telescopes
to $\prod_{j=0}^{m-2}(Q+2j)=f_2(d,m+1)$, with value one for $m=1$.
This proves \eqref{o:eq:restricted-tree-count}.
\end{proof}

We now compute the contribution with at least one satellite.
For an odd order $d\ge3$ and $1\le h\le\lfloor(d+1)/4\rfloor$, define
\begin{equation}\label{o:eq:local-lowering}
 \begin{aligned}
 a_{d,h}(t)={}&(d+2)4^{-h}
 \sum_{m=1}^h\frac{d!!}{(d-2m+2)!!\,4^m m!}\\
 &\quad\times
 \sum_{\substack{h_1+\cdots+h_m=h\\h_j\ge1}}
 \prod_{j=1}^m(2h_j-1)\Gamma(2h_j)A_{h_j}(t).
 \end{aligned}
\end{equation}
Set $a_{d,0}=1$ for every $d$ and $a_{d,h}=0$ for every inadmissible $h>0$.
For each original face label $i$ use $h_i$ for the sum of genera
of the satellites at that face. Denote by $\mathcal S_\mu$ the
mass of these tree reconstructions in the normalization of $x_\mu$.
Then
\begin{equation}\label{o:eq:sunflower}
 \mathcal S_\mu(t)=
 \sum_{\substack{0\le h_i\le\lfloor(d_i+1)/4\rfloor\\1\le H=\sum_i h_i\le g,\ D-2H\ge2}}
 \frac{\Gamma(D-2H)}{\Gamma(D)}
 \prod_i a_{d_i,h_i}(t)\,x_{\mu-4\bh}(t).
\end{equation}
Empty cores contribute zero. All surviving cores have dimension at least
two. In particular, for $\ell=2$, admissibility forces $H\le g-1$.
Their original source slots remain labelled, including a slot that has
become a simple pole.

\begin{proof}[Proof of \eqref{o:eq:sunflower}]
For one face and one ordered list of $m$ satellites, the number
of joinings is $b f_2(d,m+1)\prod_j(2q_j-1)$ by
Lemma~\ref{o:lem:rooted-joining}. This count is independent of
the priority order. The factor $1/K_j!$ in \eqref{o:eq:color-mass}
is already included in $\mathcal B_{q_j}$. Thus each satellite
contributes $\mathcal B_{q_j}/2=\Gamma(2q_j)A_{q_j}/4$ by
\eqref{o:eq:Abelian-Laplace-conversion}. Removing the auxiliary
ordering at this face gives the multiplier
\[
 \frac{b f_2(d,m+1)}{4^m m!}
       \prod_{j=1}^m(2q_j-1)\Gamma(2q_j)A_{q_j}(t).
\]
There is no change in the number of vertices of the cylinder graph
of the core. Thus $2^{1-c}$ stays unchanged, and by
Lemma~\ref{o:lem:signed-static} the factor two in each original
vertex density belongs to the corresponding root.

The core has dimension $D'=D-2H$, since each satellite removes
$2q_j-1$ edges and one bridge. Its order at label $i$ is $d_i-4h_i$.
In the ratio of the volume prefactors the power $2^{D-D'}$ combines
with $\M(\mu-4\bh)/\M(\mu)$ to give
\[
 2^{2H}\prod_i 2^{-4h_i}
       \frac{d_i+2}{d_i-4h_i+2}
 =\prod_i 4^{-h_i}\frac{d_i+2}{d_i-4h_i+2}.
\]
The denominators cancel the initial corner counts $b$. Summing the
ordered genera gives \eqref{o:eq:local-lowering}, with the remaining
factor $\Gamma(D')/\Gamma(D)$ as claimed.
\end{proof}

For instance, one torus gives $a_{d,1}(t)=(d+2)\pi^2t/48$ for
$d\ge3$. For two tori on one face the normalized tree count is
$bd$ and the order divisor is $2!$. On two distinct faces the
count is the product of their two initial lengths, with no order
divisor.

\subsection{The case with no quadratic core}
By Lemma~\ref{o:lem:delete-wall} this case occurs only for $\ell=2$,
so $D=2g$. Let $\mathcal E_\mu$ denote its mass in the normalization
of $x_\mu$, extended by zero to all other signatures. The $s$ pieces
satisfy $\sum_i e_i=D-s$ and $\sum_i q_i=g$.
We first give the estimate needed for uniform asymptotics.

\begin{proposition}\label{o:prop:wall}
For every odd signature of dimension $D>0$,
\begin{equation}\label{o:eq:wall}
 \cZ^\circ_{\bk,D}(t)=x_\mu(t)+\mathcal S_\mu(t)
                         +\one_{\ell=2}\mathcal E_\mu(t),
\end{equation}
where all three terms have nonnegative coefficients. In particular
$0\preceq x_\mu\preceq\cZ^\circ_{\bk,D}\preceq\cZ_{\bk,D}$.
For $\ell=2$ there is an absolute constant $C$ such that, with
$U_1(D)=C$ and $U_s(D)=(CD)^s$ for $s\ge2$,
\begin{equation}\label{o:eq:wall-bound}
 \mathcal E_\mu(t)\preceq
 \frac{\pi\kappa_1\kappa_2}{2^{D+1}\Gamma(D)}
 \sum_{s=1}^g\frac{U_s(D)}{4^ss!}
 \sum_{\substack{q_1+\cdots+q_s=g\\ q_i\ge1}}
    \prod_{i=1}^s(2q_i-1)\Gamma(2q_i)A_{q_i}(t).
\end{equation}
\end{proposition}
\begin{proof}
At generic paired widths the product of the vertex limits splits
according to the sets $S$ at all vertices. If all are empty,
Lemma~\ref{r5:lem:graph-domination} identifies the term with
the actual integral. Otherwise Lemma~\ref{o:lem:delete-wall} gives
precisely the cases just treated. Integrating and applying
Proposition~\ref{o:prop:identification} gives \eqref{o:eq:wall}
and the asserted inequalities.

Fix an ordered tuple of pieces, all cylinder labels and an endpoint
lift. Write $R_{\bq}=\prod_i e_i$. If $k_i$ of the $2s$ new ends
fall in piece $i$, then $k_i\ge1$ and there are
$\binom{2e_i+k_i-1}{k_i}$ placements, by giving the number of
successive ends at each corner. The resulting positions can be
paired in $(2s-1)!!$ ways. Allow all pairings, and allow two ways
to label the faces when a joining has the required type. Thus the
number of admissible joinings is at most
\[
 \begin{aligned}
 2(2s-1)!!\sum_{\substack{\sum k_i=2s\\k_i\ge1}}
       \prod_i\binom{2e_i+k_i-1}{k_i}
 &\le 2^{s+1}(2s-1)!!R_{\bq}\binom{2D-1}{s}\\
 &\le R_{\bq}(CD)^s .
 \end{aligned}
\]
For the first bound lower each bottom index by one at cost
$2e_i/k_i\le2e_i$. The remaining convolution is the coefficient of
$z^s$ in $(1-z)^{-\sum_i(2e_i+1)}=(1-z)^{-(2D-s)}$. The last
bound follows from $(2s-1)!!/s!\le2^s$.
When $s=1$, designate the start of the arc belonging to the first
labelled face. There are $2e_1$ corners for this end, and the prescribed
degree fixes the arc length and hence the other end. Even allowing
both orders in a single corner gives $O(e_1)$ choices.

By Lemma~\ref{o:lem:signed-static}, the factor $1/2$ from the
determinant cancels the factor two in the unique vertex density.
Use the bound $R_{\bq}U_s(D)$ for each allocation separately.
Equations \eqref{o:eq:color-mass} and
\eqref{o:eq:Abelian-Laplace-conversion} supply the factor $4^{-s}$
and the Abelian factors in \eqref{o:eq:wall-bound}. Dividing by $s!$
and multiplying by $2^{D+1}/(\M(\mu)\Gamma(D))$ gives the result.
\end{proof}

\section{Uniform estimates and the first two volume corrections}\label{sec:odd-spectrum}

In this section $D$ tends to infinity through even integers.
In the exact decomposition \eqref{o:eq:positive-decomposition},
the single row of the Gaussian sum gives $b_D\Phi_{D/2}(t)$.
At $t=1$ this is $1+O(D^{-2})$. Where, then, does the first volume
correction come from? For boundedly many poles there are three possible contributions
at order $D^{-1}$. One comes from the partition $(D-2,2)$, one from a
disconnected component of dimension two, and one from a wall with a
single genus-one satellite. Their separate values depend on the
number of simple zeros. We compute all three terms to the next
order to determine how this dependence cancels at first order
and reappears in \eqref{r17:eq:F}.

We retain the cylinder variable to prove Theorem~\ref{thm:cylinder-main}.
The coefficient norm controls the total error in the cylinder law.
To study the generating function at complex arguments we shall need
a more precise estimate, which we give at the end of the section.

\subsection{The single row}
The polynomial $\Phi_m$ in \eqref{o:eq:H} has nonnegative coefficients. If a
permutation of $m$ letters is weighted by
$\prod_{\text{cycles }c}(\zeta(2|c|)/2)$, its normalized cycle-count
polynomial is $\Phi_m(t)/\Phi_m(1)$. Delecroix, Goujard, Zograf and
Zorich study this permutation law in \cite[Section~3]{DGZZ22} and
prove mod-Poisson convergence for cylinder counts in the holomorphic
principal stratum in \cite[Theorem~1.12]{DGZZ22}.
We include the needed coefficient estimate in our normalization.

\begin{lemma}\label{o:lem:reference}
For every fixed $T>0$,
\begin{equation}\label{o:eq:reference-real}
 b_D\Phi_{D/2}(T)=O_T(D^{(T-1)/2}),\qquad
 b_D\Phi_{D/2}(1)=1+\frac{\pi^2}{16D^2}+O(D^{-3}).
\end{equation}
Uniformly for $|t-1|\le1/4$,
\begin{equation}\label{o:eq:reference-local}
 D^{-(t-1)/2}b_D\Phi_{D/2}(t)
 =\frac{\sqrt\pi}{\Gamma(t/2)}+O(D^{-1}).
\end{equation}
The same local formula holds with $b_D\Phi_{D/2}(t)$ replaced by $Q_D^{\rm ref}(t)$.
\end{lemma}
\begin{proof}
Euler's product gives
\[
 \sum_{m\ge0}\Phi_m(t)z^m
 =S(\sqrt z)^{t/2}
 =(1-z)^{-t/2}G(z)^{t/2},
 \qquad
 G(z)=\prod_{j\ge2}(1-z/j^2)^{-1}.
\]
The function $G$ is nonvanishing and analytic for $|z|<4$, with
$G(1)=2$. Its branch of $\log G$ vanishing at zero is analytic there.
For $|t-1|\le1/4$, the coefficients of
$G(z)^{t/2}$ have a common geometric bound. The coefficient of
$(1-z)^{-t/2}$ is
\[
 \beta_m(t)=\frac{\Gamma(m+t/2)}{\Gamma(t/2)\Gamma(m+1)}.
\]
For $j\le m/2$, uniformly in that neighbourhood,
$\beta_{m-j}(t)/\beta_m(t)=1+O((j+1)/m)$. In the convolution with the
coefficients of $G^{t/2}$, the terms $j>m/2$ are exponentially small
relative to $\beta_m(t)$. Hence
\[
 \Phi_m(t)=\frac{2^{t/2}}{\Gamma(t/2)}m^{t/2-1}
            (1+O(m^{-1})).
\]
The same argument holds for each fixed real $T>0$.
Since $b_D=(\sqrt\pi/2)\sqrt D(1+O(D^{-1}))$ and $m=D/2$,
this proves \eqref{o:eq:reference-local} and the first bound in
\eqref{o:eq:reference-real}. At $t=1$ put $s=1-z$. Expanding the sine gives
\[
 \sqrt{G(z)/2}=\sqrt{sS(\sqrt z)/2}
 =1-\tfrac38s+\left(\frac{\pi^2}{48}-\frac{13}{128}\right)s^2+O(s^3).
\]
Relative to $[z^{D/2}]s^{-1/2}$, the coefficients of $s^{1/2}$ and
$s^{3/2}$ have ratios $-1/(D-1)$ and $3/((D-1)(D-3))$.
After removing $s^3$ from the Taylor remainder its quotient is
analytic for $|z|<4$. Convolution with $s^{5/2}$ therefore gives
a relative error $O(D^{-3})$. Stirling's formula gives
\begin{align*}
 b_D&=\tfrac{\sqrt\pi}2 D^{1/2}
          \left(1-\tfrac1{8D}+\tfrac1{128D^2}+O(D^{-3})\right),\\
 \beta_{D/2}(1)&=\sqrt{\frac2{\pi D}}
          \left(1-\tfrac1{4D}+\tfrac1{32D^2}+O(D^{-3})\right).
\end{align*}
Multiplying by the preceding coefficient expansion and $\sqrt2$
gives the second assertion of \eqref{o:eq:reference-real}.
Dividing by $b_D\Phi_{D/2}(1)=1+O(D^{-2})$ gives the statement for $Q_D^{\rm ref}$.
\end{proof}

\subsection{The contribution of the other rows}
We begin with an arbitrary partition $\bk$ of $2D$ into odd parts.
In particular, this estimate will apply to the sources on either side
of a cut in the cylinder graph. Put $p=\#\{i:\kappa_i=1\}$.

\begin{theorem}\label{o:thm:spectral}
For every fixed $P\ge0$ and $1\le T<3$, uniformly over all sufficiently
large even $D$ and all partitions $\bk$ of $2D$ into odd parts with at
most $P$ unit parts,
\begin{equation}\label{o:eq:SD}
 \|\cZ_{\bk,D}-b_D\Phi_{D/2}\|_T
 \le C_{P,T}D^{(T-3)/2}.
\end{equation}
In fact the nonprincipal spectral terms are absolutely summable at
this scale:
\begin{equation}\label{o:eq:absoluteSD}
 2b_D\sum_{\substack{\lambda\vdash D\text{ strict}\\\lambda\ne(D)}}
 |a_\lambda(\bk)|R_\lambda
 \|\cU_t(Q_\lambda)\|_T
 \le C_{P,T}D^{(T-3)/2}.
\end{equation}
\end{theorem}

Write $m=D-\lambda_1$ for the first-row defect. We need two
estimates. When $m$ is large, one choice of radii controls the
source coefficient and another controls the gluing factor.
Their product decays exponentially in the entropy of the partition.
For bounded $m$, extracting the large row as a coefficient rather
than bounding its contour integral gains a power of $D$.

\subsection{Entropy and separated contours}
For a strict partition $\lambda\vdash D$, let
\begin{equation}\label{o:eq:entropydef}
 l=\len(\lambda),\qquad x_i=\lambda_i/D,\qquad
 E(\lambda)=D\Ent(x)=\sum_i\lambda_i\log(D/\lambda_i),\qquad
 m=D-\lambda_1.
\end{equation}
All logarithms are natural.

\begin{lemma}\label{o:lem:entropy-length}
For $D\ge4$ and $l\ge2$,
\begin{equation*}
 E(\lambda)\ge\frac{l^2}{16}\log D,
 \qquad E(\lambda)\ge m\log2.
\end{equation*}
\end{lemma}
\begin{proof}
The last $l-j$ parts of any strict partition of length $l$ sum
to at least $(l-j)(l-j+1)/2$. Thus $(D-l(l-1)/2,l-1,\ldots,1)$
majorizes all such partitions of $D$ and minimizes their entropy. Discarding the nonnegative contribution from its first part gives
\[
 E(\lambda)\ge\sum_{j=1}^{l-1}j\log(D/j)
 \ge\frac{l(l-1)}2\log\frac D{l-1}.
\]
Since $l(l+1)/2\le D$, we have $l-1<\sqrt{2D}$, and
$\log(D/(l-1))\ge\tfrac14\log D$ for $D\ge4$.
Also $l(l-1)\ge l^2/2$. This proves the first assertion.
For $i\ge2$, $\lambda_i\le D/2$, so the entropy contribution of the tail is at least $m\log2$.
\end{proof}

We use the following elementary separation estimate. If
$r_j/r_i\le e^{-\epsilon(j-i)/l}$ for $i<j$ and $0<\epsilon\le1$, then
\begin{equation}\label{o:eq:kernel-exp}
 K_l^+(\boldsymbol r)\le e^{C_\epsilon l^2}.
\end{equation}
Indeed each pair is at most $4l/(\epsilon(j-i))$, and
\[
 \sum_{d=1}^{l-1}(l-d)\log(l/d)
 \le l\log\frac{l^{l-1}}{(l-1)!}\le l^2.
\]
The bound has no factor $\log D$ in its exponent, which is needed when $l$ grows.

We first apply the separation estimate to the source factor in the
spectral sum.

\begin{lemma}\label{o:lem:source}
For fixed $P$ and all sufficiently large $D$, uniformly over all allowed sources and all strict $\lambda\vdash D$ with $l\ge2$,
\begin{equation}\label{o:eq:source-exp}
 |a_\lambda(\bk)|R_\lambda\le e^{-E(\lambda)/4}.
\end{equation}
\end{lemma}
\begin{proof}
Choose $\epsilon=1/96$ and use the ordered radii
\begin{equation*}
 r_i=x_i^{1/3}e^{-\epsilon(i-1)/l}
\end{equation*}
in \eqref{o:eq:a}. Strictness gives the required ordering and \eqref{o:eq:kernel-exp} applies. For every source part $\kappa_s\ge3$,
\[
 \sum_i r_i^{\kappa_s}\le\sum_i r_i^3\le1.
\]
A unit source part costs at most $\sum_i x_i^{1/3}\le l^{2/3}$. Write $p\le P$ for their actual number. Hence
\[
 |a_\lambda(\bk)|
 \le 2^{-l}l^{2p/3}e^{C_\epsilon l^2}
       \prod_i x_i^{-2\lambda_i/3}
       \exp\left(\frac{2\epsilon}{l}\sum_i(i-1)\lambda_i\right).
\]
Uniform two-sided Stirling inequalities for $(2a-1)!!$ imply
\[
 R_\lambda\le C_0^{l+1}\prod_i x_i^{\lambda_i}.
\]
Since $x_i\le1/i$ and $(i-1)/l\le\log i$, the last exponential in the source bound is at most $e^{2\epsilon E(\lambda)}$. Thus, before absorbing the pole factor, we have
\begin{equation}\label{o:eq:source-pole-explicit}
 |a_\lambda|R_\lambda
 \le l^{2p/3}\exp\left(-\frac{5}{16}E(\lambda)+C_0'l^2\right),
\end{equation}
where $C_0'$ is absolute. For $p\le P$ this is at most
$\exp(-5E(\lambda)/16+C_P'l^2)$.
By Lemma~\ref{o:lem:entropy-length}, $C_P'l^2\le E(\lambda)/16$ once $D$ is sufficiently large depending only on $P$. This proves \eqref{o:eq:source-exp} for every row length simultaneously.
\end{proof}

For the gluing factor, we place the first variable near its dominant
singularity while keeping the remaining variables inside the analytic
domain.

\begin{lemma}\label{o:lem:Uglobal}
Fix $T>0$ and $\gamma>0$. For sufficiently large $D$, uniformly over all strict $\lambda\vdash D$ with $l\ge2$,
\begin{equation}\label{o:eq:Uglobal}
 \onorm{\cU_t(Q_\lambda)}
 \le C_{T,\gamma}D^{T/2}e^{\gamma E(\lambda)}.
\end{equation}
\end{lemma}
\begin{proof}
Choose $0<\eta<1/4$ sufficiently small that $3\eta/\log2\le\gamma/2$.
For large $D$, use in \eqref{o:eq:Umajor} the radii
\begin{equation}\label{o:eq:U-radii}
 r_1=1-D^{-1},\qquad
 r_i=(1-\eta)e^{-\eta(i-2)/l}\quad(2\le i\le l).
\end{equation}
The first radius is strictly larger than the second. All tail radii stay a fixed distance from one. For the tail pairs, \eqref{o:eq:kernel-exp} applies. Each first-tail pair is at most $4/\eta$ for $D\ge2/\eta$. Consequently
\[
 K_l^+(\boldsymbol r)\le e^{C_\eta l^2},\qquad
 \prod_i r_i^{-\lambda_i}\le4e^{3\eta m}.
\]
In \eqref{o:eq:multiG}, only the factor $S(r_1)^{T/2}$ can grow with $D$. It is at most $C_TD^{T/2}$. Every other argument in a numerator is at most $1-\eta/2$. The denominators are at least one on the positive real radii. Thus
\[
 G_l(\boldsymbol r;T)\le C_TD^{T/2}e^{C_{T,\eta}l^2}.
\]
Combining these estimates gives
\[
 \onorm{\cU_t(Q_\lambda)}
 \le C_TD^{T/2}\exp\{3\eta m+C_{T,\eta}'l^2\}.
\]
Lemma~\ref{o:lem:entropy-length} bounds the first exponent by
$\gamma E/2$, and the second by $\gamma E/2$ for all sufficiently large $D$. This proves \eqref{o:eq:Uglobal}.
\end{proof}

Taking $\gamma=1/8$ and combining the two lemmas gives the all-row estimate
\begin{equation}\label{o:eq:combined}
 |a_\lambda(\bk)|R_\lambda\,
 \onorm{\cU_t(Q_\lambda)}
 \le C_TD^{T/2}e^{-E(\lambda)/8}.
\end{equation}
The estimate holds for the entire coefficient norm in $t$.

\subsection{Fixed tails near a single row}
The factor $D^{T/2}$ in \eqref{o:eq:Uglobal} is sufficient for the entropy region, but is one power too large near the single row. We obtain the sharp coefficient scale there.

\begin{lemma}\label{o:lem:source-endpoint}
Fix $m\ge1$ and a strict partition $\tau\vdash m$. Suppose that
$\bk$ has at most $P$ unit parts. For $\lambda=(D-m,\tau)$ and $D>2m$,
\begin{equation}\label{o:eq:source-endpoint}
 |a_\lambda(\bk)|R_\lambda
 \le C_{P,m,\tau}D^{-\lceil m/3\rceil}.
\end{equation}
\end{lemma}
\begin{proof}
By homogeneity, put $z_1=1$ in \eqref{o:eq:a} and extract the tail monomial with exponents $2\tau$. The first-tail factors become
$\prod_{i=2}^l(1-z_i)/(1+z_i)$. The remaining ordered Laurent kernel involves only the fixed tail variables. The source factor becomes
\[
 \prod_s\left(1+\sum_{i=2}^l z_i^{\kappa_s}\right).
\]
Only its terms of total degree at most $2m$ can contribute. Each selected nonunit source factor contributes at least degree three, so at most
$\lfloor2m/3\rfloor$ such factors are selected. Their number is at most $2D/3$. The at most $P$ unit factors have bounded coefficients through degree $2m$. It follows that this truncated source polynomial has coefficient sum at most $C_{P,m}D^{\lfloor2m/3\rfloor}$.

The coefficient functional consisting of the fixed tail Laurent kernel and the first-tail factors is bounded on the finite-dimensional space of polynomials of degree at most $2m$, with a bound depending only on
$m,\tau$. Indeed, the expansion of a pair factor indexed by $i<j$
moves a nonnegative exponent from $i$ to $j$. The total moved across
any cut between consecutive tail variables cannot exceed the final
sum of the exponents to its right, which is at most $2m$. This
bounds each Laurent exponent separately.
Hence
$|a_\lambda|\le C_{P,m,\tau}D^{\lfloor2m/3\rfloor}$.
Finally
\[
 R_\lambda=\frac{\prod_{a\in\tau}(2a-1)!!}
 {(2D-1)(2D-3)\cdots(2D-2m+1)}=O_{m,\tau}(D^{-m}).
\]
Their product is \eqref{o:eq:source-endpoint}.
\end{proof}

We record the dependence on the number $p$ of unit parts. Write
$U=1+p$, $s_m=\lfloor 2m/3\rfloor$ and $r_m=2m-3s_m$.
For fixed $m$ the preceding argument gives, without a bound on $p$,
\begin{equation}\label{r16:eq:selection}
 |a_{(D-m,\tau)}(\bk)|R_{(D-m,\tau)}
 \ll_m \sum_{i=0}^{s_m} D^{i-m}U^{2m-3i}
 =D^{-\lceil m/3\rceil}U^{r_m}
       \sum_{i=0}^{s_m}(U^3/D)^i .
\end{equation}
Indeed, choosing $i$ nonunit source factors leaves room for at most
$2m-3i$ unit factors. Each chosen factor has only a bounded number of
tail variables in which to place its exponent. The Laurent coefficient
functional above has a bound independent of $p$. The same right-hand
side bounds $D^{-m}$ times the number of subsets of source labels of
weight $2m$, by the identical selection argument without the kernel.
In particular, if $p\le A\log(D+1)$ for fixed $A$, the last sum is
bounded for large $D$, and the exponent $r_m$ is at most two.

The corresponding gluing estimate reduces to inserting a polynomial
of fixed weight into the large row. We begin with a power-sum monomial.

\begin{lemma}\label{o:lem:row-insertion}
For a fixed monomial $p_\rho$ in the odd power sums and fixed $T>0$,
\begin{equation}\label{o:eq:row-insertion}
 \onorm{\cU_t(q_n p_\rho)}
 =\cU_T(q_n p_\rho)
 \le C_{T,\rho}(n+1)^{T/2-1}.
\end{equation}
\end{lemma}
\begin{proof}
For a monomial in the odd power sums, the coefficients in $t$ are
nonnegative by \eqref{o:eq:U-pairing}. The same holds after
multiplication by $q_n$, proving the equality. For each fixed odd $a$, put
\[
 v_a(z)=T\sum_{b>0\text{ odd}}\frac{W_{ab}}b z^b.
\]
This series has nonnegative coefficients and is analytic for $|z|<2$, since
\[
 \frac{W_{ab}}b
 =2^{1-a-b}\binom{a+b-1}{a-1}\zeta(a+b).
\]
Applying \eqref{o:eq:W} to $q(z)\exp(\sum_a s_ap_a)$ gives
\begin{equation}\label{o:eq:tilted-generating}
 S(z)^{T/2}
 \exp\left(\sum_a s_av_a(z)+\frac T4\sum_{a,b}s_as_bW_{ab}\right).
\end{equation}
Taking the finitely many derivatives indexed by $\rho$ proves
\[
 \sum_{n\ge0}\cU_T(q_np_\rho)z^n=S(z)^{T/2}A_{T,\rho}(z),
\]
where $A_{T,\rho}$ is analytic for $|z|<2$ and has nonnegative coefficients. Only the finitely many generators in the inserted monomial enter this Gaussian moment identity.

For $\alpha=T/2>0$, write
\[
 S(z)^\alpha=(1-z^2)^{-\alpha}
              \prod_{j\ge2}(1-z^2/j^2)^{-\alpha}.
\]
The second factor has nonnegative coefficients and is analytic for $|z|<2$.
The coefficients of $(1-w)^{-\alpha}$ are
$\Gamma(n+\alpha)/(\Gamma(\alpha)\Gamma(n+1))=O_\alpha((n+1)^{\alpha-1})$.
Convolution with an analytic series of radius larger than one
preserves this bound. To see this, split the convolution at half
its index and use geometric decay on the remaining tail. The same argument accommodates both parities in the $z$-series and convolution with $A_{T,\rho}$. This proves \eqref{o:eq:row-insertion}.
\end{proof}

Expansion along the large row reduces a fixed-tail Schur $Q$-function
to finitely many such insertions.

\begin{lemma}\label{o:lem:U-endpoint}
For fixed $T>0$, $m\ge1$, strict $\tau\vdash m$, and $D>2m$,
\begin{equation}\label{o:eq:U-endpoint}
 \onorm{\cU_t(Q_{(D-m,\tau)})}
 \le C_{T,m,\tau}D^{T/2-1}.
\end{equation}
\end{lemma}
\begin{proof}
Expand the Pfaffian defining $Q_{(D-m,\tau)}$ along its first row. In every pair $Q_{D-m,b}$, formula \eqref{o:eq:Qpair} transfers at most $b\le m$ units to the large part. The remaining Pfaffian entries have bounded weight. Hence, for fixed $\tau$,
\begin{equation}\label{o:eq:fixed-tail-decomp}
 Q_{(D-m,\tau)}=
 \sum_{j=0}^{m}q_{D-m+j}P_{\tau,j}(p),
\end{equation}
where the polynomials $P_{\tau,j}$, of weight $m-j$, do not depend on $D$. This includes the pair with an appended zero when needed. Expand each fixed polynomial in power sums, take its finitely many absolute coefficients, and apply Lemma~\ref{o:lem:row-insertion}. All indices $D-m+j$ are comparable with $D$. This proves \eqref{o:eq:U-endpoint}.
\end{proof}

\subsection{Summation of all nonprincipal modes}
We now prove \eqref{o:eq:absoluteSD}. We use the elementary partition bound
\begin{equation}\label{o:eq:partition-bound}
 p(n)\le e^{3\sqrt n}\qquad(n\ge1),
\end{equation}
where $p(n)$ is the ordinary partition number. For completeness, Euler's product evaluated at $e^{-s}$ gives
\[
 p(n)\le\exp\left(sn+\sum_{j\ge1}\frac1{j(e^{sj}-1)}\right)
 \le\exp\left(sn+\frac{\pi^2}{6s}\right).
\]
Choosing $s=\pi/\sqrt{6n}$ proves \eqref{o:eq:partition-bound}.

We use $128$ as a cutoff only to make the first geometric sum below
start at $D^{-128/32}=D^{-4}$.

\begin{lemma}\label{o:lem:entropy-sum}
With the fixed integer $M=128$,
\begin{equation*}
 \sum_{\substack{\lambda\vdash D\text{ strict}\\D-\lambda_1\ge M}}
 e^{-E(\lambda)/8}=O(D^{-4}).
\end{equation*}
\end{lemma}
\begin{proof}
For $m=D-\lambda_1\le D/2$, merging all tail parts decreases entropy, so
\[
 E(\lambda)\ge D h(m/D)\ge m\log(D/m),
 \qquad h(x)=-x\log x-(1-x)\log(1-x).
\]
For fixed $m$ there are at most $p(m)$ tail partitions. In the range
$M\le m\le\sqrt D$, their total contribution is bounded by
\[
 \sum_{m=M}^{\lfloor\sqrt D\rfloor}
 \exp(3\sqrt m)D^{-m/16}
 \le\sum_{m=M}^{\infty}D^{-m/32}=O(D^{-4}),
\]
for sufficiently large $D$. For $\sqrt D<m\le D/2$,
$E\ge m\log2$, and the sum is $O(e^{-c\sqrt D})$ by
\eqref{o:eq:partition-bound}. If $m>D/2$, then
$\lambda_1<D/2$, so $E\ge D\log2$. All these terms together are at most
$e^{3\sqrt D-D\log2/8}$. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{o:thm:spectral}]
Let $1\le T<3$ be fixed. For the region $D-\lambda_1\ge128$, combine
\eqref{o:eq:combined}, Lemma~\ref{o:lem:entropy-sum}, and
$b_D=O(\sqrt D)$. Its contribution to \eqref{o:eq:absoluteSD} is
\begin{equation}\label{o:eq:bulk}
 O_{P,T}\left(D^{(T+1)/2-4}\right)=O_{P,T}(D^{(T-7)/2}).
\end{equation}
Every remaining nonprincipal partition is $(D-m,\tau)$ with
$1\le m<128$ and $\tau$ a strict partition of $m$. There are only finitely many such tails. Lemmas~\ref{o:lem:source-endpoint} and
\ref{o:lem:U-endpoint} give, term by term,
\begin{equation}\label{o:eq:near-sum}
 2b_D|a_{(D-m,\tau)}|R_{(D-m,\tau)}
 \onorm{\cU_t(Q_{(D-m,\tau)})}
 =O_{P,T,m,\tau}\left(D^{(T-1)/2-\lceil m/3\rceil}\right).
\end{equation}
Since $\lceil m/3\rceil\ge1$, their finite sum is
$O_{P,T}(D^{(T-3)/2})$. Together with \eqref{o:eq:bulk}, this proves
\eqref{o:eq:absoluteSD}. The exact spectral identity \eqref{o:eq:spectral-identity} and
\eqref{o:eq:onerow} then imply \eqref{o:eq:SD}.
\end{proof}

\subsection{Centering a fixed tail}

At $t=1$ a cancellation in the gluing factor improves the bound
for every odd defect. We need both its value and its first derivative.
For the rest of this scalar calculation let $L=\pi^2$.
We keep the two arguments in the notation $L(x,y)$ of \eqref{o:eq:L}.

\begin{lemma}\label{o:lem:insertion-limit}
Let $\tau$ be a fixed strict partition of $m$ and $D>2m$ even.
Let $\xi_j$ have centered Wick moments with covariance $W_{ij}/2$
and put $v_j(z)=\sum_{k>0\ {\rm odd}}W_{jk}z^k/k$. The function
\[
 A_\tau(z)=z^m\EE Q_\tau\bigl((\xi_j+v_j(z)-z^{-j})_{j>0\ {\rm odd}}\bigr)
\]
is even and analytic for $|z|<2$. As $D\to\infty$,
\begin{equation}\label{o:eq:insertion-limit}
 b_D\cU_1(Q_{(D-m,\tau)})
 =A_\tau(1)+\frac{A_\tau'(1)}{2D}+O_\tau(D^{-2}),
 \qquad A_\tau(1)=\cU_1(Q_\tau).
\end{equation}
In particular $A_\tau(1)=0$ for odd $m$.
\end{lemma}
\begin{proof}
In \eqref{o:eq:Qcoeff} take $z$ as the first variable. Each
interaction with a subsequent variable $y$ multiplies $q(y)$ by
\[
 \frac{1-y/z}{1+y/z}
 =\exp\left(-2\sum_{j>0\ {\rm odd}}\frac{z^{-j}y^j}{j}\right).
\]
This translates $p_j$ by $-z^{-j}$ simultaneously in all tail
variables. Apply \eqref{o:eq:tilted-generating} with $T=1$ to obtain
\[
 \cU_1(Q_{(D-m,\tau)})
 =[z^D]S(z)^{1/2}A_\tau(z).
\]
The factor $z^m$ changes the first index from $D-m$ to $D$ and
removes all negative powers by weighted homogeneity. Each $v_j$
is odd and analytic for $|z|<2$. Invariance of the moments under
$\xi\mapsto-\xi$ gives the asserted parity. We may thus write
$A_\tau(z)=B_\tau(z^2)$ with $B_\tau$ analytic for $|w|<4$.
In $w=z^2$, the expansion
\[
 B_\tau(w)=A_\tau(1)-\tfrac12 A_\tau'(1)(1-w)+O_\tau((1-w)^2)
\]
and the coefficient ratios in Lemma~\ref{o:lem:reference} give
\eqref{o:eq:insertion-limit} with leading term $A_\tau(1)$.
This accounts for both singularities $z=\pm1$.

For $|x|<1$ the absolute sum at degree $2k$ in \eqref{o:eq:L}
at $y=1$ is at most $\zeta(2k)((1+|x|)/2)^{2k}/(2k)$.
Differentiating once in $y$ costs at most a factor $2k$ in this
bound. Thus evaluation and differentiation give
\begin{align*}
 \sum_{j>0\ {\rm odd}}\frac{v_j(1)}j x^j
 &=L(x,1)=\tfrac12\log\frac{S((1+x)/2)}{S((1-x)/2)}
 =\tfrac12\log\frac{1+x}{1-x},\\
 \sum_{j>0\ {\rm odd}}\frac{v'_j(1)}j x^j
 &=\partial_y L(x,1)=-\frac{x}{1-x^2}
                    +\frac{\pi}{2}\tan\frac{\pi x}{2}.
\end{align*}
In particular $v_j(1)=1$. The translated variables at one are
therefore centered. Every monomial of odd weight has odd ordinary
degree and vanishing expectation.
\end{proof}

For later use the derivative is
\begin{equation}\label{r17:eq:moment-derivative}
 A'_\tau(1)=m\cU_1(Q_\tau)+
 \sum_{j>0\ {\rm odd}}(j+v'_j(1))\cU_1(\partial_{p_j}Q_\tau).
\end{equation}
The first two shifts are $1+v'_1(1)=L/4$ and $3+v'_3(1)=L^2/16$.
For even $m$ the derivative moments in the sum vanish.

\subsection{An envelope with unrestricted pole number}
The geometric comparison will create quadratic cores with more poles
than the original surface. We therefore record an estimate in which
the dependence on the number of unit source parts remains explicit.

First, for each fixed $P$ and $1\le T<3$,
\begin{equation}\label{o:eq:fixed-envelope}
 \|\cZ_{\bk,D}\|_T\le C_{P,T}(D+1)^{\alpha_T},
 \qquad \alpha_T=\frac{T-1}{2},\qquad p\le P.
\end{equation}
Indeed, Lemma~\ref{o:lem:row-insertion} with an empty insertion bounds
$b_D\Phi_{D/2}(T)$ by $C_T(D+1)^{\alpha_T}$, and
Theorem~\ref{o:thm:spectral} bounds the error. Finitely many small values
of $D$ are absorbed in the constant.

When the number of poles is no longer bounded, the same estimates give
the following explicit dependence.

\begin{lemma}\label{o:lem:pole-envelope}
For every fixed $1\le T<3$, there is $C_T\ge1$ such that, for all
even $D\ge2$ and all odd source partitions with $p$ unit parts,
\begin{equation}\label{o:eq:pole-envelope}
 \|\cZ_{\bk,D}\|_T
 \le C_T^{p+1}\Gamma(1+p/3)(D+1)^{\beta_T},
 \qquad \beta_T=\frac{T+1}{2}=\alpha_T+1.
\end{equation}
The source need not correspond to a nonempty connected stratum.
\end{lemma}
\begin{proof}
We first consider strict partitions of length $l\ge2$, leaving the
single row to the end. For $D\ge4$, Lemma~\ref{o:lem:entropy-length}
gives $E(\lambda)\ge l^2\log D/16$. Thus
\eqref{o:eq:source-pole-explicit} implies, above an absolute dimension threshold,
\[
 |a_\lambda|R_\lambda\le l^{2p/3}e^{-E(\lambda)/4}.
\]
This threshold does not depend on $p$. Apply
Lemma~\ref{o:lem:Uglobal} with entropy allowance $1/16$ to obtain
\[
 |a_\lambda|R_\lambda\|\cU_t(Q_\lambda)\|_T
 \le C_TD^{T/2}l^{2p/3}e^{-3E(\lambda)/16}.
\]
Reserve one factor $e^{-E/16}$ for the poles. For some absolute $c>0$,
\begin{equation}\label{o:eq:pole-absorption}
 l^{2p/3}e^{-E/16}
 \le (l^2)^{p/3}e^{-cl^2}
 \le C^{p+1}\Gamma(1+p/3).
\end{equation}
The last inequality follows by maximizing $y^{p/3}e^{-cy}$ and using
the elementary lower bound for $\Gamma(1+p/3)$.
The remaining sum $\sum_{\lambda\ne(D)}e^{-E(\lambda)/8}$ is uniformly
bounded. Lemma~\ref{o:lem:entropy-sum} treats its tail, and the finitely
many first-row defects below $128$ contain a fixed number of partitions.
Multiplication by $2b_D=O(\sqrt D)$ proves \eqref{o:eq:pole-envelope}
for nonprincipal terms. The one-row contribution has the smaller
bound $C_T(D+1)^{\alpha_T}$. Finally, bounded $D$ allows only finitely
many source partitions and $p\le2D$, so enlarging $C_T$ completes the
proof without any pole-dependent dimension threshold.
\end{proof}

The norm also gives a polynomial tail bound for the cylinder coefficients. If
$\cZ_{\bk,D}(t)=\sum_jz_{\bk,D,j}t^j$, then for fixed $p\le P$,
$1<T<3$ and $A>0$,
\begin{equation*}
 \sum_{j\ge A\log D}|z_{\bk,D,j}|
 \le C_{P,T}D^{(T-1)/2-A\log T}.
\end{equation*}
This follows by multiplying the norm bound \eqref{o:eq:fixed-envelope}
by $T^{-A\log D}$. The bound decays polynomially once $A\log T>(T-1)/2$.

For a logarithmic number of poles, the source estimate retains more
information than Lemma~\ref{o:lem:pole-envelope}. We shall need this
improvement both for the original source and for the quadratic cores
obtained by lowering its zero orders.

\begin{lemma}\label{r5:lem:log-source}
Fix $A>0$. For an odd source $\bk$ of weight $2D$, with $D\ge2$ even
and $p$ unit parts, set $u=\max\{0,p-A\log(D+1)\}$. There are
$C_A\ge1$ and an integer $M_A\ge128$ such that
\begin{align}
 2b_D\!\!\sum_{\substack{\lambda\vdash D\ {\rm strict}\\D-\lambda_1\ge M_A}}
 |a_\lambda(\bk)|R_\lambda|\cU_1(Q_\lambda)|
 &\le C_A^{u+1}\Gamma(1+u/3)D^{-3},\label{r16:eq:log-bulk}\\
 |\cZ_{\bk,D}(1)|
 &\le C_A^{u+1}\Gamma(1+u/3)(D+1).
 \label{r5:eq:log-excess}
\end{align}
\end{lemma}
\begin{proof}
Let $l,m,E$ be the length, first-row defect and entropy of a strict
partition of $D$, as in \eqref{o:eq:entropydef}. For $l\ge2$,
\eqref{o:eq:source-pole-explicit} gives
\[
 |a_\lambda(\bk)|R_\lambda
 \le l^{2p/3}\exp(-5E/16+C l^2).
\]
For sufficiently large $D$, Lemma~\ref{o:lem:entropy-length} gives
$Cl^2\le E/32$. There is a fixed $M_A\ge128$ for which
\[
 (2A/3)\log(D+1)\log l\le E/32
 \qquad (m\ge M_A).
\]
Indeed, since $E\ge l^2\log D/16$, this holds whenever $l\ge L_A$
with $(4A/3)\log l\le l^2/512$. For $l<L_A$ and
$M_A\le m\le\sqrt D$, merging the tail parts gives
$E\ge m\log(D/m)\ge(m/2)\log D$. Choose $M_A$ large enough for these
lengths. For $m>\sqrt D$, use $E\ge\sqrt D\log 2$.
The remaining unit parts cost at most
\[
 l^{2u/3}e^{-E/32}\le C^{u+1}\Gamma(1+u/3)
\]
by the maximization in \eqref{o:eq:pole-absorption}.
Applying Lemma~\ref{o:lem:Uglobal} with $T=1$ and $\gamma=1/32$
leaves at least $E/8$ in the negative exponent. Thus the part of
\eqref{o:eq:spectral-identity} with $m\ge M_A$ is bounded by
\[
 C_A^{u+1}\Gamma(1+u/3)\,D
 \sum_{\substack{\lambda\text{ strict}\\m\ge M_A}}e^{-E(\lambda)/8}
 =O\!\left(C_A^{u+1}\Gamma(1+u/3)D^{-3}\right)
\]
by Lemma~\ref{o:lem:entropy-sum}. This gives \eqref{r16:eq:log-bulk}
after increasing $C_A$.

For $1\le m<M_A$ the coefficient extraction in
Lemma~\ref{o:lem:source-endpoint} uses at most $2m$ unit factors and
$\lfloor2m/3\rfloor$ other factors. It gives
\[
 |a_\lambda(\bk)|R_\lambda
 \le C_m(1+p)^{2m}D^{-\lceil m/3\rceil}.
\]
The gluing factor multiplied by $b_D$ is $O_m(1)$ by
Lemma~\ref{o:lem:U-endpoint}. For arbitrary $u$, use
$1+p\le(1+A\log(D+1))(1+u)$. For each fixed $m$ the logarithmic
factor to the power $2m$ times $D^{-\lceil m/3\rceil}$ is bounded,
and $(1+u)^{2m}\le C_A^{u+1}$ after increasing $C_A$. Since $\Gamma$
has positive infimum on $[1,\infty)$, adding the bounded single row
of Lemma~\ref{o:lem:reference} proves \eqref{r5:eq:log-excess}.
Bounded $D$ admits only finitely many sources.
\end{proof}

\subsection{The unrestricted count through the second correction}

Write $p,q,r$ for the multiplicities of $1,3,5$ in the source $\bk$.
For a geometric signature they count simple poles, simple zeros
and zeros of order three. Put
\[
 X=q/D,\qquad Y=r/D,\qquad U=1+p,\qquad
 c=L/32,\qquad a=L/48.
\]
We use these ratios at each $D$ without imposing a limiting distribution.
Binomial coefficients in $p$ are evaluated as polynomials, also when
a shifted upper argument is negative.

\begin{proposition}\label{o:prop:source-correction}
Fix $B>0$. Uniformly for odd sources of weight $2D$, with $D$ even
and $p\le B\log(D+1)$, as $D\to\infty$,
\begin{equation}\label{o:eq:source-correction}
 \cZ_{\bk,D}(1)=1+\frac{cX(p-2)}{D}
                   +\frac{Z_2}{D^2}+O_B(U^6/D^3),
\end{equation}
where
\begin{equation}\label{r17:eq:Z2}
 \begin{aligned}
 Z_2={}&\frac L{16}+\frac{L(p-1)(p-4)}{32}
 +c\left(3X(p-2)+\binom{p-1}4-\binom{p-1}3\right)\\
 &+\frac{L^2}{1024}\bigl((5p^2-25p+38)X^2+23XY\bigr)
 +\frac{27L^3X^4}{16384}.
 \end{aligned}
\end{equation}
In particular
\begin{equation}\label{r5:eq:log-source}
 \cZ_{\bk,D}(1)=1+O_B(U/D).
\end{equation}
\end{proposition}
\begin{proof}
The single row in \eqref{o:eq:spectral-identity} gives
$1+L/(16D^2)+O(D^{-3})$ by Lemma~\ref{o:lem:reference}.
All defects $m\ge M_B$ together contribute $O_B(D^{-3})$
by \eqref{r16:eq:log-bulk} with $u=0$. For $7\le m<M_B$
use \eqref{r16:eq:selection} and Lemma~\ref{o:lem:insertion-limit}
to get $O_B(U^2/D^3)$. At $m=5$ the centered moment vanishes,
giving the same bound. This leaves just the strict tails in the
table below.

For $\lambda=(D-m,\tau)$ put $k=s_m=\lfloor 2m/3\rfloor$,
$\sigma_j(\boldsymbol y)=\sum_i y_i^j$ and
$K=\prod_{i<j}(y_i-y_j)/(y_i+y_j)$. Define
\begin{equation}\label{r17:eq:T}
 \begin{aligned}
 T_\tau={}&\frac{\prod_i(2\tau_i-1)!!}{2^{m+\ell(\tau)}}
 [\boldsymbol y^{2\tau}]\,K\prod_i\frac{1-y_i}{1+y_i}
 (1+\sigma_1)^p
 \sum_{\alpha+\beta=k}\frac{(X \sigma_3)^\alpha(Y \sigma_5)^\beta}{\alpha!\beta!}.
 \end{aligned}
\end{equation}
The ordered expansions in \eqref{o:eq:a}, with $y_i$ the ratios
of the tail variables to the first variable, give
\[
 2a_\lambda R_\lambda
 =D^{-\lceil m/3\rceil}\left(T_\tau+O_{B,m}(U^{r_m+3}/D)\right),
 \qquad T_\tau=O_m(U^{r_m}).
\]
Indeed, the terms selecting fewer than $k$ nonunit labels satisfy
the error bound by \eqref{r16:eq:selection} and $U^3/D=o_B(1)$.
Exactly $k$ such labels leave at most $r_m=2m-3k\le2$
units of weight beyond their minimum. Thus only parts three and
five can occur. Replacing $\binom q\alpha\binom r\beta$
by $D^k X^\alpha Y^\beta/(\alpha!\beta!)$ costs $O_m(D^{k-1})$,
uniformly even for vanishing multiplicities. The first-row factor
in \eqref{o:eq:R} is $(2D)^{-m}(1+O_m(D^{-1}))$.

Put $P=(p-1)(p-4)$. Let $G_\tau=A_\tau(1)$ for even $m$
and $G_\tau=A'_\tau(1)/2$ for odd $m$.
\begin{center}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}lrr@{}}
\toprule
$\tau$ & $T_\tau$ & $G_\tau$\\
\midrule
$(1)$ & $P/8$ & $L/4$\\
$(2)$ & $3X(p-2)/8$ & $L/12$\\
$(3)$ & $15X^2/32$ & $L^2/24$\\
$(2,1)$ & $3X^2/32$ & $-L^2/48$\\
$(4)$ & $105X(XP+4Y)/128$ & $L^2/160$\\
$(3,1)$ & $-15X(XP-8Y)/256$ & $L^2/240$\\
$(6)$ & $3465X^4/1024$ & $61L^3/120960$\\
$(5,1)$ & $315X^4/1024$ & $L^3/3024$\\
$(4,2)$ & $-315X^4/1024$ & $19L^3/40320$\\
$(3,2,1)$ & $45X^4/1024$ & $-L^3/2880$\\
\bottomrule
\end{tabular}
\end{center}

Here are details of the finite evaluations. In \eqref{r17:eq:T}
expand each factor of $K$ as $1+2\sum_{j\ge1}(-y_l/y_i)^j$
for $i<l$, extracting the last variable first. At each step the kernel on the remaining variables involves only
nonnegative powers of its last variable. Its required exponent is
bounded by the sum of the target exponents in the corresponding
suffix, as in the proof of \eqref{o:eq:Umajor}. For instance the degree-two part of
$\prod_i(1-y_i)/(1+y_i)\cdot(1+\sigma_1)^p$ is
\[
 \tfrac12 P\sum_i y_i^2+\bigl((p-2)^2-p\bigr)\sum_{i<l} y_i y_l.
\]
The mixed coefficient uses $p(p-1)$ choices of two unit labels.
For $(3,1)$ this gives $-PX^2/4+2XY$ before multiplication by
$15/64$. For the last column, start with $q_0=1$, use
$nq_n=2\sum_{j\le n,\ j\ {\rm odd}}p_jq_{n-j}$ and
\eqref{o:eq:Qpair}, and pair variables by \eqref{o:eq:U-pairing}.
For instance \eqref{r17:eq:moment-pf} and parity give
$G_{(3,2,1)}=-G_{(3,1)}G_{(2)}=-L^3/2880$.
For the odd row $(2,1)$ use $Q_{2,1}=\tfrac43(p_1^3-p_3)$, so
\eqref{r17:eq:moment-derivative} gives
$G_{(2,1)}=2(L/4)(L/24)-(2/3)(L^2/16)=-L^2/48$.

Except for $(2)$, every displayed row contributes
$T_\tau G_\tau/D^2+O_B(U^5/D^3)$ by \eqref{o:eq:insertion-limit}.
For the remaining row we use the exact coefficient
\begin{align*}
 4a_{(D-2,2)}
 &=[z^4](1-z)(1+z)^{p-1}(1+z^3)^q\\
 &=q(p-2)+\binom{p-1}4-\binom{p-1}3.
\end{align*}
Moreover
\[
 R_{(D-2,2)}=\frac3{(2D-1)(2D-3)}
 =\frac3{4D^2}(1+2/D+O(D^{-2})).
\]
Since $A'_{(2)}(1)=2A_{(2)}(1)$, the gluing factor is
$(L/12)(1+1/D+O(D^{-2}))$. This gives the first correction
in \eqref{o:eq:source-correction} and the parenthesis multiplying
$c$ in \eqref{r17:eq:Z2}, with error $O_B(U^4/D^3)$.
Adding the remaining rows proves \eqref{r17:eq:Z2}.
Finally $Z_2=O(U^4)$ and $U^3/D=o_B(1)$ give \eqref{r5:eq:log-source}.
\end{proof}

\subsection{Comparison with the positive count}
We now pass from the Gaussian sum to diagrams with strictly
positive lengths. Our aim is the following estimate.

\begin{theorem}\label{o:thm:joint}
For fixed $P\ge0$ and $1\le T<3$, uniformly over all sufficiently
large-dimensional odd signatures with $p(\mu)\le P$,
\begin{equation*}
 \left\|x_\mu(t)-b_D\Phi_{D/2}(t)\right\|_T
 =O_{P,T}\!\left(D^{(T-3)/2}\right).
\end{equation*}
\end{theorem}

By Theorem~\ref{o:thm:spectral} and the triangle inequality, it
suffices to prove the following comparison.

\begin{theorem}\label{o:thm:bridge}
For every fixed $P\ge0$ and $1\le T<3$, uniformly over sufficiently
large-dimensional odd signatures with $p(\mu)\le P$,
\begin{equation}\label{o:eq:bridge}
 \|\cZ_{\bk,D}-x_\mu\|_T
 \le C_{P,T}D^{(T-3)/2}.
\end{equation}
\end{theorem}

\subsection{Uniform control of disconnected contributions}
In this subsection $1\le T<3$ is fixed. A configuration with
$s\ge2$ connected components admits $2^{s-1}-1$ unordered cuts
into two nonempty unions of components. In the sum over ordered
source subsets below each cut occurs twice. Positivity and
\eqref{o:eq:algebraic-model} give
\begin{equation}\label{o:eq:cut-bound}
 0\preceq\cZ_{\bk,D}-\cZ^\circ_{\bk,D}
 \preceq\frac1{2\pi}
 \sum_{\varnothing\ne B\subsetneq[\ell]}
 \frac{\Gamma(D_B)\Gamma(D-D_B)}{\Gamma(D)}
 \cZ_{\bk_B,D_B}\cZ_{\bk_{B^c},D-D_B}.
\end{equation}
The sum omits terms unless $D_B,D-D_B$ are positive even integers.
If the source has at most $P$ unit parts, so does each block.
The factor $1/\pi$ and
the Gamma quotient are the ratio of the full normalization to the
product of the two block normalizations.

\begin{lemma}\label{o:lem:subset-count}
Suppose $p\le P$. Let $N_j$ count subsets of source labels of weight
$2j$, where
$1\le j\le D/2$. For fixed $j$,
\begin{equation}\label{o:eq:subset-small}
 N_j\le C_{P,j}D^{\lfloor2j/3\rfloor}.
\end{equation}
For the whole range,
\begin{equation}\label{o:eq:subset-entropy}
 N_j\le2^P\exp\left(\frac{2D}{3}h(j/D)\right),
 \qquad h(x)=-x\log x-(1-x)\log(1-x).
\end{equation}
\end{lemma}
\begin{proof}
The $p\le P$ unit labels can be chosen in at most $2^P$ ways. Every
chosen nonunit label has weight at least three, proving
\eqref{o:eq:subset-small}. For \eqref{o:eq:subset-entropy}, bound the
coefficient of $z^{2j}$ in $\prod_i(1+z^{\kappa_i})$ on the real radius
$r=(j/(D-j))^{1/3}\le1$. There are at most $2D/3$ nonunit factors and
$r^{\kappa_i}\le r^3$. Hence
$N_j\le2^Pr^{-2j}(1+r^3)^{2D/3}$, the stated entropy expression.
\end{proof}

\begin{proposition}\label{o:prop:disconnected}
For fixed $P\ge0$ and $1\le T<3$, uniformly over $p\le P$,
\begin{equation}\label{o:eq:disconnected}
 \onorm{\cZ_{\bk,D}-\cZ^\circ_{\bk,D}}
 =O_{P,T}(D^{\alpha_T-1}).
\end{equation}
\end{proposition}
\begin{proof}
Apply \eqref{o:eq:fixed-envelope} to \eqref{o:eq:cut-bound}. After using
symmetry it is enough to sum, over even $2\le j\le D/2$,
\[
 C_{P,T}N_j
 \frac{\Gamma(j)\Gamma(D-j)}{\Gamma(D)}
 (j+1)^{\alpha_T}(D-j+1)^{\alpha_T}.
\]
For fixed $j$, \eqref{o:eq:subset-small} makes this
$O_{P,T,j}(D^{\alpha_T-\lceil j/3\rceil})=O(D^{\alpha_T-1})$.
For the remaining $j$, uniform Stirling bounds give
\[
 \frac{\Gamma(j)\Gamma(D-j)}{\Gamma(D)}
 \le C\exp(-Dh(j/D)).
\]
Together with \eqref{o:eq:subset-entropy}, their summands are bounded by
$C_{P,T}D^{2\alpha_T}e^{-Dh(j/D)/3}$.
Fix, for example, $j_0=48$. For $j_0\le j\le\sqrt D$,
$Dh(j/D)\ge(j/2)\log D$, and the sum is $O(D^{-8})$ before the
factor $D^{2\alpha_T}$. For $\sqrt D<j\le D/2$,
$Dh(j/D)\ge j\log2$, so the sum is exponentially small in $\sqrt D$.
The finitely many $j<j_0$ were already treated. This proves
\eqref{o:eq:disconnected}.
\end{proof}

\subsection{Uniform summation of the wall terms}
We now estimate \eqref{o:eq:wall}, allowing the pole count of the core to
grow. Write
\[
 W=\sum_{d_i\ge3}(d_i+2)\le2D.
\]
In a term of \eqref{o:eq:sunflower} with $m$ Abelian satellites,
only a zero receiving at least one satellite can become a new pole.
The core therefore has at most $P+m$ poles. This is the pole bound used in Lemma~\ref{o:lem:pole-envelope}.

\begin{lemma}\label{o:lem:factorials}
For positive integers $H\ge m$,
\begin{equation}\label{o:eq:factorial-convolution}
 \sum_{\substack{h_1+\cdots+h_m=H\\h_i\ge1}}
 \prod_i\Gamma(2h_i)
 \le3^{m-1}\Gamma(2H-2m+2).
\end{equation}
For even $n\ge2$ and $1\le T<4$,
\begin{equation}\label{o:eq:genus-sum}
 \sum_{q=0}^{(n-2)/2}(T/4)^q
 \Gamma(2q+2)\Gamma(n-2q)
 \le\frac{\Gamma(n)}{1-T/4}.
\end{equation}
Also, for $2m\le D-2$,
\begin{equation}\label{o:eq:gamma-ratio-bound}
 \frac{\Gamma(D-2m)}{\Gamma(D)}
 \le\left(\frac e{D-1}\right)^{2m}.
\end{equation}
\end{lemma}
\begin{proof}
For $r\ge0$,
$\sum_{j=0}^r(2j+1)!(2r-2j+1)!\le3(2r+1)!$.
For $r\ge2$, the endpoints contribute twice the rightmost factorial.
Each of the $r-1$ interior terms is at most $6(2r-1)!$, whose sum is
at most the remaining factorial. The cases $r=0,1$ are direct.
Iteration gives \eqref{o:eq:factorial-convolution}.
In \eqref{o:eq:genus-sum}, both integer Gamma arguments are at least two
and their sum is $n+2$. Log-convexity bounds their product by $\Gamma(n)$.
Now sum the geometric series. Finally, the product of the largest $2m$
entries of $1,\ldots,D-1$ has geometric mean no smaller than that of
all the entries, and $(D-1)!\ge((D-1)/e)^{D-1}$. This proves
\eqref{o:eq:gamma-ratio-bound}.
\end{proof}

\begin{proposition}\label{o:prop:sunflower-bound}
Uniformly over $p\le P$,
\begin{equation*}
 \onorm{\mathcal S_\mu}=O_{P,T}(D^{\alpha_T-1}),\qquad 1\le T<3.
\end{equation*}
\end{proposition}
\begin{proof}
Use \eqref{o:eq:abelian-bound} in the nonnegative expression
\eqref{o:eq:local-lowering}. The double-factorial ratio at a zero with $m_i\ge1$
satellites has $m_i-1$ factors, each at most $d_i+2$. Summing over the
allocation of $m$ satellites over the set $I=\{i:d_i\ge3\}$ uses the
multinomial identity
\[
 \sum_{\substack{(m_i)_{i\in I}\ge0\\\sum_{i\in I}m_i=m}}\prod_{i\in I}\frac{(d_i+2)^{m_i}}{m_i!}
 =\frac{W^m}{m!}.
\]
Enlarging the locally admissible sums only adds nonnegative terms.
Consequently, for given total genus $H$ and number $m$, the coefficient
mass, before multiplying the normalized core, is bounded by
\begin{equation}\label{o:eq:mass-Hm}
 \frac{(C W)^m}{m!}(T/4)^H
 \frac{\Gamma(D-2H)}{\Gamma(D)}
 \sum_{\substack{h_1+\cdots+h_m=H\\h_i\ge1}}
       \prod_i\Gamma(2h_i),
\end{equation}
where $C$ depends only on the bound $B_{\rm Ab}$ in \eqref{o:eq:abelian-bound}.
Write $H=m+q$, apply \eqref{o:eq:factorial-convolution}, then sum $q$
by \eqref{o:eq:genus-sum} with $n=D-2m$. The total mass for fixed $m$ is
at most
\begin{equation}\label{o:eq:mass-m}
 \frac{(C_T W)^m}{m!}\frac{\Gamma(D-2m)}{\Gamma(D)}
 \le \frac1{m!}\left(\frac{C'_T}{D}\right)^m,
\end{equation}
where we may take $C'_T=8e^2C_T$ by $W\le2D$,
$1/(D-1)\le2/D$ and \eqref{o:eq:gamma-ratio-bound}.

For $m=1$, the core has at most $P+1$ poles. Positivity in
Proposition~\ref{o:prop:wall} bounds its actual normalized polynomial by
its algebraic one. Thus \eqref{o:eq:fixed-envelope} supplies
$C_{P,T}(D+1)^{\alpha_T}$, and the $m=1$ contribution is
$O(D^{\alpha_T-1})$.

For $m\ge2$ apply Lemma~\ref{o:lem:pole-envelope}. We may
increase a Gamma argument from $1+p'/3$ to $1+(P+m)/3$ for
$p'\le P+m$ at the expense of an absolute constant, by log-convexity
and the positive infimum of $\Gamma$ on $[1,\infty)$. The core
bound is
\[
 C_{P,T}^{m+1}\Gamma\bigl(1+(P+m)/3\bigr)(D+1)^{\beta_T}.
\]
For fixed $P$, the function
\[
 F_P(z)=\sum_{m\ge2}\frac{\Gamma(1+(P+m)/3)}{m!}z^m
\]
is entire, by Stirling's formula, and is $O_P(z^2)$ as $z\to0$.
Applying this with $z=C_{P,T}/D$ to \eqref{o:eq:mass-m} bounds the sum
of all $m\ge2$ terms by $O(D^{\beta_T-2})=O(D^{\alpha_T-1})$.
These two envelopes cover every lowered core, including growing-pole
and low-genus cores.
\end{proof}

\begin{proposition}\label{o:prop:special-bound}
For $\ell=2$ and fixed $1\le T<4$,
\begin{equation}\label{o:eq:special-bound}
 \onorm{\mathcal E_\mu}
 \le C_TD^2(T/4)^{D/2}.
\end{equation}
\end{proposition}
\begin{proof}
It suffices to count all insertions allowed by
\eqref{o:eq:wall-bound}, regardless of the exact number of
admissible joinings. For $T\ge1$ the norm of $\mathcal E_\mu$ is
its value at $T$. Use $(2q-1)A_q(T)\le B_{\rm Ab}T^q$ from
\eqref{o:eq:abelian-bound} and $\kappa_1\kappa_2\le D^2$. The total
genus of the pieces is $g=D/2$, so applying
\eqref{o:eq:factorial-convolution} to their Gamma factors gives
\[
 \onorm{\mathcal E_\mu}
 \le C D^2(T/4)^{D/2}
 \left(1+\sum_{s=2}^{D/2}\frac{(CD)^s}{s!}
             \frac{\Gamma(D-2s+2)}{\Gamma(D)}\right).
\]
The constant term in parentheses uses the separate bound for a
single piece. For $s\ge2$, apply \eqref{o:eq:gamma-ratio-bound}
with $m=s-1$. After enlarging $C$ the summands are at most
$C^sD^{2-s}/s!$, whose sum is bounded independently of $D$.
This proves \eqref{o:eq:special-bound}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{o:thm:bridge}]
Propositions~\ref{o:prop:identification} and \ref{o:prop:wall} give the exact
decomposition \eqref{o:eq:positive-decomposition}.
Proposition~\ref{o:prop:disconnected} bounds the first term by
$O_{P,T}(D^{\alpha_T-1})$.
Proposition~\ref{o:prop:sunflower-bound} gives the same bound for all
quadratic-core wall terms, including those with growing-pole cores.
Proposition~\ref{o:prop:special-bound} bounds the remaining two-singularity
terms by an exponentially small quantity. Since
$\alpha_T-1=(T-3)/2$, this proves \eqref{o:eq:bridge}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{o:thm:joint}]
Combine Theorems~\ref{o:thm:spectral} and \ref{o:thm:bridge} by the triangle
inequality. The normalization of the actual polynomial is that of
Proposition~\ref{o:prop:metric-formula}. Every estimate is uniform for $p(\mu)\le P$, with the larger core
pole counts controlled by Lemma~\ref{o:lem:pole-envelope}.
\end{proof}

\subsection{The leading term for bounded pole number}
Evaluating the marked estimate at one gives the leading term uniformly
in the signature.

\begin{corollary}\label{o:cor:leading}
For each fixed $P$, uniformly over odd signatures with at most $P$
simple poles,
\begin{equation}\label{o:eq:leading}
 x_\mu(1)=1+O_P(D^{-1}).
\end{equation}
\end{corollary}
\begin{proof}
Apply Theorem~\ref{o:thm:joint} at $T=1$ and
Lemma~\ref{o:lem:reference}. The zero orders sum to $4g-4+p$,
so $2g\le D\le6g-6+2P$ in the large-genus range. The constants
and the threshold thus depend only on $P$.
\end{proof}

\subsection{Volumes with a logarithmic number of poles}
\label{r5:sec:log-volumes}

We evaluate the two subtractions in \eqref{o:eq:positive-decomposition}
at $t=1$. Keep the notation of Proposition~\ref{o:prop:source-correction}.
Throughout this subsection $B>0$ is fixed and the estimates are
uniform for odd signatures with $p\le B\log(D+1)$ as $D\to\infty$.

\begin{proposition}\label{o:prop:geometric-correction}
The disconnected contribution satisfies
\begin{equation}\label{o:eq:disconnected-correction}
 \cZ_{\bk,D}(1)-\cZ^\circ_{\bk,D}(1)
 =\frac{cpX}{D}+\frac{J_2}{D^2}+O_B(U^6/D^3),
\end{equation}
where
\begin{equation}\label{r17:eq:J2}
 \begin{aligned}
 J_2={}&c\left(3pX+\binom p4+cpX^2(p-3)\right)
             -\tfrac12 c^2p(p-1)X^2\\
 &+\frac{9L^2}{1024}X^2\binom p2
  +\frac{23L^2}{1024}XY+\frac{81L^3}{2048}\frac{X^4}{24}.
 \end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
\emph{Marking small components.}
For a block of labels $I$ with source $\nu=\bk_I$ and dimension
$j=D_I$ write $B_\nu=\Gamma(j)\cZ^\circ_{\nu,j}(1)/\pi$.
The mass with this connected component marked is
\begin{equation}\label{o:eq:marked-small-component}
 B_\nu\frac{\Gamma(D-j)}{\Gamma(D)}
 \cZ_{\bk_{I^c},D-j}(1).
\end{equation}
Indeed the exponential formula in \eqref{o:eq:cumulant} leaves
an unrestricted complement. For several disjoint prescribed
blocks use the product of the $B_\nu$ and the total removed
dimension in the Gamma ratio and the complement. The masses here
are connected completed masses on the marked blocks.

The following table gives all blocks needed at this precision.
For clarity the middle column of numbers records the coefficients
$a_\lambda(\nu)$ of \eqref{o:eq:a} in decreasing lexicographic
order of the strict partitions of $j$.
\begin{center}
\begin{tabular}{@{}clcr@{}}
\toprule
$j$ & $\nu$ & $(a_\lambda(\nu))_\lambda$ & $B_\nu$\\
\midrule
2 & $(3,1)$ or $(1^4)$ & $(1/2)$ & $c$\\
4 & $(3,3,1,1)$ & $(1/2,-1/4)$ & $9L^2/512$\\
4 & $(5,3)$ & $(1/2,1/2)$ & $23L^2/1024$\\
6 & $(3^4)$ & $(1/2,1/2,-3/2,3/2)$ & $81L^3/2048$\\
\bottomrule
\end{tabular}
\end{center}
In fact the unrestricted weight before passing to connected blocks is
\[
 2^{-j}\cU_1(\cG p_\nu)=2^{-j}
 \sum_{\lambda\vdash j\ {\rm strict}} a_\lambda(\nu)
 \left(\prod_i(2\lambda_i-1)!!\right)\cU_1(Q_\lambda)
\]
by \eqref{o:eq:DFIZ}. The moments are the even rows of the preceding
table. Only $(3,3,1,1)$ splits into blocks of positive even dimension.
It has two pairings into $(3,1)$, so we subtract $2c^2$ from
$10L^2/512$.

For fixed removed dimension the complement has at most
$2B\log(D-j+1)$ unit parts for large $D$. Its mass is
$1+O_B(U/D)$ by \eqref{r5:eq:log-source}, also for formal sources.
By the subset estimate following \eqref{r16:eq:selection}, single
marks in dimensions $2,4,6$ therefore cost respectively
$O_B(U/D)$, $O_B(U^2/D^2)$ and $O_B(D^{-2})$ in total.
In dimensions four and six a loss of at least one nonunit label
from the maximum $s_j$ costs an additional factor $O_B(U^3/D)$
in these bounds. The possibilities attaining $s_j$ are precisely
the last three rows. Their respective numbers of label sets are
$\binom q2\binom p2$, $qr$ and $\binom q4$. Replacing the
complement by one and $\Gamma(D-j)/\Gamma(D)$ by $D^{-j}$
gives the second line of \eqref{r17:eq:J2} after taking the
leading powers in $q,r$, with total error $O_B(U^5/D^3)$.

There are $pq$ choices of $(3,1)$ and $\binom p4$ choices of
$(1^4)$. For the first,
\[
 \cZ_{\bk_{I^c},D-2}(1)=1+\frac{cX(p-3)}{D}+O_B(U^4/D^2),
\]
by \eqref{o:eq:source-correction}, since the new density is
$(q-1)/(D-2)=X+O(D^{-1})$. For the second we may use
$1+O_B(U/D)$. Inserting
$\Gamma(D-2)/\Gamma(D)=D^{-2}(1+3/D+O(D^{-2}))$
gives $cpX/D$ and the parenthesis multiplied by $c$ in
\eqref{r17:eq:J2}, with error $O_B(U^5/D^3)$.

By inclusion and exclusion, the mass with at least one component
of dimension two, four or six differs from the single-mark sum minus
the unordered pair sum by at most the triple-mark sum. For two or three marks the
bound is at most a constant times the product of the individual
bounds, by the formula after \eqref{o:eq:marked-small-component}
and the bounded complementary mass. Thus triples and pairs involving
dimension four or six cost $O_B(U^3/D^3)$. Pairs involving four
poles as one block cost $O_B(U^5/D^3)$ since that block alone
costs $O_B(U^4/D^2)$. Two disjoint $(3,1)$ blocks have
$p(p-1)q(q-1)/2$ unordered placements. Their subtraction gives
the negative term of \eqref{r17:eq:J2}, up to $O_B(U^3/D^3)$.

\emph{Cuts with both sides of dimension at least eight.}
Every disconnected object with no component of dimension two, four
or six admits such a cut. Use \eqref{o:eq:cut-bound}, with smaller
dimension $8\le j\le D/2$. The complementary mass is bounded by
\eqref{r5:eq:log-source} with $2B$ in place of $B$. For fixed $j$
the smaller block ranges over finitely many sources, and
$\Gamma(j)\Gamma(D-j)/\Gamma(D)=O_j(D^{-j})$.
The subset bound following \eqref{r16:eq:selection} gives
\[
 O_{B,j}\bigl(D^{-\lceil j/3\rceil}U^{r_j}\bigr)
       =O_{B,j}(U^2/D^3).
\]
For the remaining cuts, \eqref{o:eq:subset-entropy} with the actual
pole count $p$ and the uniform Stirling bound in the proof of
Proposition~\ref{o:prop:disconnected} bound the subset count times
the Gamma ratio by $C2^p\exp(-Dh(j/D)/3)$.
If $J_B\le j\le\sqrt D$, Lemma~\ref{o:lem:pole-envelope} bounds the
smaller mass by $\exp(O_B(j\log\log D))$, since it has at most
$\min(2j,B\log(D+1))$ unit parts. As $Dh(j/D)\ge(j/2)\log D$,
the total for this $j$ is at most $C_BD^{B\log 2-j/7}$ for large
$D$. Choose a fixed integer $J_B>7(B\log 2+3)$ to make the sum
$O_B(D^{-3})$. For $\sqrt D<j\le D/2$, both source masses are
bounded by \eqref{r5:eq:log-source} with $2B$, and
$Dh(j/D)\ge j\log 2$. This range contributes exponentially little
in $\sqrt D$. This proves \eqref{o:eq:disconnected-correction}.
\end{proof}

Put
\[
 w=2-3X,\qquad W=\sum_{d_i\ge3}(d_i+2)=Dw-p,\qquad
 \mathcal W_\mu=\mathcal S_\mu(1)+\one_{\ell=2}\mathcal E_\mu(1).
\]
The wall contains actual volumes of smaller cores. We first
obtain an estimate for these volumes using only upper bounds.

\begin{lemma}\label{r17:lem:preliminary}
Uniformly in the stated range,
\[
 x_\mu(1)=1-\frac{L}{24D}+O_B(U^4/D^2).
\]
In $\mathcal W_\mu$ the terms other than one or two genus-one
satellites have total mass $O_B(D^{-3})$.
\end{lemma}
\begin{proof}
In \eqref{o:eq:sunflower}, write $m$ for the number of satellites,
$H$ for their total genus and $d'=D-2H$ for the dimension of the
quadratic core. Its pole count $p'$ is at most $p+m$. By
Proposition~\ref{o:prop:wall} the actual core mass is bounded by
the unrestricted one. The bounds \eqref{o:eq:mass-Hm} and
\eqref{o:eq:mass-m} on the other factors are independent of $p$.

If $d'<\sqrt D$, retain $2^{-H}\le2^{-(D-\sqrt D)/2}$ from $4^{-H}$
in \eqref{o:eq:mass-Hm}. The remaining $2^{-H}$ still gives
$(C/D)^m/m!$ after summation over $H$, by \eqref{o:eq:genus-sum}
with $T=2$. Lemma~\ref{o:lem:pole-envelope} bounds the core by
$(D+1)C^{p+m+1}\Gamma(1+(p+m)/3)$, increasing $C$ if necessary
by log-convexity. Stirling's inequalities give
\[
 \Gamma(1+(p+m)/3)
 \le C^{p+m+1}\Gamma(1+p/3)\Gamma(1+m/3).
\]
After summation over $m$, this part is bounded by
\[
 2^{-(D-\sqrt D)/2}(D+1)C^{p+1}\Gamma(1+p/3)
 \sum_{m\ge1}\frac{\Gamma(1+m/3)}{m!}(C/D)^m.
\]
The power series is entire and the logarithm of
$(D+1)C^{p+1}\Gamma(1+p/3)$ is $O_B(\log D\log\log D)$.
Thus this range is exponentially small in $D$.
Proposition~\ref{o:prop:special-bound} also gives exponential decay
for the purely Abelian term.

Suppose $d'\ge\sqrt D$. Since $p'\le 2B\log(d'+1)+m$, the excess
$u'$ in Lemma~\ref{r5:lem:log-source} with $A=2B$ is at most $m$.
Log-convexity gives
$\Gamma(1+u'/3)\le\max(1,\Gamma(1+m/3))\ll\Gamma(1+m/3)$.
By \eqref{r5:eq:log-excess} and \eqref{o:eq:mass-m}, the contribution
from $m\ge4$ is at most
\[
 (D+1)\sum_{m\ge4}
  \frac{C_B^{m+1}\Gamma(1+m/3)}{m!D^m}=O_B(D^{-3}).
\]
For $m\le3$ use \eqref{r5:eq:log-source} with $2B+3$ to bound
the core by a constant. Hence $m=3$ costs $O_B(D^{-3})$.
For $m=1$ and $H\ge2$, log-convexity gives
$\Gamma(2H)\Gamma(D-2H)\le\Gamma(4)\Gamma(D-4)$.
Summing $4^{-H}$ in \eqref{o:eq:mass-Hm} gives $O_B(WD^{-4})$.
For $m=2$ and $H\ge3$ use \eqref{o:eq:factorial-convolution} and
\[
 \Gamma(2H-2)\Gamma(D-2H)\le\Gamma(4)\Gamma(D-6).
\]
Both arguments on the left are at least four for large $D$.
The bound is $O_B(W^2 D^{-6})$. This proves the claim on the
discarded terms.

The remaining one- and two-torus terms are $O_B(D^{-1})$ and
$O_B(D^{-2})$ by \eqref{o:eq:mass-m}. Thus
\eqref{o:eq:positive-decomposition}, \eqref{r5:eq:log-source}
and \eqref{o:eq:disconnected-correction} imply
$x_\mu(1)=1+O_B(U/D)$ for every fixed $B>0$. Apply this result
with $2B+3$ to the cores of dimension $D-2$, which have at most
$p+1$ poles. By \eqref{o:eq:local-lowering}, $a_{d,1}(1)=a(d+2)$
for $d\ge3$. The one-torus term is therefore
\begin{equation}\label{r17:eq:torus}
 \frac{a}{(D-1)(D-2)}
 \sum_{d_i\ge3}(d_i+2)x_{\mu-4e_i}(1)
 =\frac{aw}{D}+O_B(U/D^2).
\end{equation}
Here $g\ge D/6-p/3+1$ follows from $2D\ge3\ell-2p$,
so fixed total genera one and two are admissible for large $D$.
Substitution in the positive decomposition, using
$Z_2,J_2=O(U^4)$ and
\[
 cX(p-2)-cpX-aw=-L/24,
\]
proves the first assertion.
\end{proof}

\begin{proposition}\label{r17:prop:wall}
In the same range,
\begin{equation}\label{o:eq:wall-correction}
 \mathcal W_\mu=\frac{aw}{D}+\frac{W_2}{D^2}+O_B(U^4/D^3),
 \qquad W_2=a\bigl[-p+w(3-L/24)\bigr]+\tfrac12 a^2w^2 .
\end{equation}
\end{proposition}
\begin{proof}
Return to the left side of \eqref{r17:eq:torus}. By
Lemma~\ref{r17:lem:preliminary} with $2B+3$ the core mass is
$1-L/(24D)+O_B(U^4/D^2)$. Using $W=Dw-p$ and
$D^2/((D-1)(D-2))=1+3/D+O(D^{-2})$ gives the bracket in $W_2$.

For two tori on distinct faces the local factors multiply.
On the same face, the summand with two satellites in
\eqref{o:eq:local-lowering} is $a^2(d+2)d/2$ for $d\ge7$ and
zero otherwise. Summing the weights before the core and Gamma
factors gives
\[
 \frac{a^2}2\left(W^2-2W-
       \sum_{d_i\in\{3,5\}}d_i(d_i+2)\right)=\frac{a^2}2 W^2+O(D).
\]
The difference from $a^2W^2/2$ is thus controlled even if a single
order is comparable to $D$. Each core has dimension $D-4$ and
at most $p+2$ poles, hence mass $1+O_B(U/D)$ by the preliminary
estimate. Multiplying by $\Gamma(D-4)/\Gamma(D)=D^{-4}(1+O(D^{-1}))$
gives $a^2w^2/(2D^2)+O_B(U/D^3)$. The remainder is covered by
Lemma~\ref{r17:lem:preliminary}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:odd-volume-main}]
By \eqref{o:eq:positive-decomposition} the second coefficient is
$Z_2-J_2-W_2$. The terms $27L^3X^4/16384$ and $23L^2XY/1024$
in \eqref{r17:eq:Z2} cancel with their counterparts in
\eqref{r17:eq:J2}. In the terms linear in $L$, Pascal's identity
gives $\binom{p-1}4-\binom{p-1}3-\binom p4=-2\binom{p-1}3$.
After substituting $w=2-3X$, these terms sum to
\[
 \frac L{96}\left(6+3(p-1)(p-4)-6\binom{p-1}3+2p-12\right)
 =\frac L{96}(-p^3+9p^2-24p+12).
\]
The part of $-W_2$ quadratic in $L$ is
$L^2(4w-w^2)/4608=L^2(4-9X^2)/4608$.
The coefficient of $L^2X^2$ in the difference is therefore
\[
 \frac{(5p^2-25p+38)-(5p^2-7p)-2}{1024}
 =-\frac{9(p-2)}{512}.
\]
The remaining constant is $L^2/1152$. Together with the first
coefficient in Lemma~\ref{r17:lem:preliminary} and the uniform
remainders, this proves \eqref{r5:eq:intro-log-volume} and
\eqref{r17:eq:F}. Equation~\eqref{eq:odd-volume-main} follows for
bounded $p$ since $X\le2/3$.
\end{proof}

For the signatures $\mu_k$ and $\nu_k$ in the introduction, both
with $D=10k$, this cancellation takes two different forms.
On $\mu_k$ the satellite alone gives the entire first correction.
On $\nu_k$ the spectral term and the satellite term both have order
$D^{-1}$. In the principal stratum there are no satellites.
Taking $n=\lfloor b\log g\rfloor$ with $0<b<B$ and $D=6g-6+2n$,
we see that the error after $1-\pi^2/(24D)$ is asymptotic to
$-\pi^2 b^3(\log D)^3/(96D^2)$. In particular the third power of
$\log D$ in the uniform bound for this error is optimal.

\subsection{The unrestricted count at a complex cylinder parameter}

Write $\alpha(t)=(\operatorname{Re}t-1)/2$. At $t=-1$ the single
row has order $D^{-1}$, as the next proposition shows.
The coefficient norm at $T=1$ only gives an error of the same order.
For an error of order $D^{-2}$ we must retain the dependence on
$\operatorname{Re}t$ in both the Gaussian and geometric estimates.

\begin{proposition}\label{o:prop:complex-source}
Fix $P\ge0$ and $1<R<2$. Uniformly on $|t|\le R$ and over the sources
of Theorem~\ref{o:thm:spectral},
\begin{align}
 \cZ_{\bk,D}(t)&=b_D\Phi_{D/2}(t)+O_{P,R}(D^{\alpha(t)-1}),
 \label{o:eq:complex-source}\\
 D^{-(t-1)/2}b_D\Phi_{D/2}(t)
 &=\frac{\sqrt\pi}{\Gamma(t/2)}+O_R(D^{-1}).
 \label{o:eq:complex-reference}
\end{align}
\end{proposition}

\begin{proof}
For a fixed monomial $F$ in the odd power sums, the tilted
generating function
\eqref{o:eq:tilted-generating} gives
$\sum_n\cU_t(q_nF)z^n=S(z)^{t/2}A_F(t,z)$.
The factor $A_F$ has fixed parity and is holomorphic for $|z|<2$,
uniformly for $t$ in compact sets. After extracting the parity factor
and setting $w=z^2$, the generating function becomes
$(1-w)^{-t/2}H_F(t,w)$, with $H_F$ holomorphic on $|w|<4$.
For $h\ge1$, the uniform Gamma-ratio expansion gives
\[
 [w^h](1-w)^{-t/2}
 =\frac{h^{t/2-1}}{\Gamma(t/2)}
       +O_R(h^{\operatorname{Re}t/2-2}).
\]
The reciprocal Gamma function is entire, so this estimate also holds
at $t=0$. The Taylor coefficients of $H_F$ have a common geometric
bound. In the convolution, the terms of index $j>h/2$ from $H_F$
are exponentially small. For $j\le h/2$, replacing
$(h-j)^{t/2-1}$ by $h^{t/2-1}$ costs
$O_R(jh^{\operatorname{Re}t/2-2})$. Hence
\[
 |\cU_t(q_n F)|\le C_{R,F}(n+1)^{\operatorname{Re}t/2-1}.
\]
When $F=1$, the analytic factor at $w=1$ is $2^{t/2}$. Taking $h=D/2$
and multiplying by $b_D$ gives \eqref{o:eq:complex-reference}.

For fixed first-row defect $1\le m<128$, use the same estimate for each
insertion in \eqref{o:eq:fixed-tail-decomp}. Together with
Lemma~\ref{o:lem:source-endpoint} it bounds the normalized contribution
of this defect by $O_{P,R,m}(D^{\alpha(t)-\lceil m/3\rceil})$.
For $m\ge128$, the absolute bound \eqref{o:eq:bulk} at $T=R$ gives
$O_{P,R}(D^{(R-7)/2})$. For $|t|\le R<2$ this is
$O_{P,R}(D^{\alpha(t)-1})$. Summing proves \eqref{o:eq:complex-source}.
\end{proof}

\subsection{The complex estimate for the actual count}

We next pass Proposition~\ref{o:prop:complex-source} through the
connected-component and wall formulas. At negative real parameters
the reference term is small. We therefore isolate the few geometric
contributions whose bounds in the coefficient norm would exceed the
required error there.

\begin{proposition}\label{o:prop:complex-actual}
Fix $P\ge0$ and $1<R<2$. Uniformly over odd signatures with at most
$P$ poles and $|t|\le R$, as $D\to\infty$,
\[
 x_\mu(t)=b_D\Phi_{D/2}(t)+O_{P,R}(D^{\alpha(t)-1}).
\]
\end{proposition}

\begin{proof}
Put $a=(R-1)/2$. In the positive expansion of $\cZ_{\bk,D}$ into
connected components, retain the objects with a component of dimension
$D-j$, $0\le j<8$. This component is unique when $D>16$. Every
remaining object has a cut with smaller side of dimension between
$8$ and $D/2$, for $D\ge32$. Indeed, a component with dimension in
$[8,D-8]$ gives such a cut. If all components have dimension less than
$8$, accumulate them until their total first reaches $8$.
The cut majorant \eqref{o:eq:cut-bound} bounds the discarded mass in
the coefficient norm at $R$ by $O_{P,R}(D^{a-3})$. For each fixed even
$j\ge8$ the bound in Proposition~\ref{o:prop:disconnected} is
$O_{P,R,j}(D^{a-\lceil j/3\rceil})$, and its entropy bound for
$j\ge48$ gives $O_{P,R}(D^{2a-8})$.
By the exponential formula, the contribution of the retained objects is
\[
 \cZ^\circ_{\bk,D}
 +\sum_{j\in\{2,4,6\}}
  \frac{\Gamma(j)\Gamma(D-j)}{\pi\Gamma(D)}
  \sum_{B:\,D_B=j}\cZ_{\bk_B,j}\,
                  \cZ^\circ_{\bk_{B^c},D-j}.
\]
The dimension shifts are even because a nonzero component survives both
contractions. By Lemma~\ref{o:lem:subset-count} the sum of the norms
of the small factors, including their Gamma prefactors, is
$O_{P,R}(D^{-1})$. This decomposition applies to every formal odd source
of sufficiently large even dimension.

In \eqref{o:eq:wall}, retain the quadratic-core terms with total
satellite genus $1\le H\le3$. Their cores have dimension $D-2H$ and at
most $P+3$ poles. By \eqref{o:eq:mass-m} the combined coefficient norm of
their other factors is $O_{P,R}(D^{-1})$. The discarded terms have norm
$O_{P,R}(D^{a-3})$, as follows. With $m\ge4$ satellites,
Lemma~\ref{o:lem:pole-envelope} and \eqref{o:eq:mass-m} give
\[
 O_{P,R}\!\left(D^{a+1}\sum_{m\ge4}
 \frac{\Gamma(1+(P+m)/3)}{m!}(C_{P,R}/D)^m\right)
 =O_{P,R}(D^{a-3}).
\]
With $1\le m\le3$ the core has norm $O_{P,R}(D^a)$. In
\eqref{o:eq:mass-Hm} apply Lemma~\ref{o:lem:factorials}. For
$4\le H\le D/4$, log-convexity gives
\[
 \frac{\Gamma(2H-2m+2)\Gamma(D-2H)}{\Gamma(D)}=O_m(D^{-8}).
\]
Indeed this bound holds at $H=4$ by the fixed Gamma shift and at $D/4$
by Stirling's formula. The remaining allocation factor is $O_m(D^m)$
and the weights $(R/4)^H$ are summable. For $H>D/4$ the Gamma quotient
is at most $\Gamma(D-2m)/\Gamma(D)$ by log-convexity over the entire
range $m\le H\le (D-2)/2$. The geometric weights then make the tail
exponentially small. The purely Abelian correction for two singularities
is exponentially small by Proposition~\ref{o:prop:special-bound}.

It remains to substitute in these two finite decompositions.
First write $Y=\cZ^\circ$ and $B=\cZ$ for the connected and full
sums, respectively. The cut formula has the form
\[
 Y=B-\mathcal R Y+O_{P,R}(D^{a-3}),
\]
where $\mathcal R$ evaluates its argument on the smaller sources of
dimension $D-2,D-4,D-6$ with the indicated small factors.
Its row sum of absolute values is $O_{P,R}(D^{-1})$, and the pole
bound stays at $P$. By positivity and \eqref{o:eq:fixed-envelope},
$Y=O_{P,R}(D^a)$. Three substitutions therefore give
\[
 Y=B-\mathcal R B+\mathcal R^2B+O_{P,R}(D^{a-3}).
\]
Indeed $\mathcal R^3Y$ is absorbed in this error, and at most
$18$ dimensions have been removed. By
Proposition~\ref{o:prop:complex-source},
$B=O_{P,R}(D^{\alpha(t)})$. For $D\ge36$ and every cumulative
shift $0\le j\le18$, we have
$(D-j)^{\alpha(t)}\le 2^{(R+1)/2}D^{\alpha(t)}$, also for negative
$\alpha(t)$. Since $a-\alpha(t)\le R<2$, the discarded error satisfies
$D^{a-3}\le D^{\alpha(t)-1}D^{-(2-R)}$. We obtain
$Y=B+O_{P,R}(D^{\alpha(t)-1})$ for every fixed pole bound.

Now write $X=x_\mu$. The truncated wall formula is
$X=Y-\mathcal R' X+O_{P,R}(D^{a-3})$ with the same dimension shifts
and row sum bound. Each application of $\mathcal R'$ increases the
pole bound by at most three. Thus the same substitution, using
$X=O_{P+9,R}(D^a)$ on the last cores, gives
\[
 X=Y-\mathcal R'Y+(\mathcal R')^2Y+O_{P,R}(D^{a-3})
  =Y+O_{P,R}(D^{\alpha(t)-1}).
\]
Together with \eqref{o:eq:complex-source} this proves the proposition.
\end{proof}

\section{Cylinder laws on connected components}\label{sec:cylinders}

We take the area limit in a fixed nonempty odd stratum before
letting the genus grow. In particular the passage from one counting convention to
another is a fixed-dimensional question. The only estimate needed
to pass from the full stratum to a non-hyperelliptic component in
large genus is a bound for the hyperelliptic volume.

\subsection{Area cutoffs and labels}
Recall from Section~\ref{o:sec:tightness} that on a labelled or
unlabelled component $W_N(E)$ and $U_N(E)$ count square-tiled
surfaces satisfying $E$ with at
most $2N$ tiles of side $1/2$. We give each isomorphism class weight
$1/|\Aut|$ in $W_N$ and weight one in $U_N$. Automorphisms preserve
the given labels. We use $W_N$ throughout, as in
\cite[Convention~3.3]{DGZZmeanders}. The frequency of $E$ is the
limit of $W_N(E)/W_N$ as $N\to\infty$, where an omitted argument
denotes the total count. Write $d\nu$ for the Masur--Veech measure
in the lattice normalization of Section~\ref{sec:odd-count}.
On each component we denote the cylinder polynomial by $Z$ with
the component as subscript, using the same normalization as in
\eqref{o:eq:Z-actual}.

Let $\pi:\cQ^{\lab}(\mu)\to\cQ^{\un}(\mu)$ forget the labels of
singularities of equal order. The unlabelled measure uses the full
automorphism group, including any ineffective stabilizer. The degree
of this orbifold cover is $s_\mu=|G_{\mathrm{lab}}(\mu)|=\prod_d m_d!$.

\begin{lemma}\label{o:lem:label-cover}
Let $\Ccal$ be a connected component of $\cQ^{\un}(\mu)$ and let
$\Lcal$ be any connected component of $\pi^{-1}(\Ccal)$. There is a
positive integer $e_{\Lcal}$ such that
\begin{equation}\label{o:eq:label-push}
 \pi_*d\nu_{\Lcal}=e_{\Lcal}d\nu_{\Ccal},\qquad
 Z_{\Lcal}(t)=e_{\Lcal}Z_{\Ccal}(t),\qquad
 \frac{Z_{\Lcal}(t)}{Z_{\Lcal}(1)}
 =\frac{Z_{\Ccal}(t)}{Z_{\Ccal}(1)}.
\end{equation}
At every finite area cutoff, the weighted count of any property
invariant under relabelling is multiplied by $e_{\Lcal}$ on $\Lcal$.
The degrees are equal on the connected lifts of $\Ccal$ and sum to
$s_\mu$.
\end{lemma}
\begin{proof}
For a point $x=(X,q)$ of the unlabelled component, let
$A_x=\Aut(X,q)$ and let $\mathscr F_x$ be the set of all legal full
labellings. Its cardinality is $s_\mu$. Locally the forgetful map is
\[
 [U\times\mathscr F_x/A_x]\longrightarrow[U/A_x].
\]
A connected lift selects an $A_x$-invariant subset
$\mathscr F_{\Lcal,x}$ of constant cardinality $e_{\Lcal}$, the
orbifold covering degree. It maps onto the connected base, since the
cover is finite. Orbit--stabilizer gives
\begin{equation*}
 \sum_{[\ell]\in\mathscr F_{\Lcal,x}/A_x}
      \frac1{|(A_x)_\ell|}
 =\frac{|\mathscr F_{\Lcal,x}|}{|A_x|}
 =\frac{e_{\Lcal}}{|\Aut(x)|}.
\end{equation*}

The period lattice and the area are pulled back from the base, so both
charts have the same Lebesgue density. The identity above gives the
measure formula, including its disintegration at area $1/2$. Summing
it instead over square-tiled surfaces satisfying a label-invariant
condition gives the finite counting formula. Apply this to $K=k$ and
take the area limit to obtain the polynomial identity. The
one-direction limits on a labelled component follow from
Proposition~\ref{o:prop:metric-formula}. For each diagram the
positive length cone is convex, the heights range over a positive
orthant and the twists over circles. Dividing twists by the respective
widths identifies these circles with fixed unit circles, so the
entire family is connected. The metric formula sums all admissible
integer heights within that family. The finite counting identity
then also gives the limits on the base.

The connected lifts partition the labellings over $x$, which gives the
degree sum. Relabelling acts transitively on the fibre and hence on the
lifts above $\Ccal$, so those lifts have equal degree.
\end{proof}

The two covers used here have different roles. The map $\pi$ forgets
labels. The canonical double cover retains every label and realizes
each labelled component in a stratum of Abelian differentials.

\begin{lemma}\label{o:lem:labelled-slice}
Let $\Lcal$ be a connected labelled component and $\widehat\Lcal$
its locus of canonical covers, with the lifts of simple poles marked.
The quotient map $P:\widehat\Lcal\to\Lcal$ is an orbifold isomorphism.
For the measure $d\widehat\nu$ defined by integral relative periods
upstairs, we have
\[
 P^*d\nu_{\Lcal}=4^D d\widehat\nu,\qquad
 \operatorname{Area}(P\widehat S)=\tfrac12\operatorname{Area}(\widehat S).
\]
The probability on the area-$1/2$ slice of $\Lcal$ is ergodic under
$\mathrm{SL}_2(\RR)$ and under each of the two integral shear groups.
\end{lemma}

\begin{proof}
Use the labelled strata of \cite[Sections~4.1 and~4.3]{DGZZmeanders},
where zeros of order zero upstairs are marked regular points.
All singularities downstairs are branch points. Each label thus
has a unique lift, and the deck involution $\tau$ identifies the
two choices of square root. Conversely, an involution reversing
$\omega$ and fixing the marks is unique. At any mark, in a coordinate
with $\omega=z^{\kappa-1}\,dz$, it takes $z^\kappa$ to $-z^\kappa$.
Thus its germ is $z\mapsto\lambda z$ with $\lambda^\kappa=-1$
and $\lambda^2=1$. As $\kappa$ is odd, $\lambda=-1$, and this
germ determines the involution globally.

A label-preserving automorphism of $(X,q)$ lifts to the canonical
cover by functoriality of the square-root construction. Of its two
lifts exactly one preserves $\omega$. Conversely, an automorphism
preserving $\omega$ and all marks conjugates $\tau$ to itself by
uniqueness and hence descends. The kernel is trivial since
$\tau^*\omega=-\omega$. This identifies stabilizers even at exceptional
points. Together with the local period charts on the anti-invariant
subspace, it proves the asserted orbifold isomorphism.

The area identity follows by integration. In the same period charts
Lemma~\ref{o:lem:half-periods} identifies the pullback of the
quadratic lattice with half the integral relative lattice on the
cover locus. Its covolume for $d\widehat\nu$ is $2^{-2D}$, proving
the measure identity, in agreement with
\cite[Proposition~4.3(3)]{DGZZmeanders}.

By \cite[Definition~4.2 and Section~4.3]{DGZZmeanders},
$\widehat\Lcal$ is an invariant arithmetic orbifold. In particular
it is connected, and its local equations $\tau^*v=-v$ in relative
periods are defined over $\Q$. Its unit-area measure is finite and
$\mathrm{SL}_2(\RR)$-ergodic by \cite[Section~4.2]{DGZZmeanders}.
Lemma~4.9 of the same paper gives ergodicity under the horizontal
and vertical integral shears. The map $P$ is equivariant and
identifies the normalized slice measures by the two identities
above. Thus these assertions apply on $\Lcal$ itself.
\end{proof}

We next compare the two counts. Scale flat lengths by $N^{-1/2}$
and put
\[
 \Omega=\{0<\operatorname{Area}\le1/2\}.
\]
A condition on $\Omega$ in a count refers to the scaled point.
The volume of this cone is the slice volume divided by $2D$.

\begin{lemma}\label{o:lem:weights}
On a fixed connected component $\Ccal$, labelled or unlabelled, let
$a_{\Ccal}$ be the order of its generic automorphism group.
The measures $N^{-D}W_N$ of the scaled points converge weakly on
$\Omega$ to $d\nu$. Moreover, uniformly in events $E$,
\[
 U_N(E)=a_{\Ccal}W_N(E)+o_{\Ccal}(N^D).
\]
Thus the two normalized counts have the same limiting frequencies on
$\Ccal$ whenever either limit exists.
\end{lemma}

\begin{proof}
In a local period chart the subgroup acting trivially fixes every
point. The union of the fixed sets of the other group elements has
measure zero. The orders of these kernels agree on overlaps by
comparison at generic points, giving $a_{\Ccal}$ by connectedness.
The exceptional set $\Sigma$ of points with larger stabilizer is
relatively closed in $\Omega$. Also $|\Aut|\le 2D$, since an
automorphism fixing an outgoing horizontal separatrix germ fixes
an open set, and there are $\sum_i\kappa_i=2D$ such germs.

On a fully labelled component $a_{\Ccal}=1$. Indeed, any nontrivial
finite automorphism group contains an element of prime order $r$. It fixes
each singularity and acts freely on its outgoing germs, so $r$ divides
every $\kappa_i$ and is odd. At a regular fixed point it would act in
a centred flat coordinate by $z\mapsto\pm z$, impossible for an
element of odd prime order. Thus the quotient map ramifies precisely
at the $\ell$ labelled points. The quotient differential has positive
odd valencies $\kappa_i/r$. If the quotient has genus $g'$,
Riemann--Hurwitz gives $D=2g-2+\ell=r(2g'-2+\ell)$, so the quotient
stratum has dimension $D/r$. There are finitely many
topological coverings of a fixed degree of the punctured quotient,
as its fundamental group is finitely generated. Pullback on each such
family gives a locus of dimension at most $D/r$. The finitely many
possible primes therefore account for a set of measure zero.

Section~\ref{o:sec:tightness} proves the asserted weak convergence
on each component directly. In particular no mass can escape through
a short saddle connection or through the tip of the area cone.
For comparison with the global normalization of
\cite[(4.5)--(4.7), (4.9)]{DGZZmeanders}, consider a labelled
component $\Lcal$. The cutoff of $2N$ tiles gives area at most $N/2$
downstairs and $N$ upstairs. Doubling flat lengths upstairs gives
a bijection with integral points of area at most $4N$ by
Lemma~\ref{o:lem:half-periods}. Writing $\widehat\Omega$ for the
cone of area at most one in $\widehat\Lcal$, we recover the same
leading constant
$4^D\widehat\nu(\widehat\Omega)=\nu_{\Lcal}(\Omega)$
by Lemma~\ref{o:lem:labelled-slice}.

Since $\Sigma$ is relatively closed and $\nu(\Sigma)=0$, the
closed-set bound for weak convergence gives $W_N(\Sigma)=o(N^D)$.
Termwise comparison now yields
\[
 0\le U_N(E)-a_{\Ccal}W_N(E)\le 2D\,W_N(\Sigma).
\]
The same estimate for the total counts and $\nu(\Omega)>0$ give
the assertion about frequencies.
\end{proof}

In particular the volume of the full labelled inverse image of an
unlabelled component $\Ccal$ is $s_\mu\Vol\Ccal$ with our orbifold
convention. If the base is given the effective orbifold volume,
this expression becomes $s_\mu\Vol_{\eff}\Ccal/a_{\Ccal}$.

\subsection{Normalization of the full-stratum law}

The estimate on the full labelled stratum now gives an approximation
to a probability law. Recall that $Q_D^{\rm ref}(t)=\Phi_{D/2}(t)/\Phi_{D/2}(1)$.

\begin{lemma}\label{o:lem:normalize}
Let $P_\mu(t)=Z_\mu(t)/Z_\mu(1)$ on the full labelled stratum.
For fixed $P\ge0$ and $1\le T<3$, uniformly for $p(\mu)\le P$ as $g\to\infty$,
\begin{equation}\label{o:eq:whole-normalized}
 \|P_\mu-Q_D^{\rm ref}\|_T=O_{P,T}(D^{\alpha_T-1}),\qquad
 \|P_\mu\|_T=O_{P,T}(D^{\alpha_T}),
 \qquad \alpha_T=(T-1)/2.
\end{equation}
\end{lemma}
\begin{proof}
Set $F=x_\mu$ and $R=b_D\Phi_{D/2}$. Theorem~\ref{o:thm:joint} at $T=1$
gives $F(1)-R(1)=O_P(D^{-1})$, and both scalar values are uniformly
bounded away from zero for large $D$. Use the exact identity
\[
 \frac{F}{F(1)}-\frac{R}{R(1)}
 =\frac{F-R}{F(1)}
  +R\frac{R(1)-F(1)}{F(1)R(1)}.
\]
The first term has norm $O_{P,T}(D^{\alpha_T-1})$ by
Theorem~\ref{o:thm:joint}. The second has the same order because
$\|R\|_T=R(T)=O_T(D^{\alpha_T})$. This proves the first estimate,
and the second follows by the triangle inequality.
\end{proof}

\subsection{The hyperelliptic contribution}
Lanneau's classification \cite[Theorem~1.1]{Lanneau08}, together with
the list in \cite{Lanneau04}, implies that for $g\ge5$ an unlabelled
odd stratum is connected unless
\begin{equation}\label{o:eq:hyp-family}
 \mu=(a,a,b,b),\qquad a,b\ge-1\text{ odd},\qquad a+b=2g-2.
\end{equation}
For $g\ge5$ this family has one hyperelliptic and one
non-hyperelliptic component. Denote the full
labelled inverse images of the non-hyperelliptic and hyperelliptic
components by $\mathcal N_\mu$ and $\mathcal H_\mu$, respectively,
taking $\mathcal H_\mu=\varnothing$ for signatures outside
\eqref{o:eq:hyp-family}. Then
$Z_\mu=Z_{\mathcal N_\mu}+Z_{\mathcal H_\mu}$.

In \eqref{o:eq:hyp-family} one has $D=a+b+4=2g+2$.
Goujard's labelled volume formula
\cite[Proposition~3.1, equations~(3.1)--(3.2)]{GoujardVol} gives
\begin{equation}\label{o:eq:hyp-volume}
 \Vol\mathcal H_\mu
 =\epsilon_{a,b}\frac{(2\pi)^D}{\Gamma(D+1)}
   \frac{a!!}{(a+1)!!}\frac{b!!}{(b+1)!!},
 \qquad
 \epsilon_{a,b}=\begin{cases}1,&a\ne b,\\3,&a=b.\end{cases}
\end{equation}
The convention $(-1)!!=0!!=1$ includes simple poles.

Goujard uses the same period lattice and labels all singularities
\cite[Conventions~1--3]{GoujardVol}. The generic hyperelliptic
involution exchanges the points of each conjugate pair. It therefore
contributes a symmetry divisor of two before labelling
\cite[equation~(2.1) and Remark~3.3]{GoujardVol}. If $a=b$, the four
labels can be paired by the involution in three ways, accounting for
the factor three in the volume of their full inverse image.

\begin{proposition}\label{o:prop:hyp-small}
For every fixed $T\ge1$, uniformly over \eqref{o:eq:hyp-family},
\begin{equation}\label{o:eq:hyp-bound}
 \frac{\|Z_{\mathcal H_\mu}\|_T}{\M(\mu)}
 \le B_D(T):=
 \frac{3\pi}{64}\frac{D^4}{\Gamma(D+1)}
       \left(\frac{\pi\sqrt T}{2}\right)^D.
\end{equation}
In particular $B_D(T)=O_{T,A}(D^{-A})$ for every fixed $A>0$.
\end{proposition}
\begin{proof}
Lemma~\ref{o:lem:metric-lattice} gives $K\le D/2$. Since the coefficients
are nonnegative,
$\|Z_{\mathcal H_\mu}\|_T\le T^{D/2}\Vol\mathcal H_\mu$.
For odd $a\ge-1$, $a!!/(a+1)!!\le1$. Also
\[
 \M(a,a,b,b)=\frac4\pi\frac{2^{2D}}{(a+2)^2(b+2)^2},
 \qquad (a+2)^2(b+2)^2\le D^4/16.
\]
Insert these inequalities and $\epsilon_{a,b}\le3$ into
\eqref{o:eq:hyp-volume}. This gives \eqref{o:eq:hyp-bound}.
Finally $D!\ge(D/e)^D$, so
$B_D(T)\le(3\pi/64)D^4(e\pi\sqrt T/(2D))^D$.
The decay is $\exp(-D\log D+O_T(D))$ independently of $a,b$.
\end{proof}

\subsection{The coefficient estimate on each component}
\begin{proof}[Proof of \eqref{eq:cylinder-main}]
Put $f=x_\mu$, $h=Z_{\mathcal H_\mu}/\M(\mu)$, $v=f(1)$
and $h_1=h(1)$. By Proposition~\ref{o:prop:hyp-small},
$\|h\|_T\le B_D(T)$, also when $\mathcal H_\mu$ is empty. Theorem~\ref{thm:odd-volume-main}
gives $v-h_1=1+O_P(D^{-1})$. The identity
\begin{equation*}
 \frac{f-h}{v-h_1}-\frac fv
 =\frac{h_1(f/v)-h}{v-h_1}
\end{equation*}
implies, using \eqref{o:eq:whole-normalized},
\begin{equation}\label{o:eq:component-error}
 \left\|\frac{Z_{\mathcal N_\mu}}{Z_{\mathcal N_\mu}(1)}-P_\mu\right\|_T
 \le C_{P,T}\bigl(D^{\alpha_T}B_D(1)+B_D(T)\bigr)
 =O_{P,T,A}(D^{-A})
\end{equation}
for each fixed $A>0$. Equation~\eqref{o:eq:label-push} identifies the
normalized count on $\mathcal N_\mu$ with that on its unlabelled base
and each connected lift. Lemma~\ref{o:lem:normalize} thus yields
\eqref{eq:cylinder-main}.
\end{proof}

For the unlabelled non-hyperelliptic component $\Ccal$ and any
connected labelled lift $\Lcal$, both volume corrections pass to
the component. Indeed, by \eqref{o:eq:label-push} the two ratios
below equal $v-h_1$. Proposition~\ref{o:prop:hyp-small} gives
$h_1=O(D^{-3})$. Thus for $p\le B\log(D+1)$, with $B>0$ fixed,
\begin{equation}\label{r17:eq:component-volume}
 \frac{s_\mu\Vol\Ccal}{\M(\mu)}
 =\frac{s_\mu\Vol\Lcal}{e_{\Lcal}\M(\mu)}
 =1-\frac{\pi^2}{24D}+\frac{F(p,X)}{D^2}
       +O_B\!\left(\frac{(1+p)^6}{D^3}\right),
\end{equation}
where $X$ is the number of simple zeros divided by $D$ and $F(p,X)$
is given by \eqref{r17:eq:F}.

\subsection{The horizontal and vertical singular leaves}
\label{r5:sec:leaves}

The singular horizontal leaves are the connected components of the
horizontal critical ribbon graph. To count diagrams with at least two
such components, we cut their singularity labels into two sets and
allow cylinder boundaries in different sets to be paired.

\begin{lemma}\label{r5:lem:two-block-gluing}
For strict partitions $\lambda\vdash j$ and $\nu\vdash D-j$, with
$1\le j<D$, and any $\eta>0$, one has
\[
 |\cU_1(Q_\lambda Q_\nu)|
 \le C_\eta D^2\exp\{\eta(E(\lambda)+E(\nu))\}.
\]
The entropy in each block uses its own size, and the entropy of a
single row is zero.
\end{lemma}
\begin{proof}
In \eqref{o:eq:Qcoeff} take two independent sets of ordered contours.
In each block use $1-D^{-1}$ for its first radius and the tail radii
of \eqref{o:eq:U-radii} with a fixed separation parameter
$\delta\in(0,1/4)$. For sufficiently large $D$ these radii are
strictly ordered within each block. Each Laurent kernel involves only
variables from its own block. Apply \eqref{o:eq:multiG} at $T=1$
to the union of the two sets of variables. The two self factors at
the first radii each cost $O(D^{1/2})$, and the interaction between
the two first radii costs $O(D)$. Every other numerator is evaluated
at modulus at most $1-\delta/2$ on the positive radii. The
denominators there are at least one. The positive Taylor majorant,
together with the two absolute Laurent kernels, thus costs at most
$C D^2\exp(C_\delta(l_\lambda+l_\nu)^2)$, where $l_\lambda,l_\nu$
are the lengths. The radial powers cost at most
$C\exp(3\delta(m_\lambda+m_\nu))$, with $m_\lambda,m_\nu$
the respective first-row defects. Choose $\delta$ small using
$m\log 2\le E$ from Lemma~\ref{o:lem:entropy-length}. Then
$(l_\lambda+l_\nu)^2\le2l_\lambda^2+2l_\nu^2$ and the
length bound in that lemma absorb the remaining exponential into
the entropy allowance when the block sizes are large. A single
row, or a block of size below this fixed threshold, contributes
only a constant to this last estimate.
\end{proof}

\begin{proposition}\label{r5:prop:horizontal-leaf}
For $p(\mu)\le P$, the contribution of diagrams with at least two
horizontal singular leaves to the volume of the full labelled stratum
is $O_P(\M(\mu)/D)$.
\end{proposition}
\begin{proof}
For $B\subseteq[\ell]$ write $p_{\bk_B}=\prod_{i\in B}p_{\kappa_i}$.
The exceptional mass divided by $\M(\mu)$ is at most
\begin{equation}\label{r5:eq:pre-gluing-cut}
 \frac{2b_D}{M_D}\sum_{\varnothing\ne B\subsetneq[\ell]}
 \cU_1\big((\cG p_{\bk_B})(\cG p_{\bk_{B^c}})\big).
\end{equation}
Indeed, by Lemma~\ref{r5:lem:graph-domination} we may bound the
actual mass of each connected cylinder graph by its completed mass.
With $s\ge2$ ribbon components there are exactly $2^s-2$ choices
of $B$ for which the first Wick pairing has no edge across the cut.
Indeed, $B$ must be a nonempty proper union of their source sets.
For a fixed cut, the first pairing on each side is independent, giving
the product inside $\cU_1$. The second pairing runs over all boundaries,
including pairs across the cut. The vertex calculation in
Proposition~\ref{o:prop:identification} identifies the contribution
of each resulting cylinder graph, connected or disconnected, with a
nonnegative integral. Finally \eqref{o:eq:algebraic-model} gives the
normalizing factor in \eqref{r5:eq:pre-gluing-cut}.

Put $j=\tfrac12\sum_{i\in B}\kappa_i$. A nonintegral $j$ gives
zero in the first Gaussian. Both parities of integral $j$ must be
retained because cylinder edges can cross $B$. For either parity,
\eqref{o:eq:DFIZ} and \eqref{o:eq:a} give
\[
 \cG p_{\bk_B}=M_j\sum_{\lambda\vdash j\ {\rm strict}}
       a_\lambda(\bk_B)R_\lambda Q_\lambda,\qquad
 R_\lambda=M_j^{-1}\prod_i(2\lambda_i-1)!! .
\]
The proofs of Lemmas~\ref{o:lem:source} and~\ref{o:lem:entropy-sum}
apply to this first Gaussian sum for every integral $j$:
all contours and entropy estimates there depend only on the positive
parts and their sum. They give
$\sum_\lambda |a_\lambda(\bk_B)|R_\lambda e^{E(\lambda)/8}
 =O_P(1)$, including the one-row coefficient $1/2$. Indeed the
sum away from first-row defects below $128$ is bounded by the entropy
tail, and there are only a bounded number of partitions of those
defects. Stirling's inequalities for $(2j-1)!!$ give
$M_jM_{D-j}/M_D\le C\exp(-Dh(j/D))$.
Combining Lemma~\ref{r5:lem:two-block-gluing} with
\eqref{o:eq:subset-entropy}, the cuts with $60\le j\le D/2$
therefore contribute at most
\[
 C_P D^{5/2}\sum_{60\le j\le D/2} e^{-Dh(j/D)/3}=o(D^{-1}).
\]
Here $Dh(j/D)\ge(j/2)\log D$ up to $\sqrt D$ and
$Dh(j/D)\ge j\log2$ thereafter. Symmetry gives the estimate for
the complementary cuts.

For each fixed $1\le j<60$, the polynomial $F=\cG p_{\bk_B}$
ranges over a finite set. With $d=D-j$ we claim
\[
 M_d^{-1}|\cU_1(F\cG p_{\bk_{B^c}})|=O_{P,j}(d^{-1/2}).
\]
For first-row defects $m<128$ in the large block, use
\eqref{o:eq:fixed-tail-decomp}, multiplying each fixed insertion by
$F$. Lemma~\ref{o:lem:row-insertion} bounds each resulting
contraction by $O_j(d^{-1/2})$ (including $m=0$), and the corresponding
source factors are bounded by Lemma~\ref{o:lem:source-endpoint}
or the one-row formula. For $1\le m<128$ and $d>2m$, the proof of
Lemma~\ref{o:lem:source-endpoint} applies equally to odd $d$.
The source has weight $2d$, the tail extraction uses only terms
of degree at most $2m$, and the double factorial ratio is still
$O_m(d^{-m})$.
For $m\ge128$, expand $F$ in the finite
Schur $Q$ basis at weight $j$ and apply
Lemma~\ref{r5:lem:two-block-gluing} with $\eta=1/8$. The large
source factor costs at most $e^{-E/4}$, leaving by
Lemma~\ref{o:lem:entropy-sum} a total $O_{P,j}(D^2d^{-4})$.
This proves the claim. As $b_D=O(\sqrt D)$ and
$M_{D-j}/M_D=O_j(D^{-j})$, each fixed cut contributes
$O_{P,j}(D^{-j})$ in \eqref{r5:eq:pre-gluing-cut}.
By \eqref{o:eq:subset-small} the number of choices of its smaller
side is $O_{P,j}(D^{\lfloor2j/3\rfloor})$. Their sum over
$1\le j<60$ is $O_P(D^{-1})$, as asserted.
\end{proof}

\subsection{Joint frequencies}
The two directions impose conditions on complementary period
coordinates. We give the details of the passage from the area slice
to those coordinates, following
\cite[Theorems~4.8 and~4.16, Corollary~4.24]{DGZZmeanders}.

\begin{lemma}\label{r5:lem:diagram-limits}
Fix a connected component $\Ccal$, labelled or unlabelled. Let $H$
and $V$ be properties of the horizontal and vertical separatrix
diagrams, respectively, with the given labels when present.
In both directions all admissible heights are counted.
The joint frequency exists and equals the product of the marginal
frequencies.
\end{lemma}

\begin{proof}
It suffices to work on a labelled component by
Lemma~\ref{o:lem:label-cover}. Denote the probability
$d\nu/\nu(\Omega)$ on the cone by $\nu_*$ and its radial projection
to the slice of area $1/2$ by $\nu_1$. The limits
$\delta_H,\delta_V$ of the two marginal frequencies exist by the
diagram count and rotation through $\pi/2$.

First restrict the counting measure to $H$, divide by the full
mass $W_N$ and project radially to the slice. The resulting measures
are dominated by the corresponding full measures, which converge to
$\nu_1$ by Lemma~\ref{o:lem:weights}. Thus they are tight, and any
subsequential limit is absolutely continuous with respect to $\nu_1$.
The integral horizontal shear preserves the lattice, the weights,
the area and the horizontal diagram. Consequently the limit is
invariant under this shear. By Lemma~\ref{o:lem:labelled-slice}
the shear acts ergodically on the labelled slice. The
Radon--Nikodym derivative of the limit with respect to $\nu_1$
is therefore constant, and its integral is $\delta_H$. The limit
is $\delta_H\nu_1$. Rotation gives the analogous result for $V$.

Write $\rho=\sqrt{2\operatorname{Area}}$ and let $\theta$ be radial
projection. For a $\nu_1$-continuity set $B$ and $0<r\le1$, we obtain
\[
 \frac{W_N(H,\rho\le r,\theta\in B)}{W_N}
 =\frac{W_{r^2N}(H,\theta\in B)}{W_{r^2N}}
   \frac{W_{r^2N}}{W_N}
 \longrightarrow \delta_H\nu_1(B)\,r^{2D}.
\]
Here the cutoff may be real. The diagram is unchanged by homothety.
Taking differences gives the limit on radial shells. These products
of shells and continuity sets determine the weak limit, since the
measures are dominated by the tight full measures. Thus on the cone
the restricted measures converge to $\delta_H\nu_*$, and similarly
to $\delta_V\nu_*$ for the vertical event.

Now take a relatively compact open rectangle in real and imaginary
period coordinates, inside $\{0<\rho<1\}\setminus\Sigma$. Use a chart
injective after removing the ineffective kernel. Each lattice point
in this rectangle has the same weight $1/a_{\Ccal}$, and the scaled
lattice is a product of real and imaginary lattices.

We use the following local form of
\cite[Proposition~4.21]{DGZZmeanders}. Fix the imaginary coordinates
of a scaled lattice point in the rectangle. All imaginary relative
periods on the canonical cover are then fixed and lie in
$(2\sqrt N)^{-1}\ZZ$ by Lemma~\ref{o:lem:half-periods}. Integrating
$\operatorname{Im}\omega$ from a marked point modulo this subgroup
gives a circle-valued height function vanishing at every marked point.
Its nonzero fibres are unions of circles projecting to closed
horizontal trajectories. By the local normal form at each marked
point and compactness away from small coordinate discs, the zero
fibre is a finite graph, possibly with regular circle components.
Thus every critical horizontal ray ends at a marked point and every
surface in the slice is horizontally periodic. On each such surface,
extend the horizontal saddle connections to a geodesic triangulation
by cutting and triangulating the cylinders. Small deformations in the
slice preserve the triangulation and keep the original saddle
connections horizontal. These still exhaust the horizontal
separatrices, and the complementary cylinders pair the same boundary
cycles. Thus the diagram is locally constant, hence constant on this
connected slice.

It follows that $H$ depends only on the imaginary coordinates of the
lattice point. By rotation, $V$ depends only on the real coordinates.
For each $N$ the fraction satisfying both events in the rectangle is
therefore the product of the two fractions there, whenever the
rectangle contains lattice points.
By the cone limits the two fractions tend to $\delta_H$ and $\delta_V$.

Any subsequential weak limit for the joint event, normalized by $W_N$,
is dominated by $\nu_*$. It therefore gives zero mass to rectangle
boundaries, to $\Sigma$ and to the area boundary. On the rectangles
above it agrees with $\delta_H\delta_V\nu_*$. Such rectangles form
a measure-determining family locally, so the measures coincide
throughout the cone. Tightness gives convergence of the total mass.
\end{proof}

If components have limiting proportions $w_i$, the joint frequency
on their union is $\sum_i w_i\delta_{H,i}\delta_{V,i}$. In general this
differs from the product of the two marginal frequencies on the union.

\begin{proof}[Proof of the singular-leaf assertion in Theorem~\ref{thm:cylinder-main}]
By Proposition~\ref{r5:prop:horizontal-leaf} the contribution of
surfaces with at least two horizontal singular leaves is
$O_P(\M(\mu)/D)$ on the full labelled stratum. Rotation through
$\pi/2$ gives the same bound for vertical leaves. The joint frequency
exists on each component by Lemma~\ref{r5:lem:diagram-limits}. Thus
the union bound gives an exceptional contribution of $O_P(\M(\mu)/D)$
on the whole stratum and hence on its subset $\mathcal N_\mu$.
Both total volumes are asymptotic to $\M(\mu)$ by
Corollary~\ref{o:cor:leading} and Proposition~\ref{o:prop:hyp-small}.
Division gives the asserted probabilities. Lemma~\ref{o:lem:label-cover}
passes these to the unlabelled stratum and to the non-hyperelliptic
component and each of its connected lifts. By
Lemma~\ref{o:lem:weights} the same conclusions hold for uniform counts
on each of these components. For the entire stratum changing the weights
multiplies each limiting component mass by $a_{\Ccal}$ before
renormalization. The hyperelliptic proportion remains smaller than any
power of $D^{-1}$, by $1\le a_{\Ccal}\le2D$ and
Proposition~\ref{o:prop:hyp-small}. Thus the full-stratum bound holds
for uniform counts as well.
\end{proof}

\subsection{The cylinder generating function and its moments}
\begin{corollary}\label{o:cor:local}
Uniformly in the signatures and components of
Theorem~\ref{thm:cylinder-main}, for each compact $E\subset\{|t|<2\}$,
\begin{equation}\label{o:eq:local-final}
 D^{-(t-1)/2}\EE_{\Ccal}t^K
 =\frac{\sqrt\pi}{\Gamma(t/2)}\bigl(1+O_{P,E}(D^{-1})\bigr),
 \qquad t\in E .
\end{equation}
At $t=0$ the relative estimate is understood by holomorphic continuation.
\end{corollary}
\begin{proof}
Take $1<R<2$ with $E\subset\{|t|<R\}$.
By Proposition~\ref{o:prop:complex-actual} and
\eqref{o:eq:complex-reference}, the normalized actual count satisfies
\[
 D^{-(t-1)/2}x_\mu(t)=\frac{\sqrt\pi}{\Gamma(t/2)}+O_{P,R}(D^{-1})
 \qquad(|t|\le R).
\]
Dividing by $x_\mu(1)=1+O_P(D^{-1})$ gives this additive estimate for
the full-stratum generating function. By \eqref{o:eq:component-error}
with $T=R$, passing to the component law costs $O_{P,R,A}(D^{-A})$
for any fixed $A$, even after multiplication by $D^{-(t-1)/2}$.
The difference between the two sides of the resulting additive estimate
is holomorphic and vanishes at zero, since $K\ge1$.
After division by $t$ it remains $O_{P,R}(D^{-1})$ on every smaller
disc by the maximum modulus principle. Since
$1/(t\Gamma(t/2))=1/(2\Gamma(1+t/2))$ has no zeros on $|t|<2$,
we obtain the relative estimate. This completes the proof of
Theorem~\ref{thm:cylinder-main}.
\end{proof}

For instance, set $L=\frac12\log D$. Expanding \eqref{o:eq:local-final}
at zero gives, for each fixed $k\ge1$,
\begin{equation*}
 \PP_{\Ccal}(K=k)=D^{-1/2}[t^k]\,
 e^{Lt}\frac{\sqrt\pi}{\Gamma(t/2)}
 +O_{P,k}\!\left(D^{-3/2}(1+\log D)^{k-1}\right).
\end{equation*}
Indeed the normalized additive error vanishes at zero, and its first
$k$ Taylor coefficients are $O_{P,k}(D^{-1})$ by Cauchy's formula.
In particular a surface has one horizontal cylinder with probability
$\sqrt\pi/(2\sqrt D)+O_P(D^{-3/2})$. Appendix~\ref{app:one-cylinder}
gives a finite formula to every order for its contribution to the volume.

For the numbers $K_h,K_v$ of maximal horizontal and vertical cylinders,
rotation through $\pi/2$ and Lemma~\ref{r5:lem:diagram-limits} give
$\PP_{\Ccal}(K_h=K_v=1)=\PP_{\Ccal}(K_h=1)^2$ on each fixed component.
For the non-hyperelliptic components and their labelled lifts in
Theorem~\ref{thm:cylinder-main}, it follows that
\[
 \PP_{\Ccal}(K_h=K_v=1)=\frac{\pi}{4D}+O_P(D^{-2}).
\]

\begin{corollary}\label{o:cor:moments}
Let $\gamma$ be Euler's constant. In the same uniform range,
\begin{equation}\label{o:eq:moment-formulas}
 \begin{aligned}
 \EE_{\Ccal}K
 &=\frac12\log D+\frac\gamma2+\log2+O_P(D^{-1}),\\
 \Var_{\Ccal}K
 &=\frac12\log D+\frac\gamma2+\log2-\frac{\pi^2}{8}
   +O_P(D^{-1}).
 \end{aligned}
\end{equation}
Moreover, along every sequence of these signatures and components with
$g\to\infty$,
\begin{equation}\label{o:eq:CLT}
 \frac{K-\frac12\log D}{\sqrt{\frac12\log D}}
 \ \Longrightarrow\ \mathcal N(0,1).
\end{equation}
The convergence of distribution functions is uniform over the family.
\end{corollary}
\begin{proof}
On a smaller fixed disk about one the limiting function
$\Psi(t)=\sqrt\pi/\Gamma(t/2)$ is bounded away from zero.
Corollary~\ref{o:cor:local} and Cauchy's formula therefore give
\[
 \log\EE_{\Ccal}t^K
 =\tfrac12(t-1)\log D+\log\Psi(t)+O_P(D^{-1})
\]
with the same error for every fixed number of derivatives at one.
The identities $\psi(1/2)=-\gamma-2\log2$ and
$\psi_1(1/2)=\pi^2/2$ give the mean and the second factorial cumulant.
Adding the mean to the latter gives the variance in
\eqref{o:eq:moment-formulas}.
For the normal limit, substitute
$t=\exp(iu/\sqrt{\frac12\log D})$ and subtract the centering term.
The logarithm of the characteristic function tends uniformly for
bounded real $u$ to $-u^2/2$. The continuity theorem gives
\eqref{o:eq:CLT}. If uniform convergence of distribution functions failed,
a sequence of violating components would contradict this same
characteristic-function argument and continuity of the Gaussian limit.
\end{proof}

For fixed $n$ the principal signature has $D=6g-6+2n$. In the
second part we recover its first two corrections from Hodge integrals
and ask how far the product asymptotic persists as $n$ increases.

\clearpage
\part{Principal strata and the number of poles}\label{part:principal}

We compute the volume of the principal stratum by a second method.
The calculation gives the same first two corrections as
Theorem~\ref{thm:odd-volume-main} and determines all subsequent
coefficients. It also lets us follow the volume and the area constant
as the number of poles grows with the genus.

\section{Hodge equations and the Borel transform}
\label{sec:hodge-borel}\label{p:sec:equations}

We now specialize to principal strata. The number of simple poles is
the order of a derivative of the Hodge potential at $x=0$.
To allow this order to grow we shall work on a fixed complex disc in
$x$. The argument starts afresh from the volume formula of
Chen--M\"oller--Sauvaget \cite[Theorem~1.3]{CMS}, Aggarwal's leading
asymptotic \cite[Theorem~1.7]{AggQ}, and the equations of
Yang--Zagier--Zhang \cite[Theorem~1]{YZZ}.

We use the Borel variable $\xi$ for the genus expansion.
Positivity gives a domain of convergence $\Omega_A$ whose section at
$x=0$ is $|\xi|<A$, with $A=\pi^3/24$. The key observation is that
in a convolution near this circle only one argument at a time can leave
$\Omega_A$. The equations become a linear Volterra system for the three
functions needed at the boundary. Its coefficient matrix in
\eqref{p:eq:matrix-Volterra} is singular at just two points on the
circle. In Section~\ref{sec:singularities} we follow these points as
$x$ varies and derive Theorem~\ref{p:thm:Hodge-polynomial}.

For the exact equations we keep the genus-zero and genus-one terms.
A summand with a negative factorial index or an unstable correlator
is set equal to zero. Later, when extracting the large-genus
asymptotics, a finite change in the genus series contributes a
polynomial to its positive-genus Borel transform.

\subsection{Hodge series and exact equations}
For stable $(g,m)$, we use the correlator notation
\[
 \left\langle\lambda_j\prod_{i=1}^m\tau_{d_i}\right\rangle_g
 =\int_{\overline{\mathcal M}_{g,m}}
       \lambda_j\prod_{i=1}^m\psi_i^{d_i}.
\]
Here $\overline{\mathcal M}_{g,m}$ is the Deligne--Mumford compactification,
$\lambda_j=c_j(\mathbb E_{g,m})$, and $\psi_i=c_1(L_i)$ is the cotangent
line class at the $i$th marking. Put
\[
 H_{g,n}=\sum_{j=0}^g
 \frac{\langle\lambda_j\tau_0^n\tau_2^{3g-3+n-j}\rangle_g}
 {(3g-3+n-j)!}.
\]
The integral in each admissible summand is thus taken over
$\overline{\mathcal M}_{g,3g-3+2n-j}$. For $g\ge2$ and $n\ge0$, the volume formula is
\begin{equation}\label{p:eq:volume}
 \Vol\mathcal Q_{g,n}
 =2^{2g+1}\pi^{6g-6+2n}
 \frac{\Gamma(4g-3+n)}{\Gamma(6g-6+2n)}H_{g,n}.
\end{equation}
This is \cite[Theorem~1.3]{CMS} with $i=g-j$, in the notation of
\cite[(1)--(2)]{YZZ}.
The correlator convention also defines $H_{g,n}$ in genera zero and one.
We use the volume identity for $g\ge2$.
The factor $\Gamma(4g-3+n)=(4g-4+n)!$ accounts for the labels of
the simple zeros.

Recall the Hodge polynomial $P_g(s)=\sum_{j=0}^g b_{g,j}s^j$ and
its scale $K_g$ from \eqref{p:eq:Hodge-polynomial} and
\eqref{p:eq:Hodge-scale}. In the present notation $P_g(1)=H_{g,0}$,
and \eqref{p:eq:volume} gives
\[
 \frac{P_g(1)}{K_g}
 =\frac{\Vol\mathcal Q_{g,0}}{M_{g,0}}.
\]

Set
\[
 \mathcal F_g(x)=\sum_{n\ge0}H_{g,n}\frac{x^n}{n!},\qquad
 w_g=\mathcal F_g'',\qquad
 w=\sum_{g\ge0}\varepsilon^{2g}w_g,
 \qquad s=\sqrt{1-2x},\quad s(0)=1.
\]
For $g\ge2$, the string and dilaton equations give
\begin{equation}\label{p:eq:string-product}
 H_{g,n}=\sum_{j=0}^g b_{g,j}
 \prod_{r=0}^{n-1}(5g-5-j+2r),\qquad
 \mathcal F_g(x)=s^{-(5g-5)}P_g(s).
\end{equation}
Indeed, if $d=3g-3-j$, removing one $\tau_0$ from
$\langle\lambda_j\tau_0^n\tau_2^{d+n}\rangle_g$ gives $d+n$
identical terms with a $\tau_1$ insertion. The dilaton factor is
$2g-2+(n-1)+(d+n-1)=5g-7-j+2n$.
Division by $(d+n)!$ and iteration prove the first identity. The second
follows by the binomial series. Differentiating twice gives
\begin{equation*}
 w_g(x)=\sum_{j=0}^g w_{g,j}s^{-(5g-1-j)}\quad(g\ge1),
 \qquad w_0=1-s.
\end{equation*}
Here $w_{g,j}=(5g-5-j)(5g-3-j)b_{g,j}$ for $g\ge2$.
The low genera are given by $\mathcal F_0''=1-s$ and
$\mathcal F_1=(1-s-\log s)/24$, so $w_1=s^{-4}/12+s^{-3}/24$.
See also \cite[Lemma~1, Proposition~1 and (80)]{YZZ}.

The exact Hodge equations are expressed in terms of a trigonometric
symbol and a Miura transform.
Write
\begin{equation}\label{p:eq:symbols}
 \B(z)=1-\frac z2\cot\frac z2
       =\sum_{r\ge1}b_rz^{2r},\qquad
 b_r=\frac{|B_{2r}|}{(2r)!}
     =\frac{2\zeta(2r)}{(2\pi)^{2r}},
\end{equation}
where $B_{2r}$ denotes a Bernoulli number, and define
\begin{equation}\label{p:eq:Miura}
 \mathscr D=\frac{\varepsilon}{2}\partial_x,\qquad
 u=\frac{\sin\mathscr D}{\mathscr D}w,\qquad u_0=1-s,\qquad q=u-u_0.
\end{equation}
We write $q=\sum_{g\ge1}\varepsilon^{2g}q_g(s)$, viewing each
coefficient as a function of $s$. The trigonometric operators act on
formal genus series. The following equations are those of
Yang--Zagier--Zhang \cite[Theorem~1]{YZZ}, obtained using Buryak's work
on Hodge integrals and the ILW hierarchy \cite{Buryak15,Buryak16}.

\begin{proposition}\label{p:prop:exact-equations}
The series in \eqref{p:eq:Miura} satisfy
\begin{align}
 (1-\B(\varepsilon\partial_x))u&=x+\frac{u^2}{2},
 \label{p:eq:first}\\
 \varepsilon u_\varepsilon-\frac{\varepsilon^2}{24}u_{xxx}
 +\left(\frac x2-\frac{u^2}{4}\right)u_x-\frac u2&=0.
 \label{p:eq:second}
\end{align}
\end{proposition}
\begin{proof}
In the notation of \cite[Theorem~1]{YZZ} the free energy is
$\mathcal H=\varepsilon^{-2}\sum_g\varepsilon^{2g}\mathcal F_g$.
Put $\mathcal H_\pm=\mathcal H(x\pm i\varepsilon/2,\varepsilon)$ and
$Z=\mathcal H_+-\mathcal H_-$. Then $Z_x=iu/\varepsilon$ and
$\partial_x^2(\mathcal H_++\mathcal H_-)=2\cos(\mathscr D)w/\varepsilon^2$.
Equation (4) of that theorem gives $\cos(\mathscr D)w=x+u^2/2$.
Since $\cos(\mathscr D)w=\mathscr D\cot(\mathscr D)u$, this is \eqref{p:eq:first}.

Their equation (5), with $\partial_\varepsilon$ taken at fixed $x$
on the shifted difference $Z$, is
\[
 \left(\varepsilon\partial_\varepsilon+\frac{x}{2}\partial_x
       -\frac{\varepsilon^2}{24}\partial_x^3\right)Z
 +\frac{\varepsilon^2}{12}Z_x^3=0.
\]
Differentiate with respect to $x$ and substitute $Z_x=iu/\varepsilon$.
After multiplication by $\varepsilon/i$, the result is exactly
\eqref{p:eq:second}.
\end{proof}

\subsection{Positivity and the leading term}
Equation~\eqref{p:eq:first} becomes
\begin{equation}\label{p:eq:q-exact}
 sq=-\B(\varepsilon\partial_x)s+
       \B(\varepsilon\partial_x)q+\frac{q^2}{2}.
\end{equation}
Yang--Zagier--Zhang give the Laurent form, the genus recursion and the
inverse Miura coefficients in \cite[(87)--(89) and the display following
(89)]{YZZ}. Their $T,u,\widetilde u$ are our $s,w,u$, respectively.
The recursion gives the support and positivity needed for the derivative
bounds below. Write $(a)_m=\prod_{j=0}^{m-1}(a+j)$ for the
rising factorial, with $(a)_0=1$.

\begin{lemma}\label{p:lem:positive}
For $g\ge1$ there are positive rational numbers $Q_{g,\ell}$ such that
\begin{equation*}
 q_g(s)=\sum_{\ell=0}^{g-1}Q_{g,\ell}s^{-4g-\ell}.
\end{equation*}
Moreover, $w_g$ is a Laurent polynomial with nonnegative coefficients and
exponents $s^{-\alpha}$ in the range $4g-1\le\alpha\le5g-1$. Consequently,
\begin{equation}\label{p:eq:derivative-bound}
 0<q_g(1)\le w_g(0),\qquad
 w_h^{(m)}(0)\le
 2^m\left(\frac{5h-1}{2}\right)_m w_h(0)\quad(h\ge1).
\end{equation}
\end{lemma}
\begin{proof}
The identity $\partial_x=-s^{-1}\partial_s$ gives
\begin{equation}\label{p:eq:Laurent-derivative}
 \partial_x^m s^{-\alpha}=2^m(\alpha/2)_m s^{-\alpha-2m}.
\end{equation}
At genus $g$, \eqref{p:eq:q-exact} is the recursion
\begin{equation*}
 q_g=-\frac{b_g}{s}\partial_x^{2g}s
 +\frac1s\sum_{r=1}^{g-1}b_r\partial_x^{2r}q_{g-r}
 +\frac1{2s}\sum_{a=1}^{g-1}q_aq_{g-a}.
\end{equation*}
The source is $b_g(4g-3)!!s^{-4g}$. A linear summand sends a tail
index $\ell$ to $\ell+1$, and a quadratic summand sends two indices
to their sum plus one. These rules give the stated support by induction.
The source supplies the positive coefficient at $\ell=0$. For $g\ge2$,
the $r=1$ summand supplies a positive coefficient at each remaining
index.

For the inverse Miura transform, use
\begin{equation}\label{p:eq:inverse-symbol}
 \mathscr S(z):=\frac{z/2}{\sin(z/2)}=1+\B(z)-2\B(z/2).
\end{equation}
Its coefficient of $z^{2r}$ is $b_r(1-2^{1-2r})>0$.
Applying it to $u_0+q$ proves the assertion about $w_g$, including the
contribution from $u_0$. Formula~\eqref{p:eq:Laurent-derivative}, applied to
its largest possible exponent, gives \eqref{p:eq:derivative-bound}.
\end{proof}

Set
\begin{equation}\label{p:eq:constants}
 A=A_*=\frac{\pi^3}{24},\qquad
 C_n=2^{3n-8}3^{n-5/2}\pi^{9/2-2n}.
\end{equation}
For the principal signature, $D=6g-6+2n$ and the product
in \eqref{eq:intro-data} is
\[
 \M(1^{4g-4+n},-1^n)
 =\frac{2^{12g+4n-10}}{3^{4g+n-4}\pi}.
\]
For every fixed $n$, Aggarwal's theorem \cite[Theorem~1.7]{AggQ}
gives $\Vol\mathcal Q_{g,n}\sim\M(1^{4g-4+n},-1^n)$.
Substitution in \eqref{p:eq:volume} and Stirling's formula give
\begin{equation}\label{p:eq:leading}
 H_{g,n}\sim C_nA^{-2g}\Gamma(2g+n-5/2)
 \qquad(n\text{ fixed}).
\end{equation}
We use the equivalence in \eqref{p:eq:leading} to locate and normalize
the first Borel singularities.

\begin{lemma}\label{p:lem:Miura-leading}
The transformed coefficients satisfy
\begin{equation}\label{p:eq:q-leading}
 q_g(1)\sim\frac2\pi C_2A^{-2g}\Gamma(2g-1/2).
\end{equation}
\end{lemma}
\begin{proof}
The direct Miura formula gives
\[
 q_g(1)=\sum_{r=0}^g\frac{(-1)^r}{2^{2r}(2r+1)!}
                w_{g-r}^{(2r)}(0).
\]
For fixed $r$, $w_{g-r}^{(2r)}(0)=H_{g-r,2+2r}$, so
\eqref{p:eq:leading} gives the limit $\pi^{2r}$ after division by
$C_2A^{-2g}\Gamma(2g-1/2)$. To control the growing sum, put $h=g-r\ge1$.
The $n=2$ case of \eqref{p:eq:leading} provides an upper bound valid for all
$h$, and
\[
 \frac{((5h-1)/2)_{2r}}{(2h-1/2)_{2r}}\le(4/3)^{2r}.
\]
Thus the normalized absolute summand is bounded by
$C(4A/3)^{2r}/(2r+1)!$. The term $h=0$ is
$O(A^{2g}/(2g+1)!)$. Dominated convergence gives
$\sum_{r\ge0}(-1)^r\pi^{2r}/(2^{2r}(2r+1)!)=2/\pi$.
\end{proof}

\subsection{The local Borel system}\label{p:sec:borel}

For a formal series with zero constant term, our Borel convention is
\[
 \mathcal B_\varepsilon\!\left(\sum_{m\ge1}a_m\varepsilon^m\right)
 =\sum_{m\ge1}\frac{a_m}{\Gamma(m)}\xi^{m-1}.
\]
The beta integral identifies multiplication with the Volterra convolution
$(f*g)(\xi)=\int_0^\xi f(\eta)g(\xi-\eta)\dd\eta$.
Multiplication by $\varepsilon^m$ becomes $m$ successive primitives. Write
\begin{equation*}
 f(\xi,x)=\sum_{g\ge1}\frac{q_g(s)}{\Gamma(2g)}\xi^{2g-1},
 \qquad J_0F=\int_0^\xi F(\eta,x)\dd\eta,
 \qquad\Tt_0=J_0\partial_x,
 \qquad V_j=\Tt_0^jf.
\end{equation*}
Unless otherwise indicated, $\partial_x$ on a Borel transform
keeps its Borel argument fixed.

\begin{proposition}\label{p:prop:core}
The functions $f$ and $V_j$, for every fixed $j$, are jointly holomorphic on
\begin{equation}\label{p:eq:core}
 \Omega_A=\{(\xi,x):2|x|<1,\quad
                  |\xi|<A(1-2|x|)^{5/4}\}.
\end{equation}
At $x=0$, on the positive real axis,
\begin{equation}\label{p:eq:Abel}
 f(\xi,0)\sim\frac1{4\sqrt3A}(1-\xi/A)^{-1/2}
 \qquad(\xi\uparrow A).
\end{equation}
\end{proposition}
\begin{proof}
Positivity gives
$|q_g(s)|\le q_g(1)(1-2|x|)^{-(5g-1)/2}$.
Together with \eqref{p:eq:q-leading}, this proves normal convergence on
\eqref{p:eq:core}. A fixed number of parameter derivatives introduces only
polynomial factors in $g$, and primitives do not shrink the domain.
At $x=0$, use $C_2=\sqrt\pi/(4\sqrt3)$ and
\[
 \sum_{g\ge1}(2g)^{-1/2}t^{2g-1}
 \sim\frac{\sqrt\pi}{2\sqrt{1-t}}.
\]
Indeed, on setting $t=e^{-u}$ the sum times $\sqrt u$ is a Riemann
sum for $\tfrac12\int_0^\infty y^{-1/2}e^{-y}\dd y$ up to the factor
$e^u$. The positive coefficients in~\eqref{p:eq:q-leading}, together
with $\Gamma(2g-1/2)/\Gamma(2g)\sim(2g)^{-1/2}$, now give
\eqref{p:eq:Abel} by comparison of the tails.
\end{proof}

\subsubsection{A three-dimensional system}
Put $P_0=x/2-u_0^2/4=s(1-s)/2$ and
$S=-\mathcal B_\varepsilon[\B(\varepsilon\partial_x)s]$.
Direct summation of \eqref{p:eq:symbols} gives
\begin{equation}\label{p:eq:source}
 S(\xi,x)=\frac1{2\pi s}\sum_{k\ge1}\frac1k
 \left[\left(1-\frac{\xi}{\pi ks^2}\right)^{-1/2}
       -\left(1+\frac{\xi}{\pi ks^2}\right)^{-1/2}\right].
\end{equation}
In particular, $S$ is holomorphic near $|\xi|=A,x=0$.
The first equation and its first two $\Tt_0$-transforms are
\begin{equation}\label{p:eq:Borel-first}
\begin{aligned}
 (\B(\Tt_0)-s)V_0&=-S-\tfrac12f*f,\\
 (\B(\Tt_0)-s)V_1&=-\Tt_0S+s_xJ_0f-f*V_1,\\
 (\B(\Tt_0)-s)V_2&=-\Tt_0^2S+2s_xJ_0V_1+s_{xx}J_0^2f
                         -f*V_2-V_1*V_1.
\end{aligned}
\end{equation}
Here $\Tt_0(f*f)=2f*V_1$.
To use \eqref{p:eq:second}, put $D_\varepsilon=\varepsilon\partial_x$,
multiply the equation by $24\varepsilon$ and subtract its genus-zero
terms of order $\varepsilon$. We obtain
\[
\begin{aligned}
 D_\varepsilon^3q
 ={}&24\varepsilon^2q_\varepsilon+24P_0D_\varepsilon q
       -12\varepsilon q/s-\varepsilon^3 u_0'''\\
    &-6\varepsilon u_0'q^2-12u_0qD_\varepsilon q-6q^2D_\varepsilon q ,
\end{aligned}
\]
where $1+u_0u_0'=1/s$. Since $\varepsilon^2\partial_\varepsilon$
becomes multiplication by $\xi$, the Borel transform gives
\begin{equation}\label{p:eq:V3}
\begin{aligned}
 V_3={}&24\xi V_0+24P_0V_1-\frac{12}{s}J_0V_0
        -\frac12u_0'''\xi^2\\
 &-6u_0'J_0(f*f)-12u_0f*V_1-6f*f*V_1.
\end{aligned}
\end{equation}
Consequently the principal matrix for $\V=(V_0,V_1,V_2)^t$ is
\begin{equation}\label{p:eq:principal-matrix}
 C(\xi,x)=\begin{pmatrix}0&1&0\\0&0&1\\24\xi&24P_0&0\end{pmatrix}.
\end{equation}
These calculations give coefficientwise identities. The finite products
and convolutions converge normally on compact subsets of the core.
For the infinite series $\B(\Tt_0)$ we give the convergence argument
below, keeping track of the parameter disc needed near $|\xi|=A$.

\subsubsection{Splitting the known past}
Fix $|\xi_0|=A$ and take $c=(1-\delta/A)\xi_0$, with $\delta>0$ small.
The base point $c$ is independent of $x$. Let
\[
 J_cF=\int_c^\xi F(\eta,x)\dd\eta,\qquad \Tt=J_c\partial_x,
 \qquad\sigma(\eta)=\frac{1-(|\eta|/A)^{4/5}}2.
\]
Thus $|x|<\sigma(\eta)$ is the parameter disc provided by the core at
$\eta$. The radii of convergence satisfy
\begin{equation}\label{p:eq:margin}
 \sigma(\eta)\ge\frac{2}{5A}(A-|\eta|),\qquad
 \pi<\frac{5A}{2}=\frac{5\pi^3}{48}<2\pi.
\end{equation}
The upper bound on $5A/2$ allows us to sum the symbols. The lower
bound will keep the moving cuts outside the core in
Proposition~\ref{p:prop:Delta}.
For $|\eta|\le|\xi|<A$ the difference
$\sigma(\eta)-\sigma(\xi)$ is at least $2(|\xi|-|\eta|)/(5A)$,
by integration of the radial derivative.

For a compact subset of $\Omega_A$ choose $d_0>0$ smaller than the
minimum of $\sigma(\xi)-|x|$ there. On the radial segment
$\eta\in[0,\xi]$ the $x$-Cauchy circles of radius
$d(\eta)=d_0+2|\xi-\eta|/(5A)$ stay in a compact subset of the core.
For any core function $V$, $m\ge1$, we have
\[
 \Tt_0^mV=\frac{1}{(m-1)!}
 \int_0^\xi(\xi-\eta)^{m-1}\partial_x^m V(\eta,x)\dd\eta.
\]
Cauchy's estimate gives $|\Tt_0^m V|\le C m (5A/2)^{m-1}$ uniformly
on our compact set. This proves normal convergence of $\B(\Tt_0)V$
and $\mathscr S(\Tt_0)V$ throughout the core. In particular,
\eqref{p:eq:Borel-first} and \eqref{p:eq:V3} hold there.

For two core germs $a,b$, define
\begin{equation}\label{p:eq:G2}
 G_2[a,b](\xi,x)=\int_{\xi-c}^{c}a(\eta,x)b(\xi-\eta,x)\dd\eta.
\end{equation}
Then
\begin{equation}\label{p:eq:split-two}
 (a*b)(\xi)=G_2[a,b](\xi)
 +\int_c^\xi\{a(\eta)b(\xi-\eta)+b(\eta)a(\xi-\eta)\}\dd\eta.
\end{equation}
To prove the identity on a core neighbourhood of $c$, take
$|\xi-c|<\delta/3$ and shrink the $x$-disc so that the bounds
$|\eta|<|c|+2\delta/3$ and $|\xi-\eta|<|c|+2\delta/3$ put the two
arguments in the core. The intersection of the two discs in $\eta$
is convex.
The original segment and the broken path
$0\to\xi-c\to c\to\xi$ lie in this intersection, so Cauchy's theorem
gives the identity. Each term subsequently continues by its displayed
integral formula.

Take the segment from $\xi-c$ to $c$ in \eqref{p:eq:G2}.
If $|\xi-c|<r_{\rm past}<|c|$, both arguments lie on this segment and
have modulus at most $|c|$. Thus $G_2$ is holomorphic for
$|x|<\sigma(c)$. In each remaining integral in \eqref{p:eq:split-two},
the factor at $\xi-\eta$ is a germ near $0$.

The corresponding triple-convolution identity is
\begin{equation}\label{p:eq:split-three}
\begin{aligned}
 a_1*a_2*a_3={}&G_3+
 \int_c^\xi\bigl[(a_2*a_3)(\xi-\eta)a_1(\eta)\\
 &\qquad +(a_1*a_3)(\xi-\eta)a_2(\eta)
          +(a_1*a_2)(\xi-\eta)a_3(\eta)\bigr]\dd\eta,
\end{aligned}
\end{equation}
where
\[
 G_3=G_2[a_1*a_2,a_3](\xi)
       +\int_c^\xi a_3(\xi-\eta)G_2[a_1,a_2](\eta)\dd\eta.
\]
Apply \eqref{p:eq:split-two} twice and interchange the two endpoint
integrals to obtain \eqref{p:eq:split-three}. All terms in $G_3$ depend
only on core values. In particular, the unknown functions occur linearly
in both endpoint formulas.

Since $\Tt V_j=V_{j+1}-V_{j+1}(c,x)$, equation~\eqref{p:eq:V3} becomes
\begin{equation}\label{p:eq:finite-system}
 \Tt\V=C\V+K\V+F.
\end{equation}
Here a kernel acts by
$(KV)(\xi,x)=\int_c^\xi K(\xi,\eta,x)V(\eta,x)\dd\eta$.
To make the required analytic domains explicit, put
$\rho=\xi-\eta$ and suppress $x$ in the kernel entries. The first two
rows of $K$ vanish, and its third row is
\begin{equation*}
\begin{aligned}
 K_{31}&=-\frac{12}{s}-12u_0'J_0f(\rho)
                   -12u_0V_1(\rho)-12(f*V_1)(\rho),\\
 K_{32}&=-12u_0f(\rho)-6(f*f)(\rho),\qquad K_{33}=0.
\end{aligned}
\end{equation*}
The first two entries of $F$ are $-V_1(c,x)$ and $-V_2(c,x)$, and
\begin{equation*}
\begin{aligned}
 F_3={}&-V_3(c,x)-\frac{12}{s}(J_0f)(c,x)
             -\frac12u_0'''\xi^2\\
 &-6u_0'\bigl((J_0(f*f))(c,x)+J_cG_2[f,f]\bigr)\\
 &-12u_0G_2[f,V_1]-6G_3[f,f,V_1].
\end{aligned}
\end{equation*}
For example, the double endpoint integral in $J_0(f*f)$ has kernel
$2J_0f(\rho,x)$, which accounts for the second term of $K_{31}$.
The kernel entries depend only on $\rho$ and $x$ and are analytic
near $(0,0)$. Their $t$- and $x$-radii, with $t=\eta-c$, can therefore
be chosen independently of $\delta$. The source is holomorphic for
$|\xi-c|<r_{\rm past}$ and $|x|<\sigma(c)$, with
$r_{\rm past}$ fixed independently of small $\delta$.

\subsubsection{The infinite symbol and its past}
For each $V_j$ we have on a core neighbourhood of $(c,0)$
\begin{equation}\label{p:eq:past}
\begin{aligned}
 &[\B(\Tt_0)-\B(\Tt)]V_j\\
 &=\frac1{2\pi}\sum_{k\ge1}\frac1k\int_0^c
 \left[\partial_xV_j\left(\eta,x+\frac{\xi-\eta}{2\pi k}\right)
       -\partial_xV_j\left(\eta,x-\frac{\xi-\eta}{2\pi k}\right)\right]\dd\eta.
\end{aligned}
\end{equation}
After expansion of the shifts and summation over $k$, the term of
degree $2\ell-1$ in $\xi-\eta$ contributes
$b_\ell(J_0^{2\ell}-J_c^{2\ell})\partial_x^{2\ell}V_j$.
To continue the right-hand side across the circle, take
$r=(1+\epsilon)\delta$. For $|\xi-c|<r$ and
$\eta\in[0,c]$,
$|\xi-\eta|\le A-|\eta|+\epsilon\delta$.
Choose $\epsilon>0$ so small that
$(1+\epsilon)5A/(2(1-\epsilon))<2\pi$. As $A-|\eta|\ge\delta$, all shifts lie inside the Cauchy discs
$|x'|<\sigma(\eta)$ whenever
\[
 |x|<\delta\left(\frac{2}{5A}-\frac{1+\epsilon}{2\pi}\right).
\]
The difference in brackets is $O(k^{-1})$ on compact subsets.
The series therefore continues the past term from a core overlap
to $|\xi-c|<r$.

It follows from \eqref{p:eq:Borel-first} that
\begin{equation}\label{p:eq:infinite-system}
 [\B(\Tt)-s]\V=L\V+G.
\end{equation}
The endpoint formulas give the kernel
\begin{equation*}
 L(\xi,\eta,x)=
 \begin{pmatrix}
 -f(\rho)&0&0\\
 s_x-V_1(\rho)&-f(\rho)&0\\
 s_{xx}\rho-V_2(\rho)&2s_x-2V_1(\rho)&-f(\rho)
 \end{pmatrix},\qquad \rho=\xi-\eta.
\end{equation*}
Its fixed kernel radii follow as for $K$. The source $G$ consists of
the known-past expressions in \eqref{p:eq:past}, the analytic source
$S$ and its first two $\Tt_0$-transforms, the middle integrals $G_2$,
and the values of the primitives at $c$. Thus $G$ is analytic near
$(\xi_0,0)$. Its parameter disc may be smaller than that of $F$.
The iteration below acts only on $F$ in \eqref{p:eq:finite-system}.

\subsection{Local analytic functional calculus}\label{p:sec:calculus}

Our aim is to turn \eqref{p:eq:infinite-system} into an integral
equation with analytic coefficients. To do so we use
\eqref{p:eq:finite-system} to eliminate every occurrence of $\Tt$ on
the left. Each parameter derivative that falls on the kernel comes
with a primitive in the difference variable. Taking a short radius
in that variable makes the combined operation small.

\subsubsection{Coefficient spaces}
Fix $0<r\le R$ and $0<S_0\le S$. For a matrix-valued kernel
$K(\rho,t,x)=\sum K_{ijn}\rho^it^jx^n$, let
\begin{equation}\label{p:eq:kernel-norm}
 \|K\|_{r,R,S}
 =\sum_{i,j,n\ge0}\|K_{ijn}\|
    \frac{i!j!n!}{(i+j+n)!}\,r^{i+1}R^jS^n.
\end{equation}
For a vector-valued source $F(z,x)=\sum F_{in}z^ix^n$, where $z=\xi-c$,
let
\begin{equation*}
 \|F\|_{r,S_0}
 =\sum_{i,n\ge0}\|F_{in}\|\frac{i!n!}{(i+n)!}\,r^iS_0^n.
\end{equation*}
For matrices we use the operator norm induced by the maximum norm on
$\C^3$, in the chosen basis. Weighted absolute
summability defines Banach spaces, denoted $\mathcal K_{r,R,S}$ and
$\mathcal X_{r,S_0}$, respectively.

These spaces consist of ordinary analytic functions on the domains
\begin{equation*}
 \frac{|\rho|}{r}+\frac{|t|}{R}+\frac{|x|}{S}<1,
 \qquad
 \frac{|z|}{r}+\frac{|x|}{S_0}<1.
\end{equation*}
To see this, the multinomial theorem bounds
$\binom{i+j+n}{i,j,n}a^ib^jc^n$ by $(a+b+c)^{i+j+n}$.
Apply this with $a=|\rho|/r$, $b=|t|/R$, $c=|x|/S$.
Evaluation and all fixed derivatives are continuous on smaller domains.
For an endpoint $z$, every segment point
$(\rho,t)=((1-\theta)z,\theta z)$, $0\le\theta\le1$, lies in the kernel
domain whenever $|z|/r+|x|/S<1$. Thus the integral operators are defined on
the required segments.

\begin{lemma}\label{p:lem:kernel-estimates}
Volterra composition and the action on a source satisfy
\begin{equation}\label{p:eq:kernel-products}
 \|K_1K_2\|_{r,R,S}\le\|K_1\|_{r,R,S}\|K_2\|_{r,R,S},\qquad
 \|KF\|_{r,S_0}\le\|K\|_{r,R,S}\|F\|_{r,S_0}.
\end{equation}
If $\mathcal J_\rho$ is the primitive in $\rho$ with zero constant, then
\begin{equation*}
 \|\mathcal J_\rho\partial_tK\|\le\frac rR\|K\|,
 \qquad
 \|\mathcal J_\rho\partial_xK\|\le\frac rS\|K\|,
 \qquad
 \|\Tt F\|\le\frac r{S_0}\|F\|.
\end{equation*}
Multiplication by a function analytic on a larger polydisc is bounded by
its ordinary absolute coefficient norm on that polydisc.
\end{lemma}
\begin{proof}
We first check the domain of composition. Put
$H(\rho,t,x)=|\rho|/r+|t|/R+|x|/S$. A subsegment of the original
segment has arguments $(\theta\rho,t+\alpha\rho,x)$ with
$\alpha,\theta\ge0$ and $\alpha+\theta\le1$. Since $r\le R$,
\[
 H(\theta\rho,t+\alpha\rho,x)
 \le H(\rho,t,x)-(1-\theta-\alpha r/R)\frac{|\rho|}{r}
 \le H(\rho,t,x).
\]
In particular, at $v=s\rho$, $0\le s\le1$, both
$(\rho-v,t+v,x)$ and $(v,t,x)$ remain in the kernel domain.
The same bound holds at every depth of iteration. On compact
subsets the coefficient series of each kernel therefore converges
normally along all these subsegments. Polynomial truncations are dense in the coefficient
norms, so the bounds below extend by continuity and the products
agree with the segment integrals.

For two monomials the composition integral in the Borel variables is
\[
 \int_0^\rho(\rho-v)^i(t+v)^jv^at^b\dd v
 =\sum_{\ell=0}^j\binom j\ell
 \frac{i!(a+\ell)!}{(i+a+\ell+1)!}
 \rho^{i+a+\ell+1}t^{j+b-\ell}.
\]
Suppose their $x$-degrees are $n,m$, and put $D=i+j+n$, $E=a+b+m$.
After division by the product of the input weights, summation gives the
upper bound
\[
 \frac{D!E!}{(D+E+1)!}
 \binom{n+m}{n}\binom{a+b+j+1}{j}\le\frac1{E+1}\le1.
\]
Here the radius ratio is $(r/R)^\ell\le1$, and we used
\[
 \sum_{\ell=0}^j\binom{a+\ell}{\ell}
                  \binom{j+b-\ell}{j-\ell}
 =\binom{a+b+j+1}{j}.
\]
For the last inequality, the product of the two binomial coefficients is
one term of the Vandermonde sum for
$\binom{j+n+E+1}{j+n}$, which is at most
$\binom{D+E+1}{D}$.

For the action of $\rho^it^jx^n$ on $t^ax^b$, the integral coefficient is
$i!(j+a)!/(i+j+a+1)!$. Dividing by the input weights leaves at most
\[
 \frac{(i+j+n)!(a+b)!}{(i+j+n+a+b+1)!}
 \binom{j+a}{j}\binom{n+b}{n}\le1.
\]
The additional radius ratios are $(r/R)^j(S_0/S)^n\le1$.
This proves \eqref{p:eq:kernel-products}.

The operator $\mathcal J_\rho\partial_t$ sends a monomial to
$j\rho^{i+1}t^{j-1}x^n/(i+1)$. Substitution in
\eqref{p:eq:kernel-norm} cancels the factorials exactly and leaves $r/R$.
The other two estimates are identical. Finally, inverse multinomial
weights are submultiplicative under multiplication of monomials.
For a left multiplier $a(\xi,x)$, expand $a(c+\rho+t,x)$ and sum its
ordinary coefficients at radii $r+R,S$. A right multiplier uses
$a(c+t,x)$ at radii $R,S$. The source version uses radii $r,S_0$.
In particular, the integral operator with kernel $a(c+t,x)$ has
kernel norm bounded by $r$ times this ordinary coefficient norm.
\end{proof}

\subsubsection{Commutation with a Volterra primitive}
Here $J_ca$ denotes the integral operator with kernel $a(\eta,x)$.

\begin{lemma}\label{p:lem:commutation}
With $c$ fixed, one has
\begin{align*}
 \Tt(aV)&=a\Tt V+J_ca_xV-J_ca_\xi\Tt V,
 \\
 \Tt(KV)&=(\mathcal J_\rho\partial_xK)V
       +(K-\mathcal J_\rho\partial_tK)\Tt V.
\end{align*}
\end{lemma}
\begin{proof}
Integrate $\partial_\xi(a\Tt V)=a_\xi\Tt V+aV_x$ to obtain the first
formula. For the second, interchange the outer primitive and the kernel
integral. The resulting kernel is $\mathcal J_\rho K$. Replace $V_x$
by $\partial_\eta(\Tt V)$ and integrate by parts. The upper boundary
term vanishes because $\mathcal J_\rho K$ is zero at $\rho=0$. The lower
one vanishes because $\Tt V(c,x)=0$. Since
$\partial_\eta=-\partial_\rho+\partial_t$, the remaining kernel is
$K-\mathcal J_\rho\partial_tK$.
\end{proof}

\begin{proposition}\label{p:prop:calculus}
Fix $0<R<R_1$, $0<S<S_1$, $0<b,b_0<R_*$ and $C_K>0$.
For $0<r\le R$ allow $c$ and $0<S_0\le S$ to vary with $r$.
Suppose $V$ is holomorphic near $(c,0)$ in the core and satisfies
$\Tt V=CV+KV+F$ there. Assume that $C$ is analytic on the polydisc
of radii $R_1,S_1$ about $(c,0)$. In one constant basis, independent
of $r$, assume that its ordinary absolute coefficient norm on this
polydisc is at most $b$ and that
\[
 \|K\|_{r,R,S}\le C_Kr,\qquad
 r/S_0\le b_0,\qquad F\in\mathcal X_{r,S_0}.
\]
For all sufficiently small $r$, with threshold depending only on the
fixed constants, every $F_*$ holomorphic on $|z|<R_*$ admits
the reduction
\begin{equation}\label{p:eq:functional-reduction}
 F_*(\Tt)V=F_*(C)V+K_*V+G_*.
\end{equation}
The kernel and source on the right are absolutely convergent sums
in $\mathcal K_{r,R,S}$ and $\mathcal X_{r,S_0}$, respectively.
The identity holds on a core neighbourhood of $c$.
\end{proposition}
\begin{proof}
Write
$\Tt^mV=C^mV+K_mV+F_m$, starting with $K_0=F_0=0$, and set
$H_m=K_m-\mathcal J_\rho\partial_tK_m$.
Lemma~\ref{p:lem:commutation} gives the exact recursions
\begin{equation}\label{p:eq:kernel-recursion}
\begin{aligned}
 K_{m+1}={}&C^mK+J_c(C^m)_x-J_c(C^m)_\xi C
       -J_c(C^m)_\xi K\\
 &+\mathcal J_\rho\partial_xK_m+H_mC+H_mK,\\
 F_{m+1}={}&C^mF-J_c(C^m)_\xi F+H_mF+\Tt F_m.
\end{aligned}
\end{equation}
Choose $b<b_1<R_*$ and take $r<(R_1-R)/2$.
On a slightly smaller fixed coefficient polydisc containing
the one of radii $r+R,S$,
submultiplicativity and Cauchy estimates give
\[
 \|C^m\|+\|(C^m)_x\|+\|(C^m)_\xi\|\le Cb_1^m.
\]
The enlargement from $b$ to $b_1$ absorbs the polynomial factor in $m$
introduced by differentiation. Using Lemma~\ref{p:lem:kernel-estimates},
\begin{equation*}
\begin{aligned}
 \|K_{m+1}\|&\le
 \left[(1+r/R)(b_1+\|K\|)+r/S\right]\|K_m\|+Crb_1^m,\\
 \|F_{m+1}\|&\le(r/S_0)\|F_m\|
                  +C(b_1^m+\|K_m\|)\|F\|.
\end{aligned}
\end{equation*}
Choose $\max\{b_1,b_0\}<\gamma<R_*$ and shrink $r$ so that the
bracket in the first line is at most $\gamma$. Iteration gives
$\|K_m\|\le Cr(\gamma^m-b_1^m)/(\gamma-b_1)$. Substituting this
bound in the second line and using $r/S_0\le b_0<\gamma$ gives
\begin{equation*}
 \|K_m\|\le C_\gamma r\gamma^m,\qquad
 \|F_m\|\le C_\gamma\|F\|\gamma^m.
\end{equation*}
Here $C_\gamma$ is independent of $r$ and $\|F\|$ need only be finite
for the chosen $r$.
For $\gamma<\rho_*<R_*$, the Taylor coefficients of $F_*$ are bounded by
$C_{\rho_*}\rho_*^{-m}$. Hence the kernel and source sums in
\eqref{p:eq:functional-reduction} converge absolutely in the stated Banach
spaces. The matrix sum is $F_*(C)$.
For each Taylor polynomial the reduction follows from the recursion.
Near $c$, choose a parameter Cauchy radius $d>0$ on which $V$ is bounded
along the integration segments. Cauchy's inequality and $m$ successive
primitives give $\|\Tt^mV(\xi,x)\|\le C(|\xi-c|/d)^m$. Thus the
differential series converges to the right-hand side on a core
neighbourhood of $c$. The integral expression then continues the
germ along any piecewise smooth path from $c$ on which $V$ continues,
provided $F_*(C)$ and $G_*$ are holomorphic along the path and
$K_*(\xi,\eta,x)$ is holomorphic for all points $\eta$ preceding
or equal to $\xi$ on it.
\end{proof}

\subsubsection{From the core to a disc across the circle}
We choose the coefficient radii, sum the symbol, and only then fix
the disc in $x$ on which the resulting integral equation will be used.

\smallskip
\noindent\emph{Coefficient radii.}
At $(\xi_0,0)$, the eigenvalues of \eqref{p:eq:principal-matrix} are the
three roots of $p^3=24\xi_0$. They are distinct and have modulus $\pi$.
Choose the eigenvectors at $(\xi_0,0)$ as a constant basis. In this
basis the matrix at $(\xi_0,0)$ has operator norm $\pi$. On a
sufficiently small fixed polydisc the sum of the norms of the
nonconstant coefficients, weighted by the corresponding powers of
the radii, is less than $\pi/2$. The ordinary absolute coefficient
norm is then less than $3\pi/2$, within the symbol radius $2\pi$.
By taking smaller fixed radii $R_1,S_1$ we keep this bound on the
polydisc centred at $(c,0)$ for every sufficiently small $\delta$.
Fix $R<R_1$, $S<S_1$ small enough that the kernel in
\eqref{p:eq:finite-system} has norm $O(r)$, as follows from its
analyticity on a fixed polydisc.

\smallskip
\noindent\emph{Summation.}
With $\epsilon$ fixed as in the estimate of \eqref{p:eq:past}, put
\begin{equation*}
 r=(1+\epsilon)\delta,
 \qquad S_0=(1-\epsilon)\sigma(c).
\end{equation*}
The holomorphy statement following \eqref{p:eq:finite-system} shows that its
source norm is finite. Moreover,
\[
 \lim_{\delta\to0}\frac r{S_0}
 =\frac{1+\epsilon}{1-\epsilon}\frac{5A}{2}<2\pi
\]
by the choice of $\epsilon$. Hence Proposition~\ref{p:prop:calculus}
applies with $b=3\pi/2$ and some fixed $b_0<2\pi$ for all sufficiently
small $\delta$. Only $F$ of \eqref{p:eq:finite-system} is differentiated
in \eqref{p:eq:kernel-recursion}. The source $G$ of
\eqref{p:eq:infinite-system} may therefore be restricted to a smaller
parameter disc after the summation.

Taking $F_*=\B$ and $R_*=2\pi$ in
Proposition~\ref{p:prop:calculus}, equation~\eqref{p:eq:infinite-system}
becomes
\begin{equation}\label{p:eq:matrix-Volterra}
 M(\xi,x)\V=\widetilde K\V+\widetilde F,
 \qquad M=\B(C)-sI.
\end{equation}
The kernel here is $L-K_*$ and the source is $G-G_*$, in the
notation of~\eqref{p:eq:functional-reduction}.

\smallskip
\noindent\emph{A disc across the circle.}
To work on such a disc we move the lower
limit of integration into that disc. We absorb the fixed segment from the
old base point to the new one into the known source, as in
Figure~\ref{p:fig:borel-domains}(a).
Write $\omega=\xi_0$ and keep $r=(1+\epsilon)\delta$. Decrease $\delta$
and then choose $h>0$ so that
\[
 h<\delta/4,\qquad
 \frac{\delta+2h}{r}+\frac{\delta+h}{R}<1.
\]
For instance, $h=\epsilon\delta/8$ works for small $\delta$, as
does any smaller positive $h$. Set $a_\omega=(1-h/(2A))\omega$ and $U_\omega=\{\xi:|\xi-\omega|<h\}$.
The segment $[c,a_\omega]$ is compactly contained in $|\xi|<A$.
There is a parameter radius $\tau_\omega>0$ on which the whole segment
lies in the core. Decrease it so that
\[
 \frac{\delta+2h}{r}+\frac{\delta+h}{R}+\frac{\tau_\omega}{S}<1,
 \qquad
 \frac{\delta+h}{r}+\frac{\tau_\omega}{S_0}<1,
 \qquad
 \tau_\omega+\frac{(1+\epsilon)\delta}{2\pi}<\frac{2\delta}{5A}.
\]
The last inequality is possible by \eqref{p:eq:margin} for the chosen
small $\epsilon$. For $\xi\in U_\omega$ and
$\eta\in[c,a_\omega]\cup U_\omega$ the first bound puts
$(\xi-\eta,\eta-c,x)$ in the kernel domain. The second bound puts
$(\xi-c,x)$ in the summed source domain. For the remaining source $G$,
if $u\in[0,c]$, then
$|\xi-u|\le A-|u|+\epsilon\delta$.
The third bound and $A-|u|\ge\delta$ put all shifted arguments in
\eqref{p:eq:past} strictly in the core. The middle integrals are
holomorphic there by \eqref{p:eq:G2} and \eqref{p:eq:split-three},
since we take $\delta+h<r_{\rm past}$.
Thus the integral over $[c,a_\omega]$ can be included in the source.
The resulting equation based at $a_\omega$ has a jointly holomorphic
source on $U_\omega$ and kernel on $U_\omega\times U_\omega$, for
$|x|<\tau_\omega$. It agrees with the core equation near $a_\omega$.
Indeed, the bounds just obtained also hold as $\xi$ runs along
$[c,a_\omega]$ and $\eta$ runs from $c$ to $\xi$ on that segment.
Hence the identity near $c$ continues along the segment. For $\xi$
near $a_\omega$ the two paths from $c$ to $\xi$ are homotopic in a
small core neighbourhood of the segment, with the kernel analytic
throughout the deformation. The radii and integration paths chosen
here are independent of $g$ and of the order of coefficient transfer.

The order of choices is useful here. We first fix the local
analytic radii $R,S$, then choose $\delta$ and hence $c,r,S_0$
so that $r/S_0$ stays strictly below $2\pi$. Finally we choose
$h$ and then $\tau_\omega$ for each patch. Passing to a finite
cover later will shrink the parameter disc only finitely many times,
before any truncation order is prescribed.

\begin{figure}[tbp]
\centering
\begingroup
\setlength{\unitlength}{1pt}%
\footnotesize
\begin{picture}(166,112)
\linethickness{0.45pt}
\qbezier(122.8,23)(129.2,64)(122.8,105)
\put(106,98){\makebox(0,0)[r]{$|\xi|=A$}}
\qbezier(109,97)(117,97)(123.3,97)
\put(126,64){\circle{36}}
\put(145,85){\makebox(0,0)[l]{$U_\omega$}}
\put(69,80){\makebox(0,0){$|\xi|<A$}}
\linethickness{1.05pt}
\put(38,64){\line(1,0){79}}
\linethickness{0.45pt}
\qbezier(117,64)(126.5,67.5)(136,71)
\put(38,64){\circle*{3}}
\put(117,64){\circle*{3}}
\put(126,64){\circle*{3}}
\put(136,71){\circle*{3}}
\put(38,54){\makebox(0,0){$c$}}
\put(116,55){\makebox(0,0){$a_\omega$}}
\put(130,57){\makebox(0,0){$\omega$}}
\qbezier(138,71)(141,71)(145,71)
\put(147,71){\makebox(0,0)[l]{$\xi$}}
\put(81,7){\makebox(0,0){(a) A patch at $x=0$}}
\end{picture}
\hspace{12pt}%
\begin{picture}(166,112)
\linethickness{0.55pt}
\qbezier(125.4,70.9)(123.2,84.8)(113.4,94.4)
\qbezier(113.4,94.4)(100.8,107)(83,107)
\qbezier(83,107)(65.2,107)(52.6,94.4)
\qbezier(52.6,94.4)(42.8,84.8)(40.6,70.9)
\qbezier(40.6,70.9)(46.3,67.45)(50.63,64.83)
\qbezier(50.63,63.17)(46.3,60.55)(40.6,57.1)
\qbezier(40.6,57.1)(42.8,43.2)(52.6,33.6)
\qbezier(52.6,33.6)(65.2,21)(83,21)
\qbezier(83,21)(100.8,21)(113.4,33.6)
\qbezier(113.4,33.6)(123.2,43.2)(125.4,57.1)
\qbezier(125.4,57.1)(119.7,60.55)(115.37,63.17)
\qbezier(115.37,64.83)(119.7,67.45)(125.4,70.9)
\put(52,64){\circle{3.2}}
\put(114,64){\circle{3.2}}
\put(57,55){\makebox(0,0){$-1$}}
\put(110,55){\makebox(0,0){$1$}}
\put(83,78){\makebox(0,0){$\Delta_{\eta,\varphi}$}}
\put(111,102){\makebox(0,0)[l]{$|\zeta|=1+\eta$}}
\put(83,7){\makebox(0,0){(b) The $\zeta=\xi/\cA(x)$ plane}}
\end{picture}
\endgroup
\caption{In (a) the heavy segment $[c,a_\omega]$ belongs to the core.
For $\xi\in U_\omega$, the remaining integration runs from $a_\omega$
to $\xi$ inside the patch. In (b) the domain in
Proposition~\ref{p:prop:Delta} is the interior of the circle with the
two closed outward sectors of half-angle $\varphi$ removed. Their
vertices at $\zeta=\pm1$ are excluded.}
\label{p:fig:borel-domains}
\end{figure}

\smallskip
\noindent\emph{Taylor approximation on the patch.}
Proposition~\ref{p:prop:calculus} gives convergence of the kernels
and sources of the Taylor polynomials after local reduction.
On the core overlap the difference of powers for $m\ge1$ is
\begin{equation}\label{p:eq:power-past}
 (\Tt_0^m-\Tt^m)V(\xi,x)
 =\frac1{(m-1)!}\int_0^c
   (\xi-\eta)^{m-1}\partial_x^mV(\eta,x)\dd\eta.
\end{equation}
The right-hand side continues this difference to the patch.
For $|x|\le\tau_\omega$ use Cauchy circles centred at $x$ with
radii $d(\eta)=(1-\theta)(\sigma(\eta)-\tau_\omega)$.
Indeed, for $\xi\in\overline U_\omega$ and $\eta\in[0,c]$ we have
$|\xi-\eta|\le A-|\eta|+\epsilon\delta$. By \eqref{p:eq:margin}
and the strict bound on $\tau_\omega+(1+\epsilon)\delta/(2\pi)$,
the ratio $|\xi-\eta|/(\sigma(\eta)-\tau_\omega)$ is uniformly
less than $2\pi$. Hence for sufficiently small $\theta>0$,
\[
 \sup_{\eta\in[0,c]}
 \frac{|\xi-\eta|}{d(\eta)}<\gamma_{\rm p}<2\pi.
\]
The graph of these Cauchy circles is compact in the core, since $c$ is
fixed. Cauchy's formula bounds \eqref{p:eq:power-past} by
$C m\gamma_{\rm p}^{m-1}$. Thus Taylor polynomials of $\B$ and
$\mathscr S$ converge normally also in their past parts. This observation
will justify taking local variations of the infinite symbols.
More precisely, on a compact family of continued paths of bounded
length in the patch, on which $\V$ is bounded, the reduced expressions
for these polynomials converge uniformly. The error is bounded by
the uniform errors of the matrix, source and past terms, with the
matrix error multiplied by $\sup\|\V\|$, plus the kernel error times
the length bound and $\sup\|\V\|$.

\section{The first singularities and the Hodge polynomial}
\label{sec:singularities}

Two local quantities determine the exponent at a simple zero of the
matrix in \eqref{p:eq:matrix-Volterra}. They are the slope of the
vanishing eigenvalue and the diagonal value of the kernel in the same
eigendirection. In our equations the second is exactly half the first.
This ratio gives a square-root singularity throughout a complex
parameter disc. Integration and coefficient extraction will then
give the expansion of $P_g$ near~$1$.

\subsection{The characteristic curve}
At $x=0$ and $|\xi|=A$, the three eigenvalues of $C$ satisfy
$p^3=24\xi$ and have modulus $\pi$. The equation $\B(p)=1$ on this
circle has just the two roots $p=\pm\pi$. Thus $M$ is invertible
except at $\xi=\pm A$, where a single eigenvalue vanishes. At each other point $\omega$ on the
circle choose $h$ in the preceding construction small enough that $M$
is invertible on the closed patch, first at $x=0$ and then on a smaller
parameter disc. After multiplication by $M^{-1}$, integrate along
$[a_\omega,\xi]$ in $U_\omega$. The $m$th iterated kernel is bounded
by $C^m\ell^{m-1}/(m-1)!$ on each compact subdisc containing the base,
where $\ell$ bounds the segment lengths. The resolvent therefore
continues the core solution through $\omega$, jointly with $x$.

Near the positive endpoint define
\begin{equation*}
 \B(p(x))=s(x),\quad p(0)=\pi,
 \qquad
 \cA(x)=\frac{p(x)^3}{24}-P_0(x)p(x).
\end{equation*}
The root is analytic because $\B'(\pi)=\pi/4\ne0$.
Differentiating the cotangent gives, on this curve,
\begin{equation}\label{p:eq:characteristic-identities}
 p\B'(p)=s^2-s+\frac{p^2}{4},\qquad
 D_c:=\frac{p^2}{8}-P_0=\frac p2\B'(p),\qquad
 p'(x)=-\frac1{s\B'(p)}.
\end{equation}
Since $P_0'=1-1/(2s)$, it follows that
\begin{equation}\label{p:eq:action-derivative}
 \cA_x=-p,\qquad \cA(0)=A.
\end{equation}
As $\B$ is even and the characteristic equation
$\xi=p^3/24-P_0p$ is odd in $p$, the other branch is $-\cA(x)$.

\subsection{The diagonal kernel}
The fixed segment absorbed into the source does not affect the
diagonal of any kernel. We may thus compute it in the equations
based at $c$. Write $O(J_c^2)$ for the action on $\V$ of an analytic
kernel vanishing on $\xi=\eta$.
Equations~\eqref{p:eq:Borel-first} and \eqref{p:eq:V3} give
\begin{equation*}
\begin{aligned}
 \Tt\V&=C\V+J_cD\V+\text{an analytic source}+O(J_c^2),\\
 [\B(\Tt)-s]\V&=J_cH\V+\text{an analytic source}+O(J_c^2),\\
 D&=\begin{pmatrix}0&0&0\\0&0&0\\-12/s&0&0\end{pmatrix},
 \qquad H=\begin{pmatrix}0&0&0\\s_x&0&0\\0&2s_x&0\end{pmatrix}.
\end{aligned}
\end{equation*}
The convolution terms have zero diagonal, since $V_j(0,x)=0$ for
$j=0,1,2$ and every primitive based at zero vanishes there.

Temporarily let $p=p(\xi,x)$ be the eigenvalue of $C$ near $\pi$.
Choose right and left eigenvectors
\begin{equation*}
 r_p=(1,p,p^2)^t,
 \qquad
 \ell_p^t=\frac{(p^2-24P_0,p,1)}{24D_c},
 \qquad \ell_p^tr_p=1.
\end{equation*}
Here $D_c=p^2/8-P_0$ also off the characteristic curve.
Differentiating $\xi=p^3/24-P_0p$ first at fixed $x$ and then
at fixed $\xi$ gives
\[
 p_\xi=\frac1{D_c},\qquad p_x|_\xi=\frac{P_0'p}{D_c}.
\]

\begin{lemma}\label{p:lem:diagonal-calculus}
If $D_{\B}$ is the diagonal value of the kernel in the reduction of
$\B(\Tt)$, then
\begin{equation}\label{p:eq:diagonal-calculus}
 \ell_p^tD_{\B}r_p
 =\B'(p)\ell_p^tDr_p
   +\frac12\B''(p)(p_x|_\xi-p\,p_\xi).
\end{equation}
\end{lemma}
\begin{proof}
Let $D_m$ denote the diagonal of $K_m$.
All primitives in $\rho$ and all products of two Volterra operators
have zero kernel on the diagonal. Thus \eqref{p:eq:kernel-recursion}
gives
\[
 D_{m+1}=C^mD+(C^m)_x-(C^m)_\xi C+D_mC,\qquad D_0=0.
\]
Since $\ell_p^t(C^m)_\bullet r_p=mp^{m-1}p_\bullet$, induction gives
\[
 \ell_p^tD_mr_p
 =mp^{m-1}\ell_p^tDr_p
 +\frac{m(m-1)}2p^{m-2}(p_x|_\xi-pp_\xi).
\]
Sum against the Taylor coefficients of $\B$.
Proposition~\ref{p:prop:calculus} justifies normal convergence and evaluation
of the diagonal.
\end{proof}

Along $\xi=\cA(x)$, the last factor in
\eqref{p:eq:diagonal-calculus} is $p'(x)$ by
\eqref{p:eq:action-derivative}. Also
\[
 \ell_p^tDr_p=-\frac1{2sD_c},\qquad
 \ell_p^tHr_p=-\frac p{8sD_c}.
\]
The critical diagonal value of the right-hand kernel in
\eqref{p:eq:matrix-Volterra} is therefore
\begin{equation}\label{p:eq:critical-diagonal}
\begin{aligned}
 k_0&=\ell_p^t(H-D_{\B})r_p\\
 &=\frac{-p/8+\B'(p)/2}{sD_c}
    +\frac{\B''(p)}{2s\B'(p)}=\frac1p.
\end{aligned}
\end{equation}
For the last equality use the derivative of
\eqref{p:eq:characteristic-identities}, namely
$(p/2)\B''(p)+(1-s)\B'(p)=p/4$.
The vanishing eigenvalue $d(\xi,x)=\B(p(\xi,x))-s(x)$ has derivative
\begin{equation}\label{p:eq:critical-slope}
 d_\xi=\frac{\B'(p)}{D_c}=\frac2p
 \qquad\text{on }\xi=\cA(x).
\end{equation}

\subsection{Eliminating the regular components}
The regular eigenvalues of $M$ can be removed by a Volterra
resolvent. The correction to the critical equation then involves
two integrations and leaves its diagonal unchanged.

\begin{lemma}\label{p:lem:Schur}
Near $\xi=\cA(x)$, the critical component of
\eqref{p:eq:matrix-Volterra} satisfies
\begin{equation}\label{p:eq:scalar-Fuchs}
 zv(z,x)=g(z,x)+\int_{c'(x)}^z k(z,t,x)v(t,x)\dd t,
 \qquad z=\xi-\cA(x),\qquad k(0,0,x)=\frac12,
\end{equation}
where the kernel and source are analytic near $z=t=x=0$.
\end{lemma}
\begin{proof}
Use the patch $U_A$ above, with $h$ small enough that the simple
eigenspace and its invariant complement admit an analytic frame
$E(\xi,x)$ throughout the patch for small $x$. Take $r_p$ for the
first column and the eigenvectors of $C$ for its two other roots
for the remaining columns. The first row of $E^{-1}$ is $\ell_p^t$.
Reduce the parameter radius so that
$|\cA(x)-A|<h/4$. The source already includes the integral from $c$ to
$a_A=A-h/2$ along the fixed core segment. All integrals below start
at $a_A$, and their kernels are jointly analytic in both arguments on
$U_A\times U_A$. In this frame,
\[
 E^{-1}ME=\begin{pmatrix}d&0\\0&M_r\end{pmatrix},
 \qquad
 E(\xi,x)^{-1}\widetilde K(\xi,\eta,x)E(\eta,x)
 =\begin{pmatrix}K_{cc}&K_{cr}\\K_{rc}&K_{rr}\end{pmatrix}.
\]
Write $(v_c,v_r)^t=E^{-1}\V$ in block form and denote the transformed
source by $(F_c,F_r)^t$. Here $M_r$ is invertible.
Multiplication by $M_r^{-1}$ gives for the regular component
\[
 v_r=M_r^{-1}F_r+\mathcal K_{rc}v_c+\mathcal K_{rr}v_r.
\]
Here $\mathcal K_{rj}=M_r^{-1}K_{rj}$ for $j=c,r$. On compact
subdiscs the iterates of $\mathcal K_{rr}$ satisfy the factorial
Volterra estimate, so
$(I-\mathcal K_{rr})^{-1}=I+\mathcal R_{rr}$ with analytic resolvent
kernel. Hence
\[
 v_r=F_r^\#+\mathcal R_{rc}v_c,\qquad
 F_r^\#=(I-\mathcal K_{rr})^{-1}M_r^{-1}F_r,
 \quad
 \mathcal R_{rc}=(I+\mathcal R_{rr})\mathcal K_{rc}.
\]
The operator $\mathcal R_{rc}$ has at least one integration. Substitution
in the critical row gives
\[
 dv_c=F_c+K_{cr}F_r^\#+(K_{cc}+K_{cr}\mathcal R_{rc})v_c.
\]
For two analytic kernels their composite has kernel
$\int_\eta^\xi K_1(\xi,\zeta)K_2(\zeta,\eta)\dd\zeta$, which is zero
on the diagonal. Thus the new critical kernel has the same diagonal as
$K_{cc}$, namely \eqref{p:eq:critical-diagonal}.
Write $d=z\widehat d(z,x)$, where
$\widehat d(0,x)=2/p(x)\ne0$. By choosing the patch small at the
outset we may assume that $\widehat d$ has no zeros there.
Dividing the critical equation by
$\widehat d$ and using \eqref{p:eq:critical-slope} gives
\eqref{p:eq:scalar-Fuchs}. All constructions are analytic in $x$.
In translated coordinates $g$ is analytic on $U_A-\cA(x)$ and
$k$ on its Cartesian square. This disc contains $|z|<h/2$ and
the lower limit $c'(x)=a_A-\cA(x)$, which need not lie in the
smaller disc since $c'(0)=-h/2$.
\end{proof}

\subsection{A convergent Fuchs normal form}
The local model $zv=\frac12\int^z v$ has exponent $-1/2$ after
differentiation. For the general theory of Volterra equations with a
regular singularity on complex domains, see \cite{FFVol}. Here we
need a convergent expansion with a moving singularity and a common
parameter disc. We prove it by adjoining the moments of $v$.
\begin{lemma}\label{p:lem:Fuchs}
Every solution of \eqref{p:eq:scalar-Fuchs} obtained from the core has the
form
\begin{equation}\label{p:eq:Fuchs-form}
 v(z,x)=v_{\rm hol}(z,x)+z^{-1/2}v_{\rm an}(z,x)
\end{equation}
on a uniform slit neighbourhood, with both coefficient functions
holomorphic near $(z,x)=(0,0)$.
\end{lemma}
\begin{proof}
Choose polydiscs on which $g$ and $k$ are bounded and analytic, and write
$k(z,t,x)=\sum_{j\ge0}k_j(z,x)t^j$.
On a smaller $z,x$-polydisc there are constants $C,R_t>0$ such that
$|\partial_zk_j(z,x)|\le C R_t^{-j}$.
Choose $0<q<R_t$ smaller also than the $z$-radius of this polydisc.
Rebase the integral at $z=-b$, with $0<b<\min(q,h/4)$.
At $x=0$ the segment from $a_A$ to $A-b$ lies
strictly inside the core. By compactness its deformation
$[a_A,\cA(x)-b]$ stays in the core and in $U_A$ for $|x|$ small.
Using the kernel on the full translated patch, absorb
$\int_{c'(x)}^{-b}k(z,t,x)v(t,x)\dd t$ into $g$. This integral is
holomorphic in $z,x$. We use the Taylor series in $t$ only in the
remaining integral from $-b$.

Put $M_j(z,x)=\int_{-b}^z t^jv(t,x)\dd t$. Differentiation of the scalar
equation gives
\[
 \begin{split}
 zv_z&=(k(z,z,x)-1)v+g_z+\sum_{j\ge0}(k_j)_zM_j,\\
 z(M_j)_z&=z^{j+1}v.
 \end{split}
\]
Adjoin a constant component. On the Banach space
\[
 \mathcal E_q=\C\oplus\ell_q^\infty\oplus\C,
 \qquad
 \|(M_j)\|_q=\sup_{j\ge0}|M_j|q^{-j},
\]
the resulting system is $zY_z=\mathscr A(z,x)Y$.
Indeed,
\[
 \left|\sum_{j\ge0}(k_j)_zM_j\right|
 \le\frac{C}{1-q/R_t}\|M\|_q.
\]
For $|z|\le q'<q$, the column $(z^{j+1})_{j\ge0}$ is the normally
convergent sum of coordinate columns, since
$\sum_{j\ge0}(q')^{j+1}q^{-j}<\infty$.
The same estimates on smaller complex polydiscs prove analyticity in
operator norm, jointly in $z,x$. All scalar entries are analytic as well.

Only the first row of the residue $\mathscr A_0(x)=\mathscr A(0,x)$
can be nonzero, and its first diagonal entry is $-1/2$. Consequently
$\mathscr A_0^2=-\mathscr A_0/2$. The operators
$P=-2\mathscr A_0$ and $Q=I-P$ are bounded analytic spectral projections.
Seek $H(z,x)=I+\sum_{n\ge1}H_n(x)z^n$ satisfying
$zH_z=\mathscr AH-H\mathscr A_0$.
If $\mathscr A=\sum_{j\ge0}A_jz^j$, then
\begin{equation}\label{p:eq:gauge-recursion}
 (nI-\ad\mathscr A_0)H_n=\sum_{j=1}^nA_jH_{n-j}.
\end{equation}
On the four blocks $P(\cdot)P$, $P(\cdot)Q$, $Q(\cdot)P$, $Q(\cdot)Q$,
the denominators are $n,n+1/2,n-1/2,n$. Since the projections are uniformly
bounded on a smaller parameter disc,
$\|(nI-\ad\mathscr A_0)^{-1}\|\le C_0/n$ for $n\ge1$.

Choose $r_0,M$ with $\|A_j(x)\|\le Mr_0^{-j}$ uniformly there.
A majorant for $\|H_n\|$ in \eqref{p:eq:gauge-recursion} is given by
\[
 n h_n=C_0M\sum_{j=1}^n r_0^{-j}h_{n-j},\qquad h_0=1.
\]
These are the coefficients of
$(1-z/r_0)^{-C_0M}$. Thus $H$ converges in operator norm, jointly with the
parameter, and $\|H-I\|<1$ on a smaller disc. It is therefore invertible.
Every solution is
\[
 Y(z,x)=H(z,x)(Q(x)+z^{-1/2}P(x))Y_*(x).
\]
Choose $0<b'<b$ inside the disc of invertibility of $H$. For $x$
in a smaller disc, the core solution and its moment integrals on
$[-b,-b']$ depend holomorphically on $x$. Indeed, the moment entries
are $O(b^{j+1})$ there, which gives normal convergence in
$\ell_q^\infty$ since $b<q$. Their values and the scalar initial data
at $-b'$ determine $Y_*(x)$ holomorphically. Take the branch of
$z^{1/2}$ fixed by $(-b')^{1/2}=i\sqrt{b'}$ and continue it from
there. The first component has the form \eqref{p:eq:Fuchs-form}.

The last component stays equal to one. The moment equations give
$M_j$ as the integrals from $-b$, first along the core segment
to $-b'$ and then along the path of continuation. The residual in
the rebased integral equation has derivative zero by construction
and vanishes at $-b'$ by the core identity. Hence this solution
continues the original Volterra solution.
\end{proof}

\subsection{A common domain at the two singularities}
\begin{proposition}\label{p:prop:Delta}
There are $\eta>0$, $0<\varphi<\pi/2$, and a neighbourhood of $x=0$
such that $f$ has a jointly analytic continuation to
$\xi/\cA(x)\in\Delta_{\eta,\varphi}$, where
\[
 \Delta_{\eta,\varphi}=
 \{\zeta:|\zeta|<1+\eta,\quad
       |\arg(\zeta-1)|>\varphi,\
       |\arg(-\zeta-1)|>\varphi\}.
\]
Near the positive endpoint,
\begin{equation*}
 f(\xi,x)=f_{\rm hol}(\xi,x)
 +\sum_{j\ge0}D_{f,j}(x)
   (1-\xi/\cA(x))^{j-1/2},
\end{equation*}
with a jointly normally convergent series and
$D_{f,0}(0)=1/(4\sqrt3A)$. The negative endpoint is determined by oddness.
\end{proposition}
\begin{proof}
Figure~\ref{p:fig:borel-domains}(b) shows the domain in the scaled
coordinate. Lemma~\ref{p:lem:Fuchs} gives the continuation at $+A$ in the moving
coordinate. In the original frame, the regular components from
Lemma~\ref{p:lem:Schur} involve an analytic source and a Volterra
integral of $v$. A term $t^{j-1/2}$ integrated against an analytic
kernel gives a holomorphic term and $z^{j+1/2}$ times an analytic
function. This follows by expanding the kernel near $(0,0)$ on a
smaller bidisc and integrating term by term, keeping the initial
segment away from zero in the source. Thus the coefficient of the
leading singular power of $\V$ is a multiple of $r_{p(x)}$.
Use the branch of $(1-\xi/\cA(x))^{1/2}$ positive on the inward
radius in the scaled coordinate. Then
$z^{1/2}=i\sqrt{\cA(x)}(1-\xi/\cA(x))^{1/2}$,
where $\sqrt{\cA(0)}=\sqrt A$. This agrees at $z=-b'$ with the
branch in Lemma~\ref{p:lem:Fuchs} by continuity from $x=0$.
The first component of $r_{p(x)}$ is $1$,
so \eqref{p:eq:Abel} determines $D_{f,0}(0)$.
After shrinking the $x$-disc, $D_{f,0}(x)$ has no zero.

Reflection gives the other local expansion, since
$V_j(-\xi,x)=(-1)^{j+1}V_j(\xi,x)$ on the core.
In the coordinate $\zeta=\xi/\cA(x)$ take small full discs about
$\pm1$ on which the coefficient functions of the two local forms
are holomorphic. At $x=0$ these discs and finitely many regular
patches cover $|\zeta|=1$. Choose overlapping angular intervals
whose closures refine this cover, with $0$ and $\pi$ in the
respective endpoint intervals and outside all other closures.
By compactness, for some $d>0$ the closed sectors with
$1-d\le|\zeta|\le1+d$ lie in the respective discs or patches.
After decreasing the minimum of the finitely many parameter radii,
these inclusions persist and $|\zeta|\le1-d/2$ lies in
\eqref{p:eq:core}.

For the solutions, slit the two endpoint discs radially outwards
from $\pm1$, using the branches fixed on the inward radii.
These cuts miss the open core slices.
Indeed $\cA'(0)=-\pi$ and $5A/2>\pi$, so for some fixed $C$ and
all sufficiently small $x$,
\[
 |\cA(x)|\ge A-\pi|x|-C|x|^2\ge A(1-2|x|)^{5/4}.
\]
The intersection of each disc or patch with the core slice
is therefore convex. In each endpoint disc choose a point on the
inward radius strictly inside the core at $x=0$. The local form
agrees with the core along this radius and, by continuation from
the initial segment in Lemma~\ref{p:lem:Fuchs}, near the chosen
point for small $x$. In a regular patch agreement holds near
$a_\omega$. The identity theorem now gives agreement on each
core intersection. Every sector overlap avoids the cuts and meets the inner collar
$1-d<|\zeta|<1-d/2$ along each of its radii. Thus agreement on the
collar determines the branch on every component of the overlap.
Taking $0<\eta<d$ and excising cones of any fixed
aperture $0<\varphi<\pi/2$ around the two cuts gives the asserted
common domain, also for $V_1$ and $V_2$.
\end{proof}

\smallskip
\noindent\emph{Continuation of the equations.}
For $0<\lambda\le1$, the numbers
$\pm\lambda\zeta-1=\lambda(\pm\zeta-1)-(1-\lambda)$
remain outside the excluded cone. Thus the scaled domain is
star-shaped about zero. For fixed $(\xi,x)$ the radial segment
and its reflection $\eta\mapsto\xi-\eta$ form a compact subset
of the continued slice. They remain there for all nearby $x$,
so the radial integrals may be differentiated at fixed $\xi$.
By the identity theorem $V_j=\Tt_0^j f$ for $j=1,2$ on the common
domain, and $V_3=\Tt_0 V_2$ satisfies \eqref{p:eq:V3}.

To reach a point of a sector, first join $a_\omega$ to a point of
the inner collar on the same radius in the $\zeta$-plane, then follow
that radius. In a regular patch the joining segment lies in the
convex core intersection. At $+A$ first follow $[a_A,\cA(x)-b']$
in the core, taking $b'$ small enough that the second point lies
in the endpoint disc. Join it to the collar in the core intersection
of that disc. At $-A$ use the reflected patch and path.

For a Taylor polynomial, the reduction including
\eqref{p:eq:power-past} agrees on the collar with the differential
expression along radial paths, hence throughout the sector by
continuation. For each fixed path, small changes of $(\xi,x)$
allow piecewise linear deformations inside the same domains, with
uniformly bounded lengths and $\sup\|\V\|$.
The estimates following \eqref{p:eq:power-past} therefore give locally
uniform convergence. The limit satisfies \eqref{p:eq:Borel-first}
by agreement on the core.

\smallskip
\noindent\emph{Primitives on the local double cover.}
Fix either endpoint $a=a(x)=\pm\cA(x)$. Split the endpoint integrals
at a fixed point of the inward radius at $x=0$ sufficiently close to
$a(0)$. Shrink the parameter disc so that this point stays in the
core and in the local coordinate disc. Its lift is fixed by the
branch on the core. The initial segment contributes a holomorphic
function of the terminal point.

In the remaining integral hold $\xi,x$ fixed and put $\eta=a+u^2$.
The proof of Proposition~\ref{p:prop:Delta} gives, for $j=0,1,2$,
\[
 V_j(a+u^2,x)=V_{j,\rm hol}(u^2,x)+u^{-1}V_{j,\rm an}(u^2,x)
\]
with both coefficient functions holomorphic. Thus for any kernel
$K$ of the reduced system, holomorphic in the two Borel arguments
on the product of the endpoint discs, we have
\[
 K(\xi,\eta,x)V_j(\eta,x)\dd\eta
 =2K(\xi,a+u^2,x)\bigl(uV_{j,\rm hol}(u^2,x)+V_{j,\rm an}(u^2,x)\bigr)\dd u .
\]
This differential is holomorphic on a full small $u$-disc,
including zero. The same argument applies to
\eqref{p:eq:split-two} and \eqref{p:eq:split-three}. In each
endpoint term only one factor reaches $a$, and the factor at
$\xi-\eta$ is holomorphic near zero, even when it is itself a
convolution. The middle terms depend only on core values.

Consequently the primitive with the prescribed initial lift depends
only on the lifted endpoint. One turn in the base interchanges the
sheets, while a closed path on the local cover contributes no
additive period. For the parameter derivatives in $\Tt_0$, set
$z=\eta-a(x)$. Then
$\partial_x|_\eta=\partial_x|_z-a'(x)\partial_z$.
The first term preserves the displayed local form. For the second,
write $G(z,x)=V_j(a(x)+z,x)$. Along a lifted path avoiding zero,
\[
 -a'(x)\int_{z_0}^{z_1}\partial_zG(z,x)\dd z
 =-a'(x)\bigl(G(z_1,x)-G(z_0,x)\bigr),
\]
where the values are taken at the prescribed lifts. Thus no
improper integral of $z^{-3/2}$ through zero is involved. We use
this identity again in Lemma~\ref{p:lem:variation-Laplace}.

These identities continue along every compact piecewise smooth path
in the punctured local cover, where derivatives at the terminal
point are still taken at fixed $\xi$. For the infinite symbols the
estimates after \eqref{p:eq:power-past} give locally uniform
convergence of the polynomial reductions along such paths. Their
path independence for fixed lifts passes to the limit. This proves
the equations on both sheets. Passage to coefficients at the branch
point is justified separately in the proof of
\eqref{p:eq:Laplace-symbol}.

\begin{corollary}\label{p:cor:inverse-Miura}
After shrinking the domain in Proposition~\ref{p:prop:Delta} if needed,
the positive-genus Borel transform $W$ of $w$ is holomorphic there
and has local expansions of the same form. At the positive endpoint
and $x=0$, its leading coefficient is $\pi/(8\sqrt3A)$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{p:prop:calculus} to $\mathscr S$ in
\eqref{p:eq:inverse-symbol}. Its past is controlled by
\eqref{p:eq:power-past}. Since $u_0=1-s$ and $\B$ has zero constant term,
the Borel transform of $(\mathscr S(\varepsilon\partial_x)-1)u_0$ is
$S(\xi,x)-S(\xi/2,x)$. Indeed, replacing $\varepsilon$ by
$\varepsilon/2$ sends a positive-genus transform $S(\xi,x)$ to
$S(\xi/2,x)/2$. Since $A<\pi$, we may take $\eta$ and the
parameter radius small enough that
$(1+\eta)|\cA(x)|<\pi|1-2x|$. By \eqref{p:eq:source} both
terms are then analytic on the full scaled disc.
The leading critical vector is $r_p$, whose first component is $1$.
Multiplication by $\mathscr S(C)$ multiplies it by $\mathscr S(p)$,
and the Volterra terms raise the local exponent. Thus the coefficient
$D_w(x)$ of $(1-\xi/\cA(x))^{-1/2}$ in $W$ is
$\mathscr S(p(x))D_{f,0}(x)$. The value at $x=0$ follows from
$\mathscr S(\pi)=\pi/2$.
\end{proof}

\subsection{Recovering the Hodge potential}

We have a common domain of continuation for the Borel transform of
the series with coefficients $\mathcal F_g''$. To recover
$\mathcal F_g$ we must also control the
two constants of integration. Integrating from a fixed negative
point in the pole variable makes the constants exponentially small
on the scale of the first singularities.

\begin{lemma}
\label{p:lem:potential-recovery}
For $g\ge2$ and real $x$ near $0$,
\[
 \mathcal F_g'(x)=\int_{-\infty}^{x}w_g(y)\dd y,
 \qquad
 \mathcal F_g(x)=\int_{-\infty}^{x}(x-y)w_g(y)\dd y.
\]
Fix a sufficiently small real $x_0<0$. Then
\begin{equation}\label{p:eq:potential-primitive}
 \mathcal F_g(x)=A_g^{\infty}+xB_g^{\infty}+
                  \int_{x_0}^x(x-y)w_g(y)\dd y,
\end{equation}
where
\[
 A_g^{\infty}=\int_{-\infty}^{x_0}(-y)w_g(y)\dd y,
 \qquad
 B_g^{\infty}=\int_{-\infty}^{x_0}w_g(y)\dd y
\]
are exponentially small relative to $w_g(0)$. The genus series with
these coefficients have Borel radius strictly greater than $A$.
After removing finitely many low-genus terms, the genus series with
coefficients $\mathcal F_g'$ and $\mathcal F_g$ have Borel transforms
on a common parameter-uniform bilateral
$\Delta$-domain. Their singular parts at the positive endpoint are
convergent series in powers $z^{k+1/2}$ and $z^{k+3/2}$, respectively,
where $z=\mathcal A(x)-\xi$ and $k\ge0$. The negative endpoint is
determined by oddness.
\end{lemma}
\begin{proof}
The string and dilaton identity \eqref{p:eq:string-product} shows
that $\mathcal F_g$ and $\mathcal F_g'$ tend to zero as
$x\to-\infty$. Since $\mathcal F_g''=w_g$, integration gives the two
identities and \eqref{p:eq:potential-primitive}. In particular,
\[
 H_{g,1}=\int_{-\infty}^{0}w_g(x)\dd x,
 \qquad
 H_{g,0}=\int_{-\infty}^{0}(-x)w_g(x)\dd x.
\]
For $x\le0$, positivity and the Laurent range give
\[
 0\le w_g(x)\le w_g(0)(1-2x)^{-(4g-1)/2}.
\]
Write $p_g=(4g-1)/2$ and $s_0=1-2x_0>1$. Direct integration yields
\[
\begin{aligned}
 0\le B_g^{\infty}&\le w_g(0)\frac{s_0^{1-p_g}}{2(p_g-1)},\\
 0\le A_g^{\infty}&\le\frac{w_g(0)}4\left(
 \frac{s_0^{2-p_g}}{p_g-2}-\frac{s_0^{1-p_g}}{p_g-1}\right).
\end{aligned}
\]
These bounds are exponentially small in $g$ relative to $w_g(0)$.
Together with \eqref{p:eq:leading}, they give Borel radii at least
$As_0>A$. Shrinking the complex $x$-neighbourhood makes this radius
greater than $|\mathcal A(x)|$ throughout it.

Since $\mathcal A'(0)=-\pi$, we may choose $x_0<0$ so close
to zero that $\mathcal A$ is univalent on a neighbourhood of
$[x_0,0]$ where Corollary~\ref{p:cor:inverse-Miura} holds.
Write its bilateral domain as
$\Delta_{\eta_W,\varphi_W}$. Fix $0<\eta<\min(\eta_W,s_0-1)$
and $\varphi_W<\varphi<\pi/2$. Then $(1+\eta)|\mathcal A(x)|<As_0$
for small $|x|$.
Now choose the splitting parameter $0<\delta<\eta/4$ so that
$1+2\delta<\mathcal A(x_0)/A$. Take it small enough also that the
segment of length $\delta|\mathcal A(x)|$ used below lies within the
convergence neighbourhood of the local expansion at the positive
endpoint. These choices are independent of the transfer order.

Put $\zeta=\xi/\mathcal A(x)$ and use the integration coordinate
$t=\mathcal A(y)/\mathcal A(x)$. Run from
$t_0(x)=\mathcal A(x_0)/\mathcal A(x)$ to $1+\delta$ along a straight
segment, and then along the real interval from $1+\delta$ to $1$.
At $x=0$, $\mathcal A(x)t$ traverses the compact interval
$\mathcal A([x_0,0])$. For small complex $x$ both segments
therefore lift by the same inverse $y=\mathcal A^{-1}(\mathcal A(x)t)$.
On the second segment the argument of $W$ in its scaled coordinate is
$\zeta/t$. For real $t\ge1$, division by $t$ preserves the bilateral
domain. The distance from the origin decreases, and translating
$\pm\zeta-1$ to the left by $t-1$ keeps it outside the excluded cone.
On the first segment at $x=0$, $1+\delta\le t\le t_0(0)$.
Consequently $\zeta/t$, with $\zeta\in\overline{\Delta_{\eta,\varphi}}$,
ranges over a compact subset of $\Delta_{\eta_W,\varphi_W}$. Even
$\zeta=\pm1$ maps strictly inside. This remains true for the
deformed first segment for small complex $x$. Its contribution is also
holomorphic across both endpoints, since $\Re t\ge1+\delta$ there
after decreasing the parameter radius. For either primitive the two segments thus give a holomorphic
continuation of its integral term on the fixed scaled domain. The
identity holds initially for small $\xi$ by normal convergence, and
the terms from $(-\infty,x_0]$ are holomorphic on the larger disc
specified above.

For the local expansion put $z=\mathcal A(x)-\xi$ and
$v=\mathcal A(y)-\mathcal A(x)$. Shrink the parameter disc so that
$|\arg\mathcal A(x)|<\varphi/2$. On the final segment,
$v+z=\mathcal A(x)(t-\zeta)$ then avoids the negative real axis,
since $|\arg(t-\zeta)|<\pi-\varphi$.
With the branches continued from real $x$ and the inward radius,
\[
 (1-\xi/\mathcal A(y))^{-1/2}
 =\sqrt{\mathcal A(y)}\,(v+z)^{-1/2}.
\]
On the final segment $v$ runs from $v_0=\delta\mathcal A(x)$ to
zero. Reversing the limits gives the analytic, nonvanishing
factor $-dy/dv=1/p(y)$.
For two primitives the additional factor $x-y$ has a simple zero at $v=0$.
The holomorphic part of $W$ gives a holomorphic primitive in both
cases. On smaller fixed neighbourhoods the remaining integrands are
normally convergent sums of terms $v^m(v+z)^{j-1/2}$, with $m,j\ge0$ and
$m\ge1$ in the second case, multiplied by coefficients holomorphic
in $x$. For real $x$ near zero and $z>0$, termwise integration gives the
following identity, which continues with the chosen branch.
\begin{equation}\label{p:eq:primitive-integral}
\begin{aligned}
 \int_0^{v_0}v^m(v+z)^{j-1/2}\dd v
 =\sum_{\ell=0}^m\binom m\ell(-z)^{m-\ell}
 \frac{(v_0+z)^{j+\ell+1/2}-z^{j+\ell+1/2}}
 {j+\ell+1/2}.
\end{aligned}
\end{equation}
The upper-endpoint terms are holomorphic in $z$. Each lower-endpoint
term has exponent $m+j+1/2$, which is at least $3/2$ for the double
primitive. Here $v_0$ stays away from zero on a fixed
smaller parameter disc. To see normal convergence at both limits,
choose uniform Taylor radii $r_1,r_2$ in $v,v+z$ for the analytic
factor multiplying $(v+z)^{-1/2}$. Take $\delta$ small in the choice
above and then take $|z|$ small enough that
$|z|<|v_0|/2$ and $|v_0|+2|z|<\min(r_1,r_2)$, with strict uniform
margins. The binomial sum of the absolute values of the upper-endpoint
numerators is bounded by
$(|v_0+z|+|z|)^m|v_0+z|^{j+1/2}$. At the lower limit the analogous
bound is $(2|z|)^m|z|^{j+1/2}$. Cauchy's bounds on the coefficients
now give normal convergence.
Oddness gives the expansion at the negative endpoint. Each omitted
low-genus term contributes a polynomial in the Borel variable.
\end{proof}

\subsection{Bilateral coefficient transfer}\label{p:sec:transfer}

We use the singularity analysis of \cite[Section~VI.5]{FS} in a
form that keeps the two endpoint contributions and the parameter
dependence explicit.

\begin{lemma}\label{p:lem:transfer}
Let $A\ne0$ and let $F$ be odd and holomorphic for
$\xi/A\in\Delta_{\eta,\varphi}$. Suppose that near $A$ it has a
convergent expansion
\[
 F(\xi)=F_{\rm hol}(\xi)+\sum_{k\ge0}D_k(1-\xi/A)^{k-\alpha},
 \qquad \alpha\in\mathbb R\setminus\mathbb Z.
\]
Take the powers positive on the inward radius in the scaled variable.
For every fixed integer $R\ge0$, as odd $m\to\infty$,
\begin{equation*}
\begin{aligned}
 \Gamma(m+1)[\xi^m]F
 ={}&2A^{-m}\sum_{k=0}^R
       \frac{D_k\Gamma(m+\alpha-k)}{\Gamma(\alpha-k)}\\
 &+O\bigl(|A|^{-m}\Gamma(m+1)m^{\alpha-R-2}\bigr)
   +O\bigl((|A|(1+\eta_1))^{-m}\Gamma(m+1)\bigr)
\end{aligned}
\end{equation*}
for some $\eta_1>0$. If $F(A\zeta)$ is jointly holomorphic in $\zeta$
and auxiliary parameters on a common $\Delta$-domain, with jointly
holomorphic regular parts and normally convergent local expansions
on common endpoint neighbourhoods, the estimate is uniform on compact
parameter sets for fixed $\alpha$.
\end{lemma}
\begin{proof}
Scale by $\xi=A\zeta$ and subtract from $F(A\zeta)$ the odd function
\[
 \sum_{k=0}^R D_k\bigl[(1-\zeta)^{k-\alpha}-(1+\zeta)^{k-\alpha}\bigr].
\]
The subtracted terms give the stated main sum by the binomial
formula. The two endpoints contribute equally to each odd coefficient.

The difference still has a holomorphic part at each endpoint.
Choose a positive integer $l>R+1-\alpha$. By Hermite interpolation
at $1$ and $-1$, one polynomial of degree $<2l$ matches these two
holomorphic parts through order $l-1$. Subtracting it leaves a
function of order $O(|1\mp\zeta|^{R+1-\alpha})$ near $\pm1$
without changing any coefficient of index $m\ge 2l$.

Deform the Cauchy contour for this last function to local Hankel
contours about $\pm1$ and arcs of a fixed outer circle. At $\zeta=1$
put $t=1-\zeta$ and choose rays $\arg t=\pm\theta$, with
$\pi/2<\theta<\pi-\varphi$. Choose $\eta_1>0$ small enough that
the rays meet $|\zeta|=1+\eta_1$ within the convergence neighbourhood
of the local expansion, and use the reflected construction at $-1$.
From $|t|=1/m$ to the crossing radius $\delta$,
$|(1-t)^{-m-1}|\le Ce^{-cm|t|}$. On the joining arc $|t|=1/m$ this
factor stays bounded. The local coefficient integral, with the
scaling included, is therefore bounded by
\[
 C|A|^{-m}\left(
 m^{\alpha-R-2}
 +\int_{1/m}^{\delta}u^{R+1-\alpha}e^{-cmu}\dd u\right)
 \le C'|A|^{-m}m^{\alpha-R-2}.
\]
The two outer arcs give the exponential error. For parameters in a
smaller compact set the local radii, the interpolation bounds and
the scaled contours can all be chosen uniformly.
\end{proof}

\subsection{Uniform Hodge-polynomial asymptotics}
\label{p:sec:Hodge-polynomials}

Recall $P_g$ and $K_g$ from \eqref{p:eq:Hodge-polynomial} and
\eqref{p:eq:Hodge-scale}. For $s$ near $1$, put
\[
 x(s)=\frac{1-s^2}{2},\qquad
 \chi(s)=5\log s-2\log\frac{\cA(x(s))}{A},
\]
where both logarithms vanish at $s=1$.
The action determines the exponential rate. To find the leading
amplitude it will suffice to use the first term of the expansion
of $W$ at $\cA(x)$.

\begin{proof}[Proof of Theorem~\ref{p:thm:Hodge-polynomial}]
By Lemma~\ref{p:lem:potential-recovery}, the Borel transform of the
genus series with coefficients $\mathcal F_g(x)$ has a parameter-uniform bilateral
$\Delta$-domain and a convergent local expansion in powers
$(\mathcal A(x)-\xi)^{k+3/2}$. The constants in
\eqref{p:eq:potential-primitive} have larger Borel radius, so they do
not contribute at either dominant endpoint.

Recall that $D_w(x)$ is the coefficient of $(1-\xi/\cA(x))^{-1/2}$
in $W$. For $z=\mathcal A(x)-\xi$ and
$v=\mathcal A(y)-\mathcal A(x)$ we have $x-y=v/p(x)+O(v^2)$.
With the orientation of \eqref{p:eq:primitive-integral}, the first
singular term of the double primitive is the singular part of
\[
 \frac{D_w(x)\sqrt{\cA(x)}}{p(x)^2}
   \int_0^{v_0} v(v+z)^{-1/2}\dd v.
\]
The integral has singular part $4z^{3/2}/3$ by
\eqref{p:eq:primitive-integral}. Consequently the coefficient of
$(1-\xi/\cA(x))^{3/2}$ for the potential is
\[
 \frac{4\cA(x)^2D_w(x)}{3p(x)^2}.
\]
Apply Lemma~\ref{p:lem:transfer} with $m=2g-1$ and $\alpha=-3/2$.
Since $\Gamma(-3/2)=4\sqrt\pi/3$, we obtain
\[
 \mathcal F_g(x)=\cA(x)^{-2g}\Gamma(2g-5/2)
 \left(
 \sum_{k=0}^R e_k(x)
   \frac{\Gamma(2g-5/2-k)}{\Gamma(2g-5/2)}
 +O_R(g^{-R-1})\right).
\]
The functions $e_k$ are holomorphic on a fixed smaller parameter disc.
The remainder in parentheses is also holomorphic there. Its uniform
bound follows by dividing the error in the lemma by the leading
Gamma factor. The leading coefficient is
\[
 e_0(x)=\frac{2\cA(x)^3D_w(x)}{p(x)^2\sqrt\pi}.
\]
In particular, $D_w(0)=\pi/(8\sqrt3 A)$ by
Corollary~\ref{p:cor:inverse-Miura}, so
$e_0(0)=A^2/(4\sqrt3\,\pi^{3/2})=C_0$.

Multiply by $s^{5g-5}$ as in \eqref{p:eq:string-product}, put
$x=x(s)$ and divide by $K_g$. The exponential factor is
$s^{5g}(\cA(x(s))/A)^{-2g}=e^{g\chi(s)}$.
By Stirling's formula the scalar
$C_0 A^{-2g}\Gamma(2g-5/2)/K_g$ has an expansion in integer powers of
$1/g$ beginning with $1$. Each Gamma quotient in the sum is the
reciprocal of a finite product of linear factors in $g$. Expanding
these factors through order $R$ gives
\eqref{p:eq:uniform-Hodge-polynomial}, with
\begin{equation}\label{p:eq:implicit-amplitude}
 \mathcal D_0(s)=s^{-5}\frac{e_0(x(s))}{C_0},\qquad
 \mathcal D_0(1)=1.
\end{equation}
All analytic domains were fixed before the choice of $R$. We take
$U$ centred at $1$ with closure in their common $s$-domain. The
coefficients are holomorphic on a neighbourhood of $\overline U$,
and the remainder after factoring out $e^{g\chi(s)}$ is holomorphic
and uniformly $O_R(g^{-R-1})$ on $U$.
\end{proof}

\section{Transport equations and fixed-pole volumes}
\label{sec:principal-expansions}

We first ask how the expansion changes when one more point is marked.
The answer gives polynomial dependence on the number of markings at
every order. To determine the coefficients of these polynomials, we
return to the two Hodge equations at the first Borel singularity. The
two equations determine the same local amplitude. Comparing them
will give an algebraic recursion with no constants of integration.

\subsection{One more marking}
Write
\[
 G_n=2g+n-\tfrac52,\qquad
 Y_{g,n}=\frac{H_{g,n}}{C_n A^{-2g}\Gamma(G_n)},\qquad
 R_{g,n}=\frac{H_{g,n+1}}{gH_{g,n}},
\]
where $A,C_n$ are as in \eqref{p:eq:constants}. Put
$\phi(x)=-2\log(\cA(x)/A)$ and
$\lambda=\phi'(0)=2\pi/A=48/\pi^2$.

\begin{lemma}\label{p:lem:marking-growth}
For every fixed nonnegative integer $n$, the expansions
\[
 R_{g,n}\sim\sum_{j\ge0}\frac{\rho_j(n)}{g^j},
 \qquad
 \log Y_{g,n}\sim\sum_{j\ge1}\frac{y_j(n)}{g^j}
\]
hold with $\rho_0=\lambda$ and polynomials
$\rho_j,y_j\in\C[N]$ of degrees at most $j$ and $j+1$, respectively.
In each expansion truncation at any integer order $R\ge0$ leaves
an error $O_{R,n}(g^{-R-1})$.
\end{lemma}

\begin{proof}
By \eqref{p:eq:string-product} and
Theorem~\ref{p:thm:Hodge-polynomial} we may write
$\mathcal F_g(x)=K_g e^{g\phi(x)}B_g(x)$, where $B_g$ has a uniform
holomorphic expansion near zero with leading term
$s^5\mathcal D_0(s)$, equal to $1$ at $x=0$. On a smaller closed disc
we have $|B_g-1|<1/2$ for all sufficiently large $g$. The expansion
of $\log B_g$ is therefore uniform there. Cauchy's formula shows that
for each integer $r\ge1$ the quantity
\[
 K_{g,r}=g^{-1}(\partial_x^r\log\mathcal F_g)(0)
         =\phi^{(r)}(0)+O_r(g^{-1})
\]
has a complete expansion in $g^{-1}$.

Differentiate $\mathcal F'_g=(\log\mathcal F_g)'\mathcal F_g$ a
total of $n$ times at zero and divide by $gH_{g,n}$. This gives
\begin{equation}\label{p:eq:successive-markings}
 R_{g,n}=\sum_{s=1}^{n+1}\binom n{s-1}g^{1-s}K_{g,s}
                         \prod_{i=1}^{s-1}R_{g,n-i}^{-1}.
\end{equation}
Starting with $R_{g,0}=K_{g,1}$, induction on $n$ proves that
$R_{g,n}$ has a complete expansion with leading term $\lambda\ne0$.
We now induct on the order $j$ to obtain the polynomials $\rho_j$.
Only $s\le j+1$ contribute at this order. For $s\ge2$ the product
uses coefficients through order $j-s+1$. Inversion about a nonzero
constant and multiplication preserve the bound that degree is at
most order, as do the shifts $N\mapsto N-i$. The binomial adds degree
$s-1$. Thus the resulting polynomial has degree at most $j$.
This computation is valid for all $n\ge0$ since $\binom n{s-1}=0$
for $n<s-1$. The shifts in such terms apply only to polynomials.

Theorem~\ref{p:thm:Hodge-polynomial} at $s=1$ and Stirling's formula
give a complete expansion of $Y_{g,0}$ with leading term $1$.
Since $C_{i+1}/C_i=\lambda/2$, we have
\begin{equation}\label{p:eq:log-Y}
 \log Y_{g,n}=\log Y_{g,0}+
 \sum_{i=0}^{n-1}\left\{
 \log(R_{g,i}/\lambda)-
 \log\left(1+\frac{i-5/2}{2g}\right)\right\}.
\end{equation}
Each coefficient of order $j$ in the summand is a polynomial in $i$
of degree at most $j$. Summation raises this bound by one.
\end{proof}

\begin{lemma}\label{p:gamma-expansion}
For fixed integers $n,R\ge0$ there are expansions
\begin{equation}\label{p:eq:Hodge-asymptotic}
 Y_{g,n}=\sum_{k=0}^R\mathfrak q_k(n)
                 \frac{\Gamma(G_n-k)}{\Gamma(G_n)}
       +O_{R,n}(g^{-R-1}),
\end{equation}
with unique polynomials $\mathfrak q_k\in\C[N]$ valid for every $n$,
$\mathfrak q_0=1$ and $\deg_N\mathfrak q_k\le 2k$.
\end{lemma}
\begin{proof}
On exponentiating the expansion of $\log Y_{g,n}$, the coefficient
of $g^{-j}$ has degree at most $2j$, since $r+1\le2r$ for $r\ge1$.
With $z=g^{-1}$ the change of basis
\[
 \frac{\Gamma(G_n-k)}{\Gamma(G_n)}
 =\frac{z^k}{\prod_{i=1}^k(2+(n-5/2-i)z)}
\]
is triangular with diagonal $2^{-k}$. Its coefficient at order
$j\ge k$ has degree at most $j-k$. Successive solution therefore
preserves the bound $2j$ and the stated remainder. Uniqueness at
each $n$ gives uniqueness as polynomials.
\end{proof}

The argument includes $n=0,1$. Thus it suffices to identify each
$\mathfrak q_k$ at the integers $n\ge2$, where only derivatives of
$w_g=\mathcal F_g''$ are needed.

\subsection{Variation at the first singularity}
We take the local variation of the first row of
\eqref{p:eq:Borel-first} and of the integrated equation \eqref{p:eq:V3}.
In each convolution only one factor at a time reaches the first
singularity. This gives the linearization about the original solution.
For the related Leibniz rule in resurgence theory see
\cite[Section~30.3]{Sauzin}. We give the argument for the moving
square-root singularity here.

Put $t=\xi-\cA(x)$, $y=t^{1/2}$. For a germ $G$ on the double cover
write $\var_{\cA}G=G(-y,x)-G(y,x)$. Consider germs of the form
$G=G_0(t,x)+t^{-1/2}G_1(t,x)$ with $G_0,G_1$ holomorphic.
They are locally integrable along rays at the endpoint. Their variations
contain only half-integral powers.
We use the formal correspondence
\begin{equation}\label{p:eq:relative-Laplace}
 \mathcal L_{\rm rel}\!\left(\sum_{j\ge0}a_j(x)t^{\nu+j}\right)
 =\sum_{j\ge0}a_j(x)\Gamma(\nu+j+1)\varepsilon^{\nu+j+1},
 \qquad
 \delta G=e^{-\cA/\varepsilon}\mathcal L_{\rm rel}\var_{\cA}G .
\end{equation}
Here $\nu\in\tfrac12+\ZZ$. We use convolution only for factors
with exponents at least $-1/2$. Lower powers arise later by formal
differentiation of Laurent series on the cover.
Write $D_\varepsilon=\varepsilon\partial_x$.
For a Borel germ $G$ at zero denote its inverse formal Borel
transform by $\check G$. In particular $\check f=q$.

\begin{lemma}\label{p:lem:variation-Laplace}
For germs of this form obtained by continuation from the core
to the positive endpoint, we have
\begin{equation}\label{p:eq:Laplace-basic}
 \delta(\Tt_0G)=D_\varepsilon\delta G,\qquad
 \delta(J_0G)=\varepsilon\delta G,\qquad
 \delta(\xi G)=\varepsilon^2\partial_\varepsilon\delta G.
\end{equation}
All three operations preserve this class of germs. For each
convolution in \eqref{p:eq:Borel-first} and \eqref{p:eq:V3},
\begin{equation}\label{p:eq:variation-product}
 \delta(G*H)=\check G\,\delta H+\check H\,\delta G,
\end{equation}
and for a triple product there is one term for each choice of the
varied factor.
\end{lemma}

\begin{proof}
Split the primitive at a fixed point of the core close to $\cA(x)$.
In the endpoint integral put $v=\eta-\cA(x)$. The derivative in
$\Tt_0=J_0\partial_x$ at fixed $\eta$ becomes
$\partial_x|_v-\cA'(x)\partial_v$. Integrate the second term by
evaluation at the two ends of the path, which avoids $v=0$.
The value at the interior end has zero variation. In the first
term the derivative at fixed $v$ preserves local integrability, so
we may take a primitive from zero. Consequently
\[
 \var_{\cA}(\Tt_0G)=
   (J_t\partial_x|_t-\cA'(x))\,\var_{\cA}G,\qquad
 J_t\psi=\int_0^t\psi(v,x)\dd v .
\]
In particular the derivative of $t^{-1/2}$ at fixed $\xi$ requires
no improper integral through the singularity. For $J_0G$ alone the
variation is $J_t\var_{\cA}G$. The gamma recurrence gives
$\mathcal L_{\rm rel}J_t=\varepsilon\mathcal L_{\rm rel}$ and
$\mathcal L_{\rm rel}(t\psi)=
\varepsilon^2\partial_\varepsilon\mathcal L_{\rm rel}\psi$.
The derivatives of the exponential in \eqref{p:eq:relative-Laplace}
supply $-\cA'$ and $\cA$, respectively. This proves
\eqref{p:eq:Laplace-basic}.

In \eqref{p:eq:split-two} the middle integral is holomorphic at
$\cA(x)$. In the term with $H$ evaluated near the endpoint, write the
integrand as $G(t-v,x)H(\cA(x)+v,x)$. In the coordinate $v=w^2$
the integrand times $\dd v$ is holomorphic at $w=0$, so we may
split the path there. The segment up to zero contributes a holomorphic
function of $t$, by integrability and holomorphy of $G$ at the
origin. On the remaining segment the variation is
\[
 \int_0^t G(t-v,x)\var_{\cA}H(v,x)\dd v.
\]
Indeed the Taylor and Puiseux series converge normally after the
integrable factor $v^{-1/2}$ is removed, and for $m\ge1$, $\alpha\ge-1/2$,
\[
 \int_0^t\frac{(t-v)^{m-1}}{\Gamma(m)}v^\alpha\dd v
 =\frac{\Gamma(\alpha+1)}{\Gamma(m+\alpha+1)}t^{m+\alpha}.
\]
Taking a turn about zero multiplies both $v^\alpha$ and the resulting
power of $t$ by $e^{2\pi i\alpha}$. The relative Laplace image is the
product of $\varepsilon^m$ with the image of $v^\alpha$.
The other endpoint gives the other term in \eqref{p:eq:variation-product}.
For \eqref{p:eq:split-three}, the germ at zero in each integral is
itself a convolution, whose inverse Borel transform is an ordinary
product. This proves the last assertion.
\end{proof}

\subsubsection{Analytic symbols}
We will apply the preceding lemma to a convergent series of operators.
To pass from polynomials to an analytic symbol, we record the finite
number of its derivatives needed at each order.

\begin{lemma}\label{p:lem:normal-order}
Let $\kappa$ and $\ell$ be analytic in $X$, $D_X=\partial_X+\ell$,
and let $F$ be analytic near the range of $\kappa$. The formal expansion
obtained by normal ordering is
\begin{equation}\label{p:eq:normal-order}
 \begin{aligned}
 F(\kappa+hD_X/6)&=\sum_{r\ge0}h^r\mathfrak N_r[F],\\
 \mathfrak N_r[F]&=\Res_{\lambda=\kappa}
 F(\lambda)\bigl((\lambda-\kappa)^{-1}D_X/6\bigr)^r
 (\lambda-\kappa)^{-1}\dd\lambda .
 \end{aligned}
\end{equation}
The operator $\mathfrak N_r[F]$ involves only the derivatives of $F$
of orders at most $2r$ at $\kappa$.
\end{lemma}

\begin{proof}
Expand $(\lambda-\kappa-hD_X/6)^{-1}$ in powers of $h$ and take the
residue term by term. For a polynomial $F$ this gives the ordinary
operator polynomial, by expanding the resolvent at infinity. At
order $h^r$ there are $r+1$ inverse factors, differentiated at most $r$
times in total at fixed $\lambda$. Hence the pole order is at most
$2r+1$. This also defines the expansion for analytic $F$ by its finite
jets. In particular,
$\mathfrak N_0[F]=F(\kappa)$ and
$\mathfrak N_1[F]=F'(\kappa)D_X/6+F''(\kappa)\kappa_X/12$.
\end{proof}

Set $\Psi=\delta f$. For $F=\B,\mathscr S$ or an entire symbol, we claim
\begin{equation}\label{p:eq:Laplace-symbol}
 \delta\bigl(F(\Tt_0)f\bigr)=F(D_\varepsilon)\Psi.
\end{equation}
For a polynomial this follows by iterating
Lemma~\ref{p:lem:variation-Laplace}.
For the Taylor polynomials $F_N$ at zero take the first component
of the reduction for $\V$, using Proposition~\ref{p:prop:calculus}
with $R_*=2\pi$ and \eqref{p:eq:power-past}. On the cover put
$G_N(y,x)=(F_N(\Tt_0)f)(\cA(x)+y^2,x)$.
By Lemmas~\ref{p:lem:Schur} and~\ref{p:lem:Fuchs} we may fix $d>0$
and then a closed disc $D$ about $x=0$ so that
$y\V(\cA(x)+y^2,x)$ is holomorphic near $\{|y|\le d\}\times D$,
$\cA(x)+y^2\in U_A$ throughout this product and
$[a_A,\cA(x)-d^2]$ lies in the core for $x\in D$.
Split each reduced integral at $\cA(x)-d^2$. In the remaining
integral from $u=i d$ to $u=y$, the substitution $\eta=\cA(x)+u^2$
gives the holomorphic factor $2u\V(\cA(x)+u^2,x)$. Joint holomorphy
of the kernels in both Borel arguments now makes $yG_N$ holomorphic
on a common neighbourhood of the closed product.

Follow the initial segment and then $|y|=d$ from $i d$ on the
cover. Both the lengths and $\sup\|\V\|$ are bounded uniformly in
$x\in D$. Thus the reductions converge uniformly on the entire
lifted circle. By the maximum modulus principle,
\[
 \sup_{x\in D,\,|y|\le d}|y(G_N-G_M)|
 \le d\sup_{x\in D,\,|y|=d}|G_N-G_M|\longrightarrow0 .
\]
Off zero the limit of $yG_N$ agrees with
$y(F(\Tt_0)f)(\cA(x)+y^2,x)$ by continuation. Cauchy's formula
therefore gives convergence of every Laurent coefficient of $G_N$
and hence of its variation, also with fixed parameter derivatives
on smaller discs.

On the formal side, conjugating $D_\varepsilon$ by
$e^{-\cA/\varepsilon}$ gives $p+\varepsilon\partial_x$,
$p=-\cA'(x)$. Apply Lemma~\ref{p:lem:normal-order} with
$X=x$, $\kappa=p$, $\ell=0$ and $h=6\varepsilon$. Since
we may take $\sup_D|p|<2\pi$, the finitely many derivatives of
$F_N$ required at each order converge uniformly at $p(x)$ to those
of $F$. This proves \eqref{p:eq:Laplace-symbol}
coefficientwise.

\subsubsection{Two equations for one variation}
The source \eqref{p:eq:source} has zero variation. The first row of
\eqref{p:eq:Borel-first} therefore gives
$[\B(D_\varepsilon)-s]\Psi=-q\Psi$.
For the second equation use the integrated form \eqref{p:eq:V3}.
Since $V_1=\Tt_0f$ and $\check V_1=D_\varepsilon q$,
\eqref{p:eq:variation-product} gives
\[
 \begin{aligned}
 \delta J_0(f*f)&=2\varepsilon q\Psi,\\
 \delta(f*V_1)&=qD_\varepsilon\Psi+(D_\varepsilon q)\Psi,\\
 \delta(f*f*V_1)&=q^2D_\varepsilon\Psi+2q(D_\varepsilon q)\Psi.
 \end{aligned}
\]
Using $u=u_0+q$ and $1+u_0u_0'=1/s$, we find
\[
 D_\varepsilon^3\Psi=24\varepsilon^2\partial_\varepsilon\Psi
      +24\left(\frac x2-\frac{u^2}4\right)D_\varepsilon\Psi
      -12\varepsilon(1+uu_x)\Psi .
\]
Divide by $24\varepsilon$ in the formal series. We have obtained the
two linearized equations
\begin{equation}\label{p:eq:linear-first}
 \begin{aligned}
 [\B(\varepsilon\partial_x)-(1-u)]\Psi&=0,\\
 \left[\varepsilon\partial_\varepsilon
 -\frac{\varepsilon^2}{24}\partial_x^3
 +\left(\frac x2-\frac{u^2}{4}\right)\partial_x
 -\frac{1+uu_x}{2}\right]\Psi&=0.
 \end{aligned}
\end{equation}
Proposition~\ref{p:prop:Delta} gives a nonzero leading coefficient
for $\Psi$ at $x=0$.

\subsection{Arithmetic transport}\label{p:sec:arithmetic}
\subsubsection{Coordinates at the endpoint}
We use the following coordinates in the transport equations and
coefficient extraction.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Coordinate & Definition or role\\
\midrule
$x$, $s=\sqrt{1-2x}$ & Pole variable and Hodge-polynomial variable\\
$\varepsilon$, $\xi$ & Genus variable and its Borel variable\\
$\mathcal A(x)$, $A=\mathcal A(0)=\pi^3/24$ &
Borel endpoint near $A$ and its value at $x=0$\\
$\Theta=\pi^2/4$, $X=x/\Theta$, $h=\varepsilon/A$ &
Constants and variables for the scaled equations\\
$a(X)=\mathcal A(\Theta X)/A$, $\kappa(X)=p(\Theta X)/\pi$ &
Scaled action and characteristic root\\
\bottomrule
\end{tabular}
\end{center}
The functions $q_g(s)$ occur in the transformed Hodge series. We
reserve $\mathfrak q_k(N)$ for the asymptotic coefficients in
\eqref{p:eq:Hodge-asymptotic}.

We record Taylor coefficients with $\Theta$ as a formal parameter.
Define
\begin{equation}\label{p:eq:beta}
 \beta(\kappa)=\kappa
      \frac{\tan(\sqrt \Theta(\kappa-1))}{\sqrt \Theta}.
\end{equation}
We work with the germ at $\kappa=1$ in $\Q[\Theta][[\kappa-1]]$.
Specializing $\Theta=\pi^2/4$ identifies $1+\Theta\beta(\kappa)$
with $\B(\pi\kappa)$. Thus the formal equations representing the
characteristic curve are
\begin{equation}\label{p:eq:implicit-beta}
 s=1+\Theta\beta,\qquad X=-\beta-\frac \Theta2\beta^2.
\end{equation}
Since $\beta(1)=0$ and $\beta'(1)=1$, formal inversion gives
$\kappa\in1+X\Q[\Theta][[X]]$. Write
\begin{equation}\label{p:eq:scaled-action}
 a(X)=\kappa^3+3\kappa s\beta,
 \qquad a_X=-6\kappa,
 \qquad c(X)=\beta'(\kappa(X))^{-1/2}.
\end{equation}
Thus $c\in1+X\Q[\Theta][[X]]$, and $a(X)$ specializes to
$\cA(\Theta X)/A$. Direct differentiation of
\eqref{p:eq:beta} gives
\begin{equation}\label{p:eq:beta-identities}
 \kappa\beta'=\kappa^2+s\beta,
 \qquad \kappa_X=-\frac1{s\beta'},
 \qquad \kappa\beta''=2\kappa+2(s-1)\beta'.
\end{equation}
These are identities over $\Q[\Theta]$ in the indicated local coordinates.

The scaled background is
\[
 U(X,h)=1-s+\sum_{g\ge1}h^{2g}U_g(X),
 \qquad U_g=(\Theta^3/9)^gq_g(s).
\]
By Lemma~\ref{p:lem:positive}, $q_g$ is a rational Laurent
polynomial in $s$. Since $s=1+\Theta\beta$, we have
$U\in\Theta\Q[\Theta][[X,h]]$ and
$U_g\in\Theta^{3g}\Q[\Theta][[X]]$.
Set
\begin{equation*}
 \mathcal P=\frac X2-\frac{U^2}{4\Theta}
     =\mathcal P_0+\sum_{g\ge1}h^{2g}\mathcal P_g.
\end{equation*}
The divisibility of $U$ by $\Theta$ puts $\mathcal P$ in
$\Q[\Theta][[X,h]]$. The coefficient
$\mathcal P_0=-s\beta/2$ equals $P_0/\Theta$ in the notation of
Section~\ref{p:sec:borel}.

\subsubsection{The algebraic transport recursion}
Write $e^{a/h}h^{-1/2}\Psi=b_*(X)+O(h)$. At order $h$, the
first equation in \eqref{p:eq:linear-first} gives
\[
  2\beta'(\kappa)(b_*)_X+\beta''(\kappa)\kappa_X b_*=0.
\]
Indeed, this is the $r=1$ term of \eqref{p:eq:normal-order} acting
on $b_*$ with $D_X=\partial_X$. Hence $b_*(X)$ is a constant
multiple of $c(X)=\beta'(\kappa(X))^{-1/2}$. The leading value in
Proposition~\ref{p:prop:Delta} makes that constant nonzero. Dividing
by it and by $e^{-a/h}h^{1/2}c(X)$ gives
$\Phi=\sum_{j\ge0}\phi_jh^j$ with $\phi_0=1$.

In the variables $X,h$, the second operator of
\eqref{p:eq:linear-first} is
\[
 h\partial_h-\frac{h^2}{216}\partial_X^3
   +\mathcal P\partial_X+\mathcal P_X-1.
\]
Conjugation by $e^{-a/h}h^{1/2}c$ replaces $\partial_X$ by
$D_X+6\kappa/h$, with $D_X=\partial_X+\ell$, $\ell=c_X/c$, and
$h\partial_h$ by $h\partial_h+a/h+1/2$. The coefficient of $h^{-1}$
vanishes since $a-\kappa^3+6\kappa\mathcal P_0=0$. At order zero,
\eqref{p:eq:beta-identities} gives
\[
 \mathcal P_0-\kappa^2/2=-\kappa\beta'/2,\qquad
 (\mathcal P_0)_X-\tfrac12-\kappa\kappa_X/2
       -\kappa\beta'\ell/2=0.
\]
For the second equality use $\ell=-\beta''\kappa_X/(2\beta')$
and $(\mathcal P_0)_X=1-1/(2s)$.
In the first equation the conjugate of
$\varepsilon\partial_x/\pi$ is $\kappa+hD_X/6$. Multiplication
of that equation by $-3\kappa/\Theta$ now gives the pair
\begin{equation}\label{p:eq:filtered-pair}
 \begin{aligned}
 \left[h\mathcal T+\sum_{r\ge2}h^rL_r\right]\Phi&=0,\\
 \left[h\partial_h+\mathcal T+\sum_{r\ge1}h^rA_r\right]\Phi&=0,
 \end{aligned}
 \qquad \mathcal T=-\frac\kappa2\beta'\partial_X.
\end{equation}
The coefficients of the first operator before division are multiples
of $\Theta$, since its
symbol contributes $\Theta\beta$ and
$U_g\in\Theta^{3g}\Q[\Theta][[X]]$ for $g\ge1$. Explicitly,
\begin{equation*}
 L_r=-3\kappa\left(
 \mathfrak N_r[\beta]+\mathbf1_{2\mid r}\,U_{r/2}/\Theta
 \right)\qquad(r\ge2),
\end{equation*}
and
\begin{equation*}
\begin{aligned}
 A_1&=6\kappa\mathcal P_1-\frac\kappa{12}D_X^2
       -\frac{\kappa_X}{12}D_X-\frac{\kappa_{XX}}{36},\\
 A_2&=\mathcal P_1D_X+(\mathcal P_1)_X-D_X^3/216,\\
 A_{2g-1}&=6\kappa\mathcal P_g,\qquad
 A_{2g}=\mathcal P_gD_X+(\mathcal P_g)_X\quad(g\ge2).
\end{aligned}
\end{equation*}
The term involving $U_{r/2}$ is omitted for odd $r$.
Every operator in these formulas has coefficients in $\Q[\Theta][[X]]$.

\begin{proposition}\label{p:prop:arithmetic}
For every $j\ge1$,
\begin{equation}\label{p:eq:phi-recursion}
 \phi_j=\frac1j\left(
       -\sum_{r=1}^j A_r\phi_{j-r}
       +\sum_{r=2}^{j+1}L_r\phi_{j+1-r}\right).
\end{equation}
Consequently $\phi_j\in\Q[\Theta][[X]]$ for all $j\ge0$.
\end{proposition}
\begin{proof}
The two operators in \eqref{p:eq:filtered-pair} act on the same
series $\Phi$ by the construction of \eqref{p:eq:linear-first}.
Their coefficients at orders
$h^{j+1}$ and $h^j$, respectively, give
\[
 \mathcal T\phi_j=-\sum_{r=2}^{j+1}L_r\phi_{j+1-r},
 \qquad
 (\mathcal T+j)\phi_j=-\sum_{r=1}^jA_r\phi_{j-r}.
\]
Subtract the first equation from the second to obtain
\eqref{p:eq:phi-recursion}. The right-hand side uses only earlier
coefficients and division by the nonzero integer $j$. Starting from
$\phi_0=1$, we can therefore run the recursion in $\Q[\Theta][[X]]$.
After specialization at $\Theta=\pi^2/4$, induction on $j$ identifies
the resulting series with the Taylor series of the coefficients of
the normalized variation $\Phi$.
\end{proof}

\subsubsection{The leading amplitude of the Hodge polynomial}
For the inverse Miura transform use the normalized local symbol
$F_{\rm loc}(\kappa)=\kappa\sec(\sqrt \Theta(\kappa-1))$. The original symbol
has the extra constant $\pi/2$. Using Proposition~\ref{p:prop:arithmetic}, define
\begin{equation}\label{p:eq:amplitude}
 b(X,h)=\sum_{j\ge0}b_j(X)h^j,
 \qquad
 b_j=c(X)\sum_{r=0}^j\mathfrak N_r[F_{\rm loc}]\phi_{j-r}.
\end{equation}
Then
\begin{equation*}
 b\in\Q[\Theta][[X,h]],\qquad b(0,0)=1.
\end{equation*}
By Corollary~\ref{p:cor:inverse-Miura} and \eqref{p:eq:Laplace-symbol},
$\delta W$ is a nonzero constant times $e^{-a/h}h^{1/2}b(X,h)$.
The terms coming from $u_0$ are holomorphic at the endpoint.
Since the leading power $(1-\xi/\cA(x))^{-1/2}$ is
$(-\cA(x))^{1/2}t^{-1/2}$ on a consistent choice of branches,
comparison of leading coefficients gives
\[
 \frac{D_w(x)\sqrt{\cA(x)}}{D_w(0)\sqrt A}=b_0(X).
\]
By \eqref{p:eq:implicit-amplitude} and $p=\pi\kappa$, we obtain,
with $x(s)=(1-s^2)/2$ and $X(s)=x(s)/\Theta$,
\begin{equation}\label{p:eq:Hodge-leading-amplitude}
 \mathcal D_0(s)=s^{-5}a(X(s))^{5/2}
                 \frac{b_0(X(s))}{\kappa(X(s))^2},
 \qquad \mathcal D_0(1)=1.
\end{equation}
The fractional powers in this formula take the value one at $s=1$.

\subsection{The marking polynomials}
To compare the transport coefficients with those of
Lemma~\ref{p:gamma-expansion}, let $G$ satisfy the hypotheses of
Lemma~\ref{p:lem:transfer} with a half-integral exponent. Write
\[
 G(\xi)=G_{\rm hol}(\xi)+\sum_{k\ge0}D_k(1-\xi/A)^{k-\alpha},
 \qquad \alpha\in\tfrac12+\ZZ,
\]
at $\xi=A$, with the branch obtained by continuation from $\xi=0$.
At $x=0$ we have $h=\varepsilon/A$. Divide $\delta G$ by $\delta[(1-\xi/A)^{-\alpha}]$.
In this quotient, formula \eqref{p:eq:relative-Laplace} gives the
coefficient
\begin{equation}\label{p:eq:gamma-dictionary}
 (-1)^k\frac{\Gamma(1-\alpha+k)}{\Gamma(1-\alpha)}D_k
 =\frac{\Gamma(\alpha)}{\Gamma(\alpha-k)}D_k
 \qquad\text{at } h^k.
\end{equation}
Indeed, the monodromy multiplier is independent of $k$ and
$(1-\xi/A)^k=(-t/A)^k$ at $x=0$. By
Lemma~\ref{p:lem:transfer}, these are precisely the multipliers of
$\Gamma(m+\alpha-k)$ after extracting the common factor
$2A^{-m}/\Gamma(\alpha)$ for odd $m$. This calculation also applies
if some leading $D_k$ vanish.

We shall use derivatives at fixed $\xi$. On the double cover they
act by $\partial_x|_t-\cA'\partial_t$. The identity
$\mathcal L_{\rm rel}\partial_t=\varepsilon^{-1}\mathcal L_{\rm rel}$
follows coefficientwise from the gamma recurrence for all half-integral
powers. Hence $\delta(\partial_xG)=\partial_x(\delta G)$, even when
a derivative introduces a negative power below $-1/2$. This is a
formal identity for the Laurent expansion on the double cover.

\subsubsection{A falling-factorial formula}
Define
\begin{equation*}
 \mathcal E(z,h)=
 \exp\left[-\frac{a(hz/6)-1}{h}-z\right]b(hz/6,h)
 =\sum_{k\ge0}\sum_{j=0}^{2k}c_{kj}(\Theta)h^kz^j.
\end{equation*}
Indeed, $a(0)=1$ and $a_X(0)=-6$ remove the negative and constant powers
of $h$ from the exponent. Each phase monomial is $h^{r-1}z^r$ with $r\ge2$,
and $r\le2(r-1)$. Every amplitude monomial $h^{m+r}z^r$, $m,r\ge0$, also
satisfies $r\le 2(m+r)$. Thus the coefficient of $h^k$ is a polynomial of degree at most
$2k$ in $z$.

\begin{proposition}\label{p:prop:marking-polynomials}
The normalized defect coefficients of \eqref{p:eq:Hodge-asymptotic} are given by
\begin{equation}\label{p:eq:marking-polynomials}
 \mathfrak q_k(N)=\sum_{j=0}^{2k}c_{kj}(\Theta)\fall{N-2}{j}.
\end{equation}
In particular $\mathfrak q_k(N)\in\Q[\Theta][N]$ and
$\deg_N\mathfrak q_k\le2k$.
\end{proposition}
\begin{proof}
Take $n\ge2$ and $d=n-2$. Since $H_{g,n}=w_g^{(d)}(0)$,
we need the coefficients of $\partial_x^d W(\xi,0)$.
The joint expansion at the positive endpoint can be differentiated
at fixed $\xi$ on smaller punctured neighbourhoods. Each derivative
lowers the exponent by at most one. Thus $\alpha=d+1/2$ and the
leading coefficient of $(1-\xi/A)^{-\alpha}$ is
\[
 D_w(0)(1/2)_d(\pi/A)^d,
\]
by $\cA'(0)=-\pi$. The derivative is odd in $\xi$ and continues to
a smaller bilateral $\Delta$-domain. Indeed, away from the endpoints
the contour stays in a compact subset of the joint domain, and at
the endpoints we have the differentiated convergent Puiseux series.
Lemma~\ref{p:lem:transfer} with $m=2g-1$ gives the gamma factors
$\Gamma(G_n-k)$ and the leading constant
\[
 \frac{2AD_w(0)}{\sqrt\pi}(\pi/A)^d
     = C_2(\pi/A)^d=C_n .
\]
Here $G_n=m+\alpha$. Division by the leading term leaves the
remainder $O_{R,n}(g^{-R-1})$ at every fixed order $R$.

By \eqref{p:eq:gamma-dictionary} and uniqueness in
\eqref{p:eq:Hodge-asymptotic}, the normalized coefficients are those
of $\partial_x^d(\delta W)|_{x=0}$ divided by its leading monomial.
This normalization removes a factor $(\pi/\varepsilon)^d$ relative
to $d=0$. Since $(\varepsilon/\pi)\partial_x=(h/6)\partial_X$,
Taylor translation in $X$ gives
\[
 \left.e^{zh\partial_X/6}
       \bigl(e^{-a(X)/h}b(X,h)\bigr)\right|_{X=0}
 =e^{-1/h}e^z\mathcal E(z,h).
\]
Taking $d![z^d]$ on both sides and using
$d![z^d]e^zz^j=\fall d j$ proves \eqref{p:eq:marking-polynomials}
for $n\ge2$. Both sides are polynomials in $n$ by
Lemma~\ref{p:gamma-expansion} and the definition of $\mathcal E$.
They agree at infinitely many integers, hence also at $0$ and $1$.
The coefficients $c_{kj}(\Theta)$ belong to $\Q[\Theta]$ by
\eqref{p:eq:scaled-action} and \eqref{p:eq:amplitude}.
\end{proof}

\subsubsection{Return to the volume normalization}
Let
\begin{equation}\label{p:eq:exact-E}
 E_{g,N}=\frac{2^{10g+4N-11}3^{4-4g-N}}{\pi^{6g+2N-5}}
          \frac{\Gamma(6g-6+2N)}{\Gamma(4g-3+N)}.
\end{equation}
At $N=0$ this is $K_g$ from \eqref{p:eq:Hodge-scale}.
For fixed $N$, the finite Stirling formula with remainder yields
\[
 \log\frac{C_NA^{-2g}\Gamma(2g+N-5/2)}{E_{g,N}}
 =\sum_{r=1}^R\frac{\Lambda_r(N)}{g^r}+O_{R,N}(g^{-R-1}),
\]
where, with $B_j(z)$ the Bernoulli polynomials,
\begin{equation}\label{p:eq:Stirling-polynomials}
 \Lambda_r(N)=\frac{(-1)^{r+1}}{r(r+1)}
 \left[\frac{B_{r+1}(N-5/2)}{2^r}
       +\frac{B_{r+1}(N-3)}{4^r}
       -\frac{B_{r+1}(2N-6)}{6^r}\right]\in\Q[N].
\end{equation}
One may obtain the stated remainder by taking sufficiently many terms in
the ordinary positive-real Stirling expansion and then expanding each
fixed shift of $ag$ to the required order.
For integer $j\ge0$ and $G_N>j$,
$\Gamma(G_N-j)/\Gamma(G_N)=\prod_{i=1}^j(G_N-i)^{-1}$ exactly.
Define the final coefficients by
\begin{equation}\label{p:eq:m-definition}
 \sum_{k\ge0}m_k(N)z^k
 =\exp\left(\sum_{r\ge1}\Lambda_r(N)z^r\right)
 \sum_{j\ge0}\mathfrak q_j(N)
 \frac{z^j}{\prod_{\ell=1}^j[2+(N-5/2-\ell)z]}.
\end{equation}
Only finitely many $j,r$ contribute to a fixed coefficient of $z$.
Each denominator has a nonzero rational constant term. Hence by
Proposition~\ref{p:prop:marking-polynomials},
$m_k(N)\in\Q[\Theta][N]=\Q[\pi^2][N]$.

The same construction gives $\deg_Nm_k\le2k$. Indeed,
$\deg_N\Lambda_r\le r+1\le2r$, so the coefficient of $z^a$ in
the exponential in \eqref{p:eq:m-definition} has degree at most $2a$.
In the $j$th summand of the second factor, its coefficient at $z^b$
has degree at most $2j+(b-j)=b+j\le2b$. Multiplication preserves
the bound $2k$ at order $z^k$.

\begin{proof}[Proof of the expansion in Theorem~\ref{thm:principal-main}]
For fixed $R,n$, expand the finitely many gamma ratios in
\eqref{p:eq:Hodge-asymptotic} and use the finite Stirling formula. The
remainder stays $O_{R,n}(g^{-R-1})$, and
\[
 \frac{H_{g,n}}{E_{g,n}}
 =\sum_{k=0}^R\frac{m_k(n)}{g^k}+O_{R,n}(g^{-R-1}).
\]
The normalization identity
\[
 2^{2g+1}\pi^{6g-6+2n}
 \frac{\Gamma(4g-3+n)}{\Gamma(6g-6+2n)}E_{g,n}
 =\frac{2^{12g+4n-10}}{3^{4g+n-4}\pi}
\]
then proves \eqref{eq:principal-main}.
Uniqueness holds first at each fixed $n$, by uniqueness of Poincar\'e
coefficients, and then as a polynomial identity, since two polynomials
agreeing at every nonnegative integer are equal.
The explicit coefficients are established in Section~\ref{p:sec:coefficients}.
\end{proof}

At $s=1$, the identities $P_g(1)=H_{g,0}$ and $K_g=E_{g,0}$
identify the Hodge and volume expansions. Uniqueness of the coefficients
of a Poincar\'e expansion gives
\[
 \mathcal D_k(1)=m_k(0)\qquad(k\ge0).
\]

\subsection{The first coefficient polynomials}\label{p:sec:coefficients}
We now compute the first three corrections. Only two coefficients
of the background, $q_1$ and $q_2$, are needed.

\subsubsection{A finite coefficient procedure}\label{p:subsec:normal-calculation}
The resolvent formula in \eqref{p:eq:normal-order} can be implemented
without manipulating differential operators abstractly. For a function
$f$, initialize $c^{(0)}_1=f$ and $c^{(0)}_m=0$ for $m\ne1$.
Set $c^{(r)}_m=0$ outside $1\le m\le2r+1$. The recursion is
\begin{equation}\label{p:eq:normal-algorithm}
 c^{(r+1)}_m=\frac16 D_Xc^{(r)}_{m-1}
       +\frac{m-2}{6}\kappa_Xc^{(r)}_{m-2},
 \qquad D_X=\partial_X+\ell .
\end{equation}
Then
\[
 \mathfrak N_r[F]f
 =\sum_{m=1}^{2r+1}
     \frac{F^{(m-1)}(\kappa)}{(m-1)!}\,c^{(r)}_m.
\]
To verify this, apply $(\lambda-\kappa)^{-1}D_X/6$ successively to
$(\lambda-\kappa)^{-1}f$. Differentiation of
$(\lambda-\kappa)^{-m}$ gives
$m\kappa_X(\lambda-\kappa)^{-m-1}$, which yields
\eqref{p:eq:normal-algorithm}. Taking the residue gives the formula.

To compute through $h^k$, it suffices to retain $\phi_j$ through
degree $2(k-j)$ in $X$ for $0\le j\le k$. Indeed, in
\eqref{p:eq:phi-recursion} the operators $A_r$ and $L_{r+1}$ acting
on $\phi_{j-r}$ have order at most $r+1\le2r$ for $r\ge1$.
In \eqref{p:eq:amplitude} the order of $\mathfrak N_r$ is at most
$r$. Thus these truncations give $b_j$ through degree $k-j$,
which is all that survives in $h^jb_j(hz/6)$ through $h^k$.

These cutoffs apply to the resulting amplitudes. In computing
their analytic coefficients one must differentiate the symbols
before truncating, or retain the extra Taylor coefficients consumed
by each differentiation.

For coefficient extraction it is convenient to work with
$\tau=\kappa-1$. The substitutions
\[
 \beta=\kappa\frac{\tan(\sqrt \Theta\tau)}{\sqrt \Theta},
 \qquad s=1+\Theta\beta,
 \qquad \partial_X=-\frac1{s\beta'}\partial_\tau
\]
make every required finite jet a rational polynomial computation in
$\Theta$. From \eqref{p:eq:q-exact} we obtain
\[
 q_1(s)=\frac1{12s^4},\qquad
 q_2(s)=\frac1{48s^8}+\frac{49}{288s^9}.
\]
Thus
\[
 U_1=\frac{\Theta^3}{108s^4},\qquad
 U_2=\frac{\Theta^6}{81}\left(\frac1{48s^8}+
                               \frac{49}{288s^9}\right),
\]
\[
 \mathcal P_1=\frac\beta2U_1,\qquad
 \mathcal P_2=\frac\beta2U_2-\frac{U_1^2}{4\Theta}.
\]
Equations \eqref{p:eq:phi-recursion}, \eqref{p:eq:amplitude} and
\eqref{p:eq:marking-polynomials} then determine the displayed polynomials.
For order $h^k$, only $\phi_0,\ldots,\phi_k$ and finitely many of their
Taylor coefficients are required. In particular, the coefficient
$h^kz^j$ is identically zero when $j>2k$.

\subsubsection{The first correction}
At $X=0$, the implicit relations \eqref{p:eq:implicit-beta} give
\[
 \kappa=1,\qquad \kappa_X=-1,\qquad \kappa_{XX}=-(\Theta+2),
 \qquad \ell=1,\quad \ell_X=4,
\]
where $\ell=c_X/c$. Substitution into the normal-ordering formulas gives
\[
 A_1(1)|_{X=0}=\frac{\Theta-10}{36},\qquad
 L_2(1)|_{X=0}=\frac{2\Theta-15}{36}.
\]
Consequently $\phi_1(0)=(\Theta-5)/36$. The first-order inverse Miura term
is $(2-\Theta)/12$, so that $b_1(0)=(1-2\Theta)/36$. Moreover
$b_0'(0)=0$ and $a''(0)=6$. Thus
\[
 [h]\mathcal E(z,h)=\frac{1-2\Theta}{36}-\frac{z^2}{12},
\]
and \eqref{p:eq:marking-polynomials} yields
\[
 \mathfrak q_1(N)=\frac{1-2\Theta}{36}-\frac{(N-2)(N-3)}{12}
 =-\frac{N^2}{12}+\frac{5N}{12}-\frac \Theta{18}-\frac{17}{36}.
\]
Since $\Lambda_1(N)=(3N^2-15N+17)/72$, we obtain
\[
 m_1(N)=\Lambda_1(N)+\frac12\mathfrak q_1(N)
       =-\frac{\Theta}{36}=-\frac{\pi^2}{144}.
\]
In particular, the independence of the first correction from the number
of poles follows from the transport equations.

\subsubsection{The second and third corrections}
The next two steps of the same recursion give
\[
 \phi_2(0)=\frac{\Theta^2-70\Theta+385}{2592},\qquad
 \phi_3(0)=\frac{432\Theta^4+1805\Theta^3+5145\Theta^2+75075\Theta-425425}{1399680}.
\]
The inverse Miura transformation gives the polynomials needed for
\eqref{p:eq:marking-polynomials} at orders two and three,
\[
\begin{aligned}
 2592[h^2]\mathcal E(z,h)
 &=4\Theta^2+20\Theta-35-(36\Theta^2+24\Theta)z\\
 &\quad +(12\Theta+30)z^2-(12\Theta+24)z^3+9z^4,\\
 1399680[h^3]\mathcal E(z,h)
 &=-4698\Theta^4-400\Theta^3-2100\Theta^2-11550\Theta+25025\\
 &\quad +(1080\Theta^3+3420\Theta^2+12600\Theta)z\\
 &\quad -(5940\Theta^3+3420\Theta^2+6300\Theta+17325)z^2\\
 &\quad +(1980\Theta^2+2700\Theta+12600)z^3\\
 &\quad -(810\Theta^2+1350\Theta+4725)z^4+(540\Theta+1080)z^5-135z^6.
\end{aligned}
\]
In particular, $\mathfrak q_j(2)=[h^j]\mathcal E(0,h)$.
For the last normalization step, put
$a_N=N-7/2$ and $b_N=N-9/2$. The gamma-ratio coefficients through
order three are
\[
 r_1=\frac{\mathfrak q_1}{2},\qquad
 r_2=\frac{\mathfrak q_2-a_N\mathfrak q_1}{4},\qquad
 r_3=\frac{\mathfrak q_3-(a_N+b_N)\mathfrak q_2
                         +a_N^2\mathfrak q_1}{8}.
\]
Hence
\[
\begin{aligned}
 m_1&=\Lambda_1+r_1,\\
 m_2&=\Lambda_2+\tfrac12\Lambda_1^2+\Lambda_1r_1+r_2,\\
 m_3&=\Lambda_3+\Lambda_1\Lambda_2+\tfrac16\Lambda_1^3
      +(\Lambda_2+\tfrac12\Lambda_1^2)r_1+\Lambda_1r_2+r_3.
\end{aligned}
\]
Substitution of \eqref{p:eq:Stirling-polynomials} and the coefficients
from \eqref{p:eq:normal-algorithm} gives, with $M=-\pi^2/144$,
\begin{equation}\label{p:eq:first-coefficients}
\begin{aligned}
 m_0(N)&=1,\\
 m_1(N)&=M,\\
 m_2(N)&=\frac M{24}N^3-\frac{3M}{8}N^2
       +\frac{4M-27M^2}{6}N+\frac{M+19M^2}{2},\\
 m_3(N)&=-\frac{8M+27M^2}{288}N^4
       +\frac{17M+65M^2}{48}N^3\\
 &\quad-\frac{860M+1890M^2-14256M^3}{576}N^2
       +\frac{104M-373M^2-6156M^3}{48}N\\
 &\quad-\frac{55M-3615M^2-28650M^3+126846M^4}{180}.
\end{aligned}
\end{equation}

These are the four volume polynomials in the revised text of
\cite[Conjecture~1]{YZZ}. In particular, the coefficient of $N$ in
$m_2$ is $(4M-27M^2)/6$ there. The first preprint
\cite[p.~5]{YZZarXiv} gives $(4M-17M^2)/6$.

\subsubsection{The degrees of the volume coefficients}

The logarithmic bound of Lemma~\ref{p:lem:marking-growth} now
identifies the highest powers at every order.

\begin{proposition}\label{p:prop:exact-volume-degrees}
Define $\ell_j(N)$ by
\[
 \log\left(\sum_{j\ge0}m_j(N)t^j\right)=\sum_{j\ge1}\ell_j(N)t^j.
\]
Then $\deg_N\ell_j\le j+1$ for $j\ge1$, and
$\deg_N m_j=\lfloor3j/2\rfloor$ for $j\ge2$. More precisely, put
$\alpha=M/24$ and $\beta_3=-(8M+27M^2)/288$, where $M=-\pi^2/144$.
For all $k\ge1$,
\[
 [N^{3k}]m_{2k}=\frac{\alpha^k}{k!},\qquad
 [N^{3k+1}]m_{2k+1}=\frac{\beta_3\alpha^{k-1}}{(k-1)!}.
\]
\end{proposition}

\begin{proof}
Taking logarithms in \eqref{p:eq:m-definition} and using
\eqref{p:eq:Hodge-asymptotic} gives $\ell_j=\Lambda_j+y_j$,
where $y_j$ is obtained by summation in \eqref{p:eq:log-Y}.
Lemma~\ref{p:lem:marking-growth} and \eqref{p:eq:Stirling-polynomials}
bound both degrees by $j+1$.

By \eqref{p:eq:first-coefficients}, $\ell_1=M$ is constant,
$[N^3]\ell_2=\alpha$, and $[N^4]\ell_3=\beta_3$. Both $\alpha$ and
$\beta_3$ are nonzero since $M<0$ and $8+27M=8-3\pi^2/16>0$.
In the exponential, a factor $\ell_jt^j$ of
order $j\ge2$ has degree at most $j+1$. Its shortfall from $3j/2$
is therefore at least $(j-2)/2$, while an order-one factor has
shortfall $3/2$. At order $2k$, only $k$ factors of order two can
attain degree $3k$. At order $2k+1$, degree $3k+1$ allows a
shortfall of only $1/2$, so it requires one factor of order three
and $k-1$ of order two. Their coefficients in the exponential give
the two formulas.
\end{proof}

Together with \eqref{p:eq:first-coefficients} and the expansion
already proved, this completes the proof of
Theorem~\ref{thm:principal-main}.

Appendix~\ref{app:bernoulli-catalan} separates an all-index sign
inequality from the asymptotic estimate furnished by this expansion.

\subsection{A uniform remainder for the logarithm of the volume}

The first correction in Theorem~\ref{thm:principal-main} is independent
of the number of poles. To see when the cubic term in $m_2(n)$ becomes
comparable to it, we estimate the error made at each successive
marking. Write $V_{g,n}=\Vol\cQ_{g,n}/M_{g,n}=H_{g,n}/E_{g,n}$.

\begin{proposition}\label{p:prop:uniform-log}
There is a $\delta>0$, independent of the truncation order $J$,
such that for every fixed integer $J\ge0$ we have, uniformly for
integers $0\le n\le\delta g$ as $g\to\infty$,
\begin{equation}\label{p:eq:uniform-log}
 \log V_{g,n}=\sum_{j=1}^J\frac{\ell_j(n)}{g^j}
       +O_J\left(\frac{(1+n)^{J+2}}{g^{J+1}}\right),
\end{equation}
where $\ell_j$ is defined in Proposition~\ref{p:prop:exact-volume-degrees}.
In particular, for $0\le t<\infty$,
\[
 \frac{n}{g^{1/3}}\longrightarrow t
 \quad\Longrightarrow\quad
 g\log V_{g,n}\longrightarrow
 -\frac{\pi^2}{144}\left(1+\frac{t^3}{24}\right).
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{p:lem:positive} and the relation between $w_{g,j}$ and
$b_{g,j}$ following \eqref{p:eq:string-product}, we have $b_{g,j}\ge0$.
Thus \eqref{p:eq:string-product} expresses $R_{g,m}$ as a weighted mean
of $(5g-5-j+2m)/g$ for $0\le j\le g$. In particular, for $g\ge3$,
\[
 c:=2\le R_{g,m}\le 5+2m/g .
\]
By Theorem~\ref{p:thm:Hodge-polynomial}, as in the proof of
Lemma~\ref{p:lem:marking-growth}, the function
$g^{-1}\log(\mathcal F_g(x)/\mathcal F_g(0))$ is holomorphic and
uniformly bounded on a fixed closed disc $|x|\le r$ for all large $g$.
We take the logarithm vanishing at zero. Cauchy's estimate gives
$|K_{g,s}|\le C s!\,r^{-s}$ for every $s\ge1$.
Consequently the absolute value of the $s$th summand in
\eqref{p:eq:successive-markings} for $n=m$ is at most
\[
 \binom m{s-1}g^{1-s}C s!\,r^{-s}c^{1-s}
 \le \frac Cr\,s\left(\frac{m}{crg}\right)^{s-1}.
\]
Fix $0<\delta<\min(1/2,cr/2)$. For $m\le\delta g$ put
$w=m/(crg)\le1/2$. The tail starting at $s=J+2$ is
$O_J((m/g)^{J+1})$, since
\[
 \sum_{s\ge J+2}s w^{s-1}
 =w^{J+1}\left(\frac{J+2}{1-w}+\frac{w}{(1-w)^2}\right).
\]

Put $t_m=(1+m)/g$. We claim that uniformly in this range
\[
 R_{g,m}=\sum_{j=0}^J\frac{\rho_j(m)}{g^j}+O_J(t_m^{J+1}),
\]
with the polynomials of Lemma~\ref{p:lem:marking-growth}.
For $J=0$ this follows from $K_{g,1}=\lambda+O(g^{-1})$ and the
tail estimate. Suppose the claim holds at every lower order,
uniformly over the same range of $m$. The term $s=1$ uses only the
expansion of $K_{g,1}$ through order $J$. For
$2\le s\le\min(m+1,J+1)$ put $L=J-s+1<J$. We need $K_{g,s}$
and the reciprocals of $R_{g,m-i}$ only through order $L$.
For $1\le i\le s-1$ we have $0\le m-i<m$ and $t_{m-i}\le t_m$.
Each term of order $j$ in a ratio or its formal reciprocal
is $O_J(t_m^j)$ by the degree bound $\deg\rho_j\le j$ and
$\rho_0=\lambda\ne0$. Multiplying the truncated reciprocal by the
actual ratio therefore gives $1+O_J(t_m^{L+1})$ by induction.
Division by the actual ratio, bounded below by $c$, proves the same
error bound for the reciprocal. The product through order $L$ thus
has error $O_J(t_m^{L+1})$. Its prefactor
$g^{1-s}\binom m{s-1}=O_J(t_m^{s-1})$ raises this to
$O_J(t_m^{J+1})$. This is the coefficient calculation of
Lemma~\ref{p:lem:marking-growth}, and proves the claim.

By \eqref{p:eq:exact-E},
\[
 \frac{V_{g,m+1}}{V_{g,m}}
 =\frac{R_{g,m}}{\lambda}
 \frac{1+(m-3)/(4g)}
 {(1+(2m-6)/(6g))(1+(2m-5)/(6g))}.
\]
Each factor lies in a fixed compact subinterval of $(0,\infty)$
containing $1$ and differs from $1$ by $O(t_m)$. Taylor's theorem
on this interval gives an error $O_J(t_m^{J+1})$ for the logarithms.
After substitution, each term of order $j$ is $O_J(t_m^j)$, so
discarding orders above $J$ preserves this bound on the error.
For each fixed $m$, uniqueness in Theorem~\ref{thm:principal-main}
identifies the coefficient of $g^{-j}$ in this logarithmic increment
as $\ell_j(m+1)-\ell_j(m)$. This identifies the coefficient
polynomials for all $m$. Summing from $m=0$ to $n-1$ and adding
the expansion of $\log V_{g,0}$ gives \eqref{p:eq:uniform-log}, since
$\sum_{m<n}t_m^{J+1}\le n^{J+2}/g^{J+1}$.

Finally, \eqref{p:eq:first-coefficients} gives $\ell_1=M=-\pi^2/144$
and $\ell_2(n)=m_2(n)-M^2/2=Mn^3/24+O((1+n)^2)$.
For $n=O(g^{1/3})$ the error in \eqref{p:eq:uniform-log} at $J=2$
is $O(g^{-5/3})$, which proves the limit.
\end{proof}

Successive error bounds in \eqref{p:eq:uniform-log} differ by
a factor $(1+n)/g$ apart from constants depending on $J$.
This factor tends to zero for $n=o(g)$. For $n/g\to u\in(0,\delta)$
the error bound is $O_J(g u^{J+2})$.

\subsubsection{Comparison on the principal family}
Take $p=n\le B\log(D+1)$, with $B>0$ fixed and $D=6g-6+2p$.
Here $p=O_B(\log g)$. By \eqref{p:eq:uniform-log} at $J=2$
and \eqref{p:eq:first-coefficients},
\[
 \log V_{g,p}=\frac M g+\frac{m_2(p)-M^2/2}{g^2}
                   +O_B\left(\frac{(1+p)^4}{g^3}\right).
\]
Since $m_2(p)=O((1+p)^3)$, exponentiation gives
$V_{g,p}=1+M/g+m_2(p)/g^2+O_B((1+p)^4/g^3)$.
Substituting $g=(D+6-2p)/6$ gives first coefficient
$6M=-\pi^2/24$ and second coefficient
\[
 36m_2(p)+6M(2p-6)=F(p,2/3)
\]
by \eqref{r17:eq:F}. The actual density of simple zeros is
$X=(2D-p)/(3D)$, so replacing $F(p,2/3)$ by $F(p,X)$ costs
$O((1+p)^2/D)$ in the coefficient. We have thus recovered both
corrections of \eqref{r5:eq:intro-log-volume} by the Hodge calculation.

\subsection{The Hodge-degree distribution}
\begin{corollary}\label{p:cor:fixed-moments}
For every fixed nonnegative integer $r$, both
\[
 \frac{P_g^{(r)}(1)}{K_gg^r}
 \quad\hbox{and}\quad
 \frac1{K_gg^r}\sum_{j=0}^g j^r b_{g,j}
\]
have complete expansions in integer powers of $g^{-1}$, with remainder
$O_{R,r}(g^{-R-1})$ after order $R$.
\end{corollary}

\begin{proof}
On a smaller disc, Cauchy's estimate gives
$\mathcal R_{g,R}^{(\ell)}(1)=O_{R,\ell}(g^{-R-1})$.
Since $\chi(1)=0$, the derivative
$\partial_s^j e^{g\chi(s)}|_{s=1}$ is a polynomial in $g$ of degree
at most $j$. Apply Leibniz's rule to
\eqref{p:eq:uniform-Hodge-polynomial} and divide by $g^r$.
The normalized error is $O_{R,r}(g^{-R-1})$.
For the second expression use $(s\partial_s)^rP_g(s)|_{s=1}$,
a finite linear combination of derivatives of order at most $r$.
\end{proof}

Twice differentiating \eqref{p:eq:string-product} gives
$w_{g,j}=(5g-5-j)(5g-3-j)b_{g,j}$. Both factors are positive for
$g\ge2$, and Lemma~\ref{p:lem:positive} gives $w_{g,j}\ge0$.
Also, $P_g(1)=H_{g,0}>0$ by Lemma~\ref{p:lem:potential-recovery}
and positivity of $w_g$. We can thus define the random Hodge degree
$J_g$ by
\[
 \mathbb P(J_g=j)=\frac{b_{g,j}}{P_g(1)},\qquad 0\le j\le g.
\]

\begin{corollary}\label{p:cor:Hodge-CLT}
Set
\[
 \mu=5-\frac{48}{\pi^2},\qquad
 \sigma^2=\frac{96(10-\pi^2)}{\pi^4}>0.
\]
Then
\[
 \mathbb E J_g=\mu g+\frac{52}{\pi^2}-5+O(g^{-1}),
 \qquad \operatorname{Var}(J_g)=\sigma^2g+O(1),
\]
and $(J_g-\mu g)/(\sigma\sqrt g)$ converges in distribution to a
standard normal random variable. For each fixed $r\ge1$,
\[
 \operatorname{cum}_r(J_g)
 =g\left.\frac{\dd^r}{\dd u^r}\chi(e^u)\right|_{u=0}
  +\left.\frac{\dd^r}{\dd u^r}\log\mathcal D_0(e^u)\right|_{u=0}
  +O_r(g^{-1}).
\]
The terms of order $g^{-1}$ and smaller have a complete expansion in
integer powers of $g^{-1}$.
\end{corollary}
\begin{proof}
Since $\mathcal D_0(1)=1$, it is bounded away from zero on a smaller
closed disc. Theorem~\ref{p:thm:Hodge-polynomial} then shows that
$P_g$ has no zeros on this disc for all sufficiently large $g$.
For complex $u$ near zero, take the logarithm that vanishes at $u=0$.
The theorem gives
\[
 \log\mathbb E e^{uJ_g}
 =g\chi(e^u)
  +\log\frac{\mathcal D_0(e^u)}{\mathcal D_0(1)}+O(g^{-1}),
\]
with a holomorphic uniform remainder. Expanding the logarithm to
any fixed order in $g^{-1}$ and applying Cauchy's formula at $u=0$
gives the stated cumulant expansion. The identities
$a_X(0)=-6$ and $a_{XX}(0)=6$ yield
\[
 \chi'(1)=5-\frac{12}{\Theta},\qquad
 \chi''(1)=-5-\frac{12}{\Theta}+\frac{60}{\Theta^2},
\]
so $\chi''(1)+\chi'(1)=60/\Theta^2-24/\Theta=\sigma^2$.
Since $b'_0(0)=0$ and $\kappa_X(0)=-1$, the amplitude in
\eqref{p:eq:Hodge-leading-amplitude} gives
$(\log\mathcal D_0)'(1)=52/\pi^2-5$, the constant term in the mean.
For the central limit theorem, substitute $u=iv/(\sigma\sqrt g)$
and subtract $\mu gu$. The resulting logarithm of the characteristic
function is $-v^2/2+O_v(g^{-1/2})$, which gives the stated limit.
This is the characteristic-function argument for analytic quasi-powers
\cite{Hwang}.
\end{proof}

\section{Area constants at fixed pole number}\label{sec:area}

Goujard's formula for the area Siegel--Veech constant of a principal
stratum involves a sum over all splittings of the genus
\cite[Section~4.2, Corollary~1]{GoujardSV}. Aggarwal used this
formula to deduce the limit $1/4$ from the leading volume asymptotic
\cite[Section~11]{AggQ}. Yang, Zagier and Zhang asked whether the
volume expansion determines the area expansion to all orders
\cite[end of Section~4]{YZZ}. It does. At a given order only finitely
many terms near the two ends of the splitting sum contribute. Each
of them amounts to shifting the genus and the number of markings by
fixed integers.

Write $c_{g,n}=c_{\mathrm{area}}(\cQ_{g,n})$. On the unit-area
stratum with normalized Masur--Veech measure, the mean sum of the
areas of maximal cylinders of waist length at most $L$ is
$\pi L^2 c_{g,n}$ for every $L>0$ \cite[(1.4)]{EKZ}.
The same identity holds on our area-$1/2$ slice with actual
cylinder areas. Indeed, dilation to unit area multiplies each
area by two and replaces $L$ by $\sqrt2 L$, leaving the quotient
by $\pi L^2$ unchanged.

\begin{theorem}\label{a:transfer}
Suppose that for all fixed integers $n,R\ge0$ the normalized principal
volumes satisfy \eqref{eq:principal-main}, with $m_0=1$ and
$m_j(N)\in\Q[\pi^2,N]$. Then there is a unique sequence
$c_j(N)\in\Q[\pi^2,N]$ such that for all fixed integers $n,R\ge0$,
\begin{equation}\label{a:area-expansion}
 c_{g,n}=\sum_{j=0}^{R}\frac{c_j(n)}{g^j}
             +O_{R,n}(g^{-R-1}).
\end{equation}
Here $c_0=1/4$, and \eqref{a:coefficient-series} below determines
all the coefficients. If $\deg_N m_j\le2j$ for every $j$, then
$\deg_N c_j\le2j$ for every $j$.
\end{theorem}

\subsection{The two ends of the splitting sum}

For $g\ge3$ and $n\ge0$, Goujard's formula in the notation of
\cite[(2), (90)]{YZZ} reads
\begin{equation}\label{a:goujard}
 4\pi^2H_{g,n}c_{g,n}
 =n(n-1)H_{g,n-1}+H_{g-1,n+2}+S_{g,n},
\end{equation}
where
\begin{equation}\label{a:separating-sum}
 S_{g,n}=\sum_{k=1}^{n+1}\binom n{k-1}
 \sum_{\substack{0\le h\le g\\
                 3h-3+k>0\\
                 3(g-h)-3+n+2-k>0}}
 H_{h,k}H_{g-h,n+2-k}.
\end{equation}
The first term on the right of \eqref{a:goujard} is omitted for
$n<2$, when there is no pair of poles. The splittings in
\eqref{a:separating-sum} are ordered, with positive-dimensional
moduli spaces of marked curves on both sides.

For a formula valid throughout this range, including $n=0,1$, see
\cite[Corollary~4.2]{ABCDGLW}. Here $2g+n-2\ge4$, so its
hypotheses hold. Its sum runs over stable splittings. In that formula
the Masur--Veech polynomials at zero have values
\[
 V\Omega^{\mathrm{MV}}_{h,k}(0)
 =2^{3-2h-k}\pi^{6h-6+2k}H_{h,k}.
\]
For the nonempty principal strata this follows from
\cite[(1.2) and Section~4.2]{ABCDGLW} and \cite[(1)--(2)]{YZZ}.
The two initial
values in \cite[Theorem~1.2]{ABCDGLW} are $1$ at $(0,3)$ and
$\zeta(2)/2$ at $(1,1)$, in agreement with $H_{0,3}=1$ and
$H_{1,1}=1/12$ from $\mathcal F_0''$ and $\mathcal F_1'$.
The ratios of the prefactors, computed after
\eqref{g:eq:area-coefficient}, cancel the factor $1/2$ in the
ordered splitting sum relative to the nonseparating term.

The endpoint $(1,1)$ records the Abelian torus in Goujard's
configuration $\mathcal C_3$. The quadratic stratum $\cQ(1,-1)$
is empty. To check the torus weight directly, put $m=4g-4+n$ and
$D=6g-6+2n$. By
\cite[Section~4.2, Corollary~1 and Figure~11]{GoujardSV} and
\eqref{p:eq:volume}, the contribution to $c_{g,n}$ including all
choices of zeros is
\[
 \frac{m(m-1)(m-2)}{2}\,\frac{\pi^2}{3}
 \frac{(D-5)!}{(D-1)!}
 \frac{\Vol\cQ_{g-1,n+1}}{\Vol\cQ_{g,n}}
 =\frac{H_{g-1,n+1}}{24\pi^2H_{g,n}}.
\]
Multiplying by $4\pi^2H_{g,n}$ gives $2H_{1,1}H_{g-1,n+1}$,
exactly the two orders in \eqref{a:separating-sum}.

In genus zero the sum starts at $k=4$. Replacing the dimension
condition on each side by stability adds exactly the contributions
of $\overline{\mathcal M}_{0,3}$, for which $H_{0,3}=1$.
When $n\ge2$, the two orderings give
$2\binom n2 H_{0,3}H_{g,n-1}=n(n-1)H_{g,n-1}$.
Thus we may include the pole-pair term in the splitting sum by
allowing the endpoint $(0,3)$.

\begin{example}\label{r17:ex:area}
For $g=3$ and $n=2$, every splitting in \eqref{a:separating-sum}
has genera $1$ and $2$. Grouping the two orders and using the Hodge recursion
\cite[(13)--(17)]{YZZ} gives
\[
\begin{aligned}
 4\pi^2 H_{3,2}c_{3,2}
 &= H_{2,4}+2H_{3,1}\\
 &\quad +2\bigl(H_{1,1}H_{2,3}+2H_{1,2}H_{2,2}
                    +H_{1,3}H_{2,1}\bigr)\\
 &=\frac{10109}{384}+\frac{20555}{41472}
                    +\frac{13897}{23040}.
\end{aligned}
\]
The term $2H_{3,1}$ accounts for the pole pair. Since
$H_{3,2}=77633/27648$, we obtain $\pi^2 c_{3,2}=2843354/1164495$,
in agreement with \cite[Table~C.2]{ABCDGLW}.
\end{example}

To bound the middle of the sum we only need the leading term
\eqref{p:eq:leading}. It follows from the case $R=0$ of the
volume hypothesis by \eqref{p:eq:volume} and Stirling's formula.

\begin{lemma}\label{a:middle-tail}
For fixed integers $n\ge0$ and $L\ge2$,
\begin{equation}\label{a:middle-tail-bound}
 \frac1{H_{g,n}}
 \sum_{k=1}^{n+1}\binom n{k-1}
 \sum_{h=L}^{g-L}|H_{h,k}H_{g-h,n+2-k}|
 =O_{L,n}(g^{-2L+2}).
\end{equation}
\end{lemma}

\begin{proof}
For each fixed $k\ge1$, \eqref{p:eq:leading} and the finitely many
smaller genera give a constant $D_k>0$ such that
\[
 |H_{h,k}|\le D_k A^{-2h}\Gamma(2h+k-5/2)
 \qquad(h\ge2).
\]
Put $G=2g+n-5/2$. The denominator $H_{g,n}$ is bounded below by a
positive multiple of $A^{-2g}\Gamma(G)$ for all sufficiently large $g$.
For $1\le k\le n+1$, the quotient in each summand is therefore
bounded by a constant depending only on $n$ times
\begin{equation}\label{a:gamma-product}
 \frac{\Gamma(2h+k-5/2)
       \Gamma(2(g-h)+n-k-1/2)}{\Gamma(G)}.
\end{equation}
Its logarithm is convex in $h$ on $[L,g-L]$. At $h=L$,
\eqref{a:gamma-product} is $O_{L,n}(g^{-(2L+k-2)})$, and at $h=g-L$
it is $O_{L,n}(g^{-(2L+n-k)})$. Both exponents are at least
$2L-1$. Summing over at most $g$ terms for each $k$ proves
\eqref{a:middle-tail-bound}.
\end{proof}

\subsection{Integer shifts of the volume formula}

Set $z=g^{-1}$ and $V_N(z)=\sum_{j\ge0}m_j(N)z^j$.
For the nonseparating term we need the shift $(h,a)=(1,2)$,
sending $(g,n)$ to $(g-h,n+a)$. At a separating endpoint
$(h,k)$ we need $(h,a)=(h,2-k)$. Write
\[
 \mathcal I=\{(h,k)\in\ZZ_{\ge0}\times\ZZ_{\ge1}:2h+k-2>0\},
 \qquad d_{h,k}=2h+k-2.
\]
For either kind of shift put $d=2h-a$. This is zero for the
nonseparating term and equals $d_{h,k}$ at a separating endpoint.
Define
\begin{equation}\label{a:endpoint-ratio}
 T_{h,a}(N,z)=
 \frac{\pi^{2(h+d-1)}z^d}{4\cdot48^d}
 \frac{\displaystyle\prod_{i=1}^{2h+d}
                    \left(1+\frac{N-3-i}{4}z\right)}
      {\displaystyle\prod_{i=1}^{2h+2d}
                    \left(1+\frac{2N-6-i}{6}z\right)}
 \frac{V_{N+a}\bigl(z/(1-hz)\bigr)}{V_N(z)}.
\end{equation}
The coefficient formula is
\begin{equation}\label{a:coefficient-series}
 \sum_{j\ge0}c_j(N)z^j=T_{1,2}(N,z)
    +2\sum_{(h,k)\in\mathcal I}
          \binom N{k-1}H_{h,k}T_{h,2-k}(N,z).
\end{equation}
Only endpoints with $d_{h,k}\le j$ occur at order $j$.
All shifted coefficients are evaluated as polynomials.
In particular, at $N=n\ge0$ the terms with $k>n+1$ vanish
by the binomial factor.

\begin{proof}[Proof of Theorem~\ref{a:transfer}]
For a fixed shift with $n+a\ge0$ we claim that
\[
 \frac{H_{g-h,n+a}}{4\pi^2H_{g,n}}\sim T_{h,a}(n,g^{-1})
\]
as a full Poincar\'e expansion. Indeed, $H_{g,n}/E_{g,n}$ is the
normalized volume, with $E_{g,n}$ given by \eqref{p:eq:exact-E}.
The two Gamma arguments $6g-6+2n$ and $4g-3+n$ decrease by
$6h-2a=2h+2d$ and $4h-a=2h+d$, respectively. The identity
$\Gamma(y-m)/\Gamma(y)=\prod_{i=1}^m(y-i)^{-1}$ gives the two
finite products in \eqref{a:endpoint-ratio}. The powers of $2,3$
and $g$ simplify by
\[
 2^{-10h+4a}3^{4h-a}
 \frac{(4g)^{2h+d}}{(6g)^{2h+2d}}
       =(48g)^{-d}.
\]
The remaining factor is $\pi^{6h-2a-2}/4=\pi^{2(h+d-1)}/4$.
The shifted genus gives $(g-h)^{-1}=z/(1-hz)$.
Since the normalized volume in the denominator tends to one, the
division preserves the error at every fixed truncation order.

Fix $n,R$ and take $L=R+2$ in Lemma~\ref{a:middle-tail}. The middle
range contributes $O_{R,n}(g^{-R-1})$ after normalization.
For $g>2L$, the two remaining ranges are disjoint and exchanged by
$(h,k)\mapsto(g-h,n+2-k)$, which preserves $\binom n{k-1}$.
Include $(0,3)$ to account for the pole pair. For $0\le h<L$,
$k\le n+1$, the other side is stable for all sufficiently large $g$.
Each of these finitely many endpoints contributes
$O_{R,n}(g^{-d_{h,k}})$.
Dropping those with $d_{h,k}>R$ and expanding the others proves
\eqref{a:coefficient-series} through $z^R$, with error
$O_{R,n}(g^{-R-1})$. All endpoints with $d_{h,k}\le R$ have $h<L$.

The numbers $H_{h,k}$ are rational and $h+d-1\ge0$ for all the
shifts used here. Hence the coefficients belong to $\Q[\pi^2,N]$.
The constant term comes only from $T_{1,2}$ and equals $1/4$.
Uniqueness at each $n$ follows by successive limits, and equality
at all nonnegative integers determines each polynomial uniquely.

Finally suppose $\deg_N m_j\le2j$. For series with constant term one,
the bound $\deg_N[z^j]F\le2j$ is preserved by multiplication,
inversion, fixed shifts of $N$ and the substitution $z\mapsto z/(1-hz)$.
It holds for each factor after extracting the monomial prefactor
in \eqref{a:endpoint-ratio}. The degree $k-1$ of the binomial
coefficient is at most $2d_{h,k}$ since $k-1=d_{h,k}+1-2h$
and $d_{h,k}\ge1$. This proves the asserted bound for $c_j$.
\end{proof}

The logarithmic degree estimate for the actual volume polynomials
improves this bound. It also singles out the terms that can contribute
to the highest power of $N$.

\begin{proposition}\label{a:prop:area-degree-bound}
For $j\ge1$, $\deg_N c_j\le j+1$. At order $z^j$ in
\eqref{a:coefficient-series}, the nonseparating term has degree
at most $j$. The contribution of $(h,k)\in\mathcal I$ vanishes
for $j<d_{h,k}$ and has degree at most $j+1-2h$ otherwise.
\end{proposition}

\begin{proof}
Let $\ell_j(N)=[z^j]\log V_N(z)$. By
Proposition~\ref{p:prop:exact-volume-degrees}, $\deg_N\ell_j\le j+1$.
For the last ratio in \eqref{a:endpoint-ratio},
\begin{equation}\label{a:log-difference}
 [z^j]\log\frac{V_{N+a}\bigl(z/(1-hz)\bigr)}{V_N(z)}
 =\ell_j(N+a)-\ell_j(N)
   +\sum_{i=1}^{j-1}\binom{j-1}{i-1}h^{j-i}\ell_i(N+a).
\end{equation}
The finite difference lowers the degree by at least one. The terms
in the sum also have degree at most $j$. Exponentiation preserves
this bound, as do the finite products and their inverses.
After extracting $z^d$, the remaining series in $T_{h,a}$ therefore
has degree at most the order in $z$. For $(h,k)\in\mathcal I$,
the binomial factor raises the bound to $j-d_{h,k}+k-1=j+1-2h$.
\end{proof}

\subsection{Initial coefficients}\label{a:sec:initial}

Put $M=-\pi^2/144$. Since $m_1=M$ is constant, the volume ratio in
$T_{1,2}$ has no linear term in $z$. Its finite products give
\[
 [z]T_{1,2}
 =\frac14\left(\frac{2N-9}{4}-\frac{4N-15}{6}\right)
 =\frac{3-2N}{48}.
\]
The endpoints of defect one are $(0,3)$ and $(1,1)$. The latter has
$H_{1,1}=\langle\tau_1\rangle_1+\langle\lambda_1\tau_0\rangle_1
=1/12$. Thus \eqref{a:coefficient-series} gives
\begin{equation}\label{a:first-correction}
 c_1(N)=\frac{3-2N}{48}+\frac{N(N-1)}{192}+\frac{\pi^2}{1152}
       =\frac{N^2-9N+12-24M}{192}.
\end{equation}
In particular the $\pi^2$ term comes entirely from the genus-one
endpoint.

The endpoints of defects two and three have Hodge numbers
\cite[(2) and Table~1]{YZZ}
\begin{equation}\label{a:low-data}
\begin{aligned}
 d_{h,k}=2\qquad & H_{0,4}=1,\qquad H_{1,2}=1/8,\\
 d_{h,k}=3\qquad & H_{0,5}=3,\qquad H_{1,3}=11/24,\qquad H_{2,1}=29/640.
\end{aligned}
\end{equation}

\begin{proposition}\label{a:initial-coefficients}
The next two correction polynomials are
\begin{equation}\label{a:second-correction}
\begin{aligned}
 c_2(N)
 &=-\frac{5+12M}{2304}N^3
   +\frac{59+180M}{2304}N^2\\
 &\quad-\frac{11+24M-72M^2}{128}N
   +\frac{23+15M-648M^2}{288}
\end{aligned}
\end{equation}
and
\begin{equation}\label{a:third-correction}
\begin{aligned}
 c_3(N)
 &=\frac{4+17M+54M^2}{4608}N^4
   -\frac{179+978M+3564M^2}{13824}N^3\\
 &\quad+\frac{929+5169M+13554M^2-42768M^3}{13824}N^2\\
 &\quad-\frac{989+4851M-4428M^2-192456M^3}{6912}N\\
 &\quad+\frac{295+1165M-16140M^2-105300M^3+253692M^4}{2880}.
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
To give the finite calculation, let $D_j$ denote the right side of
\eqref{a:log-difference} for a given $(h,a)$, and set
\[
 \omega_j=D_j+\frac{(-1)^{j-1}}{j}
   \left\{\sum_{i=1}^{2h+d}\left(\frac{N-3-i}{4}\right)^j
         -\sum_{i=1}^{2h+2d}\left(\frac{2N-6-i}{6}\right)^j\right\}.
\]
The $\omega_j$ are the logarithmic coefficients after removal of the
monomial prefactor in \eqref{a:endpoint-ratio}. Thus
\[
 \frac{4\cdot48^d}{\pi^{2(h+d-1)}z^d}T_{h,a}
 =1+\omega_1z+\left(\omega_2+\tfrac12\omega_1^2\right)z^2
    +\left(\omega_3+\omega_1\omega_2+\tfrac16\omega_1^3\right)z^3+O(z^4).
\]
Use $\ell_1=M$, $\ell_2=m_2-M^2/2$ and
$\ell_3=m_3-Mm_2+M^3/3$ from \eqref{p:eq:first-coefficients}.
In \eqref{a:coefficient-series} retain this expansion through degree
$3-d$ for each shift. Substituting $H_{0,3}=1$, $H_{1,1}=1/12$
and \eqref{a:low-data}, and collecting powers of $N$ gives
\eqref{a:second-correction} and \eqref{a:third-correction}.
\end{proof}

Let $C_j^{\mathrm{YZZ}}(N)$ denote the polynomials printed after
(91) in the authors' revised text \cite[p.~15]{YZZ}.
In the additive normalization of (91),
\eqref{a:first-correction}, \eqref{a:second-correction}
and \eqref{a:third-correction} give
\[
 c_0=C_0^{\mathrm{YZZ}}=\tfrac14,\qquad
 4c_j=C_j^{\mathrm{YZZ}}\quad(1\le j\le3).
\]
The factor of four can already be checked at $N=0$. The
nonseparating term contributes $1/16$ to $c_1(0)$ and the two
orders of the torus endpoint contribute $\pi^2/1152$ together.
Their sum is $(1-2M)/16$, whereas the printed value of
$C_1^{\mathrm{YZZ}}(0)$ is $(1-2M)/4$.
There is a separate difference between versions. The coefficient
of $N$ in the printed second correction is $-(11+24M-72M^2)/32$
in \cite[p.~15]{YZZ} and $-(11+6M-72M^2)/32$
in \cite[p.~15]{YZZarXiv}.

For a finite-genus check, set $n=0$ in \eqref{a:goujard}. Then
\[
 \pi^2c_{g,0}=
 \frac{H_{g-1,2}+\sum_{h=1}^{g-1}H_{h,1}H_{g-h,1}}{4H_{g,0}} .
\]
The table gives two values obtained from the Hodge recursion
\cite[(13)--(17)]{YZZ}. Starting with $\mathcal F_0,\mathcal F_1$,
we compute $\mathcal F_h$ successively from (17) and use
$H_{h,k}=\mathcal F_h^{(k)}(0)$ in the displayed ratio. This
calculation uses rational arithmetic up to the final division by
$\pi^2$. The source file includes the calculation for this table and the example above.
\begin{center}
\begin{tabular}{rrr}
\toprule
$g$ & $c_{g,0}$ & $g(c_{g,0}-1/4)$\\
\midrule
50 & 0.2514481413185523 & 0.07240706592761\\
100 & 0.2507173084579682 & 0.07173084579682\\
\bottomrule
\end{tabular}
\end{center}
By \eqref{a:first-correction} the last column tends to
$1/16+\pi^2/1152=0.07106736493\ldots$.

\subsection{The highest powers of the pole number}
\label{g:sec:area-diagonal}

Only genus zero can attain the bound $j+1$ in
Proposition~\ref{a:prop:area-degree-bound}. Its entire contribution
to that degree can be read from two functions. Recall the phase
and its initial slope,
\begin{equation}\label{g:eq:phase}
 \phi(x)=-2\log\frac{\cA(x)}{A}=-2\log a(x/\Theta),
 \qquad \lambda=\phi'(0)=\frac{2\pi}{A}=\frac{48}{\pi^2},
\end{equation}
where $A=\pi^3/24$, $\Theta=\pi^2/4$ and $\phi(0)=0$.
The second function records the two orders of each genus-zero
splitting. Integrating $\mathcal F''_0(x)=1-s$ with
$\mathcal F'_0(0)=0$ gives
\begin{equation}\label{g:eq:W}
 W(x)=2\mathcal F'_0(x)=
 \frac{(1-s)^2(1+2s)}{3}=x^2+O(x^3),\qquad s=\sqrt{1-2x}.
\end{equation}

\begin{theorem}\label{g:thm:exact-area-degrees}
For every $j\ge1$, $\deg_N c_j=j+1$. Let $r=r(u)$ be the solution
of $r\phi'(r)=u$ near zero with $r(0)=0$. Then as Taylor series at
$u=0$,
\begin{equation}\label{g:eq:area-diagonal}
 \sum_{j\ge1}[N^{j+1}]c_j(N)\,u^{j+1}
      =\frac{\phi'(r)W(r)}{4\pi^2}.
\end{equation}
\end{theorem}

\begin{proof}
For a formal series $F(N,z)=\sum_{j\ge0} f_j(N)z^j$ with
$\deg_N f_j\le j$, put
\[
 \mathfrak d F(u)=\sum_{j\ge0}[N^j]f_j(N)\,u^j.
\]
In a product, the coefficient of $N^jz^j$ can only come from
terms of the form $N^iz^i$ in each factor. Hence $\mathfrak d$
preserves sums, products and inversion of units. It is unchanged by
any fixed shift of $N$.

Apply $\mathfrak d$ to the expansion of
$R_{g,N}=H_{g,N+1}/(gH_{g,N})$ in Lemma~\ref{p:lem:marking-growth},
with $z=g^{-1}$, and denote the result by $R(u)$. In
\eqref{p:eq:successive-markings}, the factor $z^{s-1}\binom N{s-1}$
gives $u^{s-1}/(s-1)!$. The factor $K_{g,s}$ is independent of
$N$, so only its constant term $\phi^{(s)}(0)$ survives. At any
given order only finitely many $s$ occur. We obtain
\[
 R(u)=\sum_{s\ge1}\frac{\phi^{(s)}(0)}{(s-1)!}
        \left(\frac{u}{R(u)}\right)^{s-1}
     =\phi'\left(\frac{u}{R(u)}\right).
\]
Since $R(0)=\lambda\ne0$, the inverse function theorem gives
$u/R(u)=r(u)$ and $R(u)=\phi'(r(u))$.

Multiply \eqref{a:coefficient-series} by $z$ and apply
$\mathfrak d$. By Proposition~\ref{a:prop:area-degree-bound}, the
nonseparating term and all endpoints with $h\ge1$ disappear.
For $k\ge3$ and $n\ge k-1$, the exact successive ratios give
\[
 z\binom n{k-1}\frac{H_{g,n+2-k}}{H_{g,n}}
   =z^{k-1}\binom n{k-1}\prod_{i=1}^{k-2}R_{g,n-i}^{-1}.
\]
The expansions agree for all such $n$, hence at each order as
polynomials in $N$. With $C(N,z)=\sum_{j\ge0}c_j(N)z^j$, this yields
\[
 4\pi^2\,\mathfrak d(zC)(u)
 =2\sum_{k\ge3}\frac{H_{0,k}}{(k-1)!}\,u^{k-1}R(u)^{2-k}
 =R(u)W(r(u)).
\]
This proves \eqref{g:eq:area-diagonal}. The pole pair $k=3$
contributes $u^2/(4\pi^2R(u))$ to $\mathfrak d(zC)(u)$, giving
$[N^2]c_1(N)=1/(4\pi^2\lambda)=1/192$.

It remains to show that the coefficient of $u^{j+1}$ in \eqref{g:eq:area-diagonal} is nonzero
for every $j\ge1$. Regard $\Theta=\pi^2/4$ in the action equations
\eqref{p:eq:beta}--\eqref{p:eq:scaled-action} as an indeterminate $T$.
The resulting series $\kappa_T(X)$ and $a_T(X)$ belong to
$\mathbb Q[T][[X]]$, take the value $1$ at $X=0$, and satisfy
$a_T'=-6\kappa_T$. At $T=\Theta$, the relations
$r=\Theta X$ and $\phi(r)=-2\log a_\Theta(X)$ give
$u=12X\kappa_\Theta(X)/a_\Theta(X)$. More generally, the equation
\[
 u=12X\kappa_T(X)/a_T(X)
\]
has a unique solution $X=X_T(u)\in u\mathbb Q[T][[u]]$, since its
linear coefficient in $X$ is $12$. Using $4\pi^2=16\Theta$ and
$\phi'(r)=12\kappa_\Theta(X)/(\Theta a_\Theta(X))$, we can write the
right side of \eqref{g:eq:area-diagonal} as the value at $T=\Theta$ of
\[
 \frac{12\kappa_T(X)}{16a_T(X)}\,
             \frac{W(TX)}{T^2},\qquad X=X_T(u).
\]
The Taylor series of $W$ has rational coefficients and starts with
$x^2$. Thus the coefficients of this expression are polynomials in
$T$, and $W(TX)/T^2$ specializes to $X^2$ at $T=0$.

At $T=0$ the action equations give
$X=\kappa(1-\kappa)$ and
$a=\kappa^2(4\kappa-3)$, with $\kappa(0)=1$. Hence
$u=12(1-\kappa)/(4\kappa-3)$ and
$X=3u(4+u)/(16(3+u)^2)$. The specialization of the last displayed
series is consequently
\[
 \frac{uX}{16}=\frac{3u^2(4+u)}{256(3+u)^2}.
\]
For $j\ge1$ its coefficient of $u^{j+1}$ is
$(-1)^{j-1}(j+3)/(256\cdot3^j)$. Each coefficient in question is
therefore a nonzero rational polynomial in $T$. Its value at the
transcendental number $T=\pi^2/4$ is nonzero. Together with
Proposition~\ref{a:prop:area-degree-bound} this proves the exact degrees.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:area-main}]
Apply Theorem~\ref{a:transfer} to the volume expansion of
Theorem~\ref{thm:principal-main}. Equation~\eqref{a:first-correction}
gives the stated first correction, and
Theorem~\ref{g:thm:exact-area-degrees} gives the degree at every
positive order.
\end{proof}

\subsection{Sums of Lyapunov exponents}

Let $L^+_{g,n}$ and $L^-_{g,n}$ be the sums of the nonnegative
Lyapunov exponents on the invariant and anti-invariant Hodge
subbundles of the canonical double cover. The formulas of
Eskin, Kontsevich and Zorich \cite[Theorem~2, (2.3)--(2.4)]{EKZ}
give
\begin{equation}\label{a:lyapunov-identity}
 L^+_{g,n}=\frac{5(g-1)-n}{18}+\frac{\pi^2}{3}c_{g,n},
 \qquad L^-_{g,n}-L^+_{g,n}=\frac{g-1+n}{3}.
\end{equation}
Indeed, there are $4g-4+n$ zeros of order $1$ and $n$ simple poles,
all of odd order. Substituting \eqref{a:area-expansion} in
\eqref{a:lyapunov-identity} extends the leading asymptotic of
\cite[Corollary~1.9]{AggQ} to all orders.

\begin{corollary}\label{a:cor:lyapunov}
For fixed integers $n,R\ge0$,
\[
 L^+_{g,n}
 =\frac{5g}{18}+\frac{\pi^2}{12}-\frac{n+5}{18}
     +\frac{\pi^2}{3}\sum_{j=1}^{R}\frac{c_j(n)}{g^j}
     +O_{R,n}(g^{-R-1}).
\]
Adding $(g-1+n)/3$ gives the expansion for $L^-_{g,n}$.
\end{corollary}

\section{Growing pole numbers and the three thresholds}\label{sec:growing-poles}

The first area correction contains $n(n-1)/(192g)$. In the volume
ratio the first term of positive degree in $n$ occurs at order
$g^{-2}$ and starts with $-\pi^2 n^3/(3456g^2)$. These terms suggest
the scales $\sqrt g$ and $g^{2/3}$. To justify them for growing $n$,
we use $H_{g,n}=n![x^n]\mathcal F_g(x)$ and take the coefficient on
a circle whose radius depends on $n/g$.

The cubic term is already of order $g^{-1}$ at $n\asymp g^{1/3}$.
For this finer comparison we use \eqref{p:eq:uniform-log}.
We first analyze the moving saddle near zero, then treat all positive
densities by real estimates, and finally combine the ranges.

\subsection{The saddle point for the pole variable}

Let $\phi,\lambda$ be as in \eqref{g:eq:phase}. With
$s=\sqrt{1-2x}$, Theorem~\ref{p:thm:Hodge-polynomial} and
\eqref{p:eq:string-product} give, on a fixed disc about zero,
\begin{equation}\label{g:eq:potential}
 \mathcal F_g(x)=K_g e^{g\phi(x)}B_g(x),\qquad
 B_g(x)=d(x)+O(g^{-1}),\qquad d(x)=s^5\mathcal D_0(s).
\end{equation}
Indeed $s^{5-5g}e^{g\chi(s)}=s^5e^{g\phi(x)}$.
The remainder is holomorphic and uniform, and $d(0)=1$. On a
smaller fixed disc, $B_g$ is bounded away from zero for all large $g$,
and the first two derivatives of the remainder are $O(g^{-1})$
by Cauchy's estimates.

For small real $u>0$ take the root $r=r(u)$ near zero of
$r\phi'(r)=u$, as in Theorem~\ref{g:thm:exact-area-degrees}, and set
\[
 v(r)=r\phi'(r)+r^2\phi''(r),\qquad
 S(u)=\phi(r)-u-u\log(\lambda r/u).
\]
Then $r\sim u/\lambda$, $v(r)\sim u$ as $u\to0^+$, and
$S$ extends analytically to $u=0$ with $S(0)=0$.

\begin{lemma}\label{g:lem:saddle}
For some $\delta>0$, uniformly as $n\to\infty$ with
$0<u=n/g\le\delta$,
\begin{equation}\label{g:eq:saddle}
 \frac{H_{g,n}}{K_g(\lambda g)^n}
 =e^{gS(u)}d(r)\sqrt{\frac{u}{v(r)}}
      \left(1+O(n^{-1}+g^{-1})\right).
\end{equation}
Suppose that the functions $\mathcal J_g$ are holomorphic and bounded by $B$
on $|x|<\rho$, where $\rho>\sup_{0<u\le\delta}r(u)$. If each $\mathcal J_g$
vanishes to order at least $k$ at zero for some fixed integer
$k\ge1$, then
\begin{equation}\label{g:eq:multiplier}
 \frac{[x^n](\mathcal J_g\mathcal F_g)}{[x^n]\mathcal F_g}
       =\mathcal J_g(r)+O_{k,B,\rho}(r^k n^{-1/2}).
\end{equation}
For any such bounded holomorphic multiplier the same conclusion
with $k=1$ follows by applying the estimate to $\mathcal J_g-\mathcal J_g(0)$.
\end{lemma}

\begin{proof}
Write $\phi(x)=\sum_{j\ge1}\alpha_j x^j$, with real coefficients.
For small $r>0$, the inequality
$1-\cos(j\theta)\le j^2(1-\cos\theta)$ gives
\[
 \Re\bigl(\phi(re^{i\theta})-\phi(r)\bigr)
 \le-\Bigl(\lambda r-\sum_{j\ge2}j^2|\alpha_j|r^j\Bigr)(1-\cos\theta)
 \le-\tfrac12\lambda r(1-\cos\theta).
\]
Choose $\delta$ so that this holds on every circle in question and
so that $|d|$ is bounded away from zero on the enclosed discs.
Write $E(\theta)=g(\phi(re^{i\theta})-\phi(r))-in\theta$. Since
$gr\asymp gv(r)\asymp n$ and $1-\cos\theta\ge2\theta^2/\pi^2$
for $|\theta|\le\pi$, we have $|e^{E(\theta)}|\le e^{-cn\theta^2}$
for some $c>0$. Hence in the Cauchy integral
\[
 \frac{r^n[x^n]\mathcal F_g}{K_g e^{g\phi(r)}}
  =\frac1{2\pi}\int_{-\pi}^{\pi}e^{E(\theta)}
                    B_g(re^{i\theta})\dd\theta
\]
replacing $B_g$ by $d$ costs $O(g^{-1}n^{-1/2})$.

Put $w=\theta\sqrt{g v(r)}$. The integral over $|w|>n^{1/12}$
is exponentially small in $n^{1/6}$. On the remaining arc,
$r\phi'(r)=u$ cancels the linear term, so
\[
 \begin{aligned}
 E(\theta)&=-w^2/2+i\gamma w^3+O(w^4/n),\\
 d(re^{i\theta})&=d(r)+i\gamma' w+O(w^2/n).
 \end{aligned}
\]
Here $\gamma,\gamma'=O(n^{-1/2})$, since every fixed positive
angular derivative of either analytic function is $O(r)$. The
cubic perturbation is uniformly $O(n^{-1/4})$ on this arc.
Factoring out $e^{-w^2/2}$, the product of the two expansions
is thus
\[
 d(r)+i\gamma' w+i\gamma d(r)w^3
      +O\bigl((w^2+w^4+w^6)/n\bigr).
\]
The odd terms integrate to zero on the symmetric arc. Integrating
the error against the Gaussian gives
\[
 [x^n]\mathcal F_g
 =\frac{K_g e^{g\phi(r)}}{r^n\sqrt{2\pi g v(r)}}
       \bigl(d(r)+O(n^{-1}+g^{-1})\bigr).
\]
Multiplication by $n!$ and Stirling's formula prove \eqref{g:eq:saddle}.

For \eqref{g:eq:multiplier}, factor $x^k$ from $\mathcal J_g$ and apply Cauchy's
estimate to the quotient on a smaller disc still containing all the
circles. Then
$|\mathcal J_g(re^{i\theta})-\mathcal J_g(r)|\le C_{k,B,\rho} r^k|\theta|$.
Subtracting $\mathcal J_g(r)$ from the ratio in \eqref{g:eq:multiplier}
introduces this difference in the numerator integral. Its absolute
value is bounded by a constant times
$r^k\int_{-\pi}^{\pi}|\theta|e^{-cn\theta^2}\dd\theta=O(r^k/n)$.
The denominator integral has order $n^{-1/2}$, proving the claim.
\end{proof}

\subsection{The volume}
Write $V_{g,n}=\Vol\cQ_{g,n}/M_{g,n}=H_{g,n}/E_{g,n}$ as in
Section~\ref{sec:principal-expansions}. To compare \eqref{g:eq:saddle}
with the exact Gamma quotient in $E_{g,n}$, first put $y=\lambda x$.
The identities \eqref{p:eq:scaled-action} and
\eqref{p:eq:beta-identities} give
$a(X)=1-6X+3X^2+(\Theta+2)X^3+O(X^4)$. It follows that
\[
 f(y):=\phi(y/\lambda)=-2\log a(y/12)
        =y+A_2 y^2+A_3 y^3+O(y^4),\qquad
 A_2=\frac5{24},\quad A_3=\frac{52-\Theta}{864}.
\]
Setting $q=\lambda r$ and reverting $q f'(q)=u$ gives
$q=u-2A_2u^2+(8A_2^2-3A_3)u^3+O(u^4)$. Since
$S'(u)=-\log(q/u)$ and $S(0)=0$, we obtain
\[
 S(u)=\frac5{24}u^2-\frac{23+\Theta}{864}u^3+O(u^4).
\]
The prefactor $d(r)\sqrt{u/v(r)}$ is $1+O(u)$.

The logarithm of the volume scale is a finite sum. By
\eqref{p:eq:exact-E} and $K_g=E_{g,0}$,
\begin{equation}\label{g:eq:gamma-sum}
 \log\frac{E_{g,n}}{K_g(\lambda g)^n}
 =\sum_{i=0}^{2n-1}\log\left(1+\frac{i-6}{6g}\right)
 -\sum_{i=0}^{n-1}\log\left(1+\frac{i-3}{4g}\right).
\end{equation}
The linear terms of the two logarithms together give
$5n^2/(24g)+O(n/g)$, and the quadratic terms give
$-23n^3/(864g^2)+O(n^2/g^2)$. After decreasing $\delta$, the sum of the
absolute Taylor remainders is $O(n^4/g^3)$ uniformly for
$1\le n\le\delta g$.
The terms of order $gu^2$ therefore cancel between $gS(u)$ and
\eqref{g:eq:gamma-sum}. Since $\Theta=\pi^2/4$,
\eqref{g:eq:saddle} yields
\begin{equation}\label{g:eq:volume-transition}
 \log V_{g,n}=-\frac{\pi^2}{3456}\frac{n^3}{g^2}
       +O\left(\frac{n^4}{g^3}+\frac ng+\frac1n\right)
       \qquad(n\to\infty,\ n\le\delta g).
\end{equation}
The cubic coefficient coincides with $[N^3]m_2(N)$ in
\eqref{p:eq:first-coefficients}.

Fix a compact interval $K\subset(0,\delta)$. For $u=n/g\in K$ we retain the
logarithms in \eqref{g:eq:gamma-sum}. Put
\[
 I(u)=S(u)-\int_0^{2u}\log(1+t/6)\dd t
             +\int_0^u\log(1+t/4)\dd t.
\]
Then
\[
 V_{g,n}=e^{gI(u)}d(r)\sqrt{\frac{u}{v(r)}}\,
             (1+u/3)^{13/2}(1+u/4)^{-7/2}\bigl(1+O_K(g^{-1})\bigr).
\]
Indeed, for $(b,c,m)=(6,6,2n)$ or $(4,3,n)$ one has
\[
 \sum_{i=0}^{m-1}\log\left(1+\frac{i-c}{bg}\right)
 =g\int_0^{m/g}\log(1+t/b)\dd t
   -(c+1/2)\log(1+m/(bg))+O(g^{-1}).
\]
The term $-1/2$ comes from the endpoint correction for the unshifted
Riemann sum and $-c$ from a first-order expansion in $c/g$.
In particular $g^{-1}\log V_{g,n}\to I(u_0)$ when
$n/g\to u_0\in(0,\delta)$, with
$I(u)=-\pi^2u^3/3456+O(u^4)$ near zero.

\subsection{The area constant}

We now take the same coefficient in both parts of the exact area
quotient. Including $(0,3)$ in the splitting sum as above gives
the generating-series form of Goujard's formula. For $g\ge3$ it reads
\begin{equation}\label{g:eq:area-coefficient}
 4\pi^2 c_{g,n}
 =\frac{[x^n]\bigl(\mathcal F''_{g-1}+W\mathcal F'_g+
                      R_g\bigr)}{[x^n]\mathcal F_g},\qquad
 R_g=\sum_{h=1}^{g-1}\mathcal F'_h\mathcal F'_{g-h}.
\end{equation}
Indeed $n![x^n]\mathcal F'_h\mathcal F'_{g-h}$ supplies precisely
the weight $\binom n{k-1}$ in \eqref{a:separating-sum}. The
genus-zero terms in the two orders give
$W\mathcal F'_g=2\mathcal F'_0\mathcal F'_g$ by \eqref{g:eq:W}.
In particular $n![x^n]x^2\mathcal F'_g$ gives the pole-pair term
of \eqref{a:goujard}. For comparison with
\cite[Corollary~4.2]{ABCDGLW}, put
$a_{g,n}=2^{3-2g-n}\pi^{6g-6+2n}$.
Writing the identity in terms of $a_{g,n}H_{g,n}$ gives their
relative weights, since
\[
 \frac{a_{g-1,n+2}}{a_{g,n}}=\pi^{-2},\qquad
 \frac{a_{h,k}a_{g-h,n+2-k}}{a_{g,n}}=2\pi^{-2}.
\]
The splitting term in that normalization thus carries a factor $1/2$.

We estimate the three terms after division by $\mathcal F_g$ on a
fixed small disc. The quotient is holomorphic there for all sufficiently
large $g$ by \eqref{g:eq:potential}. First,
\[
 \frac{W\mathcal F'_g}{\mathcal F_g}
     =gW\phi'+W\frac{d'}d+O(g^{-1}).
\]
The Gamma quotient in \eqref{p:eq:Hodge-scale} gives
$K_{g-1}/K_g=(A^2/(4g^2))(1+O(g^{-1}))$.
Twice differentiating \eqref{g:eq:potential} at genus $g-1$ therefore
gives
\[
 \frac{\mathcal F''_{g-1}}{\mathcal F_g}
   =\frac{A^2}{4}e^{-\phi}(\phi')^2+O(g^{-1}).
\]
For the positive-genus sum the exponentials in
$\mathcal F'_h\mathcal F'_{g-h}/\mathcal F_g$ cancel. The estimates
for $B_h,B'_h$ extend to the finitely many smaller $h\ge2$ by increasing
the constant. Hence, for $2\le h\le g-2$, the absolute value of this
quotient is bounded by $C h(g-h)K_h K_{g-h}/K_g$. By Stirling's formula,
$K_h\asymp A^{-2h}\Gamma(2h-5/2)$ for $h\ge2$.
Log-convexity bounds the product of Gamma functions in the numerator
by its value at $h=2$, so $K_h K_{g-h}/K_g=O(g^{-4})$ throughout this
range. Summing at most $g$ terms gives $O(g^{-1})$. The two terms
with a genus-one factor also contribute $O(g^{-1})$, since
$\mathcal F'_1$ is analytic and $gK_{g-1}/K_g=O(g^{-1})$.
All three remainders are holomorphic and uniform on the disc. By
further decreasing $\delta$ we may assume that the circles of
Lemma~\ref{g:lem:saddle} stay in its interior with a fixed margin.

It follows that the numerator inside the coefficient in
\eqref{g:eq:area-coefficient}, divided by $\mathcal F_g$, is
$gW\phi'+L+O(g^{-1})$, where
\[
 L=W\frac{d'}d+\frac{A^2}{4}e^{-\phi}(\phi')^2,\qquad
 L(0)=A^2\lambda^2/4=\pi^2.
\]
Apply \eqref{g:eq:multiplier} to $W\phi'$, which vanishes to second
order, and to $L-L(0)$. The analytic $O(g^{-1})$ remainder is a uniformly bounded
multiplier after multiplication by $g$. This yields
\begin{equation}\label{g:eq:area-saddle}
 4\pi^2 c_{g,n}
 =gW(r)\phi'(r)+L(r)
       +O\left(\frac{gr^2+r}{\sqrt n}+\frac1g\right).
\end{equation}

The positive-density limit follows directly. If $n/g\to u\in(0,\delta)$,
let $r=r(u)$ and $s=\sqrt{1-2r}$. Dividing \eqref{g:eq:area-saddle}
by $g$ and using $u=r\phi'(r)$ and $2r=1-s^2$, we get
\[
 \lim_{g\to\infty}\frac{c_{g,n}}g
   =\frac{\phi'(r)W(r)}{4\pi^2}
   =\frac{u(1-s)(1+2s)}{6\pi^2(1+s)}.
\]
We have recovered the function in \eqref{g:eq:area-diagonal}, this
time as a limit along sequences of growing pole number.

\subsection{Volume and area at positive pole density}
\label{g:sec:global}

For large $n/g$ the saddle can leave the disc of
\eqref{g:eq:potential}. We now give a real-variable argument
that works at every positive density. We use the explicit real
action and Kazarian's recursion. The argument is independent of
the continuation to the moving singularities in
Sections~\ref{p:sec:equations}--\ref{sec:singularities} and the
small-density prefactor above. The only large-genus volume estimate we use
is \eqref{p:eq:leading} for $n=2$.
Positivity bounds the coefficient
in terms of $\mathcal F_g$ at a single real point.
Kazarian's recursion gives an upper bound on $0<x<1/2$ with
exponential rate determined by the action. The linear terms of
the recursion give a matching lower bound from a single Hodge degree.

\begin{proposition}\label{g:prop:global}
The functions $r(u)$ and $I(u)$ defined above extend real analytically
to $0<u<\infty$, with $0<r(u)<1/2$. If $n/g\to u\in(0,\infty)$, then
\[
 \lim_{g\to\infty}\frac1g\log V_{g,n}=I(u).
\]
Put $\ell_\infty=\log(3\pi^2/32)$. The rate satisfies
\[
 I''(u)<0\quad(u>0),\qquad I'(0)=0,\qquad
 \lim_{u\to\infty} I'(u)=\ell_\infty .
\]
In particular, $u\ell_\infty<I(u)<0$ for $u>0$, and $I(u)/u$
decreases strictly to $\ell_\infty$.
If $n/g\to\infty$, then $n^{-1}\log V_{g,n}\to\ell_\infty$.
\end{proposition}

For $0\le s\le1$, let $\rho=\rho(s)$ be the unique root of
$\B(\rho)=s$ in $[0,\pi]$. The function $\B$ increases strictly
there by \eqref{p:eq:symbols}, and $\B'(\rho)>0$ for $\rho>0$ in
this interval. For $x(s)=(1-s^2)/2$, the branch $p(x(s))$ therefore
continues as $\rho(s)$ on $0<s\le1$, with continuous limit zero at $s=0$. By
\eqref{p:eq:characteristic-identities} and \eqref{p:eq:action-derivative}
the corresponding continuation of the action is
\[
 B(s)=\cA(x(s))=\frac{\rho^3}{24}-\frac{s(1-s)\rho}{2}
       =\int_0^s t\rho(t)\dd t,\qquad B(1)=A.
\]
Indeed $B'(s)=s\rho(s)$ and $B(0)=0$. For $0<s\le1$ put
\[
 F(s)=\frac{4s^5}{B(s)^2},\qquad
 y(s)=\frac{sF'(s)}{F(s)}=5-\frac{2s^2\rho(s)}{B(s)}.
\]
Since $\B(\rho)/\rho^2$ increases from $1/12$, we have
$\rho(s)\sqrt{t/s}\le\rho(t)\le\sqrt{12t}$ for $0<t\le s$.
Integration, also using $\rho(t)\le\rho(s)$, gives
\[
 \frac25s^2\rho(s)\le B(s)\le\frac12s^2\rho(s),\qquad
 0\le y(s)\le1,\qquad F(s)\ge25/12 .
\]
As $\rho(s)\sim\sqrt{12s}$ at zero, the continuous extensions satisfy
$F(0)=25/12$ and $y(0)=0$. The identity we shall use in the recursion is
\begin{equation}\label{g:eq:real-balance}
 F(s)\left(1-s\frac{1-y(s)}{5-y(s)}\right)
 =\frac{(5-y(s))^2}{12}.
\end{equation}
For $s>0$ this follows by substituting $z=5-y(s)$ and observing that
$(1-s)z+4s=s\rho^3/(6B(s))$. Continuity gives the identity at zero.

\begin{lemma}\label{g:lem:real-bound}
With the coefficients of $w_g$ from Section~\ref{sec:hodge-borel},
put $\widehat P_g(s)=\sum_{j=0}^g w_{g,j}s^j$ for $g\ge1$. Then
\[
 \limsup_{g\to\infty}\ \max_{0\le s\le1}
 \left(\frac{\widehat P_g(s)}{(g!)^2 F(s)^g}\right)^{1/g}\le1.
\]
\end{lemma}

\begin{proof}
Our $w_{g,j}$ are the $c_{g,j}$ of \cite[Theorem~1]{Kazarian}.
Multiplying that recurrence by $s^j$, summing over $j$, and moving
the terms with $w_{g,j-1}$ to the left gives, for $g\ge2$,
\begin{equation}\label{g:eq:real-recursion}
\begin{aligned}
 &\sum_{j=0}^g\left(1-s\frac{g-j}{5g-3-j}\right)w_{g,j}s^j\\
 &\quad=\sum_{j=0}^{g-1}\frac{(5g-6-j)(5g-4-j)}{12}w_{g-1,j}s^j
    +\frac12\sum_{h=1}^{g-1}\widehat P_h(s)\widehat P_{g-h}(s).
\end{aligned}
\end{equation}
Fix $\epsilon>0$, set $F_\epsilon=(1+\epsilon)F$ and let
\[
 T_g=\max_{0\le s\le1}\frac{\widehat P_g(s)}{(g!)^2 F_\epsilon(s)^g}.
\]
By \eqref{p:eq:leading} at $n=2$ and Stirling's formula,
\[
 \left(\frac{\widehat P_g(1)}{(g!)^2}\right)^{1/g}
 =\left(\frac{H_{g,2}}{(g!)^2}\right)^{1/g}\longrightarrow
 \frac4{A^2}=F(1).
\]
Since $\widehat P_g(s)\le\widehat P_g(1)$ and $F(1)/(25/12)<2$,
we have $T_g\le C2^g$.

Suppose that $T_g$ is unbounded. Choose indices $g$ with
$T_g>\max_{1\le h<g}T_h$ and $T_g\to\infty$. Passing to a subsequence,
let the maximizing points $s_g$ converge to $s_*\in[0,1]$.
If $s_*=1$, then $\widehat P_g(s_g)\le\widehat P_g(1)$ gives
$\limsup T_g^{1/g}\le F(1)/F_\epsilon(1)<1$, a contradiction.
For $k=g,g-1$ introduce the weights
\[
 \mu_k(j)=\frac{w_{k,j}s_g^j}{T_g(k!)^2F_\epsilon(s_g)^k},
 \qquad 0\le j\le k.
\]
Their total mass is one for $k=g$ and at most one for $k=g-1$.
For every small real $t$ with $s_ge^t\le1$,
\[
 \sum_j\mu_k(j)e^{jt}\le
 \left(\frac{F(s_ge^t)}{F(s_g)}\right)^k.
\]
For each $\delta>0$ the mass of $j/k\ge y(s_*)+\delta$ is thus
bounded, for $t>0$, by
\[
 \exp\left(k\left[\log\frac{F(s_ge^t)}{F(s_g)}
                         -t(y(s_*)+\delta)\right]\right).
\]
The limiting bracket has derivative $-\delta$ at $t=0$.
When $s_*=0$ the bracket in the limit is simply $-t\delta$.
Since $s_*<1$, we may fix $t>0$ small enough to obtain exponential decay.
A negative $t$ treats the lower tail $j/k\le y(s_*)-\delta$, which
is empty when $s_*=0$.

Divide \eqref{g:eq:real-recursion} at $s_g$ by
$T_g(g!)^2F_\epsilon(s_g)^g$. By symmetry and $T_{g-h}\le T_g$,
the quadratic term is at most
\[
 \sum_{1\le h\le g/2}\frac{T_h}{\binom gh^2}=o(1).
\]
Indeed each fixed summand tends to zero, and
$\binom gh\ge(g/h)^h\ge2^h$ gives the summable majorant $C2^{-h}$.
The left side converges by concentration of $\mu_g$. The linear term
is the sum against $\mu_{g-1}$ of
$(5g-6-j)(5g-4-j)/(12g^2 F_\epsilon(s_g))$.
Using concentration and the mass bound for $\mu_{g-1}$, we obtain,
with $y_*=y(s_*)$,
\[
 1-s_*\frac{1-y_*}{5-y_*}
 \le\frac{(5-y_*)^2}{12(1+\epsilon)F(s_*)}.
\]
This contradicts \eqref{g:eq:real-balance}. Thus $T_g$ is bounded
for every $\epsilon>0$, proving the lemma.
\end{proof}

For the reverse bound we keep a single Hodge degree. To estimate
its coefficient we use both linear terms of Kazarian's recurrence.
Extending the real parameter to $s>1$ allows us to treat every
degree $0\le j\le g$ in the same induction.

The function $\B$ increases from zero to infinity on $[0,2\pi)$
by \eqref{p:eq:symbols}. Extend $\rho(s)$ to $s>0$ by inversion,
and $B,F,y$ by their preceding formulas. The identity
\eqref{g:eq:real-balance} still holds, and $y$ increases strictly
from zero to one. Indeed, $\rho\B'(\rho)/\B(\rho)$ is the mean of
$2j$ with weights proportional to $b_j\rho^{2j}$. Its derivative
with respect to $\log\rho$ is the strictly positive variance.
Thus $e(s)=s\rho'(s)/\rho(s)$, the reciprocal of this mean,
decreases strictly. For $0<t<1$, the logarithmic derivative of
$\rho(st)/\rho(s)$ with respect to $\log s$ is $e(st)-e(s)>0$.
Consequently
\[
 \frac{B(s)}{s^2\rho(s)}=\int_0^1t\frac{\rho(st)}{\rho(s)}\dd t
\]
is strictly increasing in $s$. As $s\to\infty$, the integrand
tends to $t$ and is bounded by $t$.
Since $\rho(s)\to2\pi$, this gives $B(s)\sim\pi s^2$, $y(s)\to1$
and $F(s)\sim4s/\pi^2$.

Write $\sigma:(0,1)\to(0,\infty)$ for the inverse of $y$ and put
\[
 \mathfrak f(z)=\inf_{s>0}\bigl(\log F(s)-z\log s\bigr)\qquad(0\le z\le1).
\]
The derivative with respect to $\log s$ is $y(s)-z$, so for
$0<z<1$ the minimum occurs at $\sigma(z)$. In particular
$\mathfrak f$ is continuous on $(0,1)$. At $z=0$ and $z=1$ the
infimum is approached as $s\downarrow0$ and $s\to\infty$, respectively,
giving $\mathfrak f(0)=\log(25/12)$ and $\mathfrak f(1)=\log(4/\pi^2)$.
For $0<z<1$ set
\[
 \mathfrak D(z)=(1-z)\sigma(z),\qquad \mathfrak L(z)=1/F(\sigma(z)).
\]
By \eqref{g:eq:real-balance},
\begin{equation}\label{g:eq:lower-balance}
 \frac{\mathfrak D(z)}{5-z}+\frac{(5-z)^2}{12}\mathfrak L(z)=1.
\end{equation}
Since $\mathfrak L(0)=12/25$ and $\mathfrak L(1)=0$ by continuity, this identity
extends $\mathfrak D$ continuously with $\mathfrak D(0)=0$ and $\mathfrak D(1)=4$.

\begin{lemma}\label{g:lem:coefficient-lower}
For every $\epsilon>0$ there exists $c_\epsilon>0$ such that
\[
 w_{g,j}\ge c_\epsilon(g!)^2
              \exp\bigl(g \mathfrak f(j/g)-\epsilon(g+j)\bigr)
 \qquad(g\ge1,\ 0\le j\le g).
\]
\end{lemma}

\begin{proof}
Write $U_{g,j}=(g!)^2\exp(g \mathfrak f(j/g)-\epsilon(g+j))$ for
$0\le j\le g$ and put $U_{g,j}=0$ otherwise. Dropping the
nonnegative quadratic term in \cite[Theorem~1]{Kazarian} gives
\[
 w_{g,j}\ge\frac{g+1-j}{5g-2-j}w_{g,j-1}
       +\frac{(5g-6-j)(5g-4-j)}{12}w_{g-1,j}
 \qquad(g\ge2,\ 0\le j\le g),
\]
with missing coefficients set to zero. We show that the same right
side with $U$ in place of $w$ is at least $U_{g,j}$ for all large $g$.

Put $z=j/g$. The quantity $g \mathfrak f(z)$ is the infimum of
$g\log F(s)-j\log s$. Evaluating at the minimizer for $(g,j-1)$
or $(g-1,j)$ gives, respectively,
\[
 \begin{aligned}
 \frac{U_{g,j-1}}{U_{g,j}}&\ge e^\epsilon\sigma((j-1)/g)
       &&(1\le j\le g),\\
 \frac{g^2U_{g-1,j}}{U_{g,j}}&\ge e^\epsilon \mathfrak L(j/(g-1))
       &&(0\le j\le g-1).
 \end{aligned}
\]
Here $\sigma(0)=0$. The first bound is trivial for $j=1$, and the
second for $j=g-1$. For $j=0$ the second holds with equality by
$\mathfrak f(0)=\log F(0)$.

For $j\ge1$, multiplying the first bound by the coefficient of
$U_{g,j-1}$ gives $e^\epsilon \mathfrak D(z-1/g)/(5-z-2/g)$.
The second term, divided by $U_{g,j}$, is bounded below for $j<g$ by
\[
 e^\epsilon\frac{(5-z-6/g)(5-z-4/g)}{12}\mathfrak L(j/(g-1)).
\]
By uniform continuity of $\mathfrak D$ and $\mathfrak L$ and the endpoint identities
$\mathfrak D(0)=\mathfrak L(1)=0$, these bounds give for the sum divided by $U_{g,j}$
the uniform lower bound
\[
 e^\epsilon\left(\frac{\mathfrak D(z)}{5-z}+\frac{(5-z)^2}{12}\mathfrak L(z)\right)
 +o(1)=e^\epsilon+o(1).
\]
This exceeds one for all sufficiently large $g$. Kazarian's
recurrence gives $w_{g,j}>0$ throughout $0\le j\le g$, so a
positive $c_\epsilon$ covers the finitely many smaller genera.
Induction first on $g$ and then on $j$ proves the claim.
\end{proof}

\begin{lemma}\label{g:lem:real-lower}
If $n/g\to u\in(0,\infty)$ and $0<r<1/2$ satisfies $r\phi'(r)=u$,
where $\phi(r)=-2\log(B(\sqrt{1-2r})/A)$, then
\[
 \liminf_{g\to\infty}\frac1g\log\frac{H_{g,n}}{K_g(\lambda g)^n}
 \ge\phi(r)-u-u\log(\lambda r/u).
\]
\end{lemma}

\begin{proof}
Put $s=\sqrt{1-2r}$, $z=y(s)$, $j=\lfloor gz\rfloor$ and
$\alpha_g=(5g-5-j)/2$. The $j$th term of \eqref{p:eq:string-product}
gives
\[
 H_{g,n}\ge\frac{w_{g,j}}{25g^2}\,2^n
                 \frac{\Gamma(\alpha_g+n)}{\Gamma(\alpha_g)} .
\]
Here $(K_g/(g!)^2)^{1/g}\to F(1)$ and
$\alpha_g/g\to\alpha=(5-z)/2=s^2\rho(s)/B(s)$.
In Stirling's formula for the logarithm of the Gamma quotient,
the term $n\log g$ cancels against the normalization before
we pass to the limit. Applying Lemma~\ref{g:lem:coefficient-lower}
and then letting $\epsilon\downarrow0$ gives the lower bound
\[
 \mathfrak f(z)-\log F(1)+u\log(2/\lambda)
 +(\alpha+u)\log(\alpha+u)-\alpha\log\alpha-u .
\]
Here $u=(1-s^2)\rho(s)/B(s)$, so
$\alpha/(\alpha+u)=s^2$ and $u/(\alpha+u)=2r$.
Substituting these identities and $\mathfrak f(z)=\log F(s)-z\log s$ gives
the claimed expression.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{g:prop:global}]
Continue $\phi(r)=-2\log(B(s)/A)$ with $s=\sqrt{1-2r}$ to
$0<r<1/2$. For each fixed $r$ in this interval, use
$P_g(s)\le\widehat P_g(s)$, \eqref{p:eq:string-product} and
Lemma~\ref{g:lem:real-bound}. Since
$(K_g/(g!)^2)^{1/g}\to F(1)$ by \eqref{p:eq:Hodge-scale}, we obtain
\[
 \limsup_{g\to\infty}\frac1g\log\frac{\mathcal F_g(r)}{K_g}
 \le-5\log s+\log\frac{F(s)}{F(1)}=\phi(r).
\]
For $n/g\to u\in(0,\infty)$, positivity gives
$H_{g,n}\le n!\mathcal F_g(r)r^{-n}$. By Stirling's formula,
\[
 \limsup_{g\to\infty}\frac1g\log\frac{H_{g,n}}{K_g(\lambda g)^n}
 \le\phi(r)-u-u\log(\lambda r/u).
\]

There is a unique $r=r(u)$ in this interval with $r\phi'(r)=u$.
Indeed, writing $b(s)=B(s)/\rho(s)$ gives
\[
 r\phi'(r)=\frac{1-s^2}{b(s)},\qquad
 b'(s)=s-\frac{b(s)}{6b(s)+2s(1-s)}>0.
\]
The derivative formula follows from $\rho\B'(\rho)=s^2-s+\rho^2/4$.
For its sign use $(1-6s)b(s)<2s^2(1-s)$, which follows from
$b(s)\le s^2/2$ when $s<1/6$ and is immediate when $s\ge1/6$.
Since $b(s)\sim(2/5)s^2$ as $s\downarrow0$, the function
$r\phi'(r)$ increases from zero to infinity. Its derivative is
\[
 \frac{d}{dr}\bigl(r\phi'(r)\bigr)
 =\frac{2}{b(s)}+\frac{(1-s^2)b'(s)}{s\,b(s)^2}>0.
\]
The inverse $r(u)$ is real analytic with $r'(u)>0$, and the earlier
formulas extend $S(u)$ and $I(u)$ to all $u>0$.
Taking this $r$ gives $S(u)$ in the last upper bound.
Lemma~\ref{g:lem:real-lower} gives the matching lower bound.
Dividing
\eqref{g:eq:gamma-sum} by $g$ and taking the two Riemann sum limits
now gives $g^{-1}\log V_{g,n}\to I(u)$.

To compute the slopes, set $\theta=\rho(s)/2\in(0,\pi/2)$.
Then $1-s=\theta\cot\theta$ and $b=b(s)=\theta^2/6-s(1-s)/2$.
Since $r\phi'(r)=u$, differentiation of $S$ gives
$S'(u)=-\log(\lambda r/u)$. Hence
\[
 \begin{aligned}
 e^{-I'(u)}
 &=\frac{\lambda r}{u}\frac{(1+u/3)^2}{1+u/4}
   =\frac{32}{3\pi^2}\frac{(3b+1-s^2)^2}{4b+1-s^2}\\
 &=\frac8{\pi^2}\frac{(\theta/\sin\theta+\cos\theta)^2}{2+\cos^2\theta}
   =:Q(\theta).
 \end{aligned}
\]
For the last substitution use
\[
 3b+1-s^2=\tfrac12\bigl(\theta^2+(1-s)(2-s)\bigr),
 \qquad 4b+1-s^2=\tfrac23\theta^2+(1-s)^2.
\]
Logarithmic differentiation gives
\[
 \frac{Q'(\theta)}{Q(\theta)}
 =\frac{2\cos\theta\,\bigl(3\sin\theta\cos\theta
                   -(1+2\cos^2\theta)\theta\bigr)}
        {\sin\theta\,(\theta+\sin\theta\cos\theta)(2+\cos^2\theta)}<0.
\]
Indeed the expression in parentheses in the numerator vanishes
at zero and has derivative $-4\sin\theta(\sin\theta-\theta\cos\theta)<0$,
since $\tan\theta>\theta$ on $(0,\pi/2)$.
Also $\theta'(u)=-r'(u)/(2s\B'(\rho))<0$, so
$I''(u)=-\theta'(u)Q'(\theta)/Q(\theta)<0$.
As $u$ increases from zero to infinity, $\theta$ decreases from
$\pi/2$ to zero and $Q$ increases from $1$ to $32/(3\pi^2)$.
This gives both endpoint slopes. Since $I(0)=0$, the ratio $I(u)/u$
is the average of $I'$ on $[0,u]$. It lies strictly between
$\ell_\infty$ and zero and decreases strictly to $\ell_\infty$.

For the superlinear limit let $m\ge g$. The product in
\eqref{p:eq:string-product} gives
\[
 4g+2m-5\le H_{g,m+1}/H_{g,m}\le5g+2m-5.
\]
By \eqref{p:eq:exact-E},
\[
 \frac{V_{g,m+1}}{V_{g,m}}
 =\frac{3\pi^2(4g+m-3)}{16(6g-6+2m)(6g-5+2m)}
   \frac{H_{g,m+1}}{H_{g,m}} .
\]
Its logarithm is $\log(3\pi^2/32)+O(g/m)$ uniformly for $m\ge g$.
Summing from $g$ to $n-1$ and using $\log V_{g,g}=O(g)$ from the
case $u=1$ gives
\[
 \log V_{g,n}=n\log(3\pi^2/32)+O\bigl(g(1+\log(n/g))\bigr).
\]
The error is $o(n)$ when $n/g\to\infty$.
\end{proof}

\subsubsection{The area constant at every positive density}
To pass from exponential growth to the area quotient we need a
ratio of adjacent coefficients and bounds on the two other terms of
\eqref{g:eq:area-coefficient}. We first bound them simultaneously for
all pole numbers. Here $\preceq$ denotes coefficientwise comparison.

\begin{lemma}\label{g:lem:area-domination}
For all sufficiently large $g$ there are coefficientwise bounds in $x$
\[
 0\preceq\mathcal F''_{g-1}\preceq25\mathcal F_g,
 \qquad 0\preceq R_g\preceq (C/g)\mathcal F_g
\]
with an absolute constant $C$.
\end{lemma}

\begin{proof}
For $k\ge8$ and $0\le j\le k-1$, the linear term of Kazarian's
recursion \cite[Theorem~1]{Kazarian} gives
\[
 w_{k,j}\ge\frac{(5k-6-j)(5k-4-j)}{12}w_{k-1,j}
 \ge\frac{(4k-5)(4k-3)}{12}w_{k-1,j}\ge k^2w_{k-1,j}.
\]
Thus for $g\ge14$ and $1\le h\le g/2$,
\[
 w_{g-h,j}\le\left(\frac{(g-h)!}{g!}\right)^2 w_{g,j}
 \qquad(0\le j\le g-h).
\]
Writing $s=\sqrt{1-2x}$, we have $s^{-a}\preceq s^{-b}$ for
$0\le a\le b$ by the binomial series. Also,
$w_{g,j}\le25g^2 b_{g,j}$ by \eqref{p:eq:string-product}
and its second derivative. Taking $h=1$ gives
\[
 \mathcal F''_{g-1}=\sum_{j=0}^{g-1} w_{g-1,j}s^{-(5g-6-j)}
 \preceq 25\mathcal F_g.
\]

For $h\ge1$ we have
\[
 \mathcal F'_h=\sum_{i=0}^h\frac{w_{h,i}}{5h-3-i}s^{-(5h-3-i)}.
\]
This includes $h=1$ by the formula for $\mathcal F_1$.
Since $5h-3-i\ge h$ and $5g-6-i-j\le5g-5-j$, the product satisfies
\[
 \mathcal F'_h\mathcal F'_{g-h}
 \preceq \frac{25g^2}{h(g-h)}
 \left(\frac{(g-h)!}{g!}\right)^2\widehat P_h(1)\mathcal F_g
 \qquad(1\le h\le g/2).
\]
Now $\widehat P_h(1)\le C_0\,3^h(h!)^2$ since
$(\widehat P_h(1)/(h!)^2)^{1/h}\to4/A^2<3$ by \eqref{p:eq:leading}.
By symmetry, it remains to use
\[
 \sum_{1\le h\le g/2}\frac{3^h}{h\binom gh^2}
 \le\sum_{1\le h\le g/2}\frac{3^h}{h}(h/g)^{2h}
 \le\frac4{g^2}\sum_{h\ge1}h(3/4)^h=O(g^{-2}),
\]
which proves the second bound.
\end{proof}

\begin{proposition}\label{g:prop:area-density}
If $n/g\to u\in(0,\infty)$, put $r=r(u)$ and $s=\sqrt{1-2r}$.
Then
\[
 \lim_{g\to\infty}\frac{c_{g,n}}g
 =J(u)=\frac{\phi'(r)W(r)}{4\pi^2}
 =\frac{u(1-s)(1+2s)}{6\pi^2(1+s)}.
\]
\end{proposition}

\begin{proof}
We first deduce a ratio limit from Proposition~\ref{g:prop:global}.
The sequence $H_{g,n}$ is log-convex in $n$ by
\eqref{p:eq:string-product}. Each product has increasing successive
ratios, and Cauchy--Schwarz preserves log-convexity under nonnegative
sums. Thus
\[
 T_g(n)=\log\frac{H_{g,n}}{K_g(\lambda g)^n}
\]
has increasing first differences. By the volume limit and the
Riemann sums in \eqref{g:eq:gamma-sum}, $T_g(n)/g\to S(u)$.
For $0<\epsilon<u$, set $k=\lfloor\epsilon g\rfloor$. Then
\[
 \frac{T_g(n)-T_g(n-k)}k\le T_g(n)-T_g(n-1)
 \le\frac{T_g(n+k)-T_g(n)}k .
\]
Taking limits first in $g$ and then in $\epsilon$ gives
$T_g(n)-T_g(n-1)\to S'(u)=-\log(\lambda r/u)$.
For $f_{g,n}=[x^n]\mathcal F_g$ we conclude that
\[
 \frac{f_{g,n-1}}{f_{g,n}}=\frac{nH_{g,n-1}}{H_{g,n}}\longrightarrow r .
\]

Write $W(x)=\sum_{k\ge2}W_k x^k$. For $1\le m\le n$ the string
product gives
\[
 \frac{f_{g,m-1}}{f_{g,m}}\le\frac{m}{4g-7+2m}
 \le\frac{n}{4g-7+2n}\le q<\tfrac12
\]
for a fixed $q$ and all large $g$. Since $W$ is analytic on
$|x|<1/2$, dominated convergence yields
\[
 \frac{[x^n](W\mathcal F'_g)}{g f_{g,n}}
 =\sum_{k=2}^{n} W_k\frac{n-k+1}{g}\frac{f_{g,n-k+1}}{f_{g,n}}
 \longrightarrow u\sum_{k\ge2}W_k r^{k-1}=\phi'(r)W(r).
\]
Indeed each fixed ratio tends to $r^{k-1}$, and its upper bound
$q^{k-1}$ gives a summable majorant after multiplication by
$(u+1)|W_k|$. Lemma~\ref{g:lem:area-domination} makes the other two
terms of \eqref{g:eq:area-coefficient} negligible after division by
$g$. The result follows from \eqref{g:eq:W} and $r\phi'(r)=u$.
\end{proof}

The diagonal series in \eqref{g:eq:area-diagonal} is thus the
Taylor series of $J$ at zero. Its real-analytic continuation gives
the limit at every positive density.

\subsection{The critical scales}

The pole pair alone gives a useful lower bound for unrestricted $n$.
In \eqref{p:eq:string-product}, each $b_{g,j}$ is nonnegative and
the last factor is at most $5g+2n-7$, so
$H_{g,n}\le(5g+2n-7)H_{g,n-1}$. The remaining terms of
\eqref{a:goujard} are nonnegative. This follows from the string
product in genus at least two and from the series
$\mathcal F_0''=1-s$, $\mathcal F_1=(1-s-\log s)/24$ in lower
genus. Keeping only the pole pair gives
\begin{equation}\label{g:eq:area-lower}
 c_{g,n}\ge\frac{n(n-1)}{4\pi^2(5g+2n-7)}
 \qquad(g\ge3,\ n\ge2).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:growing-poles}]
Write $M=-\pi^2/144$. For $n=o(g)$, \eqref{p:eq:uniform-log}
with $J=2$ gives
\begin{equation}\label{g:eq:two-orders}
 \begin{aligned}
 g\log V_{g,n}
 &= M+\frac{Mn^3}{24g}
 +O\left(\frac{(1+n)^2}{g}+\frac{(1+n)^4}{g^2}\right)\\
 &=M\left(1+\frac{n^3}{24g}\right)+o(1+n^3/g).
 \end{aligned}
\end{equation}
Dividing the error in the first line by $1+n^3/g$ gives
$O(g^{-1/3}+(1+n)/g)$, as is seen by splitting at $n=g^{1/3}$.
If $n/g^{1/3}\to t<\infty$, then $\log V_{g,n}=O(g^{-1})$, so
$V_{g,n}-1=\log V_{g,n}+O(g^{-2})$. Since $D/g\to6$, this gives
the first profile. If $n/g^{2/3}\to t<\infty$, division of
\eqref{g:eq:two-orders} by $g$ gives the third profile.
For $n/g^{2/3}\to\infty$ in the sublinear range,
$\log V_{g,n}\sim-\pi^2n^3/(3456g^2)$, so $V_{g,n}\to0$.
The same limit holds without the sublinear restriction. From
every subsequence we may extract a further one with $n/g$ converging
in $[0,\infty]$. The case of zero limit was just proved, and all
other cases follow from Proposition~\ref{g:prop:global}.

Now let $n/g^{1/3}\to\infty$. From each subsequence extract a
further one along which $n/g^{2/3}$ converges in $[0,\infty]$.
A positive or infinite
limit gives a limiting volume ratio strictly below one. For a zero
limit we have $V_{g,n}-1\sim\log V_{g,n}$ and
$g\log V_{g,n}\to-\infty$ by \eqref{g:eq:two-orders}.
In either case $D(V_{g,n}-1)\to-\infty$.

Finally, if $n\to\infty$ and $n=o(g)$, then
$r\sim n/(\lambda g)$, $W(r)=r^2+O(r^3)$ and $L(r)=\pi^2+O(r)$.
The error in \eqref{g:eq:area-saddle} divided by $gr^2$ is
$O(n^{-1/2}+n^{-3/2}+n^{-2})$, and $r/(gr^2)=O(n^{-1})$.
Thus
\[
 c_{g,n}-\frac14\sim\frac{g\lambda r^2}{4\pi^2}
 \sim\frac{n^2}{192g}.
\]
This gives the finite area profiles for growing $n$.
Bounded $n$ are covered by Theorem~\ref{thm:area-main}, and the
subsequence argument combines the two cases. When $n/\sqrt g\to\infty$,
the reciprocal of the lower bound in \eqref{g:eq:area-lower} is
$O(g/n^2+1/n)=o(1)$.
\end{proof}

\begin{corollary}\label{g:cor:thresholds}
For every sequence of nonnegative integers $n=n(g)$ as $g\to\infty$,
\[
 \begin{aligned}
 D(V_{g,n}-1)\longrightarrow-\pi^2/24
    &\quad\Longleftrightarrow\quad n=o(g^{1/3}),\\
 c_{g,n}\longrightarrow1/4
    &\quad\Longleftrightarrow\quad n=o(\sqrt g),\\
 V_{g,n}\longrightarrow1
    &\quad\Longleftrightarrow\quad n=o(g^{2/3}).
 \end{aligned}
\]
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:growing-poles} at $t=0$. Conversely, if
a critical ratio fails to tend to zero, it has a subsequence
converging to some $t\in(0,\infty]$. The corresponding profile
has a different value there.
\end{proof}

When $n/g\to\infty$, the Lyapunov identity
\eqref{a:lyapunov-identity} gives more. The Hodge norm bound
$0\le L^+_{g,n}\le g$ \cite[(3.7) and (3.10)]{EKZ} yields
$c_{g,n}=n/(6\pi^2)+O(g)$.

\section{Further questions}\label{sec:further-questions}

\subsection{Area constants beyond the principal family}
For a fixed bound on the number of simple poles, does the area
Siegel--Veech constant tend uniformly to $1/4$ on the non-hyperelliptic
components of all odd strata? This is the bounded-pole, odd-signature
case of \cite[Conjecture~2]{ADGZZ}. Chen, Goujard and M\"oller
express the area constant of an odd stratum as an intersection ratio
and describe its principal boundary
\cite[Corollary~1.3 and Sections~4 and~6.2]{CGMarea}.
Theorem~\ref{thm:odd-volume-main} gives uniform asymptotics for the
quadratic volume factors of large genus whose signatures remain odd
and have at most logarithmically many simple poles.
The area limit also requires estimates for the remaining factors and
for the sum over principal graphs, including exceptional configurations
with few singularities.

\subsection{One even zero}
Does the product asymptotic hold for
$\cQ(2,1^{4g-6+p},-1^p)$ with $p$ bounded? The order-two zero has
valency four in a ribbon diagram. A local ribbon graph containing
an odd-valent vertex still has a non-bipartite dual, as in
Lemma~\ref{o:lem:metric-lattice}. A component containing only the
even-valent vertex may have a bipartite dual. In this case the
perimeters satisfy a balance relation even before any cylinder ends
are paired. A volume estimate for
this family would also require a treatment of the even trace in the
Gaussian source.

\subsection{A prefactor at positive pole density}
For small positive $u=n/g$ we know the prefactor multiplying
$e^{gI(u)}$ as well as the exponential rate. Does the prefactor
formula extend uniformly to compact subintervals of $(0,\infty)$?
Proposition~\ref{g:prop:global} identifies the rate everywhere, but
the lower bound from one Hodge degree loses the contribution of the
nearby degrees that would be needed for this finer estimate.

\clearpage
\part*{Appendices}
\appendix

\section{The exact correction for two singularities}
\label{app:small-corners}

For $D=2g$ and $\ell=2$, Proposition~\ref{o:prop:wall} bounds
the mass of the one-cycle configurations without computing each
multiplicity. Here we give the exact cylinder polynomial.
Order the two labels so that $d_1<d_2$. Equality is impossible
since both orders are odd and their sum is divisible by four. For an ordered composition
$\bq=(q_1,\ldots,q_s)$ of $g$, use \eqref{o:eq:f2} to define
\begin{equation}\label{o:eq:joining}
 J(d_1,d_2;\bq)
 =\sum_{\substack{I\subseteq[s]\\
 c_I=d_1+2-4\sum_{i\in I}q_i>0}}
 c_I f_2(d_1,|I|+1)f_2(d_2,s-|I|+1).
\end{equation}
Then
\begin{equation}\label{o:eq:special}
 \mathcal E_\mu(t)
 =\frac{\pi\kappa_1\kappa_2}{2^{D+1}\Gamma(D)}
 \sum_{s=1}^{g}\frac1{4^ss!}
 \sum_{\substack{q_1+\cdots+q_s=g\\q_i\ge1}}
 J(d_1,d_2;\bq)
 \prod_{i=1}^s(2q_i-1)\Gamma(2q_i)A_{q_i}(t).
\end{equation}

\subsection{Admissibility on the cycle}
Use the chamber \eqref{o:eq:two-chamber}, and order the pieces
temporarily by increasing maximal cylinder label. After contracting
the pieces the cycle may be a loop, a pair of parallel edges or a
longer cycle. Each tree attached to it satisfies the parent-edge rule
of Section~\ref{sec:odd-volume}. Let $v_*$ be the cycle vertex reached
from the greatest piece $s$. If $v_*\ne s$, let $e_*$ denote the
end at $v_*$ of the tree edge towards $s$.

The two cycle attachments at every vertex other than $v_*$ have opposite
colors. If $c_-,c_+$ are the two cycle corners at $v_*$, the remaining
condition is the \emph{absolute} sign rule
\[
 \chi_{v_*}(c_-)=\chi_{v_*}(c_+)=
 \begin{cases}
  +1,&v_*=s,\\
  -\chi_{v_*}(e_*),&v_*\ne s.
 \end{cases}
\]
Thus both corners are black when $s$ lies on the cycle. Otherwise their
common color is opposite to the branch towards $s$. These rules, together
with the prescribed face degrees, are equivalent to admissibility.
Compare the weak admissibility criterion in \cite[Lemma~6.8]{MP}.
Here the coloring is fixed before the cycle positions are chosen,
so we must determine the sign at the special vertex as well.

Leaf elimination expresses each tree length as a signed sum of the
balances in its detached subtree. Its greatest index determines its sign
by \eqref{o:eq:superincreasing}, giving the parent-edge rules. Assume these
rules hold. The positive tree lengths leave effective cycle balances
\[
 \widetilde\delta_v
 =\delta_v-\sum_{e\text{ a tree edge at }v}\chi_v(e)z_e.
\]
Each is a signed sum over its rooted cluster. Since the clusters are
disjoint,
$|\widetilde\delta_{v_*}|>\sum_{v\ne v_*}|\widetilde\delta_v|$.
Its sign is positive if $v_*=s$ and equals $-\chi_{v_*}(e_*)$ otherwise,
because the positive branch length towards $s$ has leading term $+\delta_s$.

Every cofactor of an unbalanced signed-cycle matrix is $\pm1$, including
a loop or two-edge cycle. Its determinant has absolute value two, so its
inverse has entries $\pm1/2$. Dominance therefore allows setting the other
effective balances to zero without changing any length sign. In this
reduced system, positivity forces opposite attachment signs at the
nonspecial vertices. All cycle lengths then have equal magnitude. The
special pair must have sign $\operatorname{sgn}\widetilde\delta_{v_*}$.
Conversely, these signs give lengths $|\widetilde\delta_{v_*}|/2>0$.
Restoring the smaller balances preserves positivity. This proves the
criterion, including faces of degree one or three.

Each piece has a cyclic face word of length $2e_i=4q_i-2$, with alternating
corner colors. Specifying one required corner color leaves $e_i$ choices
of a cyclic root. The product
\begin{equation*}
 R_{\bq}=\prod_{i=1}^s e_i
\end{equation*}
is the rotation factor.
In particular the factors $e_i$ are retained before taking inverse
automorphism weights.

\subsection{Counting the joinings}
For $d_1,d_2\ge3$ the following count is the formula of
M\"oller and Prado \cite[Propositions~6.6 and~6.7, (64) and (66)]{MP}.
Their genus-zero coefficient comes from the isoresidual count of
Chen, Gendron, Prado and Tahar \cite[proof of Theorem~1.2]{CGPT}.
We give a direct proof for all odd orders $d_i\ge-1$.
The key is to sum over the position of the greatest piece before
extracting the two face degrees.

\begin{lemma}\label{o:lem:two-joinings}
For fixed indexed pieces, cylinder labels, endpoint lifts and the
chamber \eqref{o:eq:two-chamber}, the
number of admissible joinings before quotienting by automorphisms is
\begin{equation}\label{o:eq:joining-count}
 J(d_1,d_2;\bq)R_{\bq}.
\end{equation}
For $d_1=-1$ or $1$ the factor is
\begin{equation}\label{o:eq:small-order-count}
 J(d_1,d_2;\bq)=f_2(d_2,s+1).
\end{equation}
\end{lemma}
\begin{proof}
Write $N$ for the number of joinings and set
\[
 a=\frac{d_1+2}{2},\qquad b=\frac{d_2+2}{2},\qquad
 n_i=e_i+1=2q_i,\qquad a+b=\sum_{i=1}^s n_i .
\]
We record half the degree of each face. Thus $a,b$ are positive
half-integers and a tree piece $i$, including its parent edge,
adds $n_i$ to the exponent for its face. Mark the pieces by distinct
variables $u_i$, even when some genera agree. Put
$u_I=\prod_{i\in I}u_i$ and $n_I=\sum_{i\in I}n_i$.

\smallskip
\noindent\emph{Attaching the trees.}
Omit the greatest piece $s$ for the moment and put
\[
 H(z)=1+\sum_{i<s}u_i z^{n_i},\qquad
 \Delta(z)=H(z)-zH'(z),\qquad w=xH(w),\quad v=yH(v).
\]
Use the formal solutions with leading terms $x,y$, respectively.
For $I\subseteq[s-1]$, $k=|I|$ and $r\in\frac12+\ZZ$,
Lagrange inversion gives, when $r+n_I=a$,
\begin{equation}\label{o:eq:joining-lagrange}
 [x^a u_I]w^r=\frac{r}{a}\fall{a}{k},
 \qquad
 [x^a u_I]\frac{w^r}{\Delta(w)}=\frac{\fall{a}{k+1}}{a},
\end{equation}
where $\fall{a}{k}$ denotes a falling factorial. Both coefficients
vanish otherwise. Indeed, the substitution $x=z/H(z)$ in the
coefficient residue gives $dx/x=\Delta(z)\,dz/(zH(z))$.
We therefore take $[z^{a-r}u_I]$ in $\Delta H^{a-1}$ and
$H^{a-1}$, respectively. The first identity follows from
$\Delta H^{a-1}=H^a-z(H^a)'/a$. This calculation also applies to
negative $r$, since $a-r$ is integral. The same identities hold
with $(y,v,b)$ in place of $(x,w,a)$.

For an initial boundary of $2r>0$ corners and final degree $2a$,
Lemma~\ref{o:lem:rooted-joining} counts the attachments of $I$,
after removing $\prod_{i\in I}e_i$, by
\[
 2r f_2(d_1,k+1)=2^k[x^a u_I]w^r
 \qquad (r+n_I=a).
\]
This includes the empty forest. Hence substitution of $w,v$ for
$x,y$ attaches both forests with a factor two per tree piece
removed. To include $s$ in one of them, temporarily add $u_s z^{n_s}$
to $H$. Differentiating at $u_s=0$ gives
\[
 \dot w=\frac{w^{n_s+1}}{\Delta(w)},\qquad
 \dot v=\frac{v^{n_s+1}}{\Delta(v)}.
\]

\smallskip
\noindent\emph{Reading the cycle.}
Delete the attached trees and follow the oriented boundary of
face~1, starting at $v_*$. On each piece record the initial corner
of its arc on this face and the number of old sides traversed.
These data determine both cycle ends. An arc of $j$ old sides
has $j+1$ available corners. If both ends occupy the same old corner,
then $j=0$ when the entrance precedes the exit there and $j=2e_i$
otherwise. The empty arc has just one gap between the ends. Inserting
trees in the resulting gaps recovers the full order of insertions
in each old corner. The exit from each arc is paired with the entrance to
the next. This also reconstructs a loop or a pair of parallel edges.
The labelled face and its orientation determine the traversal,
so there is no division by two for reversal.

Count one cycle side per piece on each face. Away from $v_*$ the
arc on face~1 has $2l-1$ old sides by the opposite-color rule,
giving exponents $l,n_i-l$. At $v_*$ it has $2l$ old sides,
giving $l+1/2,n_i-l-1/2$. Define
\[
 P=\sum_{i<s}u_i\sum_{l=1}^{n_i-1}w^l v^{n_i-l},
 \qquad
 Q_s=\sum_{l=0}^{n_s-1} w^{l+1/2}v^{n_s-l-1/2}.
\]
We claim that
\begin{equation}\label{o:eq:joining-series}
 \frac{N}{2^{s-1}R_{\bq}}=[x^a y^b u_{[s-1]}]\mathscr N,\qquad
 \mathscr N=
 \frac{Q_s+\sqrt{w/v}\,\dot w\,\partial_wP
             +\sqrt{v/w}\,\dot v\,\partial_vP}{1-P},
\end{equation}
where the partial derivatives treat $w,v$ as independent.
The factor $(1-P)^{-1}$ enumerates the ordered string following
$v_*$, including the empty string. The squarefree coefficient
assigns each index exactly once, either to the cycle or to a forest.

If $s$ lies on the cycle, then $v_*=s$ and its initial corner
is black. Each other cycle piece allows either initial color.
For a cycle of $h$ pieces this gives $2^{h-1}$ choices after
removing the rotations. Together with $2^{s-h}$ from the forests
this accounts for $2^{s-1}$ and gives the term with $Q_s$.

Suppose instead that $s$ lies in the forest of face~1. Now all
$h$ cycle pieces allow either initial color. On the receiving
piece $i=v_*$, precisely $l$ corners of the arc of $2l$ old sides
have color opposite to its ends. The path to $s$ must start at
one of them. If the initial face degree is $2r$, then
\eqref{o:eq:restricted-tree-count} multiplies the unrestricted
forest count by $l/(2r)$. The extra factor two from the
colors makes this $l/r$. Consequently the marked forest replaces
$w^r$ by $(l/r)\partial_{u_s}w^r|_{u_s=0}=l w^{r-1}\dot w$.
Only the receiving piece is distinguished. Its monomial in $P$
must therefore be replaced by
\[
 \sqrt{w/v}\,\dot w\,\partial_w(u_i w^l v^{n_i-l})
 =l u_i\dot w\,w^{l-1/2}v^{n_i-l-1/2}.
\]
The other cycle pieces still form an unrestricted ordered string.
The omitted value $l=0$ allows no initial corner. Interchanging
the two faces gives the last term in \eqref{o:eq:joining-series}.

\smallskip
\noindent\emph{Extracting the degrees.}
Set $E=H(v)/v-H(w)/w$. Finite geometric sums give
\[
 1-P=\frac{wvE}{w-v},\qquad
 Q_s=\sqrt{wv}\,\frac{w^{n_s}-v^{n_s}}{w-v}.
\]
Differentiating the first identity yields
\[
 \frac{\partial_w P}{1-P}=\frac{v}{w(w-v)}-\frac{\Delta(w)}{w^2 E},
 \qquad
 \frac{\partial_v P}{1-P}=\frac{w}{v(v-w)}+\frac{\Delta(v)}{v^2 E}.
\]
In \eqref{o:eq:joining-series} the two terms involving $1/E$
cancel $Q_s/(1-P)$. Hence
\[
 \begin{aligned}
 \mathscr N
 &=\frac{\sqrt{wv}}{v-w}
   \left(\frac{v^{n_s}}{\Delta(v)}-\frac{w^{n_s}}{\Delta(w)}\right)\\
 &=\sum_{r\in\frac12+\ZZ_{\ge0}} w^r v^{-r}
   \left(\frac{v^{n_s}}{\Delta(v)}-\frac{w^{n_s}}{\Delta(w)}\right).
 \end{aligned}
\]
Here $w/v$ has $x$-order one, so the expansion is valid in
$\Q[[u_1,\ldots,u_{s-1}]]((y^{1/2}))((x^{1/2}))$.
Only $r\le a$ can contribute.

Let $I$ consist of the indices assigned to the $w$ factor, including
$s$ for the second term only. In both terms $r=a-n_I>0$ and
$b=n_{[s]\setminus I}-r$. If $s\notin I$, the first identity
in \eqref{o:eq:joining-lagrange} applies to $w^r$ and the second
to $v^{n_s-r}/\Delta(v)$. If $s\in I$, the second applies to
$w^{n_s+r}/\Delta(w)$ and the first to $v^{-r}$, whose factor
$-r/b$ cancels the minus sign. Thus
\[
 \frac{N}{R_{\bq}}
 =2^{s-1}\sum_{\substack{I\subseteq[s]\\ n_I<a}}
 \frac{(a-n_I)\fall{a}{|I|}\fall{b}{s-|I|}}{ab}
 =J(d_1,d_2;\bq).
\]
Indeed $c_I=2(a-n_I)$ and
$f_2(d_1,k+1)=2^{k-1}\fall{a}{k}/a$ even for $k=0$,
and likewise for $d_2$. This proves \eqref{o:eq:joining-count}.
For $d_1=-1$ or $1$ we have $a<2\le n_i$ for every $i$, so only
$I=\varnothing$ remains. This gives \eqref{o:eq:small-order-count},
including $g=s=1$, when $N=1$.
\end{proof}

To deduce \eqref{o:eq:special}, repeat the mass calculation in
Proposition~\ref{o:prop:wall}, now using \eqref{o:eq:joining-count}
in place of the bound. The count is independent of the priority
order, since \eqref{o:eq:joining} is symmetric in the indexed
genera. In particular, for each composition the product before
quadratic volume normalization is
\[
 \frac{J(d_1,d_2;\bq)}{s!}
 \prod_{i=1}^s\frac{(2q_i-1)\mathcal B_{q_i}(t)}{2}
 =\frac{J(d_1,d_2;\bq)}{4^ss!}
 \prod_{i=1}^s(2q_i-1)\Gamma(2q_i)A_{q_i}(t).
\]
Multiplying by $2^{D+1}/(\M(\mu)\Gamma(D))$ proves the formula.

\subsection{Examples in genera one to three}
By
\cite[Theorem~1.1 and Table~1]{Yak},
\[
 A_1(t)=\frac{\pi^2}{3}t,
 \qquad A_2(t)=\pi^4\left(\frac t{270}+\frac{t^2}{216}\right).
\]
Consider the sector of Figure~\ref{fig:marked-two-piece} with
one torus cylinder and two cylinders on the genus-two piece.
For the chosen labels, if the monogon lies on the genus-two piece its
loop has three black
corners to choose from. The bridge can meet any of the seven exterior
corners and must meet the black torus corner. This gives $21$ joinings.
If the monogon lies on the torus, either torus corner can carry its
loop. The bridge uses the opposite torus corner and any of the three
black corners of the genus-two piece. This gives six more. Their sum is
$27=R_{(1,2)}f_2(9,3)$, as in \eqref{o:eq:small-order-count}.
In the genus order $(1,2)$, the factor for the cylinder labels and
end orders is $\binom31\,2/(2^3 3!)=1/8$, including the Abelian
label factor $1/2!$. The two genus orders cancel the divisor $2!$
in \eqref{o:eq:special}. After summation over all label allocations
and both genus orders, the mass of this sector in physical volume units is
\[
 \frac{2^7}{\Gamma(6)}\frac{27}{4^2}
 \Gamma(2)\Gamma(4)\,[t]A_1(t)\,[t^2]A_2(t)\;t^3
 =\frac{\pi^6}{60}t^3,
\]
using the coefficients displayed above.

For the empty strata $\cQ(1,-1)$ and $\cQ(3,1)$ the special
contributions, in physical volume units, are respectively $2A_1(t)$
and $24A_2(t)+A_1(t)^2/2$, their entire connected algebraic values.
For $\cQ(5,-1)$ the special contribution is
$24A_2(t)+5A_1(t)^2/6$. Subtracting it from
$\pi^4(2t/9+5t^2/18)$ gives
\[
 Z_{(5,-1)}(t)=12\zeta(4)t+\frac83\zeta(2)^2t^2,
\]
whose total is $28\pi^4/135$ \cite[Appendix~A]{GoujardVol}.

Both types of wall occur for $\cQ(5,3)$. Here are the coefficients
in units of $\pi^6$, with all rows in the volume normalization of
$Z_\mu$. The first row follows by \eqref{o:eq:spectral-identity}
at $\bk=(7,5)$. The only nonempty quadratic core is $\cQ(5,-1)$,
giving $A_1(t)Z_{(5,-1)}(t)/20$ by \eqref{o:eq:sunflower}.
For the other three rows of corrections, \eqref{o:eq:joining} gives
$J=1,6,30$ for the lists $(3),(1,2),(1,1,1)$, respectively.
Their masses, including both orders when $s=2$, are $160A_3$,
$36A_1A_2/5$ and $A_1^3/12$, using \eqref{o:eq:special}
and the values in \cite[Theorem~1.1 and Table~1]{Yak}.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Contribution & $[t]$ & $[t^2]$ & $[t^3]$\\
\midrule
Completed & $47/945$ & $7/90$ & $5/108$\\
Quadratic core & $0$ & $1/450$ & $1/810$\\
Only Abelian pieces, $s=1$ & $64/2835$ & $2/45$ & $11/486$\\
\hphantom{Only Abelian pieces, }$s=2$ & $0$ & $2/225$ & $1/90$\\
\hphantom{Only Abelian pieces, }$s=3$ & $0$ & $0$ & $1/324$\\
\midrule
Actual & $11/405$ & $1/45$ & $2/243$\\
\bottomrule
\end{tabular}
\end{center}
Subtracting the four corrections gives
\[
 Z_{(5,3)}(t)/\pi^6=\frac{11t}{405}+\frac{t^2}{45}+\frac{2t^3}{243}.
\]
Its value $14/243$ at $t=1$ agrees with
\cite[Appendix~A, p.~2241]{GoujardVol}. At $t=1$ each correction agrees with the corresponding
entry in \cite[p.~5]{MP} after applying \cite[(56)]{MP}. For
$g=3$ and two singularities the conversion factor is
$-16\pi^6/15$, giving completed volume $73\pi^6/420$.
The probability generating function is obtained by dividing
$Z_{(5,3)}(t)$ by $Z_{(5,3)}(1)$.

\section{The signs of the Bernoulli--Catalan numbers}
\label{app:bernoulli-catalan}

Gibbons, Stokes and Veselov introduced the Bernoulli--Catalan
polynomials in their study of the delay Painlev\'e-I equation
\cite[Section~5]{GSV}. Write $Q_j^{\mathrm{BC}}$ for their polynomials.
They are determined by $Q_1^{\mathrm{BC}}(z)=z-1/2$ and
\[
 Q_j^{\mathrm{BC}}(z)=K(\partial_z)
     \sum_{r=1}^{j-1}Q_r^{\mathrm{BC}}(z)Q_{j-r}^{\mathrm{BC}}(z),
 \qquad K(v)=\frac{\tanh(v/2)}{v},\qquad j\ge2 .
\]
The associated numbers are
$\tau_j^*=Q_j^{\mathrm{BC}}(0)+Q_j^{\mathrm{BC}}(1)$.
Since $K$ is even, induction gives
$Q_j^{\mathrm{BC}}(1-z)=(-1)^jQ_j^{\mathrm{BC}}(z)$, so the
odd-indexed numbers vanish. The first two even-indexed values
are $\tau_2^*=1/12$ and $\tau_4^*=-23/576$.
Gibbons, Stokes and Veselov conjectured that the signs alternate at
every even index \cite[following~(5.6)]{GSV}.

\begin{theorem}\label{bc:thm:sign}
For every integer $m\ge1$,
\[
 (-1)^{m+1}\tau_{2m}^*>0.
\]
\end{theorem}

Our starting point is the integral identity of Gibbons, Stokes and
Veselov \cite[(5.7)]{GSV}. We use positivity in the Hodge recursion
to compare the even and odd terms in that integral. For $m\ge2$,
the two products involving $Q_1^{\mathrm{BC}}$ together dominate
the total contribution of the even pairs after integration.
The argument uses only formal power series.

Put $u_h(x)=[\varepsilon^{2h}]u(x,\varepsilon)$ in \eqref{p:eq:Miura},
so $u_0=1-s$ and $u_h(x)=q_h(s)$ for $h\ge1$, with $s=\sqrt{1-2x}$.
Write $a_h=u_h(0)$ for $h\ge1$. By \eqref{p:eq:q-exact},
\begin{equation}\label{bc:eq:positive}
 u_h=\frac1s\left(\sum_{r=1}^h b_r u_{h-r}^{(2r)}
         +\frac12\sum_{j=1}^{h-1}u_j u_{h-j}\right).
\end{equation}
Here $b_r$ is defined by \eqref{p:eq:symbols} and the derivatives
are in $x$. By Lemma~\ref{p:lem:positive}, $u_h$ for $h\ge1$ is a
positive linear combination of $s^{-d}$ with $4h\le d\le5h-1$.
Since $b_1=1/12$ and $1/s$ has nonnegative Taylor coefficients and
constant term one, the summand with $r=1$ gives
\begin{equation}\label{bc:eq:compare}
 u_h\succeq\tfrac1{12}u_{h-1}'',\qquad
 u_h'(0)\ge4h a_h,\qquad
 a_{h+1}\ge\tfrac43 h^2a_h\qquad(h\ge1).
\end{equation}
The symbol $\succeq$ denotes coefficientwise comparison in $x$.
The derivative bounds follow from \eqref{p:eq:Laurent-derivative},
in particular $u_h''(0)\ge4h(4h+2)a_h$.

\begin{lemma}\label{bc:lem:product}
For all $i,j\ge1$ one has $a_i a_j\le a_{i+j-1}/12$.
\end{lemma}
\begin{proof}
First we prove $a_h\le L_h:=4^{h-1}((h-1)!)^2/12$ by induction.
We have $a_1=L_1$. For $h\ge2$, divide \eqref{bc:eq:positive} at
$x=0$ by $L_h$. The term with $r=h$ is $b_h(4h-3)!!/L_h$.
It equals $1/16$ at $h=2$ and decreases thereafter, since
$b_{h+1}/b_h\le1/(4\pi^2)<1/36$ by \eqref{p:eq:symbols} and
$(4h-1)(4h+1)/(4h^2)<4$.
For $k=h-r\ge1$, the exponent bound and the induction hypothesis give
\[
 u_k^{(2r)}(0)
 \le L_k\prod_{v=0}^{r-1}(5k-1+4v)(5k+1+4v)
 \le L_k25^r\prod_{v=0}^{r-1}(k+v)^2.
\]
Since $L_h/L_k=4^r\prod_{v=0}^{r-1}(k+v)^2$, the remaining linear
terms contribute at most
\[
 \sum_{r\ge1}b_r(25/4)^r
 \le \frac{25/48}{1-25/144}=\frac{75}{119}.
\]
The quadratic terms contribute at most
\[
 \frac1{2L_h}\sum_{j=1}^{h-1}L_jL_{h-j}
 =\frac1{96(h-1)^2}\sum_{j=1}^{h-1}\binom{h-2}{j-1}^{-2}
 \le\frac1{96(h-1)}.
\]
The three bounds sum to less than one, completing the induction.

Suppose $i\le j$. Iterating \eqref{bc:eq:compare} gives
\[
 \frac{a_{i+j-1}}{a_j}
 \ge (4/3)^{i-1}\prod_{v=0}^{i-2}(j+v)^2
 \ge (16/3)^{i-1}((i-1)!)^2
 \ge 12L_i\ge12a_i,
\]
since $j+v\ge2(v+1)$ in this range. For $i=1$ the product is empty.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{bc:thm:sign}]
In the notation of \eqref{p:eq:Miura}, the generating function of
\cite[Theorem~7.2, (7.5)--(7.6)]{GSV} takes the form
\begin{equation}\label{bc:eq:series}
 \mathcal U(t):=u(i\varepsilon t,\varepsilon)
 =\sum_{d\ge1}(i\varepsilon)^d Q_d^{\mathrm{BC}}(t+1/2).
\end{equation}
Under this substitution $\varepsilon\partial_x=-i\partial_t$.
Since $2K(iv)=(1-\B(v))^{-1}$ and $2K(\partial_t)t=t$,
\eqref{p:eq:first} gives
$\mathcal U=i\varepsilon t+K(\partial_t)\mathcal U^2$.
The constant term in $\varepsilon$ vanishes and each coefficient
is a polynomial in $t$, so the recursion determines the series uniquely.
With $z=t+1/2$, the integral identity \cite[(5.7)]{GSV} now reads
\begin{equation}\label{bc:eq:average}
\begin{aligned}
 \sum_{m\ge1}(-1)^m\tau_{2m}^*\varepsilon^{2m}
 &=\mathcal U(-1/2)+\mathcal U(1/2)\\
 &=2\left.\bigl(\cos(\mathscr D)u\bigr)\right|_{x=0}
   =\int_{-1/2}^{1/2}\mathcal U(t)^2\dd t .
\end{aligned}
\end{equation}
One can also obtain the last equality by applying $2\sin(\mathscr D)/
\mathscr D$ to \eqref{p:eq:first} and setting $x=0$.
Indeed, $\sin(\mathscr D)/\mathscr D$ averages the translates by
$i\varepsilon t$ over this interval, and the linear term averages to zero.

Write $[\varepsilon^{2h}]\mathcal U=E_h$ and
$[\varepsilon^{2h+1}]\mathcal U=iZ_h$. Then $E_0=0$, $Z_0=t$, and
for $h\ge1$,
\[
 \begin{aligned}
 E_h(t)&=\sum_{v=0}^h\frac{(-1)^vt^{2v}}{(2v)!}u_{h-v}^{(2v)}(0),\\
 Z_h(t)&=\sum_{v=0}^h\frac{(-1)^vt^{2v+1}}{(2v+1)!}u_{h-v}^{(2v+1)}(0).
 \end{aligned}
\]
For $0\le t\le1/2$, \eqref{bc:eq:compare} bounds each successive
absolute term by the previous one times $12t^2/((d+1)(d+2))$,
where $d$ is the previous power of $t$. For $E_h$ the first
multiplier can be as large as $3/2$, but all subsequent multipliers
are at most $1/4$. The alternating sum starting at the second term
therefore lies between $-6t^2a_h$ and zero. Thus
$-a_h/2\le(1-6t^2)a_h\le E_h(t)\le a_h$, so $|E_h(t)|\le a_h$.
For $Z_h$ every multiplier is at most $1/2$, giving
$Z_h(t)\ge t(1-2t^2)u_h'(0)\ge0$.

For $m\ge2$ we have
\[
 [\varepsilon^{2m}]\mathcal U^2
 =\sum_{j=1}^{m-1}E_j E_{m-j}
   -\sum_{j=0}^{m-1}Z_j Z_{m-1-j}.
\]
By parity these bounds on $|E_j|$ and the nonnegativity of each
$Z_j Z_{m-1-j}$ hold throughout $[-1/2,1/2]$.
Lemma~\ref{bc:lem:product} bounds the first sum by $(m-1)a_{m-1}/12$.
Keeping the two terms with $j=0,m-1$ in the second sum and using
\eqref{bc:eq:average} and \eqref{bc:eq:compare} gives
\[
 \begin{aligned}
 (-1)^m\tau_{2m}^*
 &\le \frac{m-1}{12}a_{m-1}
    -2u_{m-1}'(0)\int_{-1/2}^{1/2}t^2(1-2t^2)\dd t\\
 &\le\left(\frac1{12}-\frac7{15}\right)(m-1)a_{m-1}<0.
 \end{aligned}
\]
Here the integral equals $7/120$. For $m=1$ the coefficient of
$\varepsilon^2$ in the integrand is $-t^2$, with integral $-1/12$.
\end{proof}

\begin{corollary}\label{cor:bernoulli-catalan}
As $m\to\infty$,
\[
 \tau_{2m}^*
 =(-1)^{m+1}\frac{\sqrt\pi}{12\sqrt3}\,
 \left(\frac{24}{\pi^3}\right)^{2m}
 \Gamma(2m-3/2)\bigl(1+O(m^{-1})\bigr).
\]
\end{corollary}

\begin{proof}
We estimate the cosine expression in \eqref{bc:eq:average} by
singularity analysis.
The contribution from $u_0(x)=1-\sqrt{1-2x}$ is convergent near
$\varepsilon=0$, since it is a sum of two evaluations at
$x=\pm i\varepsilon/2$. Its Borel transform is entire.

Use $h=\varepsilon/A$ and $p=\pi\kappa$ as in
Section~\ref{p:sec:arithmetic}. The scaled symbol of the cosine is
$F(\kappa)=\cos(\pi\kappa/2)$. Proposition~\ref{p:prop:calculus}
applies to the entire symbol $v\mapsto\cos(v/2)$ at each point of
the first Borel circle. Its Taylor polynomials also converge in the
past integrals by \eqref{p:eq:power-past}. Thus its action on the
positive-genus series has the bilateral continuation of
Proposition~\ref{p:prop:Delta}. The corresponding local expression is
an analytic matrix multiplier and an analytic Volterra integral of
the solution, together with an analytic source. Integrating the
convergent half-integer expansion preserves its form.
The effect on its variation is therefore given by
\eqref{p:eq:Laplace-symbol}. The symbol is even, so the transformed
Borel germ is odd and the two endpoints contribute equally to its
odd coefficients.

Normalize this variation by the leading relative Laplace monomial
of $u$ at $x=0$. By Lemma~\ref{p:lem:normal-order}, the coefficients
of $1$ and $h$ after applying the cosine are, respectively,
\[
 F(1),\qquad F(1)\phi_1(0)+\frac{F'(1)}6\frac{c_X(0)}{c(0)}
                         +\frac{F''(1)}{12}\kappa_X(0).
\]
Section~\ref{p:sec:coefficients} gives $c_X(0)/c(0)=1$.
Since $F(1)=F''(1)=0$ and $F'(1)=-\pi/2$, the first surviving
coefficient is $-\pi/12$ at order $h$.
By \eqref{p:eq:q-leading}, the leading Gamma coefficient of $u$ is
$B=(2/\pi)C_2=1/(2\sqrt{3\pi})$, multiplying
$A^{-2m}\Gamma(2m-1/2)$.
With $\alpha=1/2$, the index $k=0$ in
\eqref{p:eq:gamma-dictionary} vanishes after applying the cosine.
Apply Lemma~\ref{p:lem:transfer} through $R=1$ at index $2m-1$.
The constant $B$ already includes both Borel singularities. The
factor $2$ from \eqref{bc:eq:average} then gives
\[
 (-1)^m\tau_{2m}^*
 =-2\frac{\pi}{12}B A^{-2m}\Gamma(2m-3/2)
       +O\bigl(A^{-2m}\Gamma(2m-5/2)\bigr).
\]
Substituting $A=\pi^3/24$ and the value of $B$ gives the assertion.
\end{proof}

\section{The contribution of one horizontal cylinder}\label{app:one-cylinder}

A single diagram and the sum over a stratum give two useful
descriptions of the one-cylinder contribution. The formula for a
quadratic diagram is due to Delecroix, Goujard, Zograf and Zorich
\cite[Proposition~2.3]{DGZZone}. For their sum in the minimal
Abelian stratum see \cite[Corollary~2.6, (2.5)]{DGZZone}.
For principal quadratic strata with a fixed number of simple poles,
\cite[(6.45)]{DGZZhigher} gives the height-one asymptotic using
Aggarwal's estimates \cite{AggQ}.

To see the normalization directly, let $a$ and $b$ be the numbers
of saddle connections appearing twice on the upper and lower
boundaries, respectively, and let $l=D-a-b$ be the number appearing
on both. A positive diagram has $a,b\ge1$. Indeed if either vanishes,
equality of perimeters forces both to vanish and the gluing would
be by translations. Let $u$ be the common sum of the lengths on
each side counted by $a$ and $b$, and $z_1,\ldots,z_l$ the other
lengths. The width is $w=2u+\sum_i z_i$. In the integer metric
lattice, $u$ and all but one length on each of the two sides,
together with the $z_i$, are free integral coordinates. Integrating
over the two simplices, for $h>0$ we get
\[
 \int_{\KK_{\DD}} e^{-hw}\,d\lambda_{\DD}
 =h^{-l}\int_0^\infty
 \frac{e^{-2hu}u^{a+b-2}}{(a-1)!(b-1)!}\,\dd u
 =\frac{\binom{a+b-2}{a-1}}{2^{a+b-1}}\,h^{1-D}.
\]
Apply $-\partial_h$ and sum over positive integer $h$. This gives
\[
 I(\DD)=\frac{\binom{a+b-2}{a-1}}{2^{a+b-1}}(D-1)\zeta(D).
\]
The integral formula \eqref{o:eq:pairing-orbits} now recovers the
single-diagram result, with the labels already included. In particular
the factor passing from height one to all heights is $\zeta(D)$.

We next compute the sum over the full labelled stratum in the product
normalization. For $\ell\ge4$ the actual and completed sums agree
at one cylinder, as observed in \cite[Section~8.1]{DGY}. For two
singularities a purely Abelian wall may still contribute. Its
contribution is exponentially small by
Proposition~\ref{o:prop:special-bound}.

For a positive integer $m$ define
\[
 L_m(\bk)=[u^{2m}]\frac{1-u}{1+u}\prod_i(1+u^{\kappa_i}),\qquad
 r_m(D)=\frac{(2m-1)!!}{\prod_{j=1}^m(2D-2j+1)}.
\]

\begin{proposition}\label{o:prop:one-cylinder-expansion}
For fixed nonnegative integers $P,r$, uniformly over odd
signatures with at most $P$ poles as $D\to\infty$,
\[
 [t]x_\mu(t)=\frac{b_D\zeta(D)}{D}
 \left(1+\sum_{m=1}^{3r}(-1)^m L_m(\bk)r_m(D)
          +O_{P,r}(D^{-r-1})\right).
\]
Here $[t]x_\mu=V_\mu^{(1)}/\M(\mu)$ is the one-cylinder volume of the full
labelled stratum in the product normalization. Only multiplicities of
parts $\kappa_i\le6r$ enter the displayed finite sum.
\end{proposition}

\begin{proof}
A disconnected object has at least two cylinders, and each term with
both a quadratic core and an Abelian satellite has at least two.
Thus the exact relation is
\[
 [t]x_\mu=[t]\cZ_{\bk,D}-\one_{\ell=2}[t]\mathcal E_\mu
\]
by \eqref{o:eq:positive-decomposition}. The subtracted term is
$O(D^2 2^{-D})$ by Proposition~\ref{o:prop:special-bound}.
The single row in
\eqref{o:eq:spectral-identity} contributes $b_D\zeta(D)/D$, since
$[t]\Phi_{D/2}(t)=\zeta(D)/D$.

For a fixed tail $\tau$ of weight $m$, expand its Schur $Q$-function
along the large row as in \eqref{o:eq:fixed-tail-decomp}. Each term is
$q_nF$ with $n=D-m+j$, $0\le j\le m$, and $F$ a fixed insertion of
weight $m-j$. A monomial in $F$ of ordinary degree at least two cannot
contribute to $[t]\cU_t(q_nF)$ for $n>0$, since a single contraction
uses exactly two power sums. For $F=p_a$ only the linear part
$2p_n/n$ of $q_n$ can contribute, and only for odd $n$. The resulting
coefficient is $W_{an}/n=O_a(n^{a-1}2^{-n})$.
A constant insertion requires $j=m$. The part paired with $D-m$ in
the Pfaffian can transfer at most its own weight. Hence a constant
occurs only for $\tau=(m)$, and its term is $2(-1)^m q_D$.
The source coefficient \eqref{o:eq:a} for $(D-m,m)$ equals
$L_m(\bk)/4$ and its ratio \eqref{o:eq:R} is $r_m(D)$.
Relative to the single row, whose source coefficient is $1/2$, this
gives exactly the displayed term, up to an exponentially small error
for each fixed $m$.

Choose a fixed integer $M\ge32(r+4)$. The proof of
Lemma~\ref{o:lem:entropy-sum} with lower cutoff $M$ bounds the entropy
sum for $m\ge M$ by $O_M(D^{-M/32})$. Its prefactor at $T=1$ is
$O(D)$ by \eqref{o:eq:combined} and $b_D=O(\sqrt D)$. After division
by $b_D\zeta(D)/D\asymp D^{-1/2}$ the tail is $O_r(D^{-r-1})$.
For the finitely many defects $3r<m<M$, the insertion calculation above
bounds each linear gluing coefficient by $O_m(\zeta(D)/D)$.
Lemma~\ref{o:lem:source-endpoint} bounds its source times the
double-factorial ratio by $O_{P,m}(D^{-\lceil m/3\rceil})$, which
completes the estimate.
\end{proof}

For $p\le P$ put $C=\pi^2/24$. The corresponding one-cylinder
probability on the full stratum is $[t]x_\mu/x_\mu(1)$. Taking
$r=2$ above and inverting \eqref{r5:eq:intro-log-volume} gives
\[
 \begin{aligned}
 \frac{D}{b_D\zeta(D)}\,\frac{[t]x_\mu}{x_\mu(1)}
 &=
 \left(1+\sum_{m=1}^{6}(-1)^m L_m(\bk)r_m(D)\right)
 \left(1+\frac C D+\frac{C^2-F(p,X)}{D^2}\right)\\
 &\quad+O_P(D^{-3}).
 \end{aligned}
\]
Both factors are bounded, the first by the fixed-defect bound
just used. For the non-hyperelliptic component and its connected
lifts, \eqref{o:eq:component-error} changes the probability by
$O_{P,A}(D^{-A})$ for every fixed $A>0$.

\section*{AI methodology}
We used OpenAI's ChatGPT to assist with literature searches, reference
checks, review of derivations, preparation of scripts for symbolic and
numerical checks, and manuscript editing. ChatGPT also contributed
mathematical arguments and drafted portions of proofs. The authors take
responsibility for the mathematical arguments, references, and presentation.

\renewcommand{\bibfont}{\small\raggedright}
\setlength{\bibsep}{2pt plus .2pt}

\end{document}